\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amscd,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,needspace}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A proof of the HLRV conjecture},pdfauthor={Qiyue Tang},pdfsubject={Mixed Hodge polynomials of generic semisimple character varieties}}
\usepackage[margin=2.5cm]{geometry}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf{Q}}
\newcommand{\C}{\mathbf{C}}
\newcommand{\Z}{\mathbf{Z}}
\newcommand{\A}{\mathbf{A}}
\newcommand{\Gm}{\mathbf{G}_m}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\LL}{\mathbb{L}}
\newcommand{\TT}{\mathbf{T}}
\newcommand{\Th}{\vartheta}
\newcommand{\La}{\Lambda}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\MHM}{\operatorname{MHM}}
\newcommand{\MMHM}{\operatorname{MMHM}}
\newcommand{\MHS}{\operatorname{MHS}}
\newcommand{\MMHS}{\operatorname{MMHS}}
\newcommand{\pH}{{}^{p}\!\mathcal{H}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\fib}{\operatorname{fib}}
\newcommand{\cofib}{\operatorname{cofib}}
\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Bun}{\operatorname{Bun}}
\newcommand{\Quot}{\operatorname{Quot}}
\newcommand{\Hilb}{\operatorname{Hilb}}

\newcommand{\GL}{\operatorname{GL}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\vir}{\mathrm{vir}}
\renewcommand{\ss}{\mathrm{ss}}
\newcommand{\sslash}{\mathbin{/\mkern-6mu/}}
\newcommand{\nil}{\mathrm{nil}}
\newcommand{\DR}{\mathrm{DR}}
\newcommand{\cS}{\mathscr{S}}
\newcommand{\cI}{\mathscr{I}}
\newcommand{\cJ}{\mathscr{J}}
\newcommand{\cP}{\mathscr{P}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\eps}{\varepsilon}
\newcommand{\into}{\hookrightarrow}
\newcommand{\xto}[1]{\xrightarrow{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title{A proof of the HLRV conjecture}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 28, 2026; revision R19}
\subjclass[2020]{Primary 14D20, 14C30; Secondary 14H60, 05E05}
\keywords{Character variety, mixed Hodge polynomial, Higgs bundle, Macdonald polynomial}
\begin{document}
\begin{abstract}
We prove the Hausel--Letellier--Rodriguez-Villegas conjecture on the mixed Hodge polynomials of generic semisimple $\mathrm{GL}_n$ character varieties.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\section{Introduction}
\label{intro:history}

The Hausel--Letellier--Rodriguez-Villegas conjecture predicts the
compactly supported mixed Hodge polynomial of a generic semisimple
$\GL_n$ character variety from a generating series of modified
Macdonald polynomials \cite[Conjecture 1.2.1]{HLRV}.  The
$E$-polynomial and Poincar\'e polynomial specializations are known
\cite{HLRV,MellitPoincare}; the full formula retains their joint
weight and cohomological grading.  Section~\ref{main:statement}
specifies the target, including arbitrary genus, rank, multiplicity
profile and generic eigenvalues.

The proposed proof follows the refined stable-pair program of
\cite{CDP,CDDP}.  It has three geometric inputs and one local
combinatorial calculation.  Their dependencies are separated below
so that a local identity is not used as a substitute for a global
comparison.

\smallskip
\noindent\textbf{Ordinary-curve comparison (Sections 3--12).}
A sufficiently positive quotient of $K_C\oplus\OO_C$ gives the
critical comparison between two local Calabi--Yau threefolds.
Sections 4--5 construct the physical model, its orientation and
the coefficient formalism.  Sections 6--7 construct stability-change
maps and Hecke operators on the complete comparison arrow; a
finite-band argument then removes its cofiber in the specified
support quotient.  Sections 8--12 supply the independent source
support, primitive extraction, punctual calculation and global Fock
assembly.  The finite symmetric actions and both gradings are
retained throughout.

\smallskip
\noindent\textbf{Root geometry and the Cauchy identity
(Sections 13--16).}
Rank, Euler characteristic and every isotropy multiplicity are
retained.  The positive support theorem is proved directly with
the marked points fixed: the bad marked-fiber locus has one extra
codimension in each integral equigeneric stratum.  The resulting
primitive calculation and two-pointed genus-zero pairing produce
the geometric Cauchy identity.

\smallskip
\noindent\textbf{Identification of the local vertex
(Sections 17--23).}
The local symmetric function is defined from the deformation
character.  Signed lattice identities give a finite-capacity
quotient for every nested block, including the zero-height boundary.
This proves every dominance inequality with the other variables
retained.  The single triangular direction, the geometric Cauchy
identity and the one-letter value identify the modified Macdonald
polynomial.

\smallskip
\noindent\textbf{Betti realization (Sections 24--28).}
The surface Hecke algebra of \cite[Sections 4--7]{HMMS} supplies
the operator construction; its geometric hypotheses in low genus,
the zero-residue restriction and the partial-flag transfer are
proved separately.  Normalized universal curve and flag classes
then compare centered perversity with Betti weight at finite-order
unitary parameters, using \cite{Shende}.  Relative toric strata and
Springer sign extraction \cite{MellitToric} address variation of
all generic eigenvalues.  Finally, purity separates compactly
supported degrees at a fixed perverse index, allowing the hook
substitution and duality calculation of Section 28.

\section{The character-variety formula}
\label{main:statement}

We prove the mixed Hodge formula of
\cite[Conjecture 1.2.1]{HLRV}. We begin by fixing its geometric
data and symmetric-function conventions.

Fix integers $g\geq0$, $m\geq1$, and $n\geq1$. For each
$p\in\{1,\ldots,m\}$ let
$\mu^p=(\mu^p_1,\ldots,\mu^p_{\ell_p})$ be a partition of $n$.
Choose pairwise distinct numbers $\xi_{p,1},\ldots,\xi_{p,\ell_p}
\in\C^*$, and let $\mathcal C_p\subset\GL_n(\C)$ be the semisimple
conjugacy class with these eigenvalues and multiplicities.
The tuple is \emph{generic} if
\begin{equation}\label{main:genericity}
 \prod_{p,a}\xi_{p,a}^{\mu^p_a}=1,
 \qquad
 \prod_{p,a}\xi_{p,a}^{\nu^p_a}\ne1
\end{equation}
whenever $0\leq\nu^p_a\leq\mu^p_a$ and
$\sum_a\nu^p_a=r$ for every $p$, with $0<r<n$.
Write $\boldsymbol\mu=(\mu^1,\ldots,\mu^m)$ and define
\begin{equation}\label{main:character-variety}
 \mathcal M_{\boldsymbol\mu}
 =\left\{(A_i,B_i,M_p)\in\GL_n(\C)^{2g}
        \times\prod_{p=1}^m\mathcal C_p:
        \prod_{i=1}^g[A_i,B_i]\prod_{p=1}^mM_p=I_n\right\}
        \sslash\GL_n(\C).
\end{equation}
Here $[A,B]=ABA^{-1}B^{-1}$ and the quotient is for simultaneous
conjugation. A common invariant subspace of dimension $0<r<n$
would meet the eigenspaces of $M_p$ in dimensions $\nu^p_a$.
Taking the determinant of the relation on this subspace gives
$\prod_{p,a}\xi_{p,a}^{\nu^p_a}=1$, contrary to
\eqref{main:genericity}. Every representation is therefore
irreducible, and its commuting endomorphisms are scalars.

\begin{lemma}\label{main:relation-smoothness}
At an irreducible point of the relation variety, the differential
of the relation map to $\operatorname{SL}_n$ is surjective.
The relation variety and its geometric $\operatorname{PGL}_n$
quotient are smooth at that point.
\end{lemma}

\begin{proof}
Write $\operatorname{Ad}_A Z=AZA^{-1}$ and use right logarithmic
tangent coordinates with the trace pairing on $\mathfrak{gl}_n$.
For $c=[A,B]$, put $a=\dot A A^{-1}$ and $b=\dot B B^{-1}$.
Differentiation gives
\[
 \dot c c^{-1}
 =(1-\operatorname{Ad}_{ABA^{-1}})a
   +(\operatorname{Ad}_A-\operatorname{Ad}_c)b.
\]
If $Z$ annihilates this image, set $K=ABA^{-1}$ and
$U=\operatorname{Ad}_{A^{-1}}Z$. The two tangent equations give
\[
 \operatorname{Ad}_K Z=Z,\qquad
 U=\operatorname{Ad}_{c^{-1}}Z=\operatorname{Ad}_B Z.
\]
The first equation also gives $\operatorname{Ad}_B U=U$.
Substituting $U=\operatorname{Ad}_B Z$ and applying
$\operatorname{Ad}_{B^{-1}}$ yields
$\operatorname{Ad}_B Z=Z$. Thus $U=Z$, and $Z$ commutes with
both $A$ and $B$.

In the product relation, the right logarithmic differential of
each factor is conjugated by the preceding product. Beginning with
the first commutator, the calculation just made shows successively
that an annihilating covector commutes with every $A_i,B_i$;
the preceding products then fix that covector. The tangent space
to the conjugacy class of $M_p$ has right logarithmic image
$(1-\operatorname{Ad}_{M_p})\mathfrak{gl}_n$. The same induction
shows commutation with every $M_p$. Conversely, a common commuting
endomorphism annihilates each term of the differential.

The common centralizer is $\C I_n$. The determinant of the
relation map is identically one, and the trace pairing identifies
$\mathfrak{sl}_n^*$ with $\mathfrak{gl}_n/\C I_n$.
The differential to $\mathfrak{sl}_n$ therefore has zero
annihilator and is surjective. Irreducibility makes all
conjugation orbits closed and the effective $\operatorname{PGL}_n$
action free. The stable geometric quotient is an \'etale locally
trivial $\operatorname{PGL}_n$ torsor, so smoothness descends to it.
\end{proof}

Subtracting the dimension $n^2-1$ of the relation target and then
that of $\operatorname{PGL}_n$ shows that a nonempty
$\mathcal M_{\boldsymbol\mu}$ is smooth affine of dimension
\begin{equation}\label{main:dimension}
 d_{\boldsymbol\mu}
 =2(g-1)n^2+2+
       \sum_{p=1}^m\left(n^2-\sum_a(\mu^p_a)^2\right).
\end{equation}
This integer is even, since $n^2-\sum_a(\mu^p_a)^2$ is even
for every $p$. Empty varieties have zero cohomology.

Let $X_1,\ldots,X_m$ be independent alphabets. We use symmetric
functions over $\Q(z,w)$, completed in total alphabet degree.
For $X=(x_1,x_2,\ldots)$,
put $p_j[X]=\sum_i x_i^j$ and
$h_r[X]=\sum_{i_1\leq\cdots\leq i_r}x_{i_1}\cdots x_{i_r}$,
with $h_0=1$. For a partition $\rho$, put
$p_\rho=\prod_a p_{\rho_a}$, $h_\rho=\prod_a h_{\rho_a}$,
and $z_\rho=\prod_{j\geq1}j^{m_j(\rho)}m_j(\rho)!$, where
$m_j(\rho)$ counts the parts equal to $j$.
The monomial function $m_\rho$ is the sum of the distinct monomials
whose positive exponents are the parts of $\rho$.
Use the Hall pairing
$\langle p_\rho,p_\sigma\rangle=\delta_{\rho\sigma}z_\rho$
and its product on independent alphabets.
For a partition $\lambda$, write $|\lambda|=\sum_i\lambda_i$
and $\|\lambda\|^2=\sum_i\lambda_i^2$. The arm $a_b$ and
leg $l_b$ of a box $b$ count the boxes to its right and below;
its hook length is $h_b=a_b+l_b+1$. For partitions of the same
size, write $\rho\leq\lambda$ in dominance order when
$\sum_{i=1}^k\rho_i\leq\sum_{i=1}^k\lambda_i$ for every $k$.

For independent parameters $q,t$, the modified Macdonald function is
\begin{equation}\label{main:macdonald-convention}
 \widetilde H_\lambda[X;q,t]
 =t^{n(\lambda)}
 J_\lambda\!\left[\frac{X}{1-t^{-1}};q,t^{-1}\right],
 \qquad n(\lambda)=\sum_{i\geq1}(i-1)\lambda_i.
\end{equation}
Here $J_\lambda=c_\lambda P_\lambda$,
$c_\lambda(q,t)=\prod_b(1-q^{a_b}t^{l_b+1})$, and
$P_\lambda$ is monic triangular in the monomial basis with respect
to dominance order and orthogonal for
\[
 \langle p_\rho,p_\sigma\rangle_{q,t}
 =\delta_{\rho\sigma}z_\rho
       \prod_j\frac{1-q^{\rho_j}}{1-t^{\rho_j}}.
\]
 The plethystic substitution in \eqref{main:macdonald-convention}
is defined by
$p_j[X/(1-t^{-1})]=p_j[X]/(1-t^{-j})$.
In particular $\widetilde H_\lambda[1;q,t]=1$.

For a formal series $F$ with constant term $1$, its plethystic
logarithm is
\begin{equation}\label{main:plethysm}
 \Log F=\sum_{r\geq1}\frac{\mu_{\mathrm{Mob}}(r)}r\log\psi_r(F),
 \qquad
 \psi_r(z,w,p_j[X_p])=(z^r,w^r,p_{rj}[X_p]),
\end{equation}
where $\mu_{\mathrm{Mob}}$ is the M\"obius function and $\log$
is the formal logarithm. Every coefficient of a prescribed
positive alphabet degree is a finite expression. If an auxiliary
rank variable $R$ is introduced, then $\psi_r(R)=R^r$.

Define
\begin{align}
 \mathcal H^g_\lambda(z,w)
 &=\prod_{b\in\lambda}
     \frac{(z^{2a_b+1}-w^{2l_b+1})^{2g}}
     {(z^{2a_b+2}-w^{2l_b})(z^{2a_b}-w^{2l_b+2})},
       \label{main:hook}\\
 \Omega_{g,m}(z,w;X_1,\ldots,X_m)
 &=\sum_\lambda\mathcal H^g_\lambda(z,w)
       \prod_{p=1}^m\widetilde H_\lambda[X_p;z^2,w^2],
       \label{main:cauchy-series}\\
 \mathbb H_{\boldsymbol\mu}(z,w)
 &=(z^2-1)(1-w^2)
       \left\langle\Log\Omega_{g,m},
                     \prod_{p=1}^m h_{\mu^p}[X_p]\right\rangle.
       \label{main:Hmu}
\end{align}
The empty partition contributes $1$ to $\Omega_{g,m}$.

For a complex algebraic variety $Y$, let $W$ and $F$ denote the
weight and Hodge filtrations on its cohomology and put
\[
 h_c^{a,b;D}(Y)=
 \dim_{\C}\Gr_F^a\Gr^W_{a+b}H_c^D(Y,\C).
\]
Write
\[
 H_c(Y;x,y,u)=\sum_{a,b,D}h_c^{a,b;D}(Y)x^ay^bu^D.
\]
If the cohomology is Hodge--Tate, these numbers vanish for
$a\ne b$. Put $Q=xy$ in this case and write $H_c(Y;Q,u)$.

The primitive central-twist case is obtained by taking
$m=1$, $\mu^1=(n)$, and $\xi_{1,1}$ a primitive $n$th root of unity.

\begin{theorem}\label{main:hlrv}
For every generic tuple of semisimple conjugacy classes as above,
the compactly supported cohomology of
$\mathcal M_{\boldsymbol\mu}$ is Hodge--Tate, and
\begin{equation}\label{main:hlrv-formula}
 H_c(\mathcal M_{\boldsymbol\mu};Q,u)
  =(u\sqrt Q)^{d_{\boldsymbol\mu}}
       \mathbb H_{\boldsymbol\mu}
                 (-Q^{-1/2},u\sqrt Q).
\end{equation}
The polynomial is independent of the generic eigenvalues.
Moreover,
$\mathbb H_{\boldsymbol\mu}(-z,w)\in\Z_{\geq0}[z,w]$.
If the variety is nonempty, this polynomial has degree
$d_{\boldsymbol\mu}$ in each variable. Its pure compactly
supported part satisfies
\begin{equation}\label{main:pure-part}
 \sum_k h_c^{k,k;2k}(\mathcal M_{\boldsymbol\mu})Q^k
 =Q^{d_{\boldsymbol\mu}/2}
                \mathbb H_{\boldsymbol\mu}(0,\sqrt Q).
\end{equation}
\end{theorem}

The theorem includes divisible multiplicity profiles and every
generic choice of eigenvalues.

\section{The ordinary-curve construction}
\label{ordinary:construction}

Let $C$ be a smooth projective connected complex curve of genus $g\geq0$,
and write $K_C$ for its canonical line bundle.
For a positive integer $n$ and a primitive $n$th root of unity $\zeta$, set
\begin{equation}\label{eq:character-variety}
 \cM_{g,n}=
 \left\{(A_1,B_1,\ldots,A_g,B_g)\in\GL_n(\C)^{2g}:
       \prod_{j=1}^{g}[A_j,B_j]=\zeta I_n\right\}\sslash\GL_n(\C).
\end{equation}
Here $[A,B]=ABA^{-1}B^{-1}$ and $\sslash$ denotes the affine
geometric invariant theory quotient for simultaneous conjugation.
Put $N_n=(g-1)n^2+1$. For $g\geq1$, this twisted character variety
is smooth of complex dimension $2N_n$.
The Hodge--Tate assertion is recovered from the weight comparison at the end of the construction.
We write $W$ for Deligne's weight filtration, use ordinary cohomology,
and set
\begin{equation}\label{eq:mixed-polynomial}
 H(\cM_{g,n};q,t)=
 \sum_{D,k}\dim\Gr^W_{2k}H^D(\cM_{g,n},\Q)\,q^kt^D.
\end{equation}

We use the arm, leg, and hook lengths fixed in
Section~\ref{main:statement}, and the factor
$\mathcal H^g_\lambda(z,w)$ of \eqref{main:hook}.
With $R$ a formal rank variable, define
\begin{align}
 \Omega(R;z,w)&=\sum_{\lambda}R^{|\lambda|}\mathcal H^g_\lambda(z,w),\label{eq:omega}\\
 \overline H_n(z,w)&=(z^2-1)(1-w^2)[R^n]\Log\Omega(R;z,w).
 \label{eq:hrv-function}
\end{align}
The empty partition contributes $1$. Here $\mu_{\mathrm{Mob}}$ denotes the M\"obius
function and $\Log$ is the plethystic
logarithm for the Adams operations
$\psi_d(R,z,w)=(R^d,z^d,w^d)$; explicitly,
\begin{equation}\label{eq:plethystic-log}
 \Log F=\sum_{d\geq1}\frac{\mu_{\mathrm{Mob}}(d)}d
          \log F(R^d;z^d,w^d).
\end{equation}

\begin{theorem}\label{thm:hrv}
For every $g\geq2$ and every $n\geq1$,
\begin{equation}\label{eq:hrv-main}
 H(\cM_{g,n};q,t)
  =(t\sqrt q)^{2N_n}
    \overline H_n\!\left(\sqrt q,-\frac1{t\sqrt q}\right).
\end{equation}
The expression on the right is independent of the choice of the
square root and is a polynomial in $q,t$.
\end{theorem}

\subsection{Notation and coefficients}

For the proof of Theorem~\ref{thm:hrv}, assume $g\geq2$ and put
$h=g-1$. Choose a maximal rank for the argument; every construction
below is coefficientwise in this finite rank range. Choose a line
bundle $L$ of sufficiently large even degree $\ell$ and sections
\begin{equation}\label{eq:positive-quotient}
 q_0=(a,b):\OO_C\oplus K_C\twoheadrightarrow L,
 \qquad A=K_CL^{-1}.
\end{equation}
Such sections exist without common zero for $\ell$ sufficiently
large. The extension class of
$0\to A\to\OO_C\oplus K_C\to L\to0$ is
$\alpha_q\in H^1(C,K_CL^{-2})$. The two threefolds
\begin{equation}\label{eq:physical-rows}
 X_0=\Tot_C(L\oplus A),\qquad
 X_1=\Tot_C(K_C\oplus\OO_C)
\end{equation}
have the volume forms induced by their determinant identifications
with $K_C$. Write
\begin{equation}\label{eq:rank-constants}
 B_r=\ell r^2,\qquad
 a_r=-hr-\frac{\ell r(r-1)}2,\qquad
 \alpha_r=\frac{a_r}{r},\qquad
 c_r=\alpha_r-\frac1{2r},\qquad N_r=hr^2+1.
\end{equation}
The symbol $a_r$ in \eqref{eq:rank-constants} is unrelated to an arm
length $a_b$.

For a line bundle $D$ on $C$, set
$\cA_r^D=\bigoplus_{j=1}^rH^0(C,D^j)$.
The Hitchin map records the coefficients of the characteristic
polynomial, using the same convention for all $D$.
Multiplication of monic spectral polynomials defines the finite
addition maps
\begin{equation}\label{eq:spectral-addition}
 \operatorname{add}:\prod_{\nu}\cA_{r_\nu}^D\longrightarrow\cA_r^D,
 \qquad \sum_\nu r_\nu=r.
\end{equation}
Their finiteness will also be proved directly below. We use
$\Exp_{\operatorname{add}}$ and $\Sym_{\operatorname{add}}$ for the
symmetric-power operations using these maps, including their
finite permutation projectors.

We write $\MHS$ for rational mixed Hodge structures,
$\MHM(Y)$ for rational algebraic mixed Hodge modules on $Y$, and
$\MMHM(Y)$ for their monodromic version; put
$\MMHS=\MMHM(\mathrm{pt})$. The symbol $t_0$ denotes classical
truncation, and $\IC_Y$ is the perverse-normalized intersection
complex. All six operations are derived. The notation $\omega_Y$ denotes the Hodge dualizing complex,
$\mathbb D$ denotes Verdier duality, and $\pH^i$ denotes perverse
cohomology. We use the perverse normalization of monodromic vanishing
cycles $\phi_f$. When taking
vanishing cycles and their products, we use the conventions of
\cite{DM}. Set
\begin{equation}\label{eq:tate-conventions}
 \TT=\Q(-1),\qquad \LL=\TT[-2],\qquad
 \Th^2=\TT,\qquad \La=\Th[-1].
\end{equation}
For every integer $m$, write $\TT^{m/2}=\Th^m$ and
$\LL^{m/2}=\La^m$.
The tensor product in $\MMHM$ is the monodromic convolution product.
The half-Tate object $\Th$ has even self-symmetry; $\La$ has odd
self-symmetry. Thus $\La^2=\LL$. We prove the relevant permutation
calculation in Section~\ref{sec:fock}. The intrinsic weights are
$\wt(\Th)=1$ and $\wt(\La)=0$. For a pure complex $K$ of weight
$w$, $\pH^i(K)$ is pure of weight $w+i$.

The ordinary embedding $\MHM(Y)\to\MMHM(Y)$ is exact, fully
faithful, and monoidal. It has an exact fiber realization to
ordinary mixed Hodge modules on its image. We use this to return to
ordinary coefficients only after proving that the objects in question
belong to that image. All preceding products are formed in $\MMHM$.
If $K$ has bounded finite-dimensional cohomology, $[K]$ denotes its
alternating class in $K_0(\MHS)$ or $K_0(\MMHS)$, as appropriate.
Square brackets around a complex, such as $[P_i[-i]]$, always
retain its Hodge structure.

For a smooth moduli space, $\Q[d]$ denotes its constant Hodge module
normalized in complex dimension $d$. For an oriented critical moduli
space $Y$, $\Phi_Y$ is its normalized monodromic Donaldson--Thomas
coefficient. On a smooth zero-potential critical chart its value is
the corresponding constant object with the normalization
\eqref{eq:tate-conventions}. The construction and all orientation
maps used in this paper are given in Section~\ref{sec:physical}.

\subsection{Moduli and the two support categories}

A compactly supported stable pair on $X_i$ is a map
$\OO_{X_i}\to F$ with $F$ pure of dimension one and zero-dimensional
cokernel. For $r\geq1$, write $P_{r,\chi}(X_i)$ for its moduli space,
where the pushdown of $F$ to $C$ has rank $r$ and Euler characteristic
$\chi$. All stable-pair moduli and their characteristic-nil loci below,
including those on root curves, use this positive-rank convention.
Their generating series have an adjoined rank-zero unit in Euler
characteristic zero; this unit is not a stable pair with $F=0$.
The framed stack used to compare stability chambers is the derived
stack of surface pairs on $S=\Tot_C(L)$, with its two additional
dual fields in the critical model. Its ordinary surface data are
\begin{equation}\label{eq:surface-data}
 (E,\Theta,s),\qquad
 \Theta:E\longrightarrow E\otimes L,\quad
 s:\OO_C\longrightarrow E.
\end{equation}
Here $E$ is a vector bundle. The additional fields, the relation
variable, and the coherent realization of its framing are described
in Section~\ref{sec:physical}. We use Euler slope
$\mu(E)=\chi(E)/\rk(E)$ and the Harder--Narasimhan filtration of
the $L$-Higgs pair $(E,\Theta)$. A cutoff $c$ means
$\mu_{\min}(E,\Theta)>c$. The symbol $\cP_{r,\chi}(c)$ denotes
the corresponding nonzero-section surface window.
The potential is
\begin{equation}\label{eq:quadratic-potential}
 g_q(E,\Theta)=\frac12
       \langle\alpha_q,\Tr(\Theta^2)\rangle.
\end{equation}
It factors through a function $g_{\cA}$ on $\cA_r^L$.

For a rank partition $\nu=(r_1,\ldots,r_s)$ of $r$, let
$\Sigma_\nu\subset\cA_r^L$ be the image of spectral addition.
There are two different Serre subcategories of the perverse heart
$\MMHM(\cA_r^L)$ in the argument. The category $\cS_r$ consists
of objects whose simple constituents have strict supports among
the $\Sigma_\nu$. It includes the single rank-$r$ semistable
unframed coefficient. The category $\cI_r$ is the Serre
subcategory generated by the perverse constituents of the
finite-addition convolutions of the framed and unframed
coefficients occurring in the proper flag correspondences,
with at least two positive-rank factors, all of rank less than
$r$. In taking these generators we first perform the indicated
shifts, Tate twists, and source vanishing-cycle operations,
and then take perverse cohomology and its simple constituents.
In particular $\cI_1=0$. For either category $\cJ$, let
$D_{\cJ}$ denote the complexes whose perverse cohomology
objects all belong to $\cJ$.

Direct images from the intermediate stacks can be unbounded on one
side. Statements about them are always made in a fixed perverse
degree. Grothendieck classes are taken at the bounded proper
endpoints. A finite-type smooth presentation gives a common lower
standard bound on the ordinary pullbacks to its \v Cech nerve.
The $m$th totalization fiber has this bound increased by $m$;
therefore only finitely many levels contribute in any fixed degree.
On the finite-dimensional Hitchin base, the same observation gives a
finite Postnikov range for each fixed perverse degree of a finite
convolution. All Grothendieck classes used later belong to bounded
proper stable-pair or Hitchin endpoints.

\subsection{Established inputs}
For a sufficiently positive effective $L$, the positive Hitchin
support theorem and cohomological $\chi$-independence hold in the
derived category of mixed Hodge modules
\cite[Theorems 0.1 and 0.4]{MSChi}. The smooth-stack integrality
theorem of \cite[Theorem 10.2.7 and Lemma 10.2.9]{BDIKP}, with its commutative
cotangent orientation, applies to the fixed-slope positive Higgs
stack. Section~\ref{sec:source} verifies its hypotheses and fixes
the scalar stabilizer parameter.

The integral localization theorem of
\cite[Corollary 7.19 and Remark 7.20]{KPS} supplies the morphism for filtered
oriented $3$-Calabi--Yau objects. We use its chart-level monodromic
Hodge realization together with the specialization exchange of
\cite{Descombes}. The smooth descent and the comparison of
orientations are included below. We use conductor transversality
only over a smooth parameter base. The all-length Hilbert
smoothness implication of \cite[Theorem 4.16(3)]{MSV}, including
reducible fibers, is proved directly below from the local
matrix and Fitting-ideal calculations of \cite{FGS}.

Finally, smooth semiprojective Higgs moduli have pure cohomology
\cite[Corollary 1.3.2]{HRVPurity}. The $P=W$ theorem for coprime
$\GL_n$ Higgs moduli is \cite[Theorem 0.2]{MSPW}.
The rational tautological classes have the Hodge types stated in
\cite{Shende}; together with tautological generation, they identify
the resulting weight pieces with Tate structures. These facts are
used only after the two stable-pair calculations and their comparison
have been proved.

\section{Critical models and their orientations}\label{phys:section}\label{sec:physical}

We first construct the comparison of coefficients used below.  All
determinants in this section are graded determinants.  Products of
determinants therefore include their Koszul commutativity maps.
The derived category of perfect complexes is used with its stable
enhancement, so that a fiber, a map of triangles, and their
compatibilities refer to the corresponding enhanced constructions.

\subsection{The framed critical model}

Let \(N\) be a rank-two bundle on \(C\), with a fixed identification
\(\det N=K_C\), and choose an exact sequence
\begin{equation}\label{phys:extension}
0\longrightarrow K_CL^{-1}\longrightarrow N
 \xrightarrow{q}L\longrightarrow0.
\end{equation}
Its signed extension class is denoted by
\(\alpha_q\in H^1(C,K_CL^{-2})\).  The sign is fixed by writing a
transition between local lifts of the quotient coordinate as
\(X_j=X_i-c_{ij}\Theta\), with \(c_{ij}\) representing \(\alpha_q\).
Put \(S=\Tot_C L\), with projection \(p:S\to C\). The map \(\Tot_C N\to S\) is the
\(K_S\)-torsor with class \(\alpha_q y\), where \(y\) is the
tautological section of the pullback of \(L\).

Let \(\cP_L\) be the derived stack of surface pairs
\(\OO_S\xrightarrow{s}G\), with \(G\) perfect and properly supported,
and write
\[
 J_G=\fib(\OO_S\to G).
\]
We work on the locus on which the ordinary sheaf \(G\) is finite over
\(C\).  It can then be described by its curve pushdown \(E\), the
endomorphism \(\Theta:E\to E\otimes L\), and its section.  The regular
function used on this stack is
\begin{equation}\label{phys:potential}
 g_q(E,\Theta,s)
 =\frac12\,\Tr_C\!\left(\alpha_q\Tr(\Theta^2)\right).
\end{equation}
Here \(\Tr_C:H^1(C,K_C)\to\C\) is Serre trace.  Formula
\eqref{phys:potential} defines a function on the derived stack as well:
use a Čech or Thom--Whitney representative of \(\alpha_q\) and the
universal trace.  Its derivative in a bundle and field direction
\((b,v)\) is \(\Tr_C(\alpha_q\Tr(\Theta v))\), since the additional
term \(\Tr(\Theta[b,\Theta])\) vanishes.

The physical enhancement of a stable pair on $X=\Tot_C N$ is the
moduli of perfect objects
\[
 I=\fib(\OO_Y\longrightarrow F),\qquad I|_D\simeq\OO_D,
 \qquad Y=\mathbf P_C(\OO_C\oplus N),\quad D=\mathbf P_C N.
\]
The displayed equivalence is a full boundary framing. If a determinant
trivialization is also specified, we retain its specified homotopy of
agreement with the determinant of this framing. The rank-one formal
identification with the fixed-determinant problem uses
$R\Gamma(Y,\OO_Y)\simeq R\Gamma(D,\OO_D)$ and the derived Picard
description near $\OO_D$; it is not used to compare higher-rank framings.
The stable-pair condition is imposed on the classical truncation.
Its pure one-dimensional sheaves have locally free curve pushdown:
curve torsion would generate a zero-dimensional submodule under the
finite support algebra.

Here is the ambient category in which sums and exact diagrams are taken.
For a connective Artin algebra $\mathsf A$, put
\begin{equation}\label{phys:ambient-framed-category}
 \mathscr F_Y(\mathsf A)=
 \Perf(Y_{\mathsf A})\mathop{\times}^{h}_{\Perf(D_{\mathsf A})}
 \Perf(C_{\mathsf A}).
\end{equation}
An object is $(I,R,\eta:I|_D\simeq p_D^*R)$. A morphism includes
the whole map $r:R_i\to R_j$ on $C_{\mathsf A}$ and a specified homotopy
between its pullback and the boundary restriction. Thus its mapping
complex is the homotopy pullback
\[
 \RHom_Y(I_i,I_j)
 \mathop{\times}^{h}_{\RHom_D(I_i|_D,I_j|_D)}
 \RHom_C(R_i,R_j).
\]
This is a stable enhanced category. Its fixed-vector-bundle loci are
used for moduli; they are not themselves asserted to be stable.
In particular a cone has framing $\operatorname{cofib}(r)$, which
can be a perfect complex. The stable-pair locus has $R=\OO_C$.

\begin{lemma}[Framed relative projective-line reconstruction]
\label{phys:p1-framed-reconstruction}
Let $T$ be a derived base, $0\to M\to V\to\OO_T\to0$ an extension
by a line bundle, $\pi:P=\mathbf P_T(V)\to T$ in the lines convention,
and $H=\OO_P(\mathbf P_T(M))$. For a perfect object $I$ framed by
$P_0\in\Perf(T)$ on $\mathbf P_T(M)$, set
\[
 G=R\pi_*(IH^{-1})[1],\qquad
 U=R\pi_*(IH^{-2}M^{-1})[1],\qquad Q=GM^{-1}.
\]
There is an equivalence, including mapping spaces, with maps of triangles
\[
 \begin{CD}
 P_0 @>>> U @>>> Q @>>> P_0[1]\\
 @V{s}VV @VVV @V{\id}VV @V{s[1]}VV\\
 G @>>> GV^\vee @>>> Q @>{c_G}>> G[1].
 \end{CD}
\]
Its inverse is
\begin{equation}\label{phys:diagonal-reconstruct}
 I=\fib(\pi^*U\longrightarrow\pi^*G\,H).
\end{equation}
All these operations, their unit and counit, commute with derived
base change and finite exact diagrams. On the open set where $G=0$
they give a specified natural identification $I\simeq\pi^*P_0$,
whose boundary restriction is the given framing.
\end{lemma}

\begin{proof}
The projective-bundle identities and diagonal resolution are
\begin{equation}\label{phys:p1-identities}
 R\pi_*H=V^\vee,\qquad R\pi_*H^{-1}=0,\qquad
 R\pi_*H^{-2}=M[-1],
\end{equation}
\[
 0\longrightarrow H_1^{-1}H_2^{-1}M^{-1}
 \longrightarrow\OO_{P\times_TP}
 \longrightarrow\OO_{\Delta_P}\longrightarrow0.
\]
The first arrow is the wedge of the two tautological lines.
Applying this finite perfect kernel to $IH^{-1}$ and tensoring by
$H$ gives \eqref{phys:diagonal-reconstruct}. Adjunction gives the
middle arrow $U\to GV^\vee$. Since $H|_{\mathbf P_T(M)}=M^{-1}$,
restriction gives $U\to Q$, with fiber $P_0$.
Conversely, push the displayed fiber down after tensoring by
$H^{-1}$ and by $H^{-2}M^{-1}$: the results are respectively
$G[-1]$ and $U[-1]$. These are the unit and counit of the diagonal
kernel, not merely identifications of deformation groups.
In cone coordinates, with the specified homotopy included, the upper
extension and its map are
\begin{equation}\label{phys:homotopy-equations}
 e_{\rm map}\in\RHom_T(Q,P_0)^1,\quad
 \varphi\in\RHom_T(Q,G)^0,\qquad
 d\varphi+se_{\rm map}=c_G,\quad de_{\rm map}=0.
\end{equation}
The connecting cochain uses the following cone convention.  If a
graded splitting of an extension has differential
\[
 d_B=\begin{pmatrix}d_A&b\\0&d_C\end{pmatrix},
 \qquad i(a)=(a,0),
\]
then $\operatorname{Cone}(i)=B\oplus A[1]$ has differential
$\left(\begin{smallmatrix}d_B&i\\0&-d_A\end{smallmatrix}\right)$.
The chain equivalence
\[
 C\longrightarrow\operatorname{Cone}(i),\qquad
 c\longmapsto((0,c),-bc)
\]
identifies its projection to $A[1]$ with $-b$, while retaining
the original inclusion $A\to B$ and quotient $B\to C$.
For the signed cocycle in \eqref{phys:extension}, dual local lifts
differ by $-c_{ij}y$.  The lower row therefore has off-diagonal
Cech differential $-c_{ij}y$ and connecting cochain
$c_G=+c_{ij}y$.  This fixes the sign of the cotangent section
without changing the framing, inclusion, or quotient.
The formulas are constructions in the stable enhancement; in
particular their maps and all higher cells are retained. The finite
projective-space Cech calculation, or the projective-bundle theorem
over derived bases, gives \eqref{phys:p1-identities} after every
derived base change. Projection formula and the same perfect
diagonal kernel give the base-change identifications of its unit
and counit. If $G=0$, the upper triangle identifies $U$ with $P_0$;
this proves the last assertion with its stated boundary normalization.
\end{proof}

Compactify the torsor over $S$ by
$Z=\mathbf P_S(V)$, where $0\to K_S\to V\to\OO_S\to0$
has class $\alpha_q y$, and put $H=\OO_Z(D_\infty)$.
Let $\mathscr F_Z^{\mathrm{fin}}(\mathsf A)$ be the full stable
subcategory of
\[
 \Perf(Z_{\mathsf A})\mathop{\times}^{h}_{\Perf(S_{\mathsf A})}
 \Perf(C_{\mathsf A})
\]
on which $G=R\pi_*(IH^{-1})[1]$ has support finite over
$C_{\mathsf A}$. Support here means the support on the classical
truncation of a perfect complex. The framing maps $r$ still come
from $C_{\mathsf A}$, not from arbitrary maps on $S_{\mathsf A}$.

\begin{lemma}[The two compactifications with full framing]
\label{phys:full-framing-compactification}
There are natural inverse exact equivalences
\[
 \Phi:\mathscr F_Y(\mathsf A)\simeq
       \mathscr F_Z^{\mathrm{fin}}(\mathsf A):\Omega.
\]
They preserve the entire boundary framing, arbitrary maps of
framing complexes, and their higher homotopies. They commute with
derived base change, finite sums and cones, and are natural for
isomorphisms of the curve, the extension, and the framing data.
\end{lemma}

\begin{proof}
Write $A=K_CL^{-1}$, $B=\mathbf P_C(A)\subset D$, and
$\bar p:\bar S=\mathbf P_C(\OO_C\oplus L)\to C$.
Let $T=\OO_{\bar S}(-1)$ be the tautological line and
$\Sigma=\mathbf P_C(L)=\bar S-S$. The inverse image of $T$ under
$\bar p^*(\OO_C\oplus N)\to\bar p^*(\OO_C\oplus L)$ is a bundle
$\mathcal E$ with
\[
 0\longrightarrow\bar p^*A\longrightarrow\mathcal E
 \longrightarrow T\longrightarrow0.
\]
The incidence morphism
\[
 b:W=\mathbf P_{\bar S}(\mathcal E)\longrightarrow Y,
 \qquad q:W\longrightarrow\bar S
\]
is the blow-up of $B$. Indeed, in a splitting chart the ideal of
$B$ is $(z_0,z_1)$ and the incidence equation is
$z_0v_1=z_1v_0$ in $Y\times\mathbf P^1$; these are the two usual
blow-up charts. The description uses the quotient map itself and
therefore glues without a choice of splitting.
Its exceptional section $E_\infty=\mathbf P_{\bar S}(\bar p^*A)$
is $\bar S$, and its strict boundary transform
$D'=q^{-1}\Sigma$ is $D$, with $b|_{D'}=\id_D$.
Moreover $E_\infty\cap D'=B$ and
$b^*D=E_\infty+D'$ as Cartier divisors.
Put
\[
 \bar V=\mathcal E\otimes T^{-1},\qquad
 M=\bar p^*A\otimes T^{-1},\qquad
 \bar H=\OO_W(E_\infty)=\OO_{\mathbf P(\mathcal E)}(1)\otimes q^*T.
\]
Thus $0\to M\to\bar V\to\OO_{\bar S}\to0$ and
$\bar H=\OO_{\mathbf P(\bar V)}(1)$.
On $S$ the tautological line is trivialized by $(1,y)$, so
$W|_S=Z$, $M|_S=K_S$, and $\bar H|_Z=H$.
In particular no untwisted identification of $\OO_{\mathbf P(\mathcal E)}(1)$
with $\bar H$ is being made.

First compare $Y$ with $W$. On $W$ keep a framing by the same
$R$ on the whole divisor $E_\infty+D'$. Equivalently, for this
fixed perfect object, keep its framings on $E_\infty,D'$ and their
specified agreement on $B$. This equivalence of framing data follows
by applying derived Hom from the perfect object to
\[
 0\longrightarrow\OO_{E_\infty+D'}
 \longrightarrow\OO_{E_\infty}\oplus\OO_{D'}
 \longrightarrow\OO_B\longrightarrow0;
\]
it does not assert descent of arbitrary perfect objects along a
closed cover. Pullback by $b$ gives such a framed object $J=b^*I$.

Conversely let $J$ have this full framing. The center
$B_{\mathsf A}\to Y_{\mathsf A}$ is quasi-smooth of virtual codimension two.
The perfect-complex blow-up theorem
\cite[Theorem C and \S4.4]{KhanBlowup} has precisely the two blocks
\[
 b^*\Perf(Y_{\mathsf A}),\qquad
 i_*\bigl(p_E^*\Perf(B_{\mathsf A})\otimes\ell\bigr),
 \qquad \ell=\OO_{E_\infty}(E_\infty)
             =\bar p^*A^{-1}\otimes T,
\]
where $i:E_\infty\to W$ and $p_E:E_\infty\to B=C$.
The order means that maps from the first block to the second vanish.
Since $i^*J=p_E^*R$, for every $T_0\in\Perf(B_{\mathsf A})$ we have
\[
 \RHom_W\bigl(J,i_*(p_E^*T_0\otimes\ell)\bigr)
 =\RHom_{E_\infty}(p_E^*R,p_E^*T_0\otimes\ell)=0,
\]
because $Rp_{E*}\ell=0$. The two-block decomposition therefore
places $J$ in the first block. Its inverse there is the actual
functor $Rb_*J$, and its counit $b^*Rb_*J\to J$ is an equivalence;
the unit is induced by $\OO_Y\simeq Rb_*\OO_W$.
These are statements about enhanced perfect categories over the
derived base, not a classical essential-image assertion followed
by an unproved extension to Artin algebras.

Restrict the counit to $D'\simeq D$ to frame $Rb_*J$ on $D$.
This recovers the specified exceptional framing too: both
identifications of $J|_{E_\infty}$ with $p_E^*R$ agree on $B$,
and restriction from $E_\infty$ to its section $B$ induces an
equivalence on the mapping spaces between pullbacks of perfect
complexes on $C$, since $Rp_{E*}\OO_{E_\infty}=\OO_C$.
Their agreement, including its higher homotopies, is therefore
unique in the relevant homotopy fiber. The exact sequence above
then supplies the full union framing.

Next compare this framed category on $W$ with $Z$.
For $J$ on $W$ put $\bar G=Rq_*(J\bar H^{-1})[1]$.
It is perfect. Derived proper base change to $\Sigma$ gives
\[
 \bar G|_\Sigma
 =Rp_{D*}\bigl(p_D^*R\otimes\OO_D(-1)\otimes L^{-1}\bigr)[1]=0,
\]
where $\bar H|_{D'}=\OO_D(1)\otimes L$.
The support of the perfect complex $\bar G$ is thus disjoint from
$\Sigma$. It is proper over $C_{\mathsf A}$, being closed in $\bar S$,
and is contained in the affine $C_{\mathsf A}$-scheme $S$; its classical
support is consequently finite over $C_{\mathsf A}$.
Lemma~\ref{phys:p1-framed-reconstruction} canonically identifies
$J$ with $q^*\bar p^*R$ away from this support.

For the inverse, start with $(I,R,\eta)$ on $Z$ and let $K$ be
the support of $G$. Its image in $\bar S$ is closed and misses
$\Sigma$: a finite support over $C$ is proper, and $\bar S\to C$
is separated. On $Z-\pi^{-1}K$ the same lemma supplies a natural
isomorphism $I\simeq\pi^*p^*R$, inducing $\eta$ on the boundary.
Glue $I$ on $Z$ to $q^*\bar p^*R$ on $q^{-1}(\bar S-K)$ using
this isomorphism. Denote the resulting perfect object by
$\operatorname{Ext}(I)$. This is ordinary open descent in the
enhanced category: explicitly it is the Mayer--Vietoris homotopy
fiber of the two open direct images mapping to their intersection.
It glues all maps and higher cells, not just isomorphism classes.
The original framing on $E_\infty\cap Z$ glues to $R$ near
$\Sigma$, and $D'$ has its fixed framing; their agreement on $B$
gives the framing on $E_\infty+D'$.

Restriction and $\operatorname{Ext}$ are inverse by the same open
descent unit and counit, using the canonical trivialization where
$\bar G=0$. This is an inverse also with the original $D'$ framing:
the framing on $D'$ induced by that trivialization and the given
one agree on $B$, because both agree there with the $E_\infty$
framing. The restriction
\[
 \RHom_{D'}(p_D^*R_i,p_D^*R_j)
 \longrightarrow\RHom_B(R_i,R_j)
\]
is an equivalence, since $Rp_{D*}\OO_{D'}=\OO_C$ and $B$ is a
section. Hence their compatible homotopy has contractible space
of choices, and the union-framing comparison follows from the
same exact sequence. Consequently
\[
 \Phi(I)=b^*I|_Z,\qquad
 \Omega(I)=Rb_*\operatorname{Ext}(I)
\]
are the claimed inverse functors. Their two composites are the
specified open-descent equivalences followed by the unit or
counit of $(b^*,Rb_*)$; the adjunction and descent triangle
identities give their coherent inverse data.

The geometric construction is unchanged by derived extension of
$\mathsf A$. The maps $b,q$ are proper, locally of finite presentation,
and of finite Tor-amplitude; their direct images preserve perfect
complexes and satisfy derived base change
\cite[\S2.1.5 and \S4.3.1]{KhanBlowup}.
The projective-line kernel has the same property. One may use a
larger common finite support when making a base change or a finite
diagram; refinement of the open cover gives the same extension
with its canonical coherent identification. This proves naturality
also when support shrinks. All functors are exact. Finite unions
of finite supports remain finite, so finite sums, cones, and exact
diagrams stay in the indicated categories. The construction is
intrinsic in the extension $N\to L$, hence glues on curve charts
and is equivariant for their automorphisms.
\end{proof}

\begin{proposition}\label{phys:critical-equivalence}
For a fixed framing bundle $R$, the ambient fixed-framing
perfect-object problem of \eqref{phys:ambient-framed-category}
is naturally equivalent to $\Crit(\mathcal P_L^R,g_q)$,
with both sides restricted to the derived open determined by the
classical locus where the surface object $G$ is an ordinary sheaf
finite over $C$. Here $\mathcal P_L^R$ is the derived stack of pairs
$p^*R\to G$, with $G$ perfect and with support finite over $C$.
For $R=\OO_C$, the target is the same derived open of
$\Crit(\cP_L,g_q)$.
Any further specified sheaf, bundle, window or PT stable-pair condition
is imposed on the identified classical truncations of this
ambient comparison, and may involve the dual fields.
In particular, this ambient reconstruction locus retains $s=0$;
PT stability is a further restriction.
The equivalence is defined over connective Artin algebras.
Its ambient enhanced comparison respects maps, their higher
homotopies, direct sums, and finite exact diagrams in
\eqref{phys:ambient-framed-category}. For finite cones, the framing
and surface data are allowed to be perfect complexes.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{phys:full-framing-compactification}, followed by
Lemma~\ref{phys:p1-framed-reconstruction} with $M=K_S$ and
$P_0=p^*R$. Thus the actual comparison from the physical category
is restriction of $b^*$ followed by the displayed diagonal kernel;
its inverse is that kernel's inverse followed by
$Rb_*\operatorname{Ext}$. Denote the physical-to-critical direction
by $\Psi$. In particular both directions already have specified
enhanced inverse data before considering their tangent complexes.

Put $J_G=\fib(p^*R\to G)$. With the framing fixed the tangent of
$\mathcal P_L^R$ is $\RHom_S(J_G,G)$. Surface duality with proper
support identifies its shifted cotangent with
$\RHom_S(GK_S^{-1},J_G[1])$. Hence
\eqref{phys:homotopy-equations}, with its specified homotopy,
is the derived zero stack of the cotangent section $(c_G,0)$.
For the monic resolution
\[
 P_G=[p^*E L^{-1}\xrightarrow{\,y-\Theta\,}p^*E]
\]
the degree-minus-one identity supplies the homotopy between
multiplication by $y$ and by $\Theta$. The torsor cocycle
$\alpha_q y$ consequently represents the full covector
$\Tr_C(\alpha_q\Tr(\Theta\,d\Theta))$.
This includes bundle directions, since
$\Tr(\Theta[b,\Theta])=0$, and is $dg_q$.
The potential is unchanged when the source framing is $R$.

In the physical local coordinates and the cone convention above,
the dictionary is
\begin{equation}\label{phys:dictionary}
 \psi=-X,\qquad e=-\eps,\qquad
 \rho_{\mathrm{cot}}=-\rho_{\mathrm{phys}}.
\end{equation}
Here $e$ denotes the canonical cotangent coordinate, whereas
$e_{\rm map}$ in \eqref{phys:homotopy-equations} is the actual
connecting cochain. In the unsigned monic entry it has coefficient
$\mu=-e$; the cochain and this coefficient are different types.
Lemma~\ref{phys:geometric-monad-identity} identifies the actual
section and universal projective-plane monad. Its explicit
actual-tangent map \eqref{phys:tangent-monic-map} and the separate
normal, section, and gauge evaluations
\eqref{phys:normal-section-evaluation}--\eqref{phys:gauge-evaluation}
fix all three canonical coordinates before checking the moment
relation. That calculation uses only the two preceding reconstruction
lemmas, the displayed matrices, and Serre evaluation, independently
of this proposition and of the later physical trace comparison.
The indicated sheaf and stability conditions are imposed on the
common classical truncation; the corresponding derived open loci
are therefore the same. This proves the assertion with the exact
and base-change compatibilities already constructed.
\end{proof}

For the split bundle \(L\oplus K_CL^{-1}\), the function is zero.
For \(N=K_C\oplus\OO_C\) and the fixed positive quotient \(q_0\),
it is the function \eqref{phys:potential}.  These two uses have the
same cone convention and the same dictionary
\eqref{phys:dictionary}.

\subsection{The full deformation complex and its trace}

We record a model that determines both the closed form and its
orientation.  It is useful to allow a framing bundle \(R\) in place
of \(\OO_C\).  On a curve and bundle chart, write \(V_0\) for the
curve pushdown and \(W\) for the two normal directions, with
\(\Delta=\det W\).  The universal coefficient algebra has ordinary
coordinates \(\Theta,X,s,\eps\), and all matrix entries of an odd
coordinate \(\rho\), with
\[
 |\rho|=-1,\qquad d\rho=[\Theta,X]+s\eps.
\]
For homogeneous coefficients and homogeneous matrix maps we use
\((a\otimes f)(b\otimes h)=(-1)^{|f||b|}ab\otimes fh\).
On the relative projective plane, let \([z_0:z_1:z_2]\) be the
homogeneous coordinates, with \(D=(z_0=0)\).
The universal perfect complex has
terms
\[
 M^{-1}=V_0\Delta^{-1}\OO(-2),\quad
 M^0=(V_0\otimes W^\vee)\OO(-1)\oplus R,\quad
 M^1=V_0\OO
\]
and arrows
\begin{align}
 \alpha&=(z_0X-z_2,\;-(z_0\Theta-z_1),\;z_0^2\eps),\nonumber\\
 \beta&=(z_0\Theta-z_1,\;z_0X-z_2,\;s),\qquad
 \gamma=-z_0^2\rho:M^{-1}\longrightarrow M^1.
 \label{phys:monad}
\end{align}
The matrix degree of \(\gamma\) is two and its coefficient degree is
minus one.  Hence it is part of the total differential, and
\(d\gamma+\beta\alpha=0\).
Projection to \(R\) gives a framing on \(2D\): near \(D=(z_0=0)\)
the remaining two-variable Koszul complex is contractible, since
one of \(z_1,z_2\) is invertible.

For objects \(i,j\), the strict morphism model
\(\widetilde{\mathcal C}_{ij}\) has generators
\[
 (g,r)\ \text{in degree }0,\qquad
 (a,b,u,v)\ \text{in degree }1,\qquad
 w\ \text{in degree }2.
\]
The source and target types are
\(g,a,b,w:V_i\to V_j\), \(r:R_i\to R_j\),
\(u:R_i\to V_j\), and \(v:V_i\to R_j\), with the normal
twists in \eqref{phys:monad}.  Its differential is
\begin{align}
 D(g,r)&=(g\Theta_i-\Theta_jg,\ gX_i-X_jg,\
          gs_i-s_jr,\ r\eps_i-\eps_jg)
          -g\rho_i+\rho_jg,\nonumber\\
 D(a,b,u,v)&=aX_i-X_ja+\Theta_jb-b\Theta_i
                 +u\eps_i+s_jv,\qquad Dw=0.
 \label{phys:hom-differential}
\end{align}
The last two terms of \(D(g,r)\) belong to the relation slot.
Indeed, applying the second line to the four field entries gives
\(g([\Theta_i,X_i]+s_i\eps_i)
-([\Theta_j,X_j]+s_j\eps_j)g\), which is canceled by their
coefficient differential.

The map to monad morphisms sends \((g,r)\) to
\(\operatorname{diag}(g,g,g,r,g)\), a field to minus the
derivative of \eqref{phys:monad}, and \(w\) to the
lower-to-top entry \(-z_0^2w\).  Denote it by \(\kappa\).
Its field entries, in the order lower, middle, frame, top, are
\[
 (-z_0b,z_0a,-z_0^2v),\qquad
 (-z_0a,-z_0b,-u).
\]
The only product of positive-degree generators that can be nonzero is
\begin{equation}\label{phys:field-product}
 (a_2,b_2,u_2,v_2)(a_1,b_1,u_1,v_1)
 =w(-a_2b_1+b_2a_1-u_2v_1).
\end{equation}
Degree-zero products and their actions are ordinary rectangular
composition.  Equations \eqref{phys:hom-differential} and
\eqref{phys:field-product} follow by multiplication of the displayed
matrices.  Thus \(\kappa\) is a morphism of differential graded
categories.

\begin{lemma}\label{phys:monad-hom}
The morphism \(\kappa\) is a quasi-isomorphism on every universal
chart and after arbitrary derived base change.  The relative
boundary-framing complex is its subcomplex \(r=0\).
\end{lemma}

\begin{proof}
All entries in the matrix Hom complex have projective-plane twists
between \(-2\) and \(2\), whose higher cohomology vanishes.
At zero fields the monad is
\(\OO\otimes R\oplus i_*V_0[-1]\).
The Koszul resolution of the point \(i\) gives the four Hom blocks
\[
\begin{array}{c|c}
 \text{source and target} & \text{nonzero cohomology}\\ \hline
 i_*V_i[-1],\,i_*V_j[-1]&
 \Hom(V_i,V_j)\otimes\bigwedge^kW\quad(k=0,1,2)\\
 \OO R_i,\,i_*V_j[-1]&\Hom(R_i,V_j)\quad(k=1)\\
 i_*V_i[-1],\,\OO R_j&\Hom(V_i,R_j)\Delta\quad(k=1)\\
 \OO R_i,\,\OO R_j&\Hom(R_i,R_j)\quad(k=0).
\end{array}
\]
For the first block, differentiation of the two Koszul equations gives
the two exterior generators, and the lower-to-top map gives their
exterior product.  The two framing maps give respectively the
restriction and the top Koszul class.  Thus the displayed map
\(\kappa\) identifies every generator with the corresponding class
in this table.

Combine simultaneous dilation in the two normal directions with the
central \(V_0\)-gauge action.  Each of \(\Theta,X,s,\eps\)
has weight one, and \(\rho\) has weight two.
The cone of \(\kappa\) is a perfect equivariant complex on the
whole affine derived chart.  If its classical support were nonempty,
the positive dilation would put the origin in its closure.  Its
derived fiber at the origin is zero by the calculation above.
Derived Nakayama then makes that support empty.  This argument is
made before imposing a stability open, and its quasi-isomorphism
can subsequently be pulled back to any derived base.
Boundary restriction is exactly \((g,r)\mapsto r\), proving the
last assertion.
\end{proof}

\begin{lemma}[Identification with the universal monad]
\label{phys:geometric-monad-identity}
The inverse of the geometric comparison just defined is represented
on every curve-and-bundle chart by \eqref{phys:monad}.
Its enhanced morphism map is the displayed $\kappa$, including
rectangular maps and the framing component $r$.
Thus the derivative of $\Psi^{-1}$ is $\kappa[1]$ on the relative
tangent models, and the derivative of $\Psi$ is its inverse.
\end{lemma}

\begin{proof}
It suffices to perform the following calculation over the universal
coefficient algebra, before any stability restriction. Trivialize
the two normal line bundles and write $t=y-\Theta$.
On $Z=W|_S$ the blow-up map is
\[
 [u:v]\longmapsto[z_0:z_1:z_2]=[u:uy:v].
\]
The pullback of the monad therefore has arrows
\[
 \alpha=(uX-v,\;ut,\;u^2\eps),\quad
 \beta=(-ut,\;uX-v,\;s),\quad\gamma=-u^2\rho.
\]
Use the ordered Cech representatives $1/(uv)$ in $H^1\OO(-2)$,
$(1/(u^2v),1/(uv^2))$ in $H^1\OO(-3)$, and the analogous ordered
three representatives in $H^1\OO(-4)$. All relevant negative
line bundles have only this cohomology, or are acyclic. Thus these
give actual functorial pushforward complexes, with the total signs
of the coefficient--matrix convention preceding \eqref{phys:monad}.

The raw complex for $G=R\pi_*(MH^{-1})[1]$ is
\[
 K_1:\quad E^2\longrightarrow E^2,\qquad
 (a,b)\longmapsto(Xa-b,ta).
\]
Its contraction to $P_G=[E\xrightarrow{t}E]$ is
\[
 p_1(a,b)=a,\quad p_1(P,Q)=Q,\qquad
 i_1(a)=(a,Xa),\quad i_1(Q)=(0,Q),\quad
 h_1(P,Q)=(0,-P).
\]
For $U=R\pi_*(MH^{-2})[1]$ the raw complex is
$K_2:E^3\to E^4\oplus R\to E$, with
\begin{align*}
 d_1(a,b,c)&=(Xa-b,Xb-c,ta,tb,\eps a),\\
 d_2(P,Q,T_0,T_1,r)&=-tP+XT_0-T_1+sr,
 \qquad \gamma_2(a,b,c)=-\rho a.
\end{align*}
It contracts to $U_0=[E\xrightarrow{(t,\eps)}E\oplus R]$.
Here $p_2$ retains $a,T_0,r$;
$i_2(a)$ has lower components $(a,Xa,X^2a)$ and the additional
degree-minus-one coefficient $\rho a$ in the $T_1$ slot;
\[
 \begin{aligned}
  i_2(T_0,r)&=(0,0,T_0,XT_0+sr,r),\\
  h_2(P,Q,T_0,T_1,r)&=(0,-P,-XP-Q),\\
  h_2(z)&=(0,0,0,-z,0).
 \end{aligned}
\]
These formulas satisfy $p_ki_k=1$ and
$dh_k+h_kd=1-i_kp_k$ in the total complex.
For example the uncanceled $T_1$ entry in $di_2-i_2d$ is
$[t,X]-s\eps=-d\rho$; the coefficient differential of the
displayed $\rho$ entry cancels it. Its composite with $-T_1$
cancels $\gamma_2$. Thus the contraction includes the odd
coordinate, and does not assume that $X$ commutes with $t$.

Multiplication by $u$ and $v$ from $K_2$ to $K_1$ has lower
components respectively $(a,b,c)\mapsto(a,b)$ and
$(a,b,c)\mapsto(b,c)$, and middle components respectively
$(P,Q,T_0,T_1,r)\mapsto(P,T_0)$ and $(Q,T_1)$.
Put $\bar u=p_1u_*i_2$ and $\bar v=p_1v_*i_2$. Then
$\bar u$ is the projection $U_0\to P_G$, whereas $\bar v$ has
$X$ on the lower term, $(X,s)$ on the upper term, and the
coefficient $+\rho$ from the lower to the upper term. Their
comparison with the raw maps retains the homotopy
\[
 p_1u_*=\bar u p_2,\qquad
 dh_v+h_vd=p_1v_*-\bar v p_2,\qquad h_v=p_1v_*h_2.
\]
Explicitly $h_v(P,Q,T_0,T_1,r)=-P$ and $h_v(z)=-z$, in the lower
and upper terms of $P_G$, respectively. These identities follow
from $dh_2+h_2d=1-i_2p_2$ and include the odd $\rho$ term.
The diagonal equation $u_1v_2-v_1u_2$ gives the reconstruction
arrow $v_2u_*-u_2v_*$, not the coordinatewise sum of these maps.

Normalize the identification of $G$ with its monic resolution by
$-p_1$, and the $Q$ part of $U$ by $-p_2$, leaving the framing
$R$ unchanged. The resulting triangle has
\[
 U=[E\xrightarrow{(t,-\eps)}E\oplus R],
 \qquad f_v:U\longrightarrow Q\text{ the projection},
\]
and $f_u:U\to G$ has lower component $-X$, upper component
$(-X,s)$, and lower-to-upper coefficient $-\rho$.
These formulas give the same map of triangles as
Lemma~\ref{phys:p1-framed-reconstruction}, and its boundary fiber
is the original $R$, with its original framing.

This normalization is fixed by the actual pair section. Indeed,
when $\eps=\rho=0$ and the two fields commute, let $K_F$ be the
two-variable spectral Koszul resolution of $F$, with last
augmentation $E\to F$ equal to the identity and differentials
\[
 (X-z,-(\Theta-y)),\qquad (\Theta-y,X-z).
\]
The chain isomorphism from the affine monad to
$\fib(R\xrightarrow{s}F)$ is $(-1,+1,+1,-1)$ on
$(\text{lower},\text{normal middle},R,\text{top})$.
It fixes the $R$ projection. In the standard fiber differential,
the $R$-to-top entry is $-s$, exactly the image of the monad
entry $+s$ under this isomorphism. Its last component forces
the minus sign in the monic identification of $G$ above.
In particular for $E=R=\OO$, $s=1$, and $\Theta=X=0$, the
result is the actual pair $\OO\to\OO_{(y,z)=(0,0)}$ with
section $+1$ and boundary framing $+1$.

We now fix all three cotangent coordinates by the actual tangent
map and Serre evaluation, independently of the physical trace
comparison below. Keep the monic augmentation just fixed and write
$A=K_CL^{-1}$, $P=P_G$, and $Q=PA^{-1}$. With pullbacks suppressed,
the relevant terms and their cohomological degrees are
\[
 \begin{array}{c|cc}
       &\text{degree }-1&\text{degree }0\\ \hline
 P     &EL^{-1}&E\\
 Q     &EK_C^{-1}&EA^{-1}
 \end{array}
 \qquad d_P=d_Q=t.
\]
The specified section has the fiber model
\begin{equation}\label{phys:section-fiber-model}
 \begin{aligned}
 J&=\fib(R\xrightarrow{s}P)=P[-1]\oplus R,\\
 J^0&=EL^{-1}\oplus R,\qquad J^1=E,\qquad d_J=(-t,-s).
 \end{aligned}
\end{equation}
Thus $J[1]$ has degrees $(-1,0)$ and differential $(t,s)$.
Projection $J\to R$ is the identity on the given framing.
For homogeneous coefficient-free maps we use
$d_{\Hom}h=d_Ph-(-1)^{|h|}h d_J$ and
$h[1]=(-1)^{|h|}h$. Coefficients are then inserted by the
coefficient--matrix Koszul rule stated before \eqref{phys:monad}.
In particular a coefficient's degree is not substituted for the
matrix degree in that rule.

Here is the map from actual infinitesimal parameters to
$\RHom_S(J,P)$. For a variation $(\dot\Theta,\dot s)$ its
degree-zero representative is
\begin{equation}\label{phys:tangent-monic-map}
 \begin{aligned}
 h_{\dot\Theta,\dot s}|_{J^0}&=(+\dot\Theta,-\dot s):
       EL^{-1}\oplus R\longrightarrow E,\\
 h_{\dot\Theta,\dot s}|_{J^1}&=0.
 \end{aligned}
\end{equation}
The first sign is the monic Kodaira--Spencer sign: over square-zero
$\tau$, the relation $(t-\tau\dot\Theta)\widetilde v=0$
gives $t\widetilde v=\tau\dot\Theta v$ in the kernel of
reduction, so the connecting class of this extension has entry
$+\dot\Theta$ with the fixed augmentation. The second sign
comes from differentiating the actual cross differential $-s$
in \eqref{phys:section-fiber-model}.
The degree-minus-one gauge representative $h_g$ has entries
\[
 h_g|_{J^0}=(g,0):EL^{-1}\oplus R\to EL^{-1},
 \qquad h_g|_{J^1}=g:E\to E.
\]
Its differential, computed in these slots, is
\begin{equation}\label{phys:gauge-tangent-check}
 d_{\Hom}h_g|_{J^0}=(tg-gt,-gs)=([g,\Theta],-gs).
\end{equation}
This is exactly the image under \eqref{phys:tangent-monic-map}
of the actual action
$(\dot\Theta,\dot s)=([g,\Theta],gs)$ of $1+\tau g$.
It checks both signs with the original section and framing.

For comparison with the strict surface Hom model $\mathcal B$,
its raw generators are $g$ in degree zero and $(a,u)$ in degree
one, with $Dg=([g,\Theta],gs)$. If $\sigma$ denotes suspension,
the map from $\mathcal B[1]$ to the monic Hom model is
\[
 \sigma g\longmapsto h_g,
 \qquad \sigma(a,u)\longmapsto h_{-a,-u},
 \quad h_{-a,-u}|_{J^0}=(-a,+u).
\]
Indeed $d_{\mathcal B[1]}=-D$, and its image is
\eqref{phys:gauge-tangent-check}. Thus raw $(a,u)$ and actual
$(\dot\Theta,\dot s)$ are not being identified without signs.
The monic elimination computes this surface model on the curve;
these formulas give its representatives in $\RHom_S(J,P)$.

We next specify the unsigned entries used in the evaluation.
For $\mu:E\to RK_C$, let $j_R(\mu):Q^{-1}\to R$ be the
coefficient $\mu$ in the degree-one Hom slot; it is not a
cotangent coordinate. For $T:E\to EK_C$, let
$j_G(T):Q^{-1}\to P^0$ be the analogous degree-one slot.
For $m:E\to EA$ let $\operatorname{diag}(m)$ act on both
terms of $Q\to P$. A degree-zero cotangent cochain
$\zeta=(\varphi,e_{\rm map}):Q\to J[1]$ has representatives
\begin{equation}\label{phys:cotangent-cochain-slots}
 \begin{aligned}
 \varphi&=\operatorname{diag}(m)+j_G(\lambda),
       \qquad e_{\rm map}=j_R(\mu),\\
 |m|&=|\mu|=0,\qquad |\lambda|=-1.
 \end{aligned}
\end{equation}
Here $j_G(\lambda)$ has matrix degree one and coefficient degree
minus one, hence total degree zero. Also $j_R(\mu)$ has total
degree one as a cochain into $R$, but degree zero as the component
into $R[1]$. Globally $m$ takes values in $\operatorname{End}(E)A$,
$\mu$ in $\Hom(E,R)K_C$, and $\lambda$ in
$\operatorname{End}(E)K_C$ with the indicated coefficient degree.

The unsigned monic Serre class $j_G(T)$ has trace $+\Tr_E(T)$.
To fix the sign, use $[\OO(-1)\xrightarrow{x_1}\OO]$ in degrees
$(-1,0)$ on the ordered cover $(x_0\ne0,x_1\ne0)$.
The local degree-one entry $1/x_0$ on the first open and zero on
the second has Cech difference $-1/x_0$. Its correction in Cech
degree one and End degree zero is
$\operatorname{diag}(-1/(x_0x_1),0)$, whose commutator is
$-1/x_0$. Thus it is closed for $\delta+(-1)^p[d,-]$.
The supertrace of the correction is $+1/(x_0x_1)$, with ordered
Serre trace $+1$ \cite[Propositions 4.2.2 and 5.2.3]{NayakSastry}.
For $t=y-\Theta$, the same calculation takes the $y^{-1}$
coefficient of $\Tr_E(T(y-\Theta)^{-1})$, which is $\Tr_E(T)$.
No commutation or diagonalization of the matrices is used.
Composition with rectangular section maps is performed before
this trace. Tensoring this finite perfect calculation with the
coefficient algebra gives its derived-base version.

Write $\mathcal E_{\rm Serre}(h,\zeta)$ for the local
$K_C$-valued Serre evaluation in tangent-first order: compose
$h[1]\zeta:Q\to P[1]$ and take this normal trace. Curve Serre
trace is applied afterwards. For the actual degree-zero variation
in \eqref{phys:tangent-monic-map}, the lower-to-upper entry is
$\dot\Theta m-\dot s\mu$, so
\begin{equation}\label{phys:normal-section-evaluation}
 \begin{aligned}
 \mathcal E_{\rm Serre}(h_{\dot\Theta,\dot s},\zeta)
   &=\Tr_E(m\dot\Theta)-\Tr_R(\mu\dot s),\\
 \mathcal E_{\rm can}(h_{\dot\Theta,\dot s},(\psi,e))
   &=\Tr_E(\psi\dot\Theta)+\Tr_R(e\dot s).
 \end{aligned}
\end{equation}
The second line is the canonical cotangent evaluation on the
actual parameters, equivalently the even-coordinate part of the
Liouville construction. The two independent blocks therefore give
$m=\psi$ and $\mu=-e$. Notice that the trace in the first line
contains the matrix coefficient $\mu$, not the cochain
$e_{\rm map}$; the latter has the different type in
\eqref{phys:cotangent-cochain-slots}.

The gauge block requires a separate suspension calculation.
Take coefficient-free $g,T$ first. The gauge map $h_g$ has Hom
degree $-1$ and $h_g[1]=-h_g$. The dual generator $j_G(T)$
has Hom degree $+1$ in $\RHom(Q,J[1])$: it goes from
$Q^{-1}$ to $(J[1])^0=P^0$. Only its composite with the
upper $-g$ component of $h_g[1]$ survives in the normal trace.
Thus
\begin{equation}\label{phys:gauge-evaluation}
 \mathcal E_{\rm Serre}(h_g,j_G(T))=-\Tr_E(Tg)
       =\mathcal E_{\rm can}(h_g,T^\vee).
\end{equation}
Here $T^\vee$ denotes the gauge-dual generator of degree $+1$,
normalized by $T^\vee(g)=\Tr_E(Tg)$. The last equality is
canonical graded evaluation: in tangent-first order its symmetry
factor is $(-1)^{(-1)(+1)}=-1$. Equivalently, in
cotangent-first order both homogeneous evaluations are positive.
Consequently the cross generator $j_G(T)$ is this canonical dual
generator, not its negative. A point of the cotangent total space
assigns to a gauge generator of degree $-1$ a coefficient of degree
$-1$; hence the coefficient $\lambda$ in
\eqref{phys:cotangent-cochain-slots} is $\rho_{\rm cot}$.

This comparison also keeps track of odd coefficients. For example,
if $|\xi|=-1$, then in coefficient-first matrix notation
\[
 \begin{aligned}
 h_g[1](\xi\otimes j_G(T))
   &=(-1)^{(-1)(-1)}\xi\otimes(-h_gj_G(T)),\\
 \mathcal E_{\rm Serre}(h_g,\xi\otimes j_G(T))
   &=+\xi\Tr_E(Tg).
 \end{aligned}
\]
The canonical evaluation has the identical sign, since moving
$\xi$ past the degree-minus-one first input contributes the same
minus. Thus the homogeneous minus in
\eqref{phys:gauge-evaluation} is not applied a second time to
the odd coordinate. More generally graded tensor evaluation and
this same coefficient--matrix rule extend the calculation to
homogeneous entries of perfect framing complexes, their shifts,
and rectangular blocks. This is also the graded evaluation in
the local Liouville construction
\cite[Definition 1.20 and the proof of Proposition 1.21]{PTVV};
the Artin-stack cotangent construction is as in
\cite[Example 3.10]{KPS}.

For clarity, $\mathcal E$ is dual evaluation in the stated
tangent-first order, whereas the retained raw-pairing convention
uses the canonical two-form in cotangent-first order. Their signs
are related as follows. If a base tangent generator has degree
$a$, its unshifted generator has degree $a+1$ and the raw dual
generator has degree $1-a$. On coefficient-free generators the
cotangent-first value of the canonical form is $(-1)^a$ times
dual evaluation; this is the tensor-shift sign in the Liouville
construction. In particular it is positive on the normal and
section tangent generators of degree zero, and negative on the
gauge tangent generator of degree minus one. With raw generators
$u,v$ in base and dual order, the same suspension convention is
\[
 \begin{aligned}
 \omega(\sigma v,\sigma u)&=(-1)^{|v|}q(v,u),\\
 q(v,u)&=(-1)^{1-a}(-1)^a\langle v,u\rangle
       =-\langle v,u\rangle.
 \end{aligned}
\]
Here $|v|=1-a$ is the raw generator degree; it is not the degree
of a coefficient used to make a total cochain, and
$\langle v,u\rangle$ is unsigned dual-on-base evaluation, not
the tangent-first $\mathcal E$. This recovers the
cotangent-first raw convention of the later trace comparison,
after the actual generator map has been fixed. Arbitrary
coefficients are then handled once by the Koszul rule, as in the
$\xi$ calculation above; no second reversal of the odd
coefficient is made.

For the later cotangent determinant diagram we retain precisely
\cite[Appendix B.1, (B.2)]{KPS}:
\begin{equation}\label{phys:dual-shift-convention}
 \beta_n:(F[n])^\vee\xrightarrow{\sim}F^\vee[-n],
 \qquad \beta_n=(-1)^n\alpha_n,
\end{equation}
where $\alpha_n$ is the rotation-compatible comparison defined
there. This dual/shift convention is distinct from the suspension
of a homogeneous Hom map used above. In particular the inverse of
$h^\vee[-1]$ in the later paired cotangent triangle is formed with
this same $\beta_n$ on both sides; no usual dual/shift convention
is substituted on one side. The evaluations just computed precede
that determinant operation.

We may now, after the three evaluations, write the dual-cone
diagram in canonical coordinates as
\[
 U=[E\xrightarrow{(t,e)}E\oplus R],\qquad
 f_u=(\psi;\ (\psi,s);\ \rho_{\rm cot}),\qquad
 f_v=\mathrm{pr}_Q.
\]
The twists are those of $Q$ above. The standard cone connecting
cochain is $-j_R(e)$, and the chain-map equation is
$d\rho_{\rm cot}=[\Theta,\psi]+se$.
Our actual monad image has $U$-entry $-\eps$, diagonal $-X$,
and cross coefficient $-\rho_{\rm phys}$. Hence, with all
three types displayed,
\[
 e_{\rm map}=j_R(\eps),\quad \mu=\eps,\quad e=-\eps,
 \qquad \psi=-X,\quad\rho_{\rm cot}=-\rho_{\rm phys}.
\]
This proves \eqref{phys:dictionary} for the actual geometric
functor. As a subsequent differential check, its cochain
$\varphi=\operatorname{diag}(-X)+j_G(-\rho_{\rm phys})$ gives
\[
 \begin{aligned}
 d\varphi&=j_G([\Theta,X]-d\rho_{\rm phys})=-j_G(s\eps),\\
 s e_{\rm map}&=j_G(s\eps).
 \end{aligned}
\]
On a pure odd algebra with $\Theta=X=s=\eps=0$ and closed
$\rho_{\rm phys}$, the only cross coefficient is
$-\rho_{\rm phys}$. This checks the already normalized dictionary;
it is not used to identify that coefficient as a canonical one.

Here is the morphism check, without replacing a rectangular map
by a diagonal infinitesimal variation. General homogeneous cochains
are checked by the retained dg differential and product calculation
\eqref{phys:hom-differential}--\eqref{phys:field-product}.
A closed degree-$k$ rectangular morphism, after shifting its source
by $[1-k]$, is a degree-one twisting entry; higher blocks must
satisfy the full Maurer--Cartan equation. These are the entries
that form actual twisted diagrams. In the source cone diagram the
off-diagonal data and their monad entries are as follows; all
products use the stipulated coefficient--matrix Koszul rule:
\[
\begin{array}{c|c|c}
\text{Hom slot}&\text{off-diagonal source datum}
 &\text{off-diagonal monad entry}\\ \hline
(g,r)&d_E=g,\ d_R=r&\operatorname{diag}(g,g,g,r,g)\\
a&\Theta=-a&\alpha_2=+ua,\ \beta_1=-ua\\
b&X=-b&\alpha_1=-ub,\ \beta_2=-ub\\
u_0&s=-u_0&\beta_R=-u_0\\
v_0&\eps=-v_0&\alpha_R=-u^2v_0\\
w&\rho=w&\gamma=-u^2w
\end{array}
\]
The source signs in this table come from the same cone
differential: its off-diagonal $t$ entry is $+a$, its $U$-to-$R$
entry is $+v_0$, and the off-diagonal components of $f_u$ are
$+b,-u_0,-w$. Thus the table is a check on the source triangle
diagram as well as on its target monad. The monad differential
is linear in each listed field, so the table is exact for these
arbitrary blocks, not just a first derivative at a point.
Its entries are precisely \eqref{phys:hom-differential}--
\eqref{phys:field-product} under $\kappa$.

Apply the displayed $p_k,i_k,h_k$ to this whole graded block
object. Their equations remain valid over the algebra of
upper triangular blocks: $d\rho=-[t,X]+s\eps$ is exactly its
off-diagonal closed-morphism equation. For three or more blocks
the same equation includes the composition and higher-homotopy
terms. Thus the contractions compare the actual images of the
whole finite twisted diagram, including each morphism and each
higher cell. Equivalently, inserting these same $h_k$ between
composable maps is the explicit coherent comparison on the dg
nerve. This proves an identification of enhanced functors, not
only an agreement of their object values or tangent maps.
Full faithfulness of $b^*$ then identifies the descended monad
and its maps with $Rb_*\operatorname{Ext}$ of these same
triangle data. Lemma~\ref{phys:monad-hom} independently verifies
the full Hom quasi-isomorphism of this morphism map.

For a change of local splitting $X_j=X_i-c_{ij}\Theta$ and
$z_{2,j}=z_{2,i}-c_{ij}z_1$, the two normal middle slots change
by $\left(\begin{smallmatrix}1&c_{ij}\\0&1\end{smallmatrix}\right)$.
The columns $\alpha$ and rows $\beta$ transform by this matrix
and its inverse, respectively; $\gamma$ and the framing are
unchanged. These matrices satisfy the cocycle identity. Bundle
frame changes obey the tensor and wedge rules already displayed.
The intrinsic blow-up and diagonal functors supply all coherence
on overlaps, including the units and counits. This proves global
and equivariant descent of this identification.
\end{proof}

Write \(\mathcal C_{ij}\) for \(r=0\).
For arbitrary framing rank this means the fiber of the entire
boundary restriction.  For rank-one framing on the diagonal it is
also the scalar trace fiber.

\begin{lemma}\label{phys:proper-trace}
The proper relative Serre trace on \(\mathcal C\) is the cochain
pairing
\begin{align}
 q_{\mathcal C}(g,w)&=q_{\mathcal C}(w,g)=\Tr(gw),\nonumber\\
 q_{\mathcal C}((a,b,u,v),(a',b',u',v'))
   &=-\Tr(ab'-ba')-\Tr(v'u)+\Tr(vu').
 \label{phys:raw-pairing}
\end{align}
The last two traces are taken on the respective framing spaces.
After the shift \(T=\mathcal C[1]\), it agrees under
\eqref{phys:dictionary} with the canonical critical pairing.
\end{lemma}

\begin{proof}
Let \(\pi\) be the projection from the relative projective plane
to its curve-and-bundle chart, and let \(\pi_D\) be its boundary
restriction. Put \(G_j=R\pi_*\RHom(M,M(-jD))\).
The second-order framing gives
\(G_2\simeq G_1\), because its boundary cone is
\(\operatorname{End}(R)\otimes R\pi_{D*}\OO_D(-D)=0\).
The pairing in question is the specific product
\[
 G_1\otimes G_1\simeq G_2\otimes G_1
 \longrightarrow G_3
 \xrightarrow{\Tr,\ \mathrm{Serre}}\Delta[-2].
\]
We compute its sign in the ordered cover
\((z_0\ne0,z_1\ne0,z_2\ne0)\).
Put \(x=z_1,y=z_2\), and order the five monad slots as
lower, middle one, middle two, frame, top.
At the origin the nonzero differential entries are
\[
 d_{21}=-y,\quad d_{31}=x,\quad
 d_{52}=-x,\quad d_{53}=-y.
\]
The contractions away from the point are
\[
 h_x=\frac{E_{13}-E_{25}}{x},\qquad
 h_y=-\frac{E_{12}+E_{35}}{y},
\]
where \(E_{ij}\) is the elementary matrix.
They satisfy \([d,h_x]=[d,h_y]=P_V\), the projector onto
the unframed summand.
Use the total differential
\(\delta_{\mathrm{\check Cech}}+(-1)^p[d,-]\) in Čech degree \(p\).
The two normal cocycles in \(G_1\) are
\(T=E_{31}-E_{52}\) and \(X=-E_{21}-E_{53}\).
A \(G_2\) lift of \(T\) has components
\[
 T/z_0,\qquad b_{01}=Th_x/z_0,\quad b_{02}=Th_y/z_0,
 \quad b_{12}=0,\qquad
 c_T=-h_x(b_{01}-b_{02}).
\]
Explicitly,
\[
 b_{01}=\frac{E_{33}+E_{55}}{z_0x},\qquad
 b_{02}=-\frac{E_{32}}{z_0y},\qquad
 c_T=\frac{-E_{13}+E_{25}}{z_0x^2}
                         -\frac{E_{12}}{z_0xy}.
\]
Multiplication then gives
\([d,b_{0i}]=-T/z_0\),
\([d,c_T]+b_{01}-b_{02}=0\), and
\[
 \operatorname{str}(c_TX)=-\frac1{z_0xy}.
\]
For the section cocycle the corresponding components are
\[
 -E_{54}/z_0^2,\quad
 -E_{24}/(z_0^2x),\quad -E_{34}/(z_0^2y),\quad
 c_u=-E_{14}/(z_0^2xy).
\]
The dual section in \(G_1\) is \(v_1=-z_0E_{41}\), and
\(\operatorname{str}(c_uv_1)=-1/(z_0xy)\).
For the gauge class the top component of its lift is
\(c_g=-h_xh_y/z_0^2=E_{15}/(z_0^2xy)\); multiplication by the relation
\(-z_0E_{51}\) has supertrace \(+1/(z_0xy)\).
Here the supertrace is
\(-m_{11}+m_{22}+m_{33}+m_{44}-m_{55}\).
Reversing the two field factors reverses their sign, whereas reversing
gauge and relation does not.  The ordered projective Serre trace
sends \(1/(z_0xy)\) to \(+1\); this is the ordered residue convention
of \cite[Proposition 5.2.3]{NayakSastry}.
Tensoring these calculations with arbitrary rectangular Hom
spaces gives exactly \eqref{phys:raw-pairing}.

There is also a direct differential check.  If \(P\) is minus the
field pairing in \eqref{phys:raw-pairing}, cyclic trace gives
\(P(Dg,z)=\Tr(gDz)\).  For opposite gauge inputs \(g,h\), the
additional ghost terms cancel as
\[
 \Tr\bigl((-g\rho_i+\rho_jg)h
       +g(-h\rho_j+\rho_ih)\bigr)=0.
\]
These identities verify the cochain relation with all ghosts.

To see that the origin calculation determines the entire universal
pairing, assign generator degree \(i\) the section-module weight
\(-i\).  The target \(\Delta[-2]\) has degree two and weight
\(-2\).  A pairing cochain of degree \(-k\), with \(r\) ghosts and
ordinary polynomial degree \(n\), would satisfy
\[
 r=2+k-i-j,\qquad n+2r=2-i-j,
 \quad\text{hence}\quad n+r+k=0.
\]
For \(k>0\) there is no such cochain; for \(k=0\) only constants on
complementary generator degrees occur.  Finite semifreeness and
exact invariants for the reductive frame group justify this
calculation in derived Hom.  Thus the comparison and its descent
are fixed by the origin computation.  The resulting universal maps pull back to every test algebra.

Finally décalage, with \(s\) denoting suspension, gives
\(\omega(su,sv)=(-1)^{|u|}q_{\mathcal C}(u,v)\).
The tangent field form is consequently
\(\Tr(d\Theta\wedge dX)+ds\wedge d\eps\), the derivative of
\(-\Tr(X\,d\Theta)-\eps\,ds\).
For a coordinate of degree \(a\), the canonical raw cross pairing
of its cotangent generator with the base generator is
\((-1)^{a+1}(-1)^a=-1\) times evaluation.
The whole dual-half reversal in \eqref{phys:dictionary} therefore
matches the gauge--relation block as well.
\end{proof}

\subsection{Closed forms and the determinant square}

We specify the closed lift of the trace just calculated.
In the convention of \cite[Theorem 2.12]{PTVV}, the leading
component of \(\mathrm{Ch}_2\) is
\(\tfrac12\Tr(\mathrm{mult})\).  We therefore use
\begin{equation}\label{phys:closed-normalization}
 \omega_{\Perf}^{\Tr}=2\mathrm{Ch}_2.
\end{equation}
We give the fixed-source construction once, allowing the tame
root curves used later. All parameter bases below are derived
base changes of this fixed curve and fixed bundle.

\begin{proposition}[The fixed-framing trace form]
\label{phys:framed-trace-form}
Let $\mathscr C$ be a fixed smooth proper tame Deligne--Mumford
curve over $\C$, and let $N$ be a fixed rank-two bundle with
a specified isomorphism $\det N\simeq K_{\mathscr C}$.
Put $Y=\mathbf P_{\mathscr C}(\OO\oplus N)$ and
$D=\mathbf P_{\mathscr C}N$. For $R\in\Perf(\mathscr C)$,
the fixed-framing fiber
\[
 \operatorname{Map}(Y,\Perf)
 \mathop{\times}\limits^h_{\operatorname{Map}(D,\Perf)}
                         \{p_D^*R\}
\]
has a closed $(-1)$-shifted symplectic trace form normalized by
$2\operatorname{Ch}_2$. Its specified paths are the boundary
path for $K_Y\to\OO_Y\to\OO_{3D}$ and the zero framing path.
Restriction from $2D$ to $D$ is an equivalence over the open
substack of pullback framings, on all derived test bases and
including higher maps. The construction and its relative Hom
and trace maps are compatible with base change and finite
diagrams of framed perfect objects.
\end{proposition}

\begin{proof}
The determinant identification gives $K_Y\simeq\OO_Y(-3D)$.
For $Z=Y,D,2D,3D$, write
$\mathfrak M_Z=\operatorname{Map}(Z,\Perf)$.
Each $Z$ is a proper tame Deligne--Mumford stack with finite
diagonal, including the nonreduced Cartier thickenings.
By \cite[Theorem A, Lemmas 4.4--4.5 and Remark 4.6]{HallRydhPerfect},
its quasi-coherent category is compactly generated and its
compact objects are precisely its perfect objects.
Exact tame coarse pushforward and proper coherent cohomology
make $\RHom_Z(E,F)$ a perfect $\C$-complex for perfect $E,F$.

For every connective algebra $B$,
\cite[Propositions 3.24 and 4.6]{BFNPerfect} identifies
$\Perf(Z_B)$ with $\Perf(Z)\otimes\Perf(B)$ in small stable
idempotent-complete categories. Every perfect object is
therefore a retract of a finite iterated extension of external
products $E\boxtimes P$. Projection formula and derived base
change \cite[Proposition 3.10]{BFNPerfect} give
\[
 \begin{split}
 R\Gamma(Z_B,E\boxtimes P)&=R\Gamma(Z,E)\otimes P,\\
 R\operatorname{Hom}_{Z_B/B}(E\boxtimes P,F\boxtimes Q)
   &=\RHom_Z(E,F)\otimes R\operatorname{Hom}_B(P,Q).
 \end{split}
\]
Finite cones and retracts show that these pushforwards and
relative Hom complexes are perfect and commute with arbitrary
derived base change. The unit on $Z_B$ is compact. This also
verifies O-compactness in \cite[Definition 2.1]{PTVV} on every
derived affine test base.

The same description verifies local finite presentation.
For a filtered colimit $B=\mathop{\rm colim}_i B_i$, perfect
modules and the finitely many attaching maps of a finite cell
descend to some $B_i$. A retract descends after its idempotent
and the relation $e^2=e$ descend in the homotopy category;
the perfect category is idempotent-complete, so the descended
idempotent splits. Mapping spectra commute with the filtered
colimit by the displayed formula, finite cones and retracts.
Inverses and their identities descend as well. Taking cores
therefore gives
\[
 \mathop{\rm colim}_i\mathfrak M_Z(B_i)
             \simeq\mathfrak M_Z(B).
\]
We prove local geometricity directly for the actual functor
\[
 \mathfrak M_Z(B)=\Perf(Z_B)^{\simeq},
\]
whose core retains all higher maps; perfect-complex descent
makes it an \'etale sheaf. We work on all connective
$\C$-algebras, using their characteristic-zero comparison with
simplicial commutative algebras in \cite{HLPMapping}.
Each fixed $Z$ is classical, proper and finitely presented
over the field $\C$, hence flat and almost finitely presented
in the derived sense.

Let $A$ be a discrete complete local Noetherian $\C$-algebra
with maximal ideal $\mathfrak m$. Proper formal GAGA
\cite[Corollary 4.3.2 and Example 4.3.3(1)]{HLPMapping},
with \cite[Definitions 1.1.1, 1.1.3 and Proposition 2.1.4]{HLPMapping},
gives the actual restriction equivalence
\[
 \operatorname{APerf}(Z_A)\xrightarrow{\sim}
 \varprojlim_{n\ge1}\operatorname{APerf}(Z_{A/\mathfrak m^n}).
\]
Restriction is strong symmetric monoidal, and the limit has
its componentwise monoidal structure
\cite[Appendix A]{HLPMapping}. Dualizable objects of
$\operatorname{APerf}$ are precisely perfect objects; duals,
with their evaluation and coevaluation, are uniquely determined
up to contractible choice and hence glue in this limit.
Taking dualizable objects and then cores therefore gives
\[
 \Perf(Z_A)\simeq\varprojlim_n\Perf(Z_{A/\mathfrak m^n}),
 \qquad
 \mathfrak M_Z(A)\simeq
       \varprojlim_n\mathfrak M_Z(A/\mathfrak m^n).
\]
This is integrability, including the higher maps.

For the deformation conditions on every connective base,
choose a finite affine \'etale atlas of $Z$. Its \v{C}ech
levels $\operatorname{Spec}C_s$ are classical affine because
$Z$ has affine diagonal, and each $C_s$ is flat over $\C$.
Descent identifies
\[
 \Perf(Z_B)\simeq
 \varprojlim_{[s]\in\Delta}\Perf(C_s\otimes_{\C}B),
 \qquad
 C_s\otimes_{\C}\tau_{\le j}B
       \simeq\tau_{\le j}(C_s\otimes_{\C}B).
\]
Affine nilcompleteness, proved in
\cite[proof of Proposition 3.1.5]{HLPMapping}, and interchange
of the \v{C}ech and Postnikov limits give nilcompleteness.
Tensoring with $C_s$ preserves finite derived pullbacks on
underlying modules and the nilpotent $\pi_0$-surjections in
\cite[Lemma 3.1.1(ii)]{HLPMapping}. The same affine result
and \v{C}ech descent give infinitesimal cohesion.
Taking cores preserves these limits.

For $\pi:Z_B\to\operatorname{Spec}B$ and perfect $P$, put
$\pi_+P=(\pi_*P^\vee)^\vee$. The perfect pushforward and
projection formula above give, for every $B$-module $Q$,
\[
 \operatorname{Map}_B(\pi_+P,Q)
 \simeq\Omega^\infty((\pi_*P^\vee)\otimes_B Q)
 \simeq\operatorname{Map}_{Z_B}(P,\pi^*Q).
\]
Since $\operatorname{QC}(Z_B)=\operatorname{Ind}\Perf(Z_B)$,
the exact functor $\pi_+$ extends by colimits to the left
adjoint of $\pi^*$ on quasi-coherent complexes. For every
connective $B\to B'$, perfect pushforward base change and
duality give
\[
 B'\otimes_B\pi_+P\simeq
       \pi'_+(P|_{Z_{B'}}).
\]
Both functors preserve colimits, so this also holds for every
quasi-coherent $P$. The source has relative Tor amplitude zero.
The universal cotangent of $\Perf$
\cite[Proposition 3.7]{TVModuli}\cite[\S2.3]{PTVV}, together
with \cite[Proposition 5.1.10 and its proof]{HLPMapping}
using these all-base adjoints, thus supplies a compatible
perfect cotangent complex
\[
 \begin{split}
 K_E&=\pi_*(E^\vee\otimes E),\\
 L_{\mathfrak M_Z,E}
   &\simeq\pi_+((E^\vee\otimes E)^\vee[-1])
    \simeq K_E^\vee[-1].
 \end{split}
\]

For integers $a\le0\le b$, let
$\mathfrak U_{a,b}\subset\mathfrak M_Z$ be the full subfunctor
where $K_E$ has cohomological Tor amplitude in $[a,b]$:
$K_E\otimes_B V$ has cohomology only in those degrees for
every discrete $\pi_0(B)$-module $V$. The perfect-complex
fiber criterion and semicontinuity
\cite[Proposition 2.22 and proof of Proposition 3.20]{TVModuli}
make these exhaustive representable Zariski opens.
Their amplitude condition is detected on residue fields, so
they inherit \'etale descent, nilcompleteness and infinitesimal
cohesion. They inherit integrability as well: after algebraizing
a formal family, its amplitude open contains the closed point
of the local scheme $\operatorname{Spec}A$ and is therefore
all of $\operatorname{Spec}A$. They also retain the full
filtered-colimit property proved above. Indeed, after a family
descends, a finite principal-open cover witnessing its Tor
condition, together with its unit-ideal relation, descends to
some later stage; the mapping spaces are unchanged in these
full subfunctors.

Put $N_{a,b}=1-a\ge1$. On discrete $B$, for $i\ge2$,
\[
 \pi_i(\mathfrak U_{a,b}(B),E)=H^{1-i}(K_E),
\]
so these discrete values are $N_{a,b}$-truncated. On every
connective $B$, the cotangent on the open has cohomological
Tor amplitude in $[1-b,1-a]$, equivalently homological Tor
amplitude in $[a-1,b-1]$; hence
\[
 L_{\mathfrak U_{a,b},E}\in
       \operatorname{QC}(B)_{\ge a-1}
       =\operatorname{QC}(B)_{\ge-N_{a,b}}.
\]
Over the derived G-ring $\C$, all the conditions of
\cite[Theorem 5.1.5]{HLPMapping} now hold. Thus each
$\mathfrak U_{a,b}$ is a derived algebraic $N_{a,b}$-stack
locally almost of finite presentation. The independently
proved full filtered-colimit property gives local finite
presentation of its classical truncation; together with the
perfect cotangent, the geometric finite-presentation criterion
\cite[proof of Lemma 2.15]{TVModuli} gives local finite
presentation.
Their directed open union is $\mathfrak M_Z$, which is
therefore locally geometric and locally of finite presentation.

For $E,F\in\Perf(Z_A)$, set
$K=R\operatorname{Hom}_{Z_A/A}(E,F)$. The actual space of maps
on any connective $A$-algebra $B$ is
\[
 \operatorname{Map}_{Z_B}(E_B,F_B)
 \simeq\Omega^\infty(K\otimes_A B)
 \simeq\operatorname{Map}_{\operatorname{Mod}_A}(K^\vee,B).
\]
If $K$ has cohomological Tor amplitude in $[c,d]$, its dual has
amplitude in $[-d,-c]$; \cite[Sub-lemma 3.9]{TVModuli} gives
this linear stack a finite geometric level and finite
presentation. On the object neighborhoods, impose independent
Tor bounds on each of the finitely many cross-Hom complexes
needed for a flag; these are additional open conditions.
The Segal description of
$\operatorname{Fun}([\ell],\Perf(Z_B))^{\simeq}$ builds
finite flags by adjoining finitely many such arrow fibers,
and fixing the source is a homotopy fiber construction.
Finite homotopy fiber products give the locally geometric, locally
finitely presented stacks of maps and finite flags needed here.
Intersecting inverse images under the finitely many restriction
maps gives compatible Artin open neighborhoods. Perfect cone
outputs admit further Tor bounds, either by finite triangle
estimates or by another open restriction. The geometric level
may depend on the open. All these constructions retain higher
maps and commute with every connective affine base change;
descent gives the same compatibility over derived Artin
parameter bases.

We next establish the full framing locus. The square-zero
ideal of $D$ in $2D$ is $J=\OO_D(-D)$. The projective-line
calculation gives
\[
 Rp_{D*}J=0,\qquad
 Rp_{2D*}\OO_{2D}=\OO_{\mathscr C},
\]
after every derived base change. For a perfect family $F$ on
$D_T$, the counit $p_{D_T}^*Rp_{D_T*}F\to F$ has a perfect
cone commuting with base change. Its vanishing locus in $T$
is open, since $D_T\to T$ is proper. Hence pullback framings
form an open substack $\mathfrak U_D\subset\mathfrak M_D$.
If $E\in\Perf(2D_T)$ has specified restriction
$p_{D_T}^*R_T$, tensoring the structure triangle with $E$ and
pushing to $\mathscr C_T$ gives $Rp_{2D_T*}E\simeq R_T$.
The counit $p_{2D_T}^*Rp_{2D_T*}E\to E$ is an equivalence on
$D_T$; its perfect cone vanishes by derived Nakayama.
The second displayed identity also gives full faithfulness.
These actual adjunction maps identify
\[
 \mathfrak M_{2D}\mathop{\times}_{\mathfrak M_D}\mathfrak U_D
                         \simeq\mathfrak U_D.
\]
This describes the entire inverse image, including all derived
test bases and higher maps, and gives the required actual
\'etale locus.

Proper Deligne--Mumford duality and regular-embedding
adjunction \cite[Corollary 2.10, Theorem 2.22 and Theorem 3.8]{NironiDuality}
give, by the Cartier Koszul resolution,
\[
 j_n^!K_Y[3]\simeq
       (K_Y\otimes\OO_Y(nD))|_{nD}[2],\qquad
 \omega_{2D}=\OO_{2D}(-D),\quad \omega_{3D}=\OO_{3D}.
\]
The trace and perfect-complex Serre duality identities extend
to every derived affine base by the external-product, cone
and retract argument above. The composite
\[
 [3D]:R\Gamma(3D,\OO_{3D})
   \xrightarrow{\partial}R\Gamma(Y,K_Y)[1]
   \xrightarrow{\operatorname{Tr}_Y}\C[-2]
\]
is a degree-two O-orientation. The triangle
$K_Y\to\OO_Y\to\OO_{3D}$ gives its boundary nullhomotopy.
For every perfect $E$, duality identifies
\[
 R\Gamma(Y,E^\vee)\simeq
 \fib\!\left(R\Gamma(3D,E^\vee|_{3D})
       \longrightarrow R\Gamma(Y,E)^\vee[-2]\right),
\]
also after derived base change. This is the nondegenerate
boundary condition of \cite[Definition 2.8]{CalaqueMapping}.
Integration in \cite[\S2.1]{PTVV} and
\cite[Theorem 2.9]{CalaqueMapping}, applied to the same universal
class $2\operatorname{Ch}_2$, gives the closed form on
$\mathfrak M_{3D}$ and the Lagrangian ambient restriction
$\mathfrak M_Y\to\mathfrak M_{3D}$ with this specified path.

For the other Lagrangian, fix $f=p_D^*R$ and apply the
symplectic argument of \cite[Lemma 3.4]{Spaide} using the
actual open equivalence just proved. On $3D$,
\[
 I_D=\OO_{2D}(-D),\qquad I_{2D}=\OO_D(-2D),
 \qquad I_DI_{2D}=0.
\]
Put $F=\mathfrak M_{3D}\times_{\mathfrak M_D}\{f\}$.
Use the preceding adjunction equivalence to describe $F$
with its specified $2D$-framing. Let $g:3D\times F\to\Perf$
be the universal map and put $V=g^*T_{\Perf}$.
In mapping-stack integration, $R\Gamma(3D,\OO_{3D})$ is placed
in weight zero with trivial mixed structure. The evaluation tangent
maps of this framed moduli problem factor through
$V\otimes^{\mathbf L}I_{2D}$.
Every Hodge component of the pulled-back weight-two trace class
has at least two such inputs. Since $I_{2D}^2=0$ on $3D$, the
multiplicative construction gives the zero map in every such
component, compatibly with the parameter de Rham differential.
This is the zero isotropic path in the full weight-two
negative-cyclic complex before tame descent. The nondegeneracy map is
\[
 R\Gamma(2D,V\otimes\omega_{2D})
 \longrightarrow R\Gamma(2D,V^\vee\otimes\omega_{2D})[2]
 \xrightarrow{\sim}R\Gamma(2D,V)^\vee.
\]
The first arrow is induced by the 2-shifted symplectic trace
form and the second by dimension-two duality, so this is an
equivalence. The framing-fiber equivalence identifies the
$D$- and $2D$-relative tangent fibers. This proves the
Lagrangian assertion with its zero path.

On compatible Artin opens the two Lagrangians intersect in
\[
 U_Y\mathop{\times}\limits^h_{U_{3D}}
       (U_{3D}\mathop{\times}\limits^h_{U_D}\{f\})
       \simeq U_Y\mathop{\times}\limits^h_{U_D}\{f\}.
\]
Their intersection has a closed $(-1)$-shifted form by
\cite[Theorem 2.9]{PTVV}. The universal class, proper trace,
boundary path and zero framing path are the same on every
open. Functoriality supplies coherent overlap identifications,
and descent for closed forms glues the form on the whole
fixed-framing fiber. Its leading pairing is the proper
relative Serre product. The construction of relative Hom and
trace uses the same restriction maps and finite diagrams.
For varying framings or flags this last assertion concerns
those maps; it does not assert a symplectic form on their
total parameter stack.
\end{proof}

Apply the proposition to the ordinary curve $\mathscr C=C$.
For the monad above the specified lift on $2D$ is its actual
projection to $R$: the entry $\alpha_R=z_0^2\eps$ vanishes,
and the kernel is the contractible Koszul complex near $D$.
The entries of the morphism map $\kappa$ into the framing
contain $z_0^2$, except for the given framing map $r$.
Thus the projection respects the full framing maps and their
finite twisted diagrams. The leading pairing is exactly
Lemma~\ref{phys:proper-trace}. The normalization
\eqref{phys:closed-normalization} leaves the coefficient
$1/2$ in \eqref{phys:potential} unchanged: that coefficient
is the quadratic primitive coefficient.

Let \(\operatorname{pr}:\mathcal C_{ij}\to\mathcal B_{ij}\) be
the projection to the surface framing complex, forgetting \(b,v,w\).
It is a strict functor.
Its kernel has \(b,v\) in degree one and \(w\) in degree two, and
has square zero by \eqref{phys:field-product}.  The pairing
\[
 (b,v),(a,u)\longmapsto\Tr(ba)+\Tr(vu),\qquad
 w,g\longmapsto\Tr(wg)
\]
identifies this kernel with
\(\mathcal B_{ji}^\vee K_C[-2]\).
Writing \(\langle-,-\rangle\) for this pairing, the two bimodule
identities are
\[
 \langle kh,b\rangle=\langle k,\operatorname{pr}(h)b\rangle,\qquad
 \langle hk,b\rangle=(-1)^{|h|(|k|+|b|)}
                         \langle k,b\operatorname{pr}(h)\rangle.
\]
Here \(k\) lies in the kernel and \(h,b\) are homogeneous
composable entries.
In generator degree two they are rectangular trace identities,
using \eqref{phys:field-product}; all other cases vanish.
Thus, after curve sections and Serre duality, there is a natural
paired triangle
\begin{equation}\label{phys:paired-triangle}
 B_{ji}^{\vee}[-3]\longrightarrow C_{ij}
 \longrightarrow B_{ij},\qquad
 B_{ij}=R\Gamma(C,\mathcal B_{ij}),\quad
 C_{ij}=R\Gamma(C,\mathcal C_{ij}).
\end{equation}
It extends to finite twisted sums and cones in
\eqref{phys:ambient-framed-category} by their block-matrix
differentials. The framing of a cone is the corresponding perfect
cone on $C$; a fixed-vector-bundle slice is not claimed to be
closed under this operation. In particular it applies when a
cofiber is a finite-length sheaf.

The leading pairing comparison of
Lemma~\ref{phys:proper-trace} extends to the full closed forms.
Both forms have weight two for normal dilation.  Write \(\delta\)
for their difference and choose its leading homotopy \(h_0\) in
weight two, by taking that component of the equivariant pairing
comparison.  Then \(\delta-Dh_0\in F^3\DR\).
For the Euler field \(\mathcal E\), Cartan's formula gives
\begin{equation}\label{phys:cartan}
 H_0=h_0+\tfrac12\iota_{\mathcal E}(\delta-Dh_0)
 \in F^2\DR,\qquad DH_0=\delta.
\end{equation}
This uses the full de Rham mixed complex.  In a formal presentation
with invariant ideal \(J\), the filtration
\(\prod_p J^{\max(m-p,0)}\Omega^p\) makes the operation continuous.
Construct \eqref{phys:cartan} on the equivariant formal diagram,
with its transition maps, before restricting to a completion at a
moving point.

For a diagonal object put \(B=B_{ii}\).
The half line is \(\det B\); its square is given by
\eqref{phys:paired-triangle}, duality, and the canonical critical
factor \((-1)^{\operatorname{vdim}\cP_L}\) in
\cite[Example 3.20]{KPS}.
This defines the orientation used throughout the paper.
The bimodule structure and the determinant double-sequence identity
\cite[Lemma 2.4]{KPS} give its direct-sum and finite-flag
compatibilities.

In the following square, $\Psi$ is the physical-to-critical
functor specified above. Lemma~\ref{phys:geometric-monad-identity}
identifies its inverse with the monad functor, so its tangent map
is the inverse of $\kappa[1]$ and its cotangent map is the
corresponding dual inverse. The canonical coordinates of this
same functor are fixed by
\eqref{phys:normal-section-evaluation}--\eqref{phys:gauge-evaluation};
the dual and shifted maps below use
\eqref{phys:dual-shift-convention} on both sides. Thus the
paired-triangle comparison uses the derivative of this same
enhanced functor with those independently evaluated coordinates.

\begin{proposition}\label{phys:orientation-square}
Let \(\Psi\) be the equivalence of
Proposition~\ref{phys:critical-equivalence}, or one of the supported
equivalences constructed below, and let \(M_A,M_B\) be the orientation
lines of its source and target. In the supported case these are the
baseline-relative orientations specified below; an absolute comparison
also requires the identity of a common baseline or a separately
specified square-preserving baseline isometry.
Its specified half-line comparison
\(\gamma:M_A\to\Psi^*M_B\) satisfies
\begin{equation}\label{phys:same-square}
 o_A=\det(d\Psi^*)\,o_B\,\gamma^{\otimes2},
 \qquad d\Psi^*:\Psi^*\mathbb L_B\longrightarrow\mathbb L_A.
\end{equation}
Here \(o_A,o_B\) are the orientation square maps and
\(\mathbb L_A,\mathbb L_B\) are cotangent complexes. For the
finite-defect equivalences of Lemma~\ref{phys:support-gluing},
these are the full cotangent complexes of the specified rank-one
\(H\)-fixed enhancements.
\end{proposition}

\begin{proof}
First consider \eqref{phys:critical-equivalence}.
Write its paired triangle as \(K\to C\to B\), with
\(h:K\xrightarrow{\sim}B^\vee[-3]\).
The cotangent triangle is
\[
 B^\vee[-1]\longrightarrow C^\vee[-1]
 \longrightarrow K^\vee[-1].
\]
Identify its last object with \(B[2]\) by the inverse of
\(h^\vee[-1]\), using the same shifted double-dual convention as
in \cite[Appendix B.1]{KPS}.
The physical and critical triangles have identical first arrows.
On the last term, the dual of the equality
\(h_{\mathrm{crit}}\Psi_K=h_{\mathrm{phys}}\), proved in
Lemma~\ref{phys:proper-trace}, is
\[
 \Psi_K^\vee[-1]h_{\mathrm{crit}}^\vee[-1]
 =h_{\mathrm{phys}}^\vee[-1].
\]
Consequently these are equivalent diagrams of fiber sequences.
Taking their graded determinants, and inserting the same critical
factor on both sides, proves \eqref{phys:same-square}.
This keeps the direction of the cotangent derivative.

For a finite exact diagram, apply this proof to the paired
bimodule triangles \eqref{phys:paired-triangle} on every entry of
its double Hom grid.  Naturality of duality and determinant
double-sequence coherence give the asserted square for the
resulting half-line map.  The supported case and the identification
of its full map with the derivative of the specified \(\Psi\) are
spelled out in Lemma~\ref{phys:supported-determinant}.
\end{proof}

\subsection{The fixed positive quotient}

We compare this orientation with the canonical one for
\(N=K_C\oplus\OO_C\).
For two fixed even-degree quotients \(q_i:N\to L_i\), put
\(A_i=\ker q_i\), and assume their kernels are generically
transverse.  In the full deformation complex the dual-section
and relation terms form a common isotropic subcomplex \(J\).
Its orthogonal quotient is
\[
 J^\perp/J=\operatorname{End}(E)\otimes N[-1],
\]
and the two isotropic halves have quotients
\(\operatorname{End}(E)\otimes A_i[-1]\).
These are filtrations of paired complexes.

\begin{lemma}\label{phys:fixed-quotient}
The two orientation roots differ by
\(\mathcal C_{\mathrm{res}}^{\,r^2}\), where
\(\mathcal C_{\mathrm{res}}\) is one fixed quadratic line depending
only on the two quotients.  Choosing its quadratic trivialization
once gives a square-preserving comparison, compatible with direct
sums and flags.  Its factors cancel canonically between a
finite modification and its same-rank baseline.
\end{lemma}

\begin{proof}
Refine the filtration by \(J\), the two isotropic halves, and
\(J^\perp\).  Determinant double-sequence coherence cancels the
common hyperbolic part of their squares.  The remaining ratio is the
Serre linking form on the fixed finite module
\(N/(A_0+A_1)\), of length
\(m=\deg L_0+\deg L_1-2(g-1)\).
Choose a local ordered frame with
\[
 A_1=\OO v_1,\quad
 A_0=\OO(uv_1+t^av_2),\quad
 v_1\wedge v_2=dt,
\]
where \(u\) is a unit.  Decomposing \(xv_2\) along these two lines
gives the linking form
\[
 b_{\mathrm{res}}(x,y)=\operatorname{Res}
              \frac{uxy\,dt}{t^a}.
\]
Adding an integral lift does not change the residue.  In the
basis \(1,t,\ldots,t^{a-1}\), its determinant is
\((-1)^{a(a-1)/2}u(0)^a\).
Tensoring with the trace form on \(\operatorname{End}(E)\)
gives
\[
 \det b_E
 =(-1)^{mr(r-1)/2}(\det b_{\mathrm{res}})^{r^2}.
\]
The length \(m\) is even, so the additional sign is one.
A change of frame acts by \(\operatorname{Ad}(g)\), whose
determinant over the finite support ring is one; its norm is also
one.  Thus this is an equality of quadratic line maps over
nonreduced bases, independent of \(E\) and of all its fields.
The difference of the critical factors has exponent
\(r^2(\deg L_1-\deg L_0)\), which is even.

For a direct sum, opposite cross-Hom blocks give the factor
\(\mathcal C_{\mathrm{res}}^{2r_1r_2}\), contracted by its
quadratic form.  The interchange sign is
\((-1)^{mr_1r_2}=1\).
The common determinant filtration gives coherence for further
blocks and refinements.  A modification and its baseline have
the same rank, so their factors cancel by evaluation, including
when the defect meets the residue divisor.
\end{proof}

\subsection{Support gluing and the derivative}

For the fixed-point calculation use the equivariant projection
\[
 q_K:K_C\oplus\OO_C\longrightarrow K_C,\qquad
 S_K=\Tot_C K_C.
\]
Transport the fixed positive-quotient orientation by
Lemma~\ref{phys:fixed-quotient}. Both quotient degrees are even,
and their kernels are generically transverse: otherwise the
component $\OO_C\to L$ of the positive quotient would vanish,
forcing a surjection $K_C\to L$ contrary to $\deg L>\deg K_C$.
The fixed quadratic
factor has exponent \(r^2\) and cancels between a modification
and its same-rank baseline. All Hom, section, support, and duality
maps below are equivariant for the torus \(H\) defined next.
Their determinant grids are taken weight by weight: weight zero
supplies the orientation of the fixed enhancement, and the moving
weights supply the localization index.

Let \(Z_\lambda\subset\Tot_C(K_C\oplus\OO_C)\)
be the monomial thickening specified by a partition \(\lambda\),
and let \(I_0=\fib(\OO\to\OO_{Z_\lambda})\).
Use the volume-preserving torus
\[
 H:(\theta,z)\longmapsto(a\theta,a^{-1}z).
\]
Consider a finite modification
\(0\to\OO_{Z_\lambda}\to F\to\widetilde T\to0\).
Ordinary \(H\)-fixed families of these modifications are identified
by curve duality with quotients of the dualizing module
\(\omega_{Z_\lambda}\), where
\(\omega_{Z_\lambda}=\Hom_C(\OO_{Z_\lambda},K_C)\).

We make the baseline convention explicit. Write \(M_H(G)\) for the
surface-half line defined in Lemma~\ref{phys:supported-determinant},
and put
\begin{equation}\label{phys:relative-baseline-root}
 M_{0,C}=M_H(G_0),\qquad
 \overline M_H(G)=M_H(G)\otimes M_{0,C}^{-1}.
\end{equation}
The invariant physical baseline is acyclic, as proved below, so its
full cotangent determinant has its canonical acyclic trivialization.
Its square map makes \(M_{0,C}\) a fixed quadratic line; it does not
give a canonical trivialization of that half line. The relative
orientation is the graded tensor quotient of the two square maps,
using that acyclic full-line trivialization. At the coefficient level
put \(U_{0,C}=\Phi_{\{I_0\}^{H}}\) and
\(\overline\Phi_G=\Phi_G\otimes U_{0,C}^{-1}\).
All supported comparisons between different baselines are first made
on these relative roots and these baseline-normalized coefficients.

If both ends use the same fixed reference baseline, tensor the
relative comparison with \(\id_{M_{0,C}}\). For different baselines an
absolute graded root comparison is asserted only after specifying
square-preserving baseline isometries of the same parity. Such
isometries, when wanted, are chosen through one fixed quadratic
reference line, so identity and composition are automatic; ordered
product comparisons use their graded tensor products. Different-parity
baseline lines are not identified. At the coefficient level one may
instead fix a unit calibration \(U_{0,C}\simeq\Q\) once per baseline,
using separately the parity calibration of \cite[\S7.8]{KPS}.
Ordered products use the Thom--Sebastiani product of these fixed
calibrations, not new independent choices.

Let two étale coordinate maps, over a smooth parameter scheme,
identify selected neighborhoods of the finite defect support with
neighborhoods on a reference curve.  Their normal lifts have the
form
\[
 (t,\theta,z)\longmapsto
 (f(t),\,\theta/f'(t),\,z),
\]
so they preserve \(dt\wedge d\theta\wedge dz\).
The coordinate maps on ordinary quotient schemes will be denoted by
\(\mathsf A,\mathsf B\). Each selected branch is required to be
universally injective on the entire finite defect support;
the other sheets over its image are removed.

\begin{lemma}\label{phys:support-gluing}
On the selected support branch there is a formal equivalence of the
specified \(H\)-fixed physical enhancements whose truncation is
\(\mathsf B\mathsf A^{-1}\) on every ordinary Artin base.
It is constructed on all connective Artin bases by restriction and
gluing with fixed determinant.
\end{lemma}

\begin{proof}
For a rank-one perfect object define
\[
 \mathscr A_I=\fib(R\mathcal Hom_Y(I,I)\xrightarrow{\operatorname{str}}\OO_Y).
\]
The identity has supertrace one, so this is the strict trace kernel
in a locally free model.
Near \(\OO_D\), the perfect-object stack equals the derived
Picard stack formally: derived Nakayama and Tor-amplitude zero
make the deformation an invertible module.
Moreover \(R\Gamma(Y,\OO_Y)\simeq R\Gamma(D,\OO_D)\).
The determinant and boundary restriction square therefore identifies
the boundary-framed formal problem with the fixed-determinant
formal problem, including all higher automorphisms.

If \(Z\) is the underlying finite defect support and \(U=Y-Z\),
the modification problem is
\begin{equation}\label{phys:modification}
 \bigl(\Perf(Y)\times_{\Pic(Y)}\{\det I_0\}\bigr)
 \mathop{\times}_{\Perf(U)\times_{\Pic(U)}\{\det I_0|_U\}}
 \{I_0|_U\}.
\end{equation}
All products in \eqref{phys:modification} are homotopy products,
retaining the compatibility of the determinant and complement
identifications. For a connective Artin algebra $B$ and a
$B$-module $P$, with trivial $H$-actions, put
\[
 E_V(P)=R\Gamma(V_B,R\mathcal Hom(I_V,I_V)\otimes_B^LP),\qquad
 Q_V(P)=R\Gamma(V_B,\OO_{V_B}\otimes_B^LP),\quad V=Y,U,D.
\]
Let $\delta_V:E_V(P)\to Q_V(P)$ be the actual determinant
differential with the tangent shift removed, and let $t_V$ be
categorical supertrace. Differentiating the homotopy products gives
\[
 C_{\rm mod}(P)=\fib\bigl(\fib(\delta_Y)\longrightarrow
                                      \fib(\delta_U)\bigr),\qquad
 \mathbb T_{\rm mod}(P)=C_{\rm mod}(P)[1].
\]
The arrow between the two fibers includes the actual restriction
square homotopy. Write $E_Z(P)=\fib(E_Y(P)\to E_U(P))$,
$Q_Z(P)=\fib(Q_Y(P)\to Q_U(P))$, and
$A_Z(P)=\fib(t_Z)=R\Gamma_Z(\mathscr A_I\otimes_B^LP)$.
The scalar unit $u$ and trace satisfy $tu=1$ as natural maps of
restriction diagrams. Taking supported sections preserves this
splitting and gives the natural projection
$P_Z:E_Z(P)\to A_Z(P)$ represented by $1-u_Zt_Z$.
If $a:C_{\rm mod}(P)\to E_Z(P)$ is the derivative of the actual
forget-determinant functor, define
\begin{equation}\label{phys:supported-projector}
 \vartheta(P)=P_Za:C_{\rm mod}(P)\longrightarrow A_Z(P).
\end{equation}
Below we prove that $\vartheta(P)^H$ is an equivalence. This
construction does not assert $\delta_Z=t_Z$ as supported arrows.
An étale map on the selected finite support is universally
injective and proper there, hence a closed immersion onto that
support.  Delete the other sheets over it.  This gives an
elementary distinguished square with the open complement.
Descent for \(\Perf\) and \(\Pic\) gives an equivalence of
\eqref{phys:modification} on the two sides.  Its inverse is the
Mayer--Vietoris homotopy fiber of the difference of restriction
maps; the same fiber on mapping complexes gives full faithfulness
and the higher cells. We use etale hyperdescent of perfect
dg-modules, including mapping spaces \cite[Lemma 3.1]{TVModuli},
and the natural derived determinant
\cite[Section 3.1, Definition 3.1]{STVDet}.
For the underlying support square and its restriction maps, see
\cite[Tags 08GW, 08H9, 08GG, 08HB]{Stacks}.
This construction uses the open complement in the derived ambient.

For the monomial baseline, its transverse ideal has scalar
endomorphisms, local \(\Ext^1\) equal to the Hilbert tangent
representation, and no higher local Ext, by the two-variable
Hilbert--Burch resolution.  The tangent-character formula
\cite[Proposition~3.19]{NakajimaHilbert} gives \(a^{h_b}\) and
\(a^{-h_b}\) at a box; none is zero-weight.
After removing scalars, the $H$-invariant baseline complex on
the complement and its overlaps is therefore acyclic. Curve
sections and localization in curve points preserve these
characters. This remains true with every coefficient module $P$:
the baseline is pulled back from its fixed ordinary perfect object,
and finite affine descent, followed on root charts by exact tame
invariants, gives the projection formula on the open complement.

We also need the actual determinant differential there. Tensoring
the fixed baseline with a line has the canonical normalization
\[
 \det(I_{0,B}|_U\otimes\mathcal L)
   \simeq\det(I_{0,B}|_U)\otimes\mathcal L^{\operatorname{rk}I_0}
   =\det(I_{0,B}|_U)\otimes\mathcal L.
\]
It is the identity for $\mathcal L=\OO$. To construct it, pull back
a fixed local finite locally free resolution of $I_0$ and apply the
alternating exterior-power formula term by term. Its naturality,
additivity and descent are those of the derived determinant
\cite[Section 3.1, Definition 3.1]{STVDet},
\cite[Section 2.2]{KPS}; hence it holds on connective bases with
all higher maps. Differentiating the tensor-line action gives
$\delta_Uu_U=1$. Since $u_U^H$ is an equivalence by the preceding
trace-free acyclicity, $\delta_U^H$ is its inverse and
$\fib(\delta_U)^H=0$, for every $P$. This is a statement about the
constant baseline, not an application of a determinant--trace
comparison to an arbitrary derived object on $U$.
For each square-zero extension the fixed baseline supplies a lift,
and the relative lifting space, including all automorphisms, is a
shift of this zero coefficient functor. Infinitesimal cohesion,
induction over small extensions and the Postnikov tower prove
that the $H$-fixed determinant fiber on the complement is
contractible. If an infinite Postnikov tower is allowed, use
nilcompleteness of $\Perf$ and $\Pic$. Thus forgetting the
complement identification is the asserted formal equivalence,
and $q:C_{\rm mod}(P)^H\to\fib(\delta_Y)^H$ is an equivalence.

The scalar restriction $Q_Y(P)\to Q_D(P)$ is an equivalence for
every $P$ by the projective-bundle formula. Determinant and trace
naturality identify the composites of $\delta_Y$ and $t_Y$ with
this restriction with the actual restriction to the boundary
line. Lifting this specified homotopy along that equivalence of
mapping spaces gives a natural homotopy $\delta_Y\simeq t_Y$.
Consequently $P_Yi_Y:\fib(\delta_Y)\to A_Y(P)$ is an equivalence,
where $i_Y$ is the actual fiber inclusion and $A_Y(P)=\fib(t_Y)$.
Localization gives an equivalence
$l:A_Z(P)^H\to A_Y(P)^H$, and naturality gives
\[
 l\,\vartheta(P)^H=(P_Yi_Y)^Hq.
\]
This proves \eqref{phys:supported-projector} is an equivalence
after $H$-invariants, naturally in all bases, coefficient modules,
restrictions and higher cells. The usual tangent comparison is
$\vartheta(P)^H[1]$.

To retain the original physical tangent comparison, set
$C_{\rm fr}(P)=\fib(E_Y(P)\to Q_D(P))$. Since $D\subset U$,
the supported-to-framed map $j:E_Z(P)\to C_{\rm fr}(P)$ is defined
by the same restriction nullhomotopy. Its scalar part $ju_Z$
factors through $\fib(Q_Y(P)\to Q_D(P))=0$. Thus
$j\simeq j|_{A_Z}P_Z$ coherently. If $c=ja$ is the actual
forget-to-framing derivative with its shift removed, then
\begin{equation}\label{phys:supported-framing-bridge}
 (j|_{A_Z})^H\vartheta(P)^H=c^H.
\end{equation}
The map $(j|_{A_Z})^H$ is an equivalence. Therefore the projector
comparison gives the original framed tangent and cotangent maps,
with their specified boundary homotopies. These assertions concern
rank-one diagonal objects; the full framing maps in
\eqref{phys:ambient-framed-category} and the rectangular Hom
complexes retain their earlier definitions. For the later
scalar-packet gluing with line baseline, the same argument applies
to its compact support union without taking $H$-invariants:
there the trace-free complement is zero and determinant is the
identity on the formal Picard problem.

It remains to identify the ordinary map.  In an ordinary Artin
family, the curve pushdown \(E\) is locally free.
The monomial annihilator acts by zero away from the defect.
A local curve parameter, or its monic characteristic polynomial,
is a nonzerodivisor on the free curve module over an Artin ring.
The annihilator consequently acts by zero everywhere.
The section gives
\(0\to\OO_{Z_\lambda}\to F\to\widetilde T\to0\)
with base-flat finite cokernel.  Relative curve duality gives its
quotient of \(\omega_{Z_\lambda}\).
Selected-sheet pullback commutes with these operations and with
the section.  Hence the truncation is exactly
\(\mathsf B\mathsf A^{-1}\) on ordinary Artin families.
\end{proof}

\begin{lemma}\label{phys:supported-determinant}
For the equivalence in Lemma~\ref{phys:support-gluing}, the
four supported Hom and section maps define an algebraic comparison
of the baseline-relative lines \(\overline M_H\).
Its square is \eqref{phys:same-square}, with the relative square maps,
for the derivative of that same equivalence. An absolute comparison
is obtained by tensoring with the identity of a common fixed baseline,
or with a separately specified square-preserving baseline isometry
as in \eqref{phys:relative-baseline-root}.
\end{lemma}

\begin{proof}
Write the surface modification triangle as \(G_0\to G\to T\).
On the equivariant surface \(S_K\), put
\[
 B_G=\fib\bigl(\RHom_{S_K}(G,G)\to R\Gamma(S_K,G)\bigr),
 \quad M(G)=\det B_G,\quad M_H(G)=\det(B_G^H).
\]
Superscripts $H,+,-$ denote the invariant, positive-weight, and
negative-weight parts for $H$. The map is precomposition by the section.
For the paired triangle
\eqref{phys:paired-triangle}, the positive-weight part of the
physical cotangent complex has determinant
\[
 \det(\mathbb L_{\mathrm{phys}}^{>0})
       =\det(B_G^-)\otimes\det(B_G^+).
\]
The localization orientation
\(M(G)\otimes\det(\mathbb L_{\mathrm{phys}}^{>0})^{-1}\)
therefore identifies with \(M_H(G)\), using the graded regrouping
maps of \cite[Section 6.5]{KPS}. The double Hom grid is
\(H\)-equivariant before taking determinants. Its full determinant
identity is
\begin{equation}\label{phys:four-hom}
 \frac{M(G)}{M(G_0)}
 =
 \det\RHom(T,G_0)\otimes\det\RHom(T,T)
 \otimes\det\RHom(G_0,T)\otimes(\det R\Gamma T)^{-1}.
\end{equation}
Its comparison maps are supported adjunction on
\(\RHom(G_0,T)\), its Serre dual on \(\RHom(T,G_0)\),
the support-equivalence unit and counit on \(\RHom(T,T)\),
and composition of pushforwards on \(R\Gamma T\).
They are algebraic and compatible with base change.
Taking weight zero in each grid entry and then the ordered
determinant product defines \(\overline\gamma\) on the relative lines
\(\overline M_H\). This is the comparison furnished by the four maps
alone. If the baseline is identical at both ends, define
\(\gamma=\overline\gamma\otimes\id_{M_{0,C}}\); for different baselines
replace this identity only by a separately specified baseline isometry.

The physical triangle is \(I_0\to I\to J\) with
\(J=\widetilde T[-1]\), since the cofiber of the map of source
sections is zero.  Represent \(I\) as the twisted sum with
differential
\[
 D_I=\begin{pmatrix}d_0&\kappa_0\\0&d_J\end{pmatrix}.
\]
For a degree-\(k\) endomorphism
\(M=\begin{pmatrix}a&b\\c&e\end{pmatrix}\), its differential has
blocks
\begin{align*}
 (\delta M)_{00}&=d_0a-(-1)^kad_0+\kappa_0c,\\
 (\delta M)_{0J}&=d_0b-(-1)^kbd_J
                    +\kappa_0e-(-1)^ka\kappa_0,\\
 (\delta M)_{J0}&=d_Jc-(-1)^kcd_0,\\
 (\delta M)_{JJ}&=d_Je-(-1)^ked_J-(-1)^kc\kappa_0.
\end{align*}
Graded cyclicity cancels the extension terms in the supertrace.
The strict trace kernel has a three-step filtration by the
upper-right block, the trace-zero upper triangular blocks, and
the whole kernel.  Its graded pieces are
\begin{equation}\label{phys:trace-filtration}
 R\mathcal Hom_Y(J,I_0),\qquad
 \mathscr A_{I_0}\oplus R\mathcal Hom_Y(J,J),\qquad
 R\mathcal Hom_Y(I_0,J).
\end{equation}
The middle identification sends \((a_0,e)\) to
\((a_0-\operatorname{str}_J(e)\id_{I_0},e)\).
The extension differential is retained in the filtered complex.

After supported sections and \(H\)-invariants, the baseline term
in \eqref{phys:trace-filtration} is acyclic and the other terms
are perfect with finite support, so their determinants are defined.
On the actual universal modification diagram and its derived base
changes, restriction and gluing preserve the triangle, composition,
identity and supertrace. The induced map $e_A$ on supported trace
kernels therefore preserves this filtration, including its
extension differential $\kappa_0$. Let $F$ be the very functor of
Lemma~\ref{phys:support-gluing}, and let $e$ be its supported End
map before imposing determinant. Naturality of forgetting
determinant and of the scalar trace splitting gives, with all
coefficient and higher compatibilities,
\[
 a'\,dF[-1]=e\,a,\qquad P'_Ze=e_AP_Z,\qquad
 (\vartheta')^H dF[-1]=e_A^H\vartheta^H.
\]
Thus the actual tangent derivative is represented by $e_A^H[1]$.
On the perfect complexes at $P=B$, its cotangent derivative is
represented by $(e_A^H)^\vee[-1]$, from the target cotangent
complex to the source, using \eqref{phys:dual-shift-convention}.
The determinant calculation below uses this shifted dual arrow.
To compare with the proper Hom grid, use the natural maps from
supported to proper sections on its surviving finite-support terms.
The possible trace-projector correction on \(\RHom(J,J)\) is
\(1-uv\), where \(u(1)=\id_J\) and \(v=\operatorname{str}_J\).
After proper sections, these maps run between
\(R\Gamma(Y,\OO_Y)\) and
\(R\Gamma(Y,R\mathcal Hom_Y(J,J))\), both perfect over the
parameter base. Their composite on the first complex is
$vu=\rk(J)\operatorname{id}=0$. The elementary upper and lower
block factorizations of
$\left(\begin{smallmatrix}1&u\\v&1\end{smallmatrix}\right)$
give the graded Sylvester identity
$\det(1-uv)=\det(1-vu)=1$ as a natural determinant homotopy.
This applies to these perfect inputs over connective derived
parameter rings, as well as nonreduced ordinary rings.

The paired triangle \eqref{phys:paired-triangle}, applied to the
same exact arrow diagram, has surface halves
\[
 \RHom(T,G_0),\quad \RHom(T,T),\quad
 \fib(\RHom(G_0,T)\to R\Gamma T).
\]
Its full half determinant is \eqref{phys:four-hom}; its weight-zero
half determinant is the same formula with invariants in every
Hom and section term. Apply the proof of
Proposition~\ref{phys:orientation-square} to this same paired grid.
Equation~\eqref{phys:supported-framing-bridge} identifies its
supported-to-proper comparison with the original physical framed
derivative. Hence the quotient of the two existing orientation
square maps, together with $\overline\gamma^{\otimes2}$, gives
$\det(dF^*)$ on the full $H$-fixed cotangent complexes. No change
of orientation square map or additional transition determinant
is introduced by $\vartheta$. The invariant baseline full
determinant is canceled by its acyclic trivialization; no
half-line trivialization follows from that step.
Tensoring with a specified square-preserving baseline comparison
gives the same assertion for the corresponding absolute \(\gamma\). The three full surface Hom Euler pairings are zero,
and the section term has Euler characteristic
\(d=\operatorname{length}T\). If \(m_0,m_+,m_-\) are the Euler
changes of the half complex in weight zero, positive weights, and
negative weights, respectively, then
\[
 m_0+m_++m_-=-d.
\]
The fixed determinant square retains the dual-half reversal
\((-1)^{m_0}\). The moving weight pieces retain their corresponding
reversal factors; their product with the fixed factor is
\((-1)^d\). These factors are independent of the even residue
length in Lemma~\ref{phys:fixed-quotient}.
\end{proof}

\subsection{The comparison over the full parameter ring}

The preceding construction also compares the closed forms on the
specified $H$-fixed physical enhancements.
On full endomorphism complexes, stable Koszul local cohomology
gives the supported product. Locally, for generators $f$ of the
support ideal, its model is the tensor product of the complexes
$[\OO\to\OO[f^{-1}]]$. These bounded flat complexes represent
the support functor and commute with derived base change.
The boundary section is invertible
on the support. Denote the maps from supported sections to
\(R\Gamma\RHom(I,I(-jD))\) by \(J_j\): multiply by the
inverse of the specified boundary section to the power \(j\),
then apply the support counit. Multiplicativity of this counit
gives \(J_i(a)J_j(b)=J_{i+j}(ab)\), with its composition
homotopies in the enhanced category. The stable Koszul model
represents these maps and products.
Restricting the inputs to the trace kernel only after taking these
products gives the proper pairing of
Lemma~\ref{phys:proper-trace}. The maps $J_1$ and $J_2$ kill the
scalar supported summand: it factors through
$R\Gamma(Y_B,\OO(-D)\otimes_B^LP)=0$ and
$R\Gamma(Y_B,\OO(-2D)\otimes_B^LP)=0$, respectively.
Thus \eqref{phys:supported-framing-bridge}, and its $2D$ version,
identify these pairings with the leading pairings on the actual
physical tangents through $\vartheta^H[1]$, over every parameter
base and with its coefficient directions retained.
The selected étale maps preserve the volume.  Their canonical
bundle maps and duality counits therefore compare this pairing
on the full moving family, including directions that move the
support.  The residue change-of-generators, localization, and
base-change identities in \cite[\S\S4,10]{NayakSastry} identify
these counits on ordinary Noetherian models. Their derived
compatibility uses perfect duality and the following flat models.
Locally a monic characteristic polynomial in the curve coordinate,
together with high powers of the two normal coordinates, defines the
stable Koszul (\v Cech) complex of flat localizations described above.
Lifting its coefficients to a connective
presentation gives the same construction after derived base
change.  Different lifts compute the same support functor and its
already defined duality counit.

Normal dilation gives both closed forms weight two.
Equation \eqref{phys:cartan} consequently constructs their full
closed homotopy on the common parameter diagram.
The following argument upgrades this statement to the particular
ordinary maps used in coefficient descent.

\begin{lemma}[The reference branch over the parameter space]
\label{phys:constant-reference-branch}
Let $S$ be a smooth coordinate-and-support parameter space and let
$W\to\mathbb A^1\times S$ be the selected relative \'etale
neighborhood used to define $\mathsf A$.  The normal coordinates are
transported by the cotangent lift, and the reference transverse
monomial ideal is fixed.  At a punctual reference quotient $q_0$ and
a point $s_0\in S$, the $\mathsf A$-side supported, fixed-determinant,
$H$-fixed formal problem is the scalar extension to
$R=\widehat{\mathcal O}_{S,s_0}$ of the reference physical formal
problem at $q_0$.  This identifies the actual restriction--gluing
functor on connective Artin test algebras, not only its ordinary
truncation.
Here the relative threefold is
$\operatorname{Tot}_W(K_{W/S}\oplus\OO_W)$, with its canonical
relative volume.  The completion is taken at $q_0$ in the full
defect moduli, and then along the resulting constant section over
$\operatorname{Spf}R$; it is not a completion inside a fiber of the
support-cycle map.  Nilpotent motions and splittings of the defect
support are therefore retained.
\end{lemma}

\begin{proof}
Translate the reference curve coordinate so that the chosen support
section is $\tau=0$.  Relative formal \'etaleness gives
\[
 \widehat W_{\mathrm{section}}
       \simeq\operatorname{Spf}R[[\tau]].
\]
After the cotangent lift, the formal transverse surface and volume
are the reference ones over this ring: the normal transformation
multiplies each transverse monomial by a unit and hence preserves
its monomial ideal.  The baseline and its section are therefore the
pullbacks of the fixed reference baseline and section.  This is a
specified isomorphism of formal ringed spaces, with the specified
volume and $H$-action.  It induces the corresponding equivalence on
perfect complexes, their maps, determinants and trace kernels after
every connective base change.  Thus it gives the constant reference
description on the formal support neighborhood.

The pulled-back object at the section is the reference perfect
object $I_{q_0}$, not only its baseline: this follows by transporting
the actual quotient $q_0$, its relative curve dual, and its section
cone.  For a connective Artin $R$-algebra $A$, restriction under the
displayed formal isomorphism sends this entire diagram to its
reference diagram over $A$. The complement rigidity proved in
Lemma~\ref{phys:support-gluing}, with its actual determinant
fiber, identifies the supported lifting and mapping spaces with
those of the $H$-fixed physical problem. Their tangent comparison
is \eqref{phys:supported-projector}, with its framed compatibility
\eqref{phys:supported-framing-bridge}. Induction over square-zero
extensions and the Postnikov tower gives an equivalence of these
same formal functors on every such $A$. This proves the asserted
scalar-extension description from the actual derived functors.

For the moving-coordinate family, write
$\upsilon=\tau v(t,p)$ and $X=s\tau$ as in
\eqref{fock:coordinate-dnc}.  Formal \'etaleness of $x$ solves
$x(t)=x(p)+s\tau$ uniquely for $t$ over
$R=\mathbb C[[p-p_0,s-s_0]]$, including when $s_0=0$.
In relative differentials one has
\[
 d_{W/B}t=\frac{s}{x'(t)}d\tau,
 \qquad
 d_{W/B}\upsilon=\frac{y'(t)}{x'(t)}d\tau.
\]
The second multiplier is a unit.  Thus the relative cotangent
change is
\[
 (\tau,\eta,z)\longmapsto
 \left(\upsilon,\eta\frac{x'(t)}{y'(t)},z\right),
\]
and it preserves $d\tau\wedge d\eta\wedge dz$ and the transverse
monomial ideal over the full ring $R$.  The first identity is not
used to identify $K_{W/B}$ with the pullback of $K_{U_t}$ at $s=0$.

No fiberwise choice of a critical
chart or square root is used.  The ordinary quotient map produced
by these operations is precisely the originally specified
$\mathsf A$, by the Artin-family identification in
Lemma~\ref{phys:support-gluing}.
\end{proof}

\begin{lemma}[The algebraic fixed reference chart]
\label{phys:fixed-reference-chart}
Use the proper reference compactification of the physical problem,
over $\mathbb P^1$ or its specified smooth proper tame root curve
$\mathscr C$. Put
\[
 Y=\mathbf P_{\mathscr C}(\OO\oplus N),\qquad
 D=\mathbf P_{\mathscr C}N,\qquad \det N=K_{\mathscr C}.
\]
Let $I=\fib(\OO_Y\to F)$ be its reference stable-pair object,
with the specified full framing $I|_D\simeq\OO_D$.
The actual full-framing enhancement has an $H$-invariant open
neighborhood $\mathfrak M_0$ of $I$ which is a locally finitely
presented derived algebraic space with perfect cotangent complex
of Tor-amplitude $[-1,0]$. The same holds for its coherent fixed
enhancement
\begin{equation}\label{phys:fixed-section-stack}
 Z=\operatorname{Map}_{BH}(BH,[\mathfrak M_0/H]),
 \qquad H=\mathbb G_m.
\end{equation}
Here local finite presentation is in the derived, homotopical
sense. The pullback of the full closed trace form of
Proposition~\ref{phys:framed-trace-form} is nondegenerate on $Z$.
Thus a derived \'etale scheme chart of $Z$ at the reference point
satisfies the hypotheses of \cite[Theorem~5.18]{BBJ} over $\C$.
\end{lemma}

\begin{proof}
The enhancement is the specified homotopy fiber
\[
 \mathfrak M=\operatorname{Map}(Y,\Perf)
   \mathop{\times}\limits^h_{\operatorname{Map}(D,\Perf)}
   \{\OO_D\}.
\]
Its identification, after completion and taking $H$-fixed objects,
with the supported physical functor is the actual
restriction--gluing identification of Lemma~\ref{phys:support-gluing}.
Differentiating the displayed fiber with its boundary identification
retained gives
\begin{equation}\label{phys:fixed-framing-complex}
 \begin{split}
 C_I&=\fib\bigl(\RHom_Y(I,I)\longrightarrow
                         R\Gamma(D,\OO_D)\bigr)\\
    &\simeq R\Gamma(Y,\mathbf R\mathcal Hom(I,I)(-D)),\\
 \mathbb T_{\mathfrak M,I}&=C_I[1],\qquad
 \mathbb L_{\mathfrak M,I}=C_I^\vee[-1].
 \end{split}
\end{equation}
The stable-pair argument of \cite[Lemma~1.15]{PTStablePairs}
gives $\mathcal Ext^{<0}(I,I)=0$ and
$\mathcal Hom(I,I)=\OO_Y$. It uses codimension two of
$\operatorname{Supp}F$ and purity of $F$, rather than sheaf stability;
the same local proof descends on the tame root charts by exact
invariants. Proper connectedness and the local-to-global spectral
sequence give $\operatorname{Ext}^{<0}(I,I)=0$ and
$\operatorname{Hom}(I,I)=\C$. Restriction takes identity to identity,
so $H^{\leq0}(C_I)=0$.

Put $E=\mathbf R\mathcal Hom(I,I)$. The compactification has
$K_Y=\OO_Y(-3D)$. Proper Serre duality and the trace identification
$E^\vee\simeq E$ give
\[
 C_I^\vee[-3]\simeq R\Gamma(Y,E(-2D))
                   \xrightarrow{\sim}R\Gamma(Y,E(-D))=C_I.
\]
The second map is an equivalence because its cone is
$R\Gamma(D,\OO_D(-D))=0$, by the $\OO_{\mathbb P^1}(-1)$
calculation on the fibers of $D\to\mathscr C$.
This is the leading framed pairing: its product lands in
$E(-3D)$ before the proper trace. Hence $C_I$ has cohomology
only in degrees $1,2$. The full closed lift is the separate
construction of Proposition~\ref{phys:framed-trace-form}.

That proposition also establishes local geometricity and derived
local finite presentation of the mapping stacks used here.
In its finite-cell description, perfect objects, attaching maps,
idempotents and equivalences descend along filtered colimits of
connective algebras, while relative perfect Hom complexes commute
with arbitrary derived base change. Taking cores and the indicated
finite homotopy fiber preserves this property.
The universal $C$ is perfect and has arbitrary derived base change.
Its Tor-amplitude $[1,2]$ locus is an intrinsic, $H$-invariant open
neighborhood $\mathfrak M_0$ of $I$.

For any ordinary algebra $B$ and any $B$-point of this open, the
space of endomorphisms with specified identity restriction to $D_B$
is, after translation by the identity, the additive mapping space
of $C_B$. It is contractible because $H^{\leq0}(C_B)=0$.
The equivalence subspace, which contains the identity, is therefore
contractible too. Thus the classical truncation is a sheaf on all
ordinary test schemes, including nonreduced ones. Reduction of
geometric level for this already locally geometric stack makes
$\mathfrak M_0$ a derived algebraic space
\cite[\S1.4, footnote~14]{HKRWeilRestrictions};
\eqref{phys:fixed-framing-complex} gives its cotangent amplitude.

The diagonal is quasi-compact and separated. Indeed, for two
bounded families the morphism stack is the linear stack of a
perfect relative Hom complex with the specified boundary homotopy
imposed by a finite homotopy fiber. Its equivalence locus is open.
These data descend to a finitely generated $\C$-algebra, where
that open in a finite type linear stack is quasi-compact;
base change gives quasi-compact Isom spaces. The classical
diagonal of an algebraic space is a monomorphism and hence separated.

The physical action on $Y$, $D$ and the framed boundary object
defines \eqref{phys:fixed-section-stack}. This is the section stack
over $BH$: its objects have coherent $H$-equivariance, with all
higher compatibilities on connective test algebras. Thus it is the
actual fixed functor. The torus is not replaced by an isogeny.
Over $\C$, $BH$ is formally proper, and $\mathfrak M_0$ is derived
$1$-Artin, locally of finite type, with affine stabilizers.
The algebraicity theorem and fixed-locus theorem
\cite[Remark~A.19, Theorem~A.20, Proposition~A.23]{AKLPRFixed}
therefore apply, including the quasi-separated and
separated-diagonal hypotheses checked above. Evaluation
$\varepsilon:Z\to\mathfrak M_0$ is a closed immersion of derived
stacks, so $Z$ is a derived algebraic space.
By \cite[Proposition~A.21]{AKLPRFixed}, its classical truncation
is the ordinary fixed algebraic space.

For evaluation and projection
\[
 e:Z\times BH\longrightarrow[\mathfrak M_0/H],\qquad
 p:Z\times BH\longrightarrow Z,
\]
\cite[Corollary~A.27, Lemma~A.28,
Corollaries~A.30--A.31]{AKLPRFixed} gives
\begin{equation}\label{phys:fixed-cotangent}
 \mathbb L_Z\simeq p_+e^*\mathbb L_{[\mathfrak M_0/H]/BH}
              \simeq(\varepsilon^*\mathbb L_{\mathfrak M_0})^{(0)}.
\end{equation}
For this linearly reductive torus, coinvariants and invariants
agree. The cotangent map is the weight-zero projection; its dual
tangent map is the inclusion. In particular $\mathbb L_Z$ is
perfect with Tor-amplitude $[-1,0]$.
The classical fixed locus is locally of finite presentation.
The criterion in \cite[\S1.5, final paragraph]{HKRWeilRestrictions},
together with this perfect cotangent complex, gives derived
local finite presentation of $Z$.

Pull back the full closed trace form along $\varepsilon$.
The volume-preserving $H$-action preserves its leading pairing.
By \eqref{phys:fixed-cotangent}, the leading map on $Z$ is
\[
 \mathbb T_Z\longrightarrow\varepsilon^*\mathbb T_{\mathfrak M_0}
 \xrightarrow{\ \omega\ }\varepsilon^*\mathbb L_{\mathfrak M_0}[-1]
 \longrightarrow\mathbb L_Z[-1].
\]
It is the weight-zero summand of an equivariant equivalence,
and is therefore nondegenerate.
On a derived \'etale scheme chart through the reference point,
\cite[Theorem~5.18 and Example~5.15]{BBJ} now provide a Darboux
cdga minimal there, together with the path of full closed forms.
After completing its smooth degree-zero part and centering the
coordinates, it is
\[
 \widehat A_{\C}=\C[[x_1,\ldots,x_m]][e_1,\ldots,e_m],\qquad
 |e_j|=-1,\qquad de_j=\frac{\partial f}{\partial x_j}\in(x)^2.
\]
The final containment is minimality. The potential can be normalized
to vanish on the reduced critical locus.
\end{proof}

\begin{proposition}\label{phys:parameter-square}
On a neighborhood of the punctual locus, the maps
\(\mathsf A,\mathsf B\) identify the algebraic \(d\)-critical
sections and the baseline-normalized oriented vanishing-cycle
coefficients \(\overline\Phi\).
The comparison holds over the entire smooth moving-support and
coordinate parameter space. When the two reference branches have
the same fixed baseline, its identity gives the comparison of the
absolute coefficients as well. For different baselines absolute
coefficient comparisons use the fixed unit calibrations specified
after \eqref{phys:relative-baseline-root}.
\end{proposition}

\begin{proof}
The ordinary map $\mathsf A$ is \'etale.  Its relative derived
\'etale lift is the restriction--gluing lift: the selected \'etale
map induces the same perfect-complex functor on every connective
Artin test algebra, as in
Lemma~\ref{phys:constant-reference-branch}.
That lemma, rather than ordinary \'etaleness by itself, identifies
the $\mathsf A$-side with the fixed reference physical formal
problem extended over $R=\mathbb C[[s_1,\ldots,s_e]]$.
Lemma~\ref{phys:fixed-reference-chart} supplies its minimal critical
model at the reference point over $\C$. Extend this same model
by the scalar-extension equivalence just identified:
\begin{equation}\label{phys:minimal-model}
 \mathcal A_R=R[[x_1,\ldots,x_m]][e_1,\ldots,e_m],
 \quad |e_j|=-1,\quad de_j=I_j(x)\in(x)^2.
\end{equation}
Put \(I=(I_1,\ldots,I_m)\subset R[[x_1,\ldots,x_m]]\).
The use of BBJ is over $\C$ on the actual fixed reference
enhancement; the displayed model is its completed scalar extension
to $R$.

Represent the two specified maps on cofibrant complete models,
calling the representatives \(\alpha,\beta\).

The de Rham complex in the following calculation is relative to
$R$.  The functions $f_A,f_B$ are the actual functions representing
the already defined smooth pullbacks of the absolute $d$-critical
sections to the parameter products.  The representative $\beta$ is
the composite of the specified restriction--gluing functor with the
original second chart map; changing cofibrant presentations does
not replace that functor or either ordinary map.

Let
\(f_A,f_B\) be their chart potentials and \(\lambda_A,\lambda_B\)
the Liouville one-forms of their critical models. Set
\[
 F=\alpha^*f_A-\beta^*f_B,\qquad
 \ell_0=\alpha^*\lambda_A-\beta^*\lambda_B.
\]
The preceding closed homotopy makes
\(F-\ell_0+H_0\) closed in the full relative de Rham complex.
Its augmentation to \(R\) is zero: both potentials are normalized
to vanish on their reduced critical loci, and the moving section
is a critical family over the reduced ring \(R\).

Give \(x,e,d_{\DR}x,d_{\DR}e\) Euler degree one and \(R\)
degree zero.  On positive Euler degree \(v\),
\(h_{\mathcal E}=\iota_{\mathcal E}/v\) contracts the augmented de Rham
differential.  The internal differential raises that degree, by
\eqref{phys:minimal-model}.  The perturbation series
\[
 h_{\mathcal E}(1+dh_{\mathcal E})^{-1}
\]
therefore converges in the combined adic and Hodge filtration
and contracts the full augmented complex.
The zero- and one-form components of a primitive satisfy
\[
 F=d\Psi_0,\qquad
 -\ell_0=d_{\DR}\Psi_0+d\psi_1.
\]
A degree-zero chart coordinate pulls back to a function of \(x\)
over \(R\); hence \(\ell_0\) has no \(d_{\DR}e_j\) component.
Degree constraints give
\[
 \Psi_0=\sum_jL_je_j,\qquad
 \psi_1=\sum_{i,j}M_{ij}e_i\,d_{\DR}e_j
       +\sum_{i,j,k}N_{ijk}e_ie_j\,d_{\DR}x_k.
\]
Comparing \(d_{\DR}e_j\) coefficients yields
\(L_j+\sum_iM_{ij}I_i=0\).  Consequently
\begin{equation}\label{phys:ideal-square}
 F=-\sum_{i,j}M_{ij}I_iI_j\in I^2
 \quad\text{in }R[[x]].
\end{equation}
This is equality of the actual functions modulo $I^2$ in
$R[[x]]$, including all parameter coefficients, and hence equality
of their absolute $d$-critical classes.  No conclusion is drawn by
discarding absolute parameter differentials.  In particular the
relative shifted-symplectic model is not being asserted to be an
absolute shifted-symplectic product with the smooth parameter base.
The coefficient comparison is the one in
\cite[Example 5.22, equations (5.35)--(5.39)]{BBJ}, applied to
the constant reference model after extension to $R$.

For original charts with acyclic Hessian variables \(y\), put
\(J=(I,y)\).  A class modulo \(J^2\) has the form
\(f_0(x)+\sum y_af_a(x)\).
If its differential vanishes modulo \(J\), its
\(dy_a\) coefficients give \(f_a\in I\).
Thus \eqref{phys:ideal-square} detects equality in the original
charts, with their Hessian factors retained.
The product parameter directions contribute the identical factor
\(K_{\mathrm{par}}\) to both half lines.  The maps are over the
parameter base, so their derivative matrices have an identity
parameter block and introduce no additional determinant.

The two \(d\)-critical sections and the relative half-line map of
Lemma~\ref{phys:supported-determinant} existed algebraically before
completion. With a common fixed reference baseline, its identity
also defines the absolute half-line map algebraically before completion.  Faithful flatness of local completion detects equality
of their sections of \(\OO/J^2\), and then equality of the two
existing square maps on the reduced base.
The identification of the critical cotangent determinant with
the \(d\)-critical canonical line is
\cite[\S\S3.5--3.6]{KPS}, with the same Hessian and critical
factor used above. Equation \eqref{phys:same-square} is therefore
the oriented \(d\)-critical comparison for the relative roots, proving
the assertion for \(\overline\Phi\). The coefficient map is
constructed by algebraic critical-chart stabilization and its
orientation torsors \cite[Theorems 5.4(d), 6.9 and Section 6.4]{BBDJS},
with monodromic Thom--Sebastiani \cite[Proposition 2.13(6)]{DM}.
A common baseline is restored by its identity. Different baselines
are restored only using the separately fixed coefficient units;
this step does not assert an isomorphism of different-parity
graded orientation lines.
\end{proof}

\section{Monodromic coefficients and localization}\label{phys:mmhm-section}

The intermediate comparisons take place in monodromic mixed Hodge
modules.  We give the descent details needed for the stack
correspondences.  For an oriented critical chart \((U,f)\) the
normalized coefficient is
\[
 \Phi_{(U,f)}
 =\phi_f^{\mathrm{mon}}(\Q_U)\La^{-\dim U},
\]
tensored with its orientation torsor.  Vanishing cycles are
normalized to be perverse exact and to satisfy \(\phi_0=\id\).
All products in this formula are monodromic products.  The
ordinary Hodge category embeds exactly and symmetrically
monoidally in this category \cite[\S2.1]{DM}.

\subsection{An explicit coefficient projector}

Let \(\pi:V\times\A^1\to V\), and let \(B_V\) be the stable
geometrically monodromic Hodge category on \(V\times\A^1\).
The constants form the image of \(\pi^*\).
Since \(\id\to R\pi_*\pi^*\) is an equivalence, the functor
\begin{equation}\label{phys:projector}
 J_VF=\cofib(\pi^*R\pi_*F\to F)
\end{equation}
is the reflector onto \(\ker R\pi_*\).
Indeed, \(R\pi_*J_VF=0\), and for \(R\pi_*K=0\) adjunction
gives \(\operatorname{Map}(J_VF,K)\simeq
\operatorname{Map}(F,K)\).
Thus the quotient by constants is this explicit kernel.

This projector also identifies the heart.  If
\(j:\Gm\into\A^1\), \(i:\{0\}\into\A^1\), the triangle
\[
 \Q_{\A^1}\longrightarrow i_*\Q
 \longrightarrow j_!\Q_{\Gm}[1]
\]
and the change of coordinates \((u,v)\mapsto(u+v,u)\) give
\begin{equation}\label{phys:DM-projector}
 J_VF\simeq
 R(\id_V\times +)_*(F\boxtimes j_!\Q_{\Gm}[1]).
\end{equation}
The first map of the resulting triangle is exactly the counit
in \eqref{phys:projector}.
Equation \eqref{phys:DM-projector} is the perverse-exact projector
of \cite[\S2.1, Lemmas 2.1--2.6]{DM}.
Its image has the usual monodromic perverse heart.
Both formulas commute with smooth pullback, and membership in
the kernel is smooth local.  They therefore descend through the
ordinary smooth nerve of an Artin stack, using the Hodge
six operations of \cite{Tubach}.
The monodromy operators and Hodge data are retained by this
equivalence. On the kernel model the weight filtration is transported
from the weight-stable Serre quotient
\cite[Section 2.1, Definition 2.7]{DM}; it is not the ambient weight
filtration of its representative \cite[Remark 2.8]{DM}.
All weights below use this intrinsic quotient convention.

For transport of paths we use the stable kernel model just constructed.
If $i_0:V\to V\times\A^1$ is the zero section, the ordinary-to-monodromic
functor used here is the exact enhanced functor
\[
 I_V=J_Vi_{0,*},\qquad
 I_V(K)=\cofib(\pi^*K\longrightarrow i_{0,*}K)
       \simeq K\boxtimes j_!\Q_{\Gm}[1].
\]
Its restriction to perverse hearts is the ordinary embedding of
\cite[Section 2.1]{DM}; no derived full-faithfulness assertion is needed.
The cofiber and the displayed equivalence are formed in the stable Hodge
category, with the counit and localization triangle, so they act on mapping
spaces and on paths.

More explicitly, let $v:V\times\Gm\to V$ and
$j_0:V_0\times\Gm\to V_0\times\A^1$. If $\Phi_{f/u}$ denotes the
unshifted enhanced vanishing-cycle functor, define
\[
 \phi_f^{\mathrm{mon}}=J_{V_0}(j_0)_!\Phi_{f/u}v^*.
\]
Here $\Phi$ is the cofiber of $i^*\to\Psi j^*$ in
\cite[Definitions 3.33 and 3.37]{Tubach}. This is the enhancement of
\cite[(29)]{DM}, with $\phi_0^{\mathrm{mon}}\simeq I_V$ and the
normalization already fixed above. The forward pullback exchange is obtained
from the right mate $a^*j_*\to j'_*a_\eta^*$ in the nearby-cycle
construction, then from its cofiber. The same construction on the finite
power covers defining $\Psi$, and passage to their colimit, defines the
total exchange. For $a:X\to Y$ and $f:Y\to\A^1$, write this
transformation of exact enhanced functors as
\[
 \operatorname{Ex}_a:
 a_0^*\phi_f^{\mathrm{mon}}\longrightarrow
 \phi_{f\circ a}^{\mathrm{mon}}a^*.
\]
Its right mate is the direct-image exchange
\[
 e_a:\phi_f^{\mathrm{mon}}Ra_*\longrightarrow
 Ra_{0,*}\phi_{f\circ a}^{\mathrm{mon}}.
\]
For a proper representable map $a$, this direct-image exchange is
invertible, by proper base change and
\cite[Theorem 3.28, Definition 3.33]{Tubach}.
The projector commutes with this proper direct image: the two terms
$\pi^*R\pi_*$ and $\id$, their counit, and the cofiber commute by smooth
base change for the product projection and functoriality of direct image.
For arbitrary pullback its base-change transformation gives the forward
exchange after $J$; it is not inverted. Units, counits and composition
homotopies are those of these constructions. They commute with smooth
pullback and therefore descend on the smooth nerve. Thus applying these
functors to a Hodge path, or to a supported square and its path, supplies
the actual monodromic path used below.

\subsection{The integral localization map}

For a derived stack $X$, define the filtered and graded stacks by
\begin{equation}\label{phys:filtered-stacks}
 \operatorname{Filt}(X)=\operatorname{Map}([\A^1/\Gm],X),
 \qquad
 \operatorname{Grad}(X)=\operatorname{Map}(B\Gm,X).
\end{equation}
Restriction at zero and evaluation at one give
$\operatorname{Grad}(X)\xleftarrow{\operatorname{gr}}
\operatorname{Filt}(X)\xrightarrow{\operatorname{ev}}X$.
We use the component specified by the chosen integral grading.
For a one-parameter torus action $\mu$, write $X^\mu$ for the
fixed locus and $X^{\mu,+},X^{\mu,-}$ for the attracting loci
as the parameter tends to zero and infinity. Their limit and
evaluation maps are
\[
 X^\mu\xleftarrow{p^\pm}X^{\mu,\pm}
                   \xrightarrow{\eta^\pm}X.
\]
The functors below are defined on the coefficient category. Their
displayed identifications are used on its subcategory of objects
monodromic for the acting torus: the underlying constructible
complexes are locally constant along its orbits, as in
\cite[Definition 7.1, Theorem 7.7]{KPS}. This is a condition on
the action on $X$, separate from the auxiliary monodromy in
$\MMHM(X)$. On that subcategory, distinguish
\[
 \operatorname{Loc}_\mu
   =(p^+)_*(\eta^+)^!\simeq(p^-)_!(\eta^-)^*,
 \qquad
 A_\mu=(p^+)_!(\eta^+)^*
       \simeq\operatorname{Loc}_{\mu^{-1}}.
\]
The first is used for filtered-stack attachment, and the second
for compact attracting strata.

Here the coefficients to which these identifications are applied
are monodromic for the acting torus. For the equivariant charts
of the filtered-stack construction \cite[Proposition 3.29]{KPS}, the $d$-critical section is
pulled back from the original stack and is invariant. In the
compact applications, $H$ from \eqref{fock:antidiagonal} and $R$
from \eqref{fock:second-torus} preserve
$dt\wedge d\theta\wedge dz$; their root-chart versions commute
with the finite root groups and preserve the same volume form.
Thus they preserve the physical $d$-critical section. On an
invariant critical chart the coefficient before the orientation
twist is equivariant, by smooth functoriality of vanishing cycles.
The orientation transport tensors it with a finite sign local
system. Its restriction to each orbit is locally constant; on a
parametrized $\Gm$-orbit any sign monodromy is killed by the cover
$t\mapsto t^2$. This proves the required torus monodromicity
without choosing a global equivariant trivialization of the
orientation. Equivariant restriction, the induced fixed-locus
orientation, and finite root-group descent preserve this property,
so it also holds for the successive compact localizations used
below.

At a fixed point, the index convention is
\[
 I_\mu=
 \bigl(\rk^+H^0(T_X)-\rk^-H^0(T_X)\bigr)
 -\bigl(\rk^+H^{-1}(T_X)-\rk^-H^{-1}(T_X)\bigr),
\]
as in \cite[Definition 7.21]{KPS}.
For the surface-half model \eqref{phys:paired-triangle}, it is
\(\chi(B^-)-\chi(B^+)\).

\begin{proposition}\label{phys:integral-localization}
On every finite-type window of the oriented
\((-1)\)-shifted symplectic stacks used here, whose classical
truncation is a quasi-separated $1$-Artin stack with affine
stabilizers, the integral map is an isomorphism in monodromic
mixed Hodge modules
\begin{equation}\label{phys:integral-map}
 \zeta_X:
 \Phi_{\operatorname{Grad}(X)}\La^{-I_\mu}
 \xrightarrow{\ \sim\ }
 R\operatorname{gr}_*\operatorname{ev}^!\Phi_X.
\end{equation}
It is compatible with products, smooth pullback, and matching
refinements of an ordered finite flag.
For a scheme with a torus action preserving its $d$-critical
section, use the coefficient, monodromic for the acting torus as
established above, and the induced fixed-locus orientation. Its
compact attracting version is
\begin{equation}\label{phys:compact-attractor}
 (p^+)_!(\eta^+)^*\Phi_X
 \simeq\Phi_{X^\mu}\La^{I_\mu}.
\end{equation}
\end{proposition}

\begin{proof}
The stacks in use are covered by finite-type quotient charts,
are quasi-separated, and have affine stabilizers.
Their orientations and their product and flag maps are supplied
by \eqref{phys:paired-triangle} and
Proposition~\ref{phys:orientation-square}.
These are the stack hypotheses of
\cite[Corollary 7.19]{KPS}.
We describe the mixed-Hodge construction of its map; this also
fixes the normalization.

On an equivariant critical chart, use the specialization exchange
constructed by units and counits in
\cite[Theorem 3.7, Proposition 6.2]{Descombes}.
Its staircase inverse follows from the adjunction triangle
identities.  Tensor it with the finite-torsor map of
\cite[(6.75)]{KPS}.  The normalization on a moving hyperbolic
quadratic block is the compact Thom map of the same repelling
axis as in \cite[Theorem 7.9]{KPS}.  Switching that axis would
introduce \((-1)^r\) in rank \(r\).
The scalar is checked on the normalized quadratic point, where
the constructed maps lie in the perverse heart.
All other maps are transformations in the Hodge six-functor system.

For a finite self-dual filtration by subbundles of the nondegenerate
quadratic vector bundle used in a critical-chart stabilization,
locally choose a splitting of the vector bundle filtration and write
\(q=q_{\mathrm{gr}}(1+N)\), with \(N\) filtration-raising and
self-adjoint.  The finite polynomial \((1+N)^{-1/2}\)
orthogonalizes it.  Orthogonal splittings form a torsor under
the filtration-raising orthogonal unipotent group, an iterated
affine-bundle torsor.  Pullback to it is fully faithful, since
its direct-image adjunction unit is an equivalence.
The constructed map and all its comparison squares descend
uniquely.  The interpolation \(\exp(t\log u)\) between
splittings has determinant one, so it contributes no orientation
character.

For smooth descent, let \(q:U\to X\) be an equivariant smooth chart
and let \(q_\mu:U^\mu\to X^\mu\) be its fixed-locus map.
Let the relative tangent of \(q\) have weight-zero, positive-weight,
and negative-weight ranks \(d_0,d_+,d_-\), and let
\(d=d_0+d_++d_-\).
For a smooth map \(h\) of relative dimension \(e\), purity is
\(h^!=h^*[2e](e)\). Applied to the fixed and attracting maps, it gives
\[
 q_\mu^*\operatorname{Loc}_X
 \simeq\operatorname{Loc}_\mu q^*[2d_-](d_-)
 =\operatorname{Loc}_\mu q^*\La^{-2d_-}.
\]
With normalized smooth pullback
\(q^\dagger=q^*\La^{-d}\), this becomes
\[
 q_\mu^\dagger\operatorname{Loc}_X
 \simeq\operatorname{Loc}_\mu q^\dagger
                  \La^{d_+-d_-}.
\]
The indices obey \(I_U=I_X+d_+-d_-\), so both the shift and
Tate factor of the local map descend.
The common charts and their fixed overlaps are
\cite[Proposition 5.27, Corollary 5.28]{KPS}.
On every level \(p_m\) of their smooth nerve, the two ordinary
pullbacks are the same invertible shift and twist of perverse
heart objects.  Hence their mapping spaces have
\(\pi_r=\Hom(A,B[-r])=0\) for \(r>0\).
The smooth comparison squares, which are purity and
Beck--Chevalley squares, give equal maps on double overlaps.
Their compositions give the higher equalities.  The discrete
mapping spaces then descend the isomorphism and its inverse
through the full nerve.  Degeneracy compatibility is obtained
by pullback of these identities, without applying smooth purity
to a nonsmooth diagonal.

For two ordered cuts, write their block weights as \(a_i,b_i\)
in the same order.  Then
\((a_i-a_j)(b_i-b_j)\ge0\) on every cross-Hom block.
This checks matching on the full cotangent complex, including
relation and obstruction terms.  Finitely many ordered cuts
admit a common multi-torus chart by the construction of
\cite[Lemma 5.30]{KPS}.
On this locus the multi-filtered square is Cartesian and its
excess map is the identity.  Chart comparisons reduce to ordinary
Beck--Chevalley by \cite[Lemma 7.4]{KPS}.
Thus the product and matching-refinement constructions in
\cite[Propositions 7.10--7.12, Lemmas 7.14--7.15]{KPS}
are the same Hodge transformations, with determinant associators
from \eqref{phys:paired-triangle}.
This proves \eqref{phys:integral-map}.
Using the inverse action changes the index sign and gives
\eqref{phys:compact-attractor}.
\end{proof}

\begin{lemma}\label{phys:closed-counit}
Suppose a filtered correspondence
\(G\xleftarrow{q}F\xrightarrow{p}U\) occurring in
\eqref{phys:integral-map} has classical evaluation a closed
immersion \(i:F_{\mathrm{cl}}\into U_{\mathrm{cl}}\).
Let \(h_U:U\to B\) and \(h_G:G\to B\) satisfy \(h_Up=h_Gq\).
Its induction map, formed from the adjoint
of \(\zeta\), is, after that isomorphism,
\[
 Rh_{U*}(i_*i^!\Phi_U\longrightarrow\Phi_U).
\]
Its cofiber is \(Rh_{U*}Rj_*j^*\Phi_U\), where \(j\) is the
complementary open immersion.
\end{lemma}

\begin{proof}
Put \(K_G=\Phi_G\La^{-I}\), and let
\(c:q^*K_G\to p^!\Phi_U\) be the adjoint of
\(\zeta:K_G\to Rq_*p^!\Phi_U\).
The triangle identity is
\(Rq_*c\circ\eta_q=\zeta\).
Consequently induction is the composite
\[
 Rh_{G*}K_G\xrightarrow{Rh_{G*}\zeta}
 Rh_{U*}Rp_*p^!\Phi_U
 \xrightarrow{Rh_{U*}\epsilon_p}Rh_{U*}\Phi_U.
\]
Here \(p_*=p_!\) because its classical map is the stated
closed immersion.  The last arrow is therefore its
counit.  The closed/open localization triangle proves the
cofiber assertion.  No properness of \(h_U\) is needed.
\end{proof}

\subsection{One-sided constructibility on finite-type windows}

We apply the preceding operations on bounded finite-type stack
windows with constructible coefficients \(K\). If
\(V\to\mathcal X\) is a smooth atlas of finite type given by finitely many charts,
\(p_m:V_m\to\mathcal X\) its ordinary nerve, and
\(f_m:V_m\to B\) the maps to a finite-dimensional base, then a
common lower standard bound \(b\) for \(p_0^*K\) is a lower
bound for every \(p_m^*K\).
Ordinary pullback is standard \(t\)-exact and \(Rf_{m*}\)
preserves this lower bound.  For
\(C^m=Rf_{m*}p_m^*K\), the normalized term \(N^mC\) is a
retract of \(C^m\), and the totalization tower has fiber
\[
 \fib(\operatorname{Tot}_m C\to\operatorname{Tot}_{m-1}C)
 \simeq (N^mC)[-m]\in D^{\ge b+m}.
\]
Thus each fixed degree depends on a finite partial
totalization.  Those finite terms have constructible cohomology.
The finite amplitude difference between the standard and
perverse structures on \(B\) gives finite constructible perverse
cohomology and a one-sided bound.  In a specified output range,
finite convolutions can likewise be computed after a finite
Postnikov truncation.

\section{Harder--Narasimhan restrictions}
\label{sec:comparison}

We first construct the restriction maps that will be inverted in a
perverse quotient. All constructions in this section are made
separately on $X_0$ and $X_1$. The identification of either physical
moduli problem with its critical presentation, including its
orientation, is the one constructed in Section~\ref{sec:physical}.

\subsection{The framed heart and its numerical bounds}

Let $X=\Tot_C(N)$ be either threefold in
\eqref{eq:physical-rows}, and let
$Y=\mathbf P_C(\OO_C\oplus N)$ with infinity divisor
$D_\infty=\mathbf P_C(N)$. In the usual tilted heart on $Y$ consider
\begin{equation}\label{cmp:heart}
 \mathscr A_X=\langle\OO_Y,
       \operatorname{Coh}_{c,\leq1}(X)[-1]\rangle_{\mathrm{ex}}.
\end{equation}
The framing is an isomorphism along $D_\infty$, retained over the
test base. In framing rank one, the weak slope of a framed object
is a real parameter $t$. For every nonzero unframed coherent sheaf
$F$, define $\mu(F[-1])=\chi(F)/\rk_C(F)$ when $\rk_C(F)>0$,
and define $\mu(F[-1])=+\infty$ when $\rk_C(F)=0$. Weak semistability
means $\mu(J)\leq\mu(Q)$ for every exact sequence
$0\to J\to I\to Q\to0$.

The heart criterion applies because
$\operatorname{End}(\OO_Y)=\C$ and
\[
 \operatorname{Hom}(\OO_Y,F[-1])=0,
 \qquad \operatorname{Hom}(F[-1],\OO_Y)
       =\Ext^1_Y(F,\OO_Y)=0.
\]
The latter vanishing follows from codimension at least two and the
local-to-global Ext spectral sequence. Thus the heart criterion
of \cite[Proposition 3.6]{TodaPT} applies. To check noetherianity,
consider a chain of epimorphisms. Its nonnegative framing and curve
ranks eventually stabilize, so its remaining kernels are
zero-dimensional objects shifted by $[-1]$. The ordinary
$H^1$ sheaves form an eventually constant chain of quotients, after
which the $H^0$ sheaves form an ascending chain inside the fixed
reflexive hull of the first one. Coherence terminates this chain.
The corresponding decreasing-chain condition for weak
Harder--Narasimhan filtrations follows because a remaining nonzero
zero-dimensional quotient has slope $+\infty$. These are the two
chain conditions in \cite[Proposition 2.12]{TodaPT}.

The boundary framing also removes infinitesimal Picard directions.
For the projection $\pi:Y\to C$, relative projective-space
cohomology gives
\begin{equation}\label{cmp:boundary-trace}
 R\pi_*\OO_Y(-D_\infty)=0.
\end{equation}
This equality is preserved by derived base change. Hence the trace
deformation complex preserving the specified boundary
trivialization vanishes.

Write $\mathscr X_{r,\chi}(c)$ for the physical window whose
projected $L$-Higgs bundle is pure with minimum Euler slope greater
than $c$. Its nonzero-section open is denoted by
$\mathscr X_{r,\chi}^{\times}(c)$.

\begin{lemma}\label{cmp:cyclic-bound}
For $e\geq1$, a compact cyclic structure sheaf $\OO_Z$ of curve rank $e$ satisfies
\[
 \chi(\OO_Z)\geq a_e.
\]
Every final $L$-Higgs Harder--Narasimhan quotient of its pushdown
is again the pushdown of a cyclic physical quotient. Consequently
its minimum Euler slope is at least $\alpha_e$. A positive-chamber
semistable framed factor of curve rank $e$ has pure projected
bundle with minimum Euler slope at least $\alpha_e$.
\end{lemma}

\begin{proof}
Write $\Hom_L$ for morphisms of $L$-Higgs bundles.
The negative line $A=K_CL^{-1}$ preserves the projected Higgs
filtration. At a strictly decreasing cut $E'\subset E$, the
off-diagonal transverse field lies in
$\Hom_L(E',(E/E')\otimes A)=0$. In the nonsplit row, two local
transverse lifts differ by a multiple of the projected field
$\Theta$; their off-diagonal blocks therefore agree. The vanishing
is global. The same argument applies to an equal-slope subobject
of a semistable factor.

Filter the cyclic module of $\OO_Z$ by monomials of total degree
at most $j$ in the two normal variables and saturate this
filtration on $C$. Let its positive successive ranks be
$r_0,\ldots,r_s$. They occur consecutively: a stage at which the
cyclic span stops growing is already preserved by both variables.
Thus $s\leq e-1$, $\sum r_j=e$, and
\[
 \sum_{j=0}^{s}jr_j\leq\frac{e(e-1)}2.
\]
In either row, $\Sym^j(N^\vee)$ has a filtration with line
quotients of degree at least $-j\ell$. Its minimum degree slope
is therefore at least $-j\ell$. A rank-$r_j$ quotient has degree
at least $-j\ell r_j$, and saturation increases degree. Therefore
\[
 \deg\pi_*\OO_Z\geq-\frac{\ell e(e-1)}2,
 \qquad \chi(\OO_Z)\geq-he-\frac{\ell e(e-1)}2=a_e.
\]
By the negative-line argument, a final Higgs quotient is a
physical quotient. A quotient of a cyclic structure sheaf is
another cyclic structure sheaf. Applying the preceding bound to
its rank $f\leq e$ gives slope at least
$\alpha_f\geq\alpha_e$.

The coherent projection of an object with
$H^0(I)=I_Z$ and $H^1(I)=Q$ is the exact sequence
\begin{equation}\label{cmp:projection-sequence}
 0\longrightarrow\pi_*\OO_Z\longrightarrow E_I
       \longrightarrow\pi_*Q\longrightarrow0.
\end{equation}
It follows by applying $R\pi_*(-D_\infty)[1]$ to the truncation
triangle and using \eqref{cmp:boundary-trace}. Finite-$t$
semistability forces $E_I$ to be pure. Indeed its maximal
zero-dimensional submodule lifts uniquely through the coherent
framing row because
$\Hom_S(TK_S^{-1},\OO_S)=\Ext^1_S(TK_S^{-1},\OO_S)=0$ on the
smooth surface $S=\Tot_C(L)$. The lift is preserved by the
field, and would give an unframed subobject of infinite slope.
Every positive-rank quotient factor of $Q$ has slope at least
$t$. Equation~\eqref{cmp:projection-sequence} now gives the lower
bound $\min(\alpha_e,t)=\alpha_e$ when $t>0$.
\end{proof}

Purity and a lower minimum-slope bound are extension closed.
For the range $c\leq c_r$ used in the restriction maps below,
a positive-rank framed graded factor has minimum slope at least
$\alpha_e\geq\alpha_r>c_r\geq c$, and the unframed good factors
have minimum slope greater than $c$. Thus every extension of these
good graded factors lies in the prescribed window. This applies
to the entire attracting fiber. The same assertion
holds for the immediate negative chamber
$t=-\epsilon$, $0<\epsilon<1/r$: a finite slope with denominator at most
$r$ that is at least $-\epsilon$ is nonnegative.

\subsection{Complete coherent flags}

The diagonal resolution of Section~\ref{sec:physical} realizes
framing rank at most one by coherent diagrams on $S$ with row
\begin{equation}\label{cmp:coherent-row}
 0\longrightarrow R\longrightarrow U
       \longrightarrow FK_S^{-1}\longrightarrow0,
 \qquad R\in\{0,\OO_S\},
\end{equation}
where $R$ is the fixed framing and $F$ the surface projection
of the physical sheaf.
The diagrams also include the compatible global field arrows.
The nonsplit torsor changes
the extra arrow but not this exact row. Exact sequences and flat
families are termwise exact; in the split case this is also the
construction of \cite[Theorem 4.5.7 and Corollary 4.5.9]{TodaCat}.

\begin{lemma}\label{cmp:complete-receiver}
For fixed graded Hilbert polynomials and a fixed position of the
framing, compatible complete coherent flags in
\eqref{cmp:coherent-row} have a representable projective evaluation
map to the middle object. The receiver includes nonsaturated
subobjects and torsion in the graded quotients.
\end{lemma}

\begin{proof}
Use the fixed compactification
$\overline S=\mathbf P_C(\OO_C\oplus L)$.
The compactly supported quotient $F$ extends by zero, as do its
field targets, and the rank-one part of $U$ extends as
$\OO_{\overline S}$. Form the product of the relative projective
flag-Quot schemes of these coherent terms. The flag of $\OO$ is
zero before the framing position and is all of $\OO$ afterwards.
Require preservation by every field arrow and containment of this
framing by setting the composites to the universal quotient
sheaves equal to zero. These are closed incidence conditions.
For example, a common sufficiently positive twist on the bounded
flag-Quot family makes them zero entries of matrices between
base-change-compatible vector bundles.

The incidence conditions imply row exactness. Before the
framed step, the flag term of $U$ has support of dimension at most
one, so it intersects the torsion-free $\OO_{\overline S}$
trivially. Its map to the corresponding term of $FK_S^{-1}$ is
injective; the prescribed Hilbert polynomials make it an
isomorphism on every fiber. After the framed step, divide by the
contained $\OO$ and apply the same argument. Flatness of the flag
terms and quotients upgrades these fiberwise identifications to
exact rows after arbitrary base change.

All changes from $\OO$ are supported on $\supp F$. Thus the
boundary flag is the fixed zero or $\OO$ flag. The resulting closed incidence
subscheme is projective over the middle object. Its field arrows
are induced by those of the middle diagram, including on a
nonsaturated inclusion.
\end{proof}

For the rank-zero framed semistable factor at finite $t$, set
$a_0=0$. This factor is the
vacuum $\OO_Y$, with Euler characteristic $\chi_0=0$.

\begin{lemma}\label{cmp:finite-types}
For fixed $r,\chi,c$, a finite list of coherent receivers suffices
for the Harder--Narasimhan decomposition in a sufficiently large
positive chamber. A single chamber parameter can be chosen after
the complete receivers, including their torsion quotients, have
been formed.
\end{lemma}

\begin{proof}
Choose a rational $\alpha\leq\min(c,\alpha_r,0)$. If $E'$ is a
pure rank-$f$ $L$-Higgs subobject of the projected middle bundle,
the torsion-free part of its Higgs quotient has Euler
characteristic at least $\alpha(r-f)$. Hence
\begin{equation}\label{cmp:prefix-bound}
 \mu(E')\leq\frac{\chi-\alpha(r-f)}{f},\qquad
 b=\max_{1\leq f\leq r}\frac{\chi-\alpha(r-f)}f.
\end{equation}
For $t>\max(b,0)$ the first factor is framed; an earlier
unframed factor would violate \eqref{cmp:prefix-bound}. Write its
class as $(1,e,\chi_0)$ and the successive unframed classes as
$(0,r_j,\eta_j)$. They satisfy
\begin{equation}\label{cmp:finite-list}
 \begin{gathered}
 a_e\leq\chi_0\leq\chi-\alpha(r-e),\qquad
 \eta_j>cr_j,\qquad
 \sum_jr_j=r-e,\qquad \chi_0+\sum_j\eta_j=\chi.
 \end{gathered}
\end{equation}
This is a finite list. The strict inequalities are retained in
the list; $\alpha$ is only a bounding device.

The projected window is bounded. Its Higgs Harder--Narasimhan
numerical list is finite, and successive slopes in the ordinary
bundle filtration of a semistable $L$-Higgs factor have gaps at
most $\ell$. In particular a rank-$f$ semistable Higgs factor of
Euler slope $\mu$ has underlying minimum degree slope at least
$\mu+h-(f-1)\ell$. The coherent extensions and compatible
arrows in \eqref{cmp:coherent-row} form finite-type families,
being represented by bounded perfect relative Hom complexes.
Form the projective receivers of
Lemma~\ref{cmp:complete-receiver} for the finite list
\eqref{cmp:finite-list}.

Their graded coherent sheaves form bounded families. For a common
large twist $k$, the length of a maximal zero-dimensional
subsheaf $T_0(G)$ is at most $h^0(G(k))$, uniformly bounded.
For each possible length, its possible positions are covered by
the relative Quot scheme with the complementary Hilbert
polynomial. This avoids requiring the maximal torsion subsheaf
itself to be flat in the family. Absorb torsion backwards in each
flag; each packet moves left through at most $r$ positive-rank
steps. Repeating the finite Quot construction still gives
bounded families. If $H$ is a pure Higgs subobject of
$G/T_0(G)$, then
\[
 \chi(H(k))\leq h^0(H(k))
       \leq h^0((G/T_0(G))(k))\leq h^0(G(k)),
\]
since $H^1(T_0(G))=0$. Thus all slopes occurring
after torsion absorption and Higgs refinement have a common upper
bound $b_{\mathrm{fl}}$.

Choose a generic $T$ above $b$, $b_{\mathrm{fl}}$, and the final
stable-pair thresholds for the finitely many framed classes.
These thresholds can be obtained directly: if
$t>\chi-a_r$, a positive-rank part of $H^1(I)$ would have Euler
characteristic at least $t$, contradicting
\eqref{cmp:projection-sequence} and Lemma~\ref{cmp:cyclic-bound}.
The remaining $H^1(I)$ is zero-dimensional, and
$\Ext^2(Q,\OO_X)=0$ on the smooth threefold lifts the truncation
triangle to an ordinary pair. Absence of zero-dimensional
subobjects makes its sheaf pure. Conversely the pure subobject
slopes of a bounded stable-pair family are uniformly bounded.
Thus $T$ is a stable-pair chamber simultaneously for every
receiver under consideration.
\end{proof}

\subsection{The closed-stratum counit}

For this attachment construction, assume $c\leq c_r$.
The numerical finiteness assertion of
Lemma~\ref{cmp:finite-types} itself holds for arbitrary fixed $c$.

For attachment retain the Harder--Narasimhan types, with strictly
decreasing unframed tail slopes; equal adjacent slopes are grouped.
Order these finite types first by increasing framed curve rank $e$,
then by decreasing anchored tail polygon, choosing a linear
extension of this order. Its vertices are
\[
 (e,\chi_0),\quad
 (e+r_1,\chi_0+\eta_1),\quad\ldots,\quad(r,\chi).
\]
The initial height $\chi_0$ is part of the polygon. Absorbing
torsion of length $d$ into the preceding flag member raises the
preceding vertex by $d$ and leaves later vertices fixed; this
includes the initial vertex. The uniform choice of $T$ puts every slope occurring in the
unframed quotient, after torsion absorption and Higgs refinement,
strictly below $T$. If the resulting framed prefix is unstable,
its first Harder--Narasimhan factor is framed and has smaller curve
rank, so the true type is earlier in the primary order. If that
prefix is semistable, it is the first true Harder--Narasimhan factor.
The true Harder--Narasimhan polygon of the remaining unframed
quotient dominates the polygon of every lifted flag, and hence
its concave majorant. Indeed, intersect a flag subobject with the
Harder--Narasimhan filtration and apply the semistable slope
inequality to each successive image; filling the available ranks
in decreasing slope order gives the asserted polygon bound.
If an unframed graded factor is unstable, take the preimage of its
first Harder--Narasimhan subobject in the corresponding flag member. The
resulting internal vertex lies strictly above that factor's
displayed chord. Torsion absorption already raises an original
vertex, including the initial vertex when torsion enters the
framed prefix. Thus every bad flag with the same framed curve
rank has a strictly higher true anchored tail polygon.

Consequently every bad displayed flag lies in an earlier true
Harder--Narasimhan type. Delete the union of the earlier proper
images and call the resulting open $U_\tau$. Its receiver has
exactly the good decreasing semistable flags. Conversely, a good
flag is the unique Harder--Narasimhan flag. This identifies the
open substacks, since an open substack is determined by its
geometric points. Evaluation is now proper and universally
injective. Its relative tangent is filtered by the forbidden
$\Hom$ groups between decreasing semistable factors, and these
vanish. It follows that evaluation is a representable closed
immersion
\begin{equation}\label{cmp:closed-hn}
 i_\tau:S_\tau\into U_\tau.
\end{equation}
Thus a family factoring through the scheme-theoretic stratum
$S_\tau$ has a unique relative flag, also over a nonreduced base.

Use $U_\tau$ also for the derived open of the physical window
with this classical truncation. Choose ordered integral weights
for this flag type, with weight zero
on its unique framed graded piece. Let $G_\tau$ be the open product
of its derived good graded-factor stacks. Using
\eqref{phys:filtered-stacks}, define
\[
 \mathfrak F_\tau=\operatorname{Filt}(U_\tau)_{\tau}
       \mathop{\times}_{\operatorname{Grad}(U_\tau)}G_\tau,
 \qquad
 G_\tau\xleftarrow{q}\mathfrak F_\tau\xrightarrow{p}U_\tau.
\]
The framing at infinity stays fixed in this mapping-stack problem.
Apply the exact equivalence of
Lemma~\ref{phys:full-framing-compactification} and the diagonal
reconstruction of Lemma~\ref{phys:p1-framed-reconstruction} to
the universal finite diagram, with its framing diagram on $C$.
On the vector-bundle locus the monic reconstruction and
Lemma~\ref{phys:geometric-monad-identity} identify its truncation
with the coherent flag rows and their compatible fields.
Every extension of the good factors lies in the cutoff window by
Lemma~\ref{cmp:cyclic-bound}. Its decreasing semistable flag is
its Harder--Narasimhan flag, so it lies in the current $U_\tau$.
Conversely a filtered object with these graded terms has that
coherent flag. The sheaf, vector-bundle, and window conditions
are imposed as opens on this common enhanced diagram problem;
the identification therefore persists over derived test bases.
The Rees construction realizes the chosen weights, and its
classical evaluation is
$t_0(p)=i_\tau$ in \eqref{cmp:closed-hn}.

Let $K_{G_\tau}$ denote the product DT coefficient with the moving
weight normalization in integral localization. The oriented
localization map of Proposition~\ref{phys:integral-localization}, equivalently
\cite[Corollary 7.19]{KPS} with its monodromic Hodge
construction, is
\begin{equation}\label{cmp:zeta}
 \zeta:K_{G_\tau}\xrightarrow{\sim}Rq_*p^!\Phi_{U_\tau}.
\end{equation}
The good product orientation is the one obtained from the same
physical orientation; its moving determinant and all refinement
maps are those of \cite[Proposition 8.34]{KPS}.

\begin{lemma}\label{cmp:counit}
Let $h_{U_\tau}$ and $h_{G_\tau}$ be the spectral maps to
$\cA_r^L$, using spectral addition on the graded factors of
$G_\tau$.
After Hitchin direct image, the induction map of the good factor
coefficient is the closed-stratum costalk counit
\begin{equation}\label{cmp:costalk}
 Rh_{U_\tau,*}i_{\tau,*}i_\tau^!\Phi_{U_\tau}
       \longrightarrow Rh_{U_\tau,*}\Phi_{U_\tau}.
\end{equation}
Its cofiber is the direct image from the next open.
\end{lemma}

\begin{proof}
Let $c:q^*K_{G_\tau}\to p^!\Phi_{U_\tau}$ be the adjoint of
$\zeta$. The triangular identity says exactly that
$Rq_*c\circ\eta_q=\zeta$. Since
$h_{U_\tau}p=h_{G_\tau}q$, the integrated induction map is
\[
 Rh_{G_\tau,*}K_{G_\tau}
 \xrightarrow{Rh_{G_\tau,*}\zeta}
 R(h_{U_\tau}p)_*p^!\Phi_{U_\tau}
 \xrightarrow{Rh_{U_\tau,*}\epsilon_p}
 Rh_{U_\tau,*}\Phi_{U_\tau}.
\]
Mixed Hodge modules are insensitive to derived nilpotent
thickenings of the underlying map. With $t_0(p)=i_\tau$, its
second arrow is \eqref{cmp:costalk}. The localization triangle
for the complementary open $j$ has cofiber
$Rh_{U_\tau,*}Rj_*j^*\Phi_{U_\tau}$. Products,
refinements, and restrictions use these same units and counits,
so their comparison cells are retained.
\end{proof}

In the split row, apply $\phi_{g_{\cA}}$ after these maps have
been constructed. The trace potential is additive under finite
spectral addition. The split coefficients are equivariant for the
cotangent action
$(\Theta,X,s,\varepsilon,\rho)\mapsto
(u\Theta,u^{-1}X,s,\varepsilon,\rho)$,
under which $g_{\cA}$ has weight two.
After the degree-two Kummer cover they are locally acyclic in
the function direction away from zero. Thus the relevant
vanishing cycles of a sum are supported where every summand has
value zero. Proper exchange for finite addition and monodromic
Thom--Sebastiani give the source images in $\cI_r$ for types with
at least two positive-rank factors. The vacuum with one rank-$r$
unframed factor is treated next.

\subsection{Vacuum removal and finite wall transport}

For $i=0,1$, let $\mathscr X_{i,r,\chi}^{\times}(c)$ be the
physical nonzero-section window in the row $X_i$, with its map
$h_i$ to $\cA_r^L$. Set
\[
 W_{i,r,\chi}^{\times}(c)=R(h_i)_*
       \bigl(\Phi_{\mathscr X_{i,r,\chi}^{\times}(c)}\otimes\La^\chi\bigr).
\]
We suppress $i$ in assertions proved separately in both rows.
Let $R_{r,\chi}$ denote the corresponding stable-pair restriction,
with the same coefficient $\Phi\La^\chi$.

\begin{proposition}\label{cmp:restrictions}
For every $c\leq c_r$, the restriction to the stable-pair
chamber has cofiber in $D_{\cI_r}$. The same is true for restriction
to every generic $t>\max(\chi/r,0)$ and for the nested-window
restriction
\begin{equation}\label{cmp:rho}
 \rho_\chi(c_1,c_2):
 W_{r,\chi}^{\times}(c_1)\longrightarrow
 W_{r,\chi}^{\times}(c_2),\qquad c_1<c_2\leq c_r.
\end{equation}
For the full ordinary source, the analogous statements hold in
$D_{\cS_r}$, using the independent rank-$r$ positive unframed
support theorem and induction on the framed rank.
\end{proposition}

\begin{proof}
First use the single sufficiently large $T$ chosen in
Lemma~\ref{cmp:finite-types}. The complete receiver of the vacuum
subobject $\OO$ is the whole locus $s=0$. Its quotient is the
full unframed object, and the dual framing field is its extension
coordinate; it is retained. If the framing complex is
$[E^{-1}\to E^0]$ of ranks $a,b$, then $b-a=\chi$.
Giving the section weight $-1$ and its dual weight $+1$ yields
index $a-b=-\chi$. The vacuum costalk of $\Phi$ is therefore
the unframed coefficient tensored with $\La^\chi=\LL^{\chi/2}$.
After the additional factor $\La^\chi$ in the definition of
$W_{r,\chi}^{\times}(c)$, the corresponding normalised vacuum
term has factor $\La^{2\chi}=\LL^\chi$.

Immediately before the type $(\OO,Q^{\ss})$, the complete
vacuum receiver pulls back to its entire fiber over the
semistable unframed quotient. Indeed every slope in every
complete quotient is less than $T$; an unstable quotient has an
earlier true refinement. Hence there is the restriction
square from the complete vacuum to its semistable part and from
the original window to this current open. Its vertical cofibers
are built from types splitting $r$ into at least two positive
ranks. Taking cofibers of the square removes precisely the
single rank-$r$ unframed term. The three-by-three lemma, followed
by the remaining costalk triangles, gives
\begin{equation}\label{cmp:large-vacuum}
 \cofib\bigl(W_{r,\chi}^{\times}(c)\to R_{r,\chi}\bigr)
       \in D_{\cI_r}.
\end{equation}

It remains to transport from $T$. At a positive wall $\lambda$,
the two-step types have classes
\[
 (1,e,\chi_0),\ (0,f,\eta),\qquad
 e+f=r,\quad\eta=\lambda f,\quad\chi_0+\eta=\chi.
\]
There are finitely many such types. The complete coherent
receiver over a wall-semistable object already has a pure
$\lambda$-semistable unframed factor. For a subobject, every HN
slope is at most $\lambda$, and its average is $\lambda$.
For a quotient, each finite HN slope is at least $\lambda$, and
\[
 \lambda f=\chi(Q)
   =\operatorname{length}T_0(Q)+\sum_jf_j\mu_j
   \geq\operatorname{length}T_0(Q)+\lambda f.
\]
Thus torsion is absent and all slopes equal $\lambda$.

The framed factor is wall-semistable as well. In
$0\to J\to I\to Q[-1]\to0$, a high-slope subobject of $J$
is one of $I$, and a low-slope unframed quotient of $J$ gives,
after extension by $Q$, a low-slope quotient of $I$. For the
opposite order, a high-slope subobject of $J$ lifts to an
extension by $Q$ of high slope, and a low-slope quotient is
already a quotient of $I$. Conversely, intersections and images
of an arbitrary subobject in these diagrams show, by weighted
averages, that every extension of good wall factors is
wall-semistable. An adjacent unstable framed factor splits off
a positive-rank factor of slope $\lambda$ and has smaller
framed rank. Ordering by that rank, the proper receivers and
Lemma~\ref{cmp:counit} give the two localization sequences
from the wall stack to the adjacent chamber opens.

If $\lambda>\max(\chi/r,0)$, the wall stack has no $s=0$
object: its vacuum subobject would have slope $\lambda$ and its
unframed quotient slope $\chi/r$. A rank-zero framed factor
would be the vacuum and would force $\lambda=\chi/r$.
Therefore both ranks are strictly between $0$ and $r$, so all
closed terms lie in $D_{\cI_r}$. The octahedral triangle transports
\eqref{cmp:large-vacuum} through the finitely many walls between
$t$ and $T$.

Two cutoffs $c_1<c_2\leq c_r$ contain the same stable-pair open,
by Lemma~\ref{cmp:cyclic-bound}. The restrictions have their
ordinary composite law. An octahedral triangle applied to their
common stable-pair restriction proves \eqref{cmp:rho}.
For the full source, the rank-$r$ unframed term is allowed in
$\cS_r$; every other term is in that category by smaller-rank
induction and finite addition. The same proof gives its stated
restriction property.
\end{proof}

For later induction, note that
\[
 c_e-c_r=\frac{(r-e)(\ell re-1)}{2re}>0\qquad(1\leq e<r).
\]
A lower-rank window appearing at the rank-$r$ cutoff is compared
to its own core by its nested restriction and the
octahedral triangle.

\subsection{The comparison arrow and its endpoints}

Let $\cP_\chi(c)=\cP_{r,\chi}(c)$ be the derived surface
nonzero-section window and $h:\cP_\chi(c)\to\cA_r^L$ its
Hitchin map. Put
\[
 \Omega_{\cP}=\omega_{t_0\cP}\LL^{(\chi+B_r)/2},\qquad
 g=g_{\cA}\circ h.
\]
Let $\pi_g:\Crit(\cP,g)\to\cP$ be the projection from the
derived critical stack to the surface-pair stack.
The physical critical presentation supplies the local comparison
$\delta_{\cP}$, constructed in \eqref{cmp:ambient-counit} and
\eqref{cmp:counit-source-normalization}. The comparison arrow is
\begin{equation}\label{cmp:delta}
 \Delta_\chi(c):
 \phi_{g_{\cA}}Rh_*\Omega_{\cP}
 \xrightarrow{e_h}Rh_*\phi_g\Omega_{\cP}
 \xrightarrow{Rh_*\delta_{\cP}}
 R(h\pi_g)_*\Phi_{\Crit(\cP,g)}.
\end{equation}
Here $e_h$ is the forward vanishing-cycle exchange. The map $h$
need not be proper. Define
\[
 \Sigma_\chi(c)=\Delta_\chi(c)\LL^{\chi/2},\qquad
 K_\chi(c)=\cofib\Sigma_\chi(c).
\]
The nested-window restrictions in
Proposition~\ref{cmp:restrictions} act on this same arrow and its
cofiber. Chamber restrictions are used separately on the two
physical coefficients. A restriction of the whole arrow to a
chamber is used only when both physical chamber loci are inverse
images of a common open in the surface-pair stack, as at the
Joyce--Song endpoint below.

\begin{lemma}[The split chamber reflection]\label{cmp:split-reflection}
Let $\mathscr X^t_{r,\chi}$ be the full finite-$t$ semistable framed
stack on $X_0=\Tot_S(K_S)$, with its specified boundary framing and
with the zero section retained. There is an isomorphism of classical
moduli stacks over $\cA_r^L$
\[
 \mathsf D:t_0\mathscr X^t_{r,\chi}
       \xrightarrow{\sim}t_0\mathscr X^{-t}_{r,-\chi}.
\]
For $0<\epsilon<1/r$, both intrinsic chamber stacks
$\mathscr X^{\pm\epsilon}_{r,\chi}$ are contained in the core
window $\mathscr X_{0,r,\chi}(c_r)$.
\end{lemma}

\begin{proof}
Finite-$t$ semistability gives pure curve pushdown by the purity
argument in Lemma~\ref{cmp:cyclic-bound}. The coherent-diagram
description of Proposition~\ref{phys:critical-equivalence} therefore
uses a vector bundle $E$ on $C$ and fields
\[
 \Theta:E\to EL,\quad X:E\to EA,\quad
 s:\OO_C\to E,\quad\varepsilon:E\to K_C,
 \qquad[\Theta,X]+s\varepsilon=0.
\]
The maps below are maps of these coherent diagrams, including
families and their specified boundary framing. They give
\begin{equation}\label{cmp:reflection-fields}
 (E,\Theta,X,s,\varepsilon)\longmapsto
 (E^\vee K_C,\Theta^{\mathsf t},X^{\mathsf t},
                   \varepsilon^{\mathsf t},-s^{\mathsf t}),
\end{equation}
with a gauge transformation $g$ sent to $(g^{-1})^{\mathsf t}$.
The transformed moment expression is the negative transpose of
the old one, so it still vanishes. Bundle duality and transposition
commute with arbitrary ordinary base change. Applying the map twice
fixes the two fields and negates both framings; the gauge map
$-\operatorname{id}_E$ identifies this square with the identity.
Thus it defines an isomorphism of the classical moduli functors.
Equivalently, this is the boundary-framed physical duality in the
coherent-diagram description of \cite[Lemma 4.5.14]{TodaCat}.

An unframed subobject is an invariant curve submodule annihilated
by $\varepsilon$, and an unframed quotient is an invariant quotient
annihilating $s$. To test semistability, it suffices to use saturated
subobjects and pure quotients. Saturation raises the subobject's
Euler slope, preserves both field invariance and the vanishing of
$\varepsilon$, and gives a pure complementary bundle. Removing
finite torsion from a quotient lowers its Euler slope and retains
the condition on $s$. Zero-dimensional subobjects are excluded by
finite-$t$ semistability.

Duality exchanges these exact sequences and reverses their arrows.
Serre duality on $C$ gives
$\chi(E^\vee K_C)=-\chi(E)$, and the same identity applies to
every unframed bundle factor. Consequently the subobject inequality
$\mu\leq t$ becomes the quotient inequality $-t\leq-\mu$, and
conversely. This proves the stability equivalence for every finite
$t$, including walls and $s=0$, as in
\cite[Lemma 4.4.6]{TodaCat}. Since $\Theta$ is transposed without
a sign, the characteristic polynomial is unchanged. The
isomorphism is therefore over the identity of the Hitchin base.

For the cutoff assertion, the coherent projection sequence
\eqref{cmp:projection-sequence} has cyclic term of minimum Euler
slope at least $\alpha_r$. Every positive-rank HN quotient of the
other term has slope at least $t$. If $t=\pm\epsilon$ and
$0<\epsilon<1/r$, every such finite slope is nonnegative, since
its denominator is at most $r$. As $\alpha_r\leq0$, purity and
extension closure give $\mu_{\min}\geq\alpha_r>c_r$.
This proves containment of both full intrinsic chamber stacks.
\end{proof}

\begin{lemma}\label{cmp:endpoints}
The core surface window is empty for $\chi<a_r$. There is a
constant $M_r$, independent of perverse degree, such that
$K_\chi(c_r)\in D_{\cI_r}$ for $\chi>rM_r$.
For the ordinary source modulo $\cS_r$, the upper vanishing
endpoint is instead $\chi>-a_r$.
\end{lemma}

\begin{proof}
Since $\ell$ is even, $\alpha_r$ is an integer. A rational
slope of denominator at most $r$ below $\alpha_r$ is at most
$\alpha_r-1/r$. Thus
$\mu_{\min}>c_r$ is equivalent to
$\mu_{\min}\geq\alpha_r$. If $\chi<a_r$, the average slope is
at most $\alpha_r-1/r<c_r$, so the whole core is empty. The
same lower bound applies to both vertices of \eqref{cmp:delta}.

A rank-$r$ semistable $L$-Higgs bundle has
\[
 \mu_{\min,\deg}(E)\geq\chi/r+h-(r-1)\ell.
\]
Consequently $H^1(C,E)=0$ when
$\chi/r>h+(r-1)\ell$. The projective Joyce--Song framing
threshold can be chosen uniformly as well. Fix a degree-one
line bundle $M$ and write $\chi=\chi_a+rk$, with
$0\leq\chi_a<r$. Tensoring the underlying Higgs bundle gives
$F=E\otimes M^{-k}$ with $\chi(F)=\chi_a$; a section
$\OO_C\to E$ becomes $M^{-k}\to F$. The finitely many
fixed-characteristic semistable families are bounded, so their
ordinary Joyce--Song constructions admit a common sufficiently
large twist bound. This is used only for the projectivity of the
ordinary pair space below, not as a tensor identification of the
physical framed moduli. Increase the bound on $\chi/r$ accordingly.
Consider a semistable physical object in the immediate chamber
$t=\chi/r+\epsilon$, $0<\epsilon<1/r^2$.
If its projected Higgs bundle $E$ were unstable, its highest Higgs
Harder--Narasimhan factor $H$ would satisfy $\mu(H)>\chi/r$.
The denominators are at most $r$, so $\mu(H)>t$. The preceding
bound, applied to the semistable bundle $H$, gives $H^1(C,H)=0$.
Serre duality then gives $\varepsilon|_H=0$ for the dual framing
$\varepsilon:E\to K_C$. The moment relation makes the
off-diagonal transverse field $H\to(E/H)A$ a Higgs morphism.
In the nonsplit row the local transverse lifts differ by a
multiple of $\Theta$, so their off-diagonal blocks agree.
Negativity of $A$ and the decreasing Higgs slopes force this
morphism to vanish. Thus $H$ is an unframed physical subobject
of slope greater than $t$, a contradiction.
Consequently $E$ is semistable, $H^1(C,E)=0$, and
$\varepsilon=0$. If $s=0$, the vacuum subobject and its full
unframed quotient would give $t\leq\chi/r$, a contradiction.
Thus $s\neq0$. The same negative-$A$ Hom vanishing preserves
every equal-slope subobject. The remaining framed stability
condition is the Joyce--Song condition: the nonzero section is
contained in no proper Higgs subbundle of the same slope.
Denote this pair space by $\cP^{\mathrm{JS}}$.
The ordinary pair stack is therefore the smooth stable framed open,
projective over the positive semistable Hitchin moduli; the
projective framing construction is described in
\cite[Definition 2.11 and (2.33)]{PToda}. The relative framing
map is smooth because $H^1(E)=0$, and the positive Higgs stack is
smooth. The framed stability kills stabilizers. Thus its Hitchin
map is proper and its two critical presentations are
$T^*[-1]\cP^{\mathrm{JS}}$ and
$\Crit(\cP^{\mathrm{JS}},g)$ with the orientations of
Section~\ref{sec:physical}. Both physical chamber opens are the
inverse images of $\cP^{\mathrm{JS}}$ under their critical
projections: the preceding stability test is an equivalence in
both directions, and equality on geometric fibers identifies
these derived opens. The local counit defining $\delta_{\cP}$
and the forward exchange $e_h$ therefore restrict naturally to
the same comparison arrow over $\cP^{\mathrm{JS}}$. On this open
$\delta$ and the proper exchange $e_h$ are isomorphisms.
Proposition~\ref{cmp:restrictions} then gives the upper endpoint
for $K_\chi$.

The ordinary-source endpoint is needed only in the split row.
Use the full source, with the zero section retained, and work
modulo $\cS_r$.  Its restriction to a sufficiently large positive
chamber is an isomorphism in this quotient by
Proposition~\ref{cmp:restrictions}.  The same proper-receiver
argument transports it across every wall between that chamber
and $-\epsilon$, where $0<\epsilon<1/r$.  Here one permits
the rank-zero framed factor $\OO$ and its single rank-$r$
unframed complement.  The latter has allowed support by the
independent Proposition~\ref{source:unframed-support}; every
other framed factor has smaller rank and is covered by the
source induction.  At the zero wall the purity argument is
unchanged: if the unframed quotient has average zero, its
nonnegative finite slopes and its torsion length force all
slopes and that length to vanish.  All walls in this bounded
interval have the finite numerical lists and complete coherent
receivers constructed above.  The transport uses the independent rank-$r$ unframed support
theorem and the smaller-rank source induction.

Lemma~\ref{cmp:split-reflection} places both immediate chambers in
the core and identifies their classical moduli stacks after replacing
$\chi$ by $-\chi$. If $\chi>-a_r$, then $-\chi<a_r$, so the
positive immediate chamber in class $-\chi$ is empty by the lower
endpoint. The negative immediate chamber in class $\chi$ is therefore
empty as well, and its direct-image coefficient is zero. The preceding
wall transport and split dimensional reduction place the full ordinary
source in $D_{\cS_r}$, proving the upper source endpoint.

\end{proof}

\section{The Hecke relation on the comparison arrow}
\label{sec:hecke}

The next construction proves a degree-zero Weyl relation on the
normalized whole arrow $\Sigma_\chi(c)=\Delta_\chi(c)\La^\chi$
formed from \eqref{cmp:delta}, including its square homotopy.
It will also supply the ordinary-source relation used to prove
support before any Hilbert-scheme calculation.

\subsection{Directed bounded presentations}

Fix a finite interval of Euler characteristics, including its two
neighboring values, and a core cutoff $c$. For $j=0,1,2$, choose nested
bounded smooth opens $\mathscr B_{\chi,j}$ of $\Bun_r(C)$.
The level-zero open contains the bundles of the core.
The level-one open contains the cutoff-$c-1$ core, level zero,
and every elementary neighbor of a level-zero target. Level two
contains the cutoff-$c-2$ core, level one, and every neighbor of
a level-one target. Each enlargement exists: elementary
modifications over a bounded family are parametrized by a
projective curve-Hecke scheme, whose image is bounded. The
directed edges run only from level two to one or from level one
to zero.

Choose a sufficiently large auxiliary divisor $D$ of degree $m$
after this finite system is fixed. On each $\mathscr B_{\chi,j}$,
let $E$ be the universal bundle and $\pi$ the universal-curve
projection. Relative Serre vanishing,
including evaluation at the active marks, makes
\begin{align*}
 V_\Theta&=\pi_*\mathcal End(E)L(D),&
 R_\Theta&=\pi_*(\mathcal End(E)L(D)|_D),\\
 V_s&=\pi_*E(D),&R_s&=\pi_*(E(D)|_D)
\end{align*}
vector bundles. The smooth ambient is
\begin{equation}\label{cmp:ambient}
 X_\chi=\Tot(V_\Theta\oplus V_s\oplus R_\Theta^\vee
                                   \oplus R_s^\vee),\qquad
 e=m r(r+1),\quad d_\chi=\chi+B_r+2e.
\end{equation}
Extend the functional $\alpha_q$ to a functional $\beta_D$ on
$H^0(L^2(2D))$. With residue-dual coordinates $\xi,\eta$, its
function is
\begin{equation}\label{cmp:ambient-function}
 F_\chi=\langle\operatorname{res}\Theta,\xi\rangle
       +\langle\operatorname{res}s,\eta\rangle
       +\tfrac12\beta_D(\Tr\Theta^2).
\end{equation}
Let $S_\chi$ be the residue-zero locus, retaining the dual
variables. Delete only the closed bad part of $S_\chi$ for the
specified cutoff. Thus every nonzero-residue point remains in
the ambient. For \eqref{cmp:delta} also take the nonzero
meromorphic-section open; on $S_\chi$ it is exactly the
nonzero holomorphic-section condition.

For a Higgs elementary modification
$0\to E_-\to E_+\to Q_x\to0$,
\begin{equation}\label{cmp:hecke-slope}
 \mu_{\min}(E_+)-1\leq\mu_{\min}(E_-)
                                  \leq\mu_{\min}(E_+).
\end{equation}
Extend a pure quotient of $E_-$ to $E_+$ and remove its torsion
to prove the first inequality; intersect a minimum-slope
quotient of $E_+$ with $E_-$ to prove the second. The change of
Euler characteristic is at most one.
Near $D$ the modification is an isomorphism. Hence residues
agree at both ends: either both are zero or neither is. In the
former case \eqref{cmp:hecke-slope} supplies one unit of cutoff
buffer; in the latter every ambient cutoff accepts the point.
The section inclusion is an inclusion of vector bundles with
line quotient, so its inverse image of the upper zero section
is the lower zero section over every base.

It follows that each one-step space is the full inverse image
of its target window along its proper arm. Properness is
preserved by this base change. The directed bundle opens ensure
that the source is in the required preceding level. In a
two-step word ending at $(\chi,0)$, both possible middle
objects lie in level one and every initial object lies in level
two. The operators are iterated in the quotient category using
these three levels.

\subsection{Choices over the whole marked curve}

Choose three effective divisors $D_1,D_2,D_3$ of the same
sufficiently large degree and with pairwise disjoint supports.
Put
\[
 U_i=(C\setminus\operatorname{supp}D_i)^2\subset C_x\times C_y.
\]
These symmetric opens cover $C_x\times C_y$: two marked points
can meet at most two of the three disjoint supports.  Over $U_i$
use $D_i$ as the auxiliary divisor.  Increase their common degree
so that all the preceding vanishings hold also for the thick
union $\Gamma_x+\Gamma_y$, including on the diagonal.

Let $B_i$ be the affine space of extensions $\beta_{D_i}$ of
$\alpha_q$, and set $T_i=U_i\times B_i$ and
$T=\coprod_i T_i$.  Thus $T\to C_x\times C_y$ is a smooth
surjective presentation.  Full frames along $D_i$ are retained
separately by their smooth action groupoids.

For a nonempty index set $I$, on $U_I=\bigcap_{i\in I}U_i$
use the common enlargement $D_I=\sum_{i\in I}D_i$.
The even hyperbolic stabilization comparisons proved below
identify the local arrows and their binary composition paths.
For $I\subset J\subset K$, the comparison for
$D_I\subset D_K$ agrees with the composite through $D_J$:
after an affine torsor of splittings this is the direct-sum
and determinant-contraction identity for the added acyclic
blocks.  Its higher compatibilities are the corresponding
identities for successive direct sums.  Consequently the local
arrows and paths descend over this symmetric open cover before
the proper curve trace is taken.

In a local lattice chart the modification is
$D_x=\operatorname{diag}(t-x,1,\ldots,1)$.
Transport the full frame by $D_x|_D$, which is invertible.
Then the two residues and their dual coordinates agree exactly.
The intertwining equation $\Theta_+D_x=D_x\Theta_-$ also gives
\[
 (t-x)^2\bigl(\Tr\Theta_+^2-\Tr\Theta_-^2\bigr)=0.
\]
The graph parameter is a relative non-zero-divisor, so it
cancels even over a nonreduced base. Thus the trace potentials
and characteristic polynomials agree on the entire curve.
Both words have the same function and the same
residue-zero ideal.

\subsection{The two derived words}

All stacks in this subsection are relative to the auxiliary parameter
space $T$, while it is present. Put $S_D=\Tot_C L(D)$ and let
$p:S_D\to C$ be its projection. The section source is the line bundle
\begin{equation}\label{cmp:section-source}
 R_D=p^*\OO_C(-D),\qquad
 R\Hom_{S_D}(R_D,F)=R\Hom_C(\OO_C(-D),p_*F).
\end{equation}
Let $\mathfrak P_D$ be the derived stack of properly supported perfect
spectral objects whose classical fibers are length-one sheaves. Its
classical truncation is $P_D=S_D\times B\Gm$; a point records a
support $(x,\lambda)$ and a line $\ell$. Denote its truncation map
by $\iota_D:P_D\to\mathfrak P_D$.

In the stable category $\operatorname{Fun}(\Delta^1,\Perf(S_D))$,
let $\mathfrak H^{\mathrm{der}}_{\chi,D}$ classify exact triangles
\[
 (R_D\to F_-)\longrightarrow(R_D\to F_+)
                           \longrightarrow(0\to Q),
\]
whose source map is $\id_{R_D}$, whose endpoint curve pushdowns are
bundles of Euler characteristics $\chi,\chi+1$ in the prescribed
bounded opens, and whose last term lies in $\mathfrak P_D$.
The cofiber functor defines $c_Q:\mathfrak H^{\mathrm{der}}_{\chi,D}
\to\mathfrak P_D$. Define the one-step stack by
\begin{equation}\label{cmp:hecke-derived-definition}
 \mathfrak H_{\chi,D}
 =\mathfrak H^{\mathrm{der}}_{\chi,D}
       \mathop{\times}\limits^{\mathbf R}_{\mathfrak P_D}P_D.
\end{equation}
Retain the common full frame along $D$ and the common dual-residue
coordinates. The endpoints identify these data along $D$, since the
support of $Q$ is disjoint from $D$. They supply smooth factors.
Restrict the proper target window and take its full inverse image.
The point map to $P_D$ specifies the active mark; its restriction at
$x$ is denoted by $\mathfrak H_{\chi,x}$.

The cotangent triangle of \eqref{cmp:hecke-derived-definition} is
\begin{equation}\label{cmp:hecke-cotangent}
 \mathbb L_{\mathfrak P_D}|_{\mathfrak H_{\chi,D}}
 \longrightarrow
 \mathbb L_{\mathfrak H^{\mathrm{der}}_{\chi,D}}|_{\mathfrak H_{\chi,D}}
       \oplus\mathbb L_{P_D}|_{\mathfrak H_{\chi,D}}
 \longrightarrow\mathbb L_{\mathfrak H_{\chi,D}}.
\end{equation}
Its first component is the cotangent map of the specified cofiber
functor. The following calculation identifies this map on the
obstruction line.

For clarity, put $M=L(D)$ and fix the source $R_D$ and its
identity by homotopy fibers.  For a specified exterior object
$Q$ in $P_D$, a triangle in
\eqref{cmp:hecke-derived-definition} is equivalently a map
\[
 (R_D\longrightarrow F_+)\longrightarrow(0\longrightarrow Q)
\]
whose underlying curve map is a quotient.  Its fiber recovers
the first arrow with source canonically $R_D$.  The mapping
complex of this map of arrows is
\[
 \fib\bigl(R\Hom_{S_D}(F_+,Q)
              \longrightarrow R\Hom_{S_D}(R_D,Q)\bigr).
\]
The spectral resolution
\[
 [\,p^*(E_+\otimes M^{-1})
                \xrightarrow{\,w-\Theta_+\,}p^*E_+\,]
\]
identifies this complex with
\[
 \left[
 \Hom_C(E_+,Q)\xrightarrow{\ q\mapsto
       (q\Theta_+-\lambda q,\ q s_+)\ }
 \Hom_C(E_+,Q\otimes M)\oplus H^0(C,Q(D))
 \right]
\]
in degrees zero and one.  Finite support and local freeness
of $E_+$ make its terms vector bundles of ranks $r$ and $r+1$.
Thus the specified derived fiber product is the derived zero
locus of these two equations on the generating-quotient open.
This assertion includes the nullhomotopy of $qs_+$.
The fiber construction, the resolution, and their maps are
defined over the parameter ring, so the identification holds
over every connective derived base.

The underlying curve quotient space is the smooth curve-Hecke
space.  Evaluation of the meromorphic field and section at the
mark is surjective by the chosen vanishings.  Composition with
the quotient then gives surjections onto the two equation
bundles, independently in the field and section directions.
Consequently this derived zero locus is smooth.  The common
full frame and dual-residue coordinates add smooth factors.

There is also a coordinate-free description of the obstruction
map in \eqref{cmp:hecke-cotangent}.  Write the curve sequence as
$0\to E_-\xrightarrow{i}E_+\xrightarrow{q}Q\to0$.
For an arrow-field error
$\alpha:E_-\to E_+\otimes M$, set
\[
 \alpha\longmapsto\partial(q\alpha)
       \ \in\ \mathcal Ext^1_C(Q,Q\otimes M),
\]
where $\partial$ is the boundary obtained by applying
$\mathcal Hom_C(-,Q\otimes M)$ to that sequence.
The map kills $iB_--B_+i$ and induces an isomorphism
\[
 \operatorname{coker}\!\left(
 \mathcal End(E_-)\otimes M\oplus\mathcal End(E_+)\otimes M
 \longrightarrow\mathcal Hom(E_-,E_+)\otimes M\right)
 \ \simeq\ \mathcal Ext^1_C(Q,Q\otimes M).
\]
The spectral resolution and the scalar action on $Q$ identify
the last sheaf with $\mathcal Ext^2_{S_D}(Q,Q)$.
This is the obstruction component of the derivative of the
cofiber functor: on the cone resolution, an arrow-field error
is the degree-two map from its first term to its last term.
With the convention $iB_--B_+i$, cone curvature has the
opposite sign and the differential of
$\operatorname{End}(\operatorname{Cone})[1]$ reverses it.
Hence the obstruction map is positive evaluation in the
ordered Koszul coordinates $(t-x,w-\lambda)$.

For $Q=x_*\ell$ this identifies the source and target globally
with
\[
 \operatorname{End}(\ell)\otimes T_xC\otimes M_x.
\]
The identification with $\bigwedge^2T_{(x,\lambda)}S_D$
uses the base tangent followed by the vertical tangent.
The boundary, cone, and spectral identifications are natural
for isomorphisms and derived pullback.  They therefore give
the global derivative of the specified cofiber functor,
independently of lattice coordinates.

A local lattice chart checks the sign explicitly. The arrow-field
differential is
\[
 (B_-,B_+)\longmapsto D_xB_--B_+D_x.
\]
Its $(i,j)$ image is the ideal generated by the corresponding
diagonal entries of $D_x$. Every entry is surjective except
$(1,1)$, whose cokernel is the line $\OO/(t-x)$ tensored by the
Higgs line. For the spectral resolution $w-\Theta$, the cone
of an arrow has differentials
\[
 E_-\xrightarrow{(w-\Theta_-,-D_x)}E_-\oplus E_+
       \xrightarrow{(D_x,w-\Theta_+)}E_+.
\]
Put $f=t-x$. The intertwining relation gives block matrices
\[
 \Theta_-=\begin{pmatrix}a&b\\ f\gamma&d\end{pmatrix},\qquad
 \Theta_+=\begin{pmatrix}a&fb\\ \gamma&d\end{pmatrix}.
\]
Let $K(f,w-a)$ denote the three-term Koszul complex with
maps $(w-a,-f)^{\mathsf t}$ and $(f,w-a)$ in degrees
$-2,-1,0$. An explicit map from the displayed cone to it is
\[
 \pi^0(z)=z_1,\qquad
 \pi^{-1}(u,v)=(u_1-bv_{\mathrm{rest}},v_1),\qquad
 \pi^{-2}(z)=z_1,
\]
where $v_{\mathrm{rest}}$ comprises the last $r-1$ coordinates.
Indeed,
\begin{align*}
 \pi^0d^{-1}(u,v)&=f(u_1-bv_{\mathrm{rest}})+(w-a)v_1,\\
 \pi^{-1}d^{-2}(z)&=((w-a)z_1,-fz_1).
\end{align*}
The remaining $r-1$ unit blocks are contractible. Replacing
$a(t)$ by $\lambda=a(x)$ is an elementary column operation,
since $a(t)-a(x)$ is divisible by $f$. Thus the cone contracts
to $K(t-x,w-\lambda)$. Its curvature is
$\Theta_+D_x-D_x\Theta_-=-(D_x\Theta_--\Theta_+D_x)$;
the differential shift in the tangent complex
$\operatorname{End}(\operatorname{Cone})[1]$ reverses this sign.
Consequently the remaining arrow obstruction maps by positive
evaluation modulo $t-x$ to the top obstruction class of the
exterior point. Intrinsically this is the isomorphism
\[
 \operatorname{End}(\ell)\otimes T_xC\otimes L(D)_x
       \xrightarrow{\sim}\Ext^2_{S_D}(Q,Q)
       =\operatorname{End}(\ell)\otimes
                     \bigwedge^2T_{(x,\lambda)}S_D.
\]
It is the derivative of $c_Q$, identified by the Koszul contraction.
Since $P_D\to\mathfrak P_D$ induces isomorphisms in tangent
degrees $-1,0$, the tangent fiber of
\eqref{cmp:hecke-cotangent} removes this obstruction without adding
a tangent direction. The remaining field and section complexes
have no $H^1$ by the choice of $D$, including evaluation at the
mark, and are vector bundles. This proves smoothness. The map
exists globally as the derivative of $c_Q$; the local calculation
therefore commutes with coordinate changes and derived base change. The $r-1$ flag dimensions cancel the $r-1$
field-preservation conditions, leaving one-step dimension
$d_\chi$ at a fixed mark.

Let $X_{\chi,j,T}$ denote the meromorphic ambient at bundle level
$j$, including the parameter space $T$. Suppressing only $D$ and the
bundle levels in the next display, define the two words by
\begin{equation}\label{cmp:hecke-words}
 W_+=\mathfrak H_{\chi,x}
          \mathop{\times}\limits^{\mathbf R}_{X_{\chi+1,T}}
                                      \mathfrak H_{\chi,y},\qquad
 W_-=\mathfrak H_{\chi-1,y}
          \mathop{\times}\limits^{\mathbf R}_{X_{\chi-1,T}}
                                      \mathfrak H_{\chi-1,x}.
\end{equation}
They are the upper and lower diagrams
\[
 E_1\longrightarrow U\longleftarrow E_2,
 \qquad E_1\longleftarrow J\longrightarrow E_2
\]
in the stable arrow category, with identity maps on the source
$R_D$. Let $\mathfrak D$ be the marked endpoint graph, on which
the marks and complete endpoints agree.

For the upper word form $J=E_1\times_U^{\mathbf R}E_2$.
The square is bicartesian and its source is $R_D$. It has canonical
cofiber identifications
\[
 \cofib(J\to E_1)\simeq\cofib(E_2\to U)=Q_y,\qquad
 \cofib(J\to E_2)\simeq\cofib(E_1\to U)=Q_x.
\]
The stable pushout recovers $U$. Finite limits and colimits supply
the inverse functors and their unit and counit on every connective
base, including mapping spaces and higher homotopies. These
identifications commute with the maps to
$\mathfrak P_D\times\mathfrak P_D$ after transposing the labels.
They consequently commute with the base change from $P_D\times P_D$
in \eqref{cmp:hecke-derived-definition}.

Away from $\mathfrak D$, the map $U\to Q_x\oplus Q_y$ is
surjective and its kernel is a curve bundle. Failure forces
coincident quotient directions, hence coincident marks and complete
endpoints, including fields, sections, and frames. Conversely a torsion
submodule of the lower pushout injects into both exterior quotients
and has the same consequence. The curve-bundle condition is open
relative Tor-amplitude. Thus the two functors restrict to inverse
equivalences of the required derived open stacks off $\mathfrak D$.

Their mutual collision obstruction is retained. Its local
complex is
\begin{equation}\label{cmp:collision-koszul}
 \Hom(\ell_x,\ell_y)\otimes
 \left[\OO\xrightarrow{(u,v)^t}\OO^2
            \xrightarrow{(-v,u)}\OO\right],
 \quad u=y-x,\quad v=\lambda_y-\lambda_x.
\end{equation}
The standard Koszul contractions apply on $u\ne0$ or $v\ne0$;
the complex is retained at $u=v=0$.

\subsection{A proper carrier and its supported class}

Choose the degree of the full frame on $D$ large enough that
\begin{equation}\label{cmp:full-frame}
 H^0(C,\mathcal Hom(E,F)(-D))=0
\end{equation}
for every ordered pair in the finite bounded families. This
depends only on the degree, so holds uniformly for the moving,
possibly nonreduced divisor. The full framed endpoints are
separated algebraic spaces. To see the separatedness assertion,
extend a generic framed isomorphism over a DVR after multiplying
by a minimal power $\tau^m$ of the uniformizer. If $m>0$, its
special fiber vanishes on $D$ and contradicts
\eqref{cmp:full-frame}; hence $m=0$. Its determinant is a
section of a degree-zero line, nonzero on $D$, and therefore
nowhere zero on the special fiber. It is an isomorphism, and
uniqueness follows from torsion-freeness over the DVR.
Fields and sections extend compatibly for the same reason.
Universally, the diagonal can also be described as the zero
locus of the boundary obstruction of the prescribed frame in
$R^1\pi_*\mathcal Hom(E,F)(-D)$; the vanishing of $R^0$ makes
the extension unique. This proves the closed-diagonal statement
over arbitrary bases and also removes stabilizers.

In the framed product of the initial level-two and final
level-zero endpoints over $T$, take the scheme-theoretic closed
union $\widetilde Z$ of the two word images and the marked
graph $\widetilde{\mathfrak D}$. A word is proper over its
final endpoint; its map to the product is proper because the
initial endpoint is separated. Each image, their union, and
the graph are therefore proper over the final endpoint.
Quotient by the common diagonal frame group
$G=\operatorname{Res}_{D/T}\GL_r$:
\[
 Z=[\widetilde Z/G],\qquad
 \mathfrak D=[\widetilde{\mathfrak D}/G].
\]
The right map $b:Z\to X_{\chi,0,T}$ is representable proper,
as is checked after the final frame atlas. The parameter $T$ is
retained in both endpoints and in this proper pushforward. The
intrinsic maps and homotopies will descend along $T\to C\times C$
before the proper curve trace is applied. The graph
$\mathfrak D$ is smooth of dimension
$q=d_\chi+\dim T-1$. Smooth descent applies to $G$, including its unipotent part.
The equalities of functions and residue coordinates descend to
the scheme-theoretic images and their union. If $a$ is the
left map, then on the carrier itself
\begin{equation}\label{cmp:carrier-identities}
 a^*F_{\mathrm{initial}}=b^*F_{\mathrm{final}},
 \qquad a^{-1}S_{\mathrm{initial}}
                    =b^{-1}S_{\mathrm{final}}
\end{equation}
as functions and closed schemes.

For ordinary Hodge Borel--Moore theory use the mapping spectrum
\[
 \operatorname{BM}_n(V)=
       \operatorname{Map}(\Q_V,\omega_V\LL^n).
\]
We first give the finite comparison between convolution and the absolute
deformation class that is needed for the two words. All the operations in
this comparison are those of the enhanced Hodge category
\cite[Theorem 3.1]{Tubach}; on a derived stack this means the category of
its classical truncation. A proper pushforward below is representable.

\begin{lemma}[The finite binary comparison]\label{cmp:finite-binary-path}
Let
\[
 X_0\xleftarrow{a_1}U\xrightarrow{b_1}M,
 \qquad M\xleftarrow{a_2}V\xrightarrow{b_2}X_2
\]
be the smooth total correspondences in one of the framed presentations,
with proper right arms. Include all auxiliary and moving parameters in
these total spaces. Set
\[
 A=U\times V,\quad D=U\mathop{\times}\limits_M^{\mathbf R}V,
 \quad q:D\longrightarrow A,
 \quad n=\dim U+\dim V-\dim M.
\]
The product $A$ here is over $\C$. The morphism $q$ is the derived
pullback of the diagonal of the total smooth separated middle endpoint.
There is a specified path from the convolution of the two smooth
fundamental morphisms to the absolute normal-deformation class
$\eta_D^{\mathrm{abs}}\in\operatorname{BM}_n(D)$. The path commutes with
restriction to opens, equivalences of the finite diagrams, and smooth
change of their common parameters. These compatibilities include smooth
atlases and simultaneous products with a common smooth factor.
\end{lemma}

\begin{proof}
We specify the operations and the path, including the comparison of twists.
For a smooth map $h$ of relative dimension $e$ write $h^\sharp$ for
the pullback on Borel--Moore spectra obtained from
$h^!\simeq h^*\LL^{-e}$. For a quasi-smooth map $f$, write
$\operatorname{sp}_f=\partial_f\gamma_t$ for its normal specialization:
$\gamma_t$ uses the coordinate class normalized by
$\partial_{\A^1}\gamma_t=\id$ and the unit section $t=1$.
This is the construction in \cite[Constructions 3.1, 3.4 and 3.6]{Khan},
performed internally in Hodge theory. Only those constructions, rather
than a composition theorem for quasi-smooth maps, are used here.

Here are the purity facts needed for this construction. For a vector
bundle $p:E\to B$ of rank $e$, the complex-oriented compact Thom
identification is
\[
 p_!\Q_E\simeq\Q_B\LL^e.
\]
It is the counit $p_!p^!\Q_B\to\Q_B$, together with smooth purity
and $\id\simeq p_*p^*$. Thus it is an internal Hodge identification,
natural under bundle isomorphisms and pullback. For an exact sequence of
bundles, pull back to its affine torsor of splittings. Composition of smooth
purity and the counit gives the direct-sum identification there. Full
faithfulness of pullback from the base of that torsor descends the
identification and its homotopy. For perfect complexes we use the Thom
functor on the $K$-theory space and its path for an exact triangle, as in
\cite[Section 2.1.5]{DJK}, with this oriented Hodge identification. One can
equivalently construct it on scheme charts using the six-operation Hodge
realization \cite[Theorem 1.4]{Tubach} and then descend. In particular,
twists below are identified by specified cotangent-triangle paths, before
passing to their ranks.

If $\pi:[E_1/E_0]\to B$ is a vector bundle stack, then
$\id\to\pi_*\pi^*$ is also an equivalence. Indeed, its smooth atlas
has nerve $E_1\times_B E_0^{\times_B k}$; the projection of every
term to $B$ is a vector bundle and its pullback unit is an equivalence.
These units are compatible with the nerve maps. Descent and the right
adjoint characterization of $\pi_*$ give the asserted equivalence on
totalization. Smooth purity therefore makes $\pi^\sharp$ an equivalence
on the appropriately twisted Borel--Moore spectra. This argument concerns
smooth pullback and homotopy invariance; $\pi$ is not assumed proper or
representable. In particular it applies to the absolute normal stack of
$D$, which is locally $[N_q/q^*T_A]$.

We will also use the following smooth-section normalization. If $s:B\to E$
is a section of a smooth map $p:E\to B$, then the normal-deformation
class of $s$, followed by smooth purity for $p$, is the identity. To see
this, use the single deformation $\mathcal D_{B/E}\to B\times\A^1$.
It is smooth, as is checked in an etale chart for the smooth section.
Its generic fiber is $E\to B$ and its zero fiber is $N_s\to B$.
Smooth pullback gives a map from the localization triangle of
$B\times\{0\}\subset B\times\A^1$ to this deformation triangle.
Apply this map to $\gamma_t(1)$ and use $\partial\gamma_t=\id$.
Cancel the normal Thom equivalence. This supplies the stated homotopy,
with positive complex orientation. This is the single-deformation proof
of \cite[Lemma 3.2.15 and Corollary 3.2.17]{DJK}; it precedes, and does
not use, their double-deformation argument.

We next identify the actual convolution map. Let $p_1:D\to U$ and
$p_2:D\to V$. The mixed exchange appearing in the convolution is
\begin{equation}\label{cmp:finite-mixed-mate}
 \begin{split}
 p_1^*b_1^!K&\longrightarrow
 p_2^!p_{2,*}p_1^*b_1^!K
 \xrightarrow{\ \mathrm{BC}\ }
 p_2^!a_2^*b_{1,*}b_1^!K
 \longrightarrow p_2^!a_2^*K.
 \end{split}
\end{equation}
The first map is the unit for $p_{2,*}=p_{2,!}\dashv p_2^!$, the middle
map is ordinary proper base change, and the last map is the proper
counit. No mixed exchange is asserted to be invertible. For example, in
the self-intersection of $\mathrm{pt}\to\A^1$ it sends
$\Q(-1)[-2]$ to $\Q$ on the classical point, and its underlying
rational map is zero; it cannot be an equivalence.

Put $u=\dim U$, $v=\dim V$, $m=\dim M$, and $d_0=\dim X_0$.
The two one-step fundamental morphisms have twists $u-d_0$ and $v-m$.
Their unpushed composite is
\[
 (a_1p_1)^*\omega_{X_0}
 \longrightarrow p_1^*b_1^!\omega_M\LL^{u-d_0}
 \longrightarrow p_2^!a_2^*\omega_M\LL^{u-d_0}
 \longrightarrow (b_2p_2)^!\omega_{X_2}\LL^{n-d_0},
\]
where the middle arrow is \eqref{cmp:finite-mixed-mate}. Proper adjunction
and the same base-change equivalence identify its pushforward with the
literal composite of the original one-step maps. The total twist is
$u-d_0+v-m=n-d_0$.

Factor $b_1$ as its graph
$\gamma:U\hookrightarrow M\times U$ followed by the smooth projection
$r:M\times U\to M$. Use the mixed mate defined with $!$-pushforwards
for these two factors; for the proper composite it is exactly
\eqref{cmp:finite-mixed-mate}. Pasting base-change squares and cancelling
the intermediate adjunction units and counits by the triangle identities
gives a specified pasting homotopy. The mate for $r$ is smooth purity.
The graph is a section of the smooth projection $M\times U\to U$,
so the preceding smooth-section calculation identifies its deformation
class with its smooth purity normalization.

For completeness, the graph part of this assertion has no composition
theorem hidden in it. Pull back the graph along
$a_2\times\id_U:V\times U\to M\times U$. If
$\delta_\gamma:\Q_U\to\gamma^!\Q_{M\times U}\LL^{-m}$ is its
normalized section class, its base-changed morphism is exactly
\[
 \Q_D\xrightarrow{p_1^*\delta_\gamma}
 p_1^*\gamma^!\Q_{M\times U}\LL^{-m}
 \xrightarrow{\mathrm{Ex}^{*!}}
 q^!\Q_A\LL^{-m}.
\]
This follows by taking its $q_!\dashv q^!$ transpose: it is the
pullback of the graph counit, preceded by the same base-change unit.
The equivalence of mapping spaces defining adjunction, with its triangle
homotopies, gives the identification of maps and the pasting homotopy.
The base-changed graph class is the deformation class of $q$:
\cite[Proposition 3.12]{HKRWeilRestrictions} identifies the actual
deformation spaces by derived base change, the induced map of localization
triangles carries $\gamma_t$ and its boundary to the corresponding maps,
and the pulled-back normal bundle has the pulled-back Thom identification.
This gives the comparison at the level of spectra. Multiplying by the
smooth orientation of $A$ consequently identifies the displayed raw
composite with
\[
 q^\dagger\eta_A^{\mathrm{sm}}
   :=(\pi_q^\sharp)^{-1}
                   \operatorname{sp}_q(\eta_A^{\mathrm{sm}})
       \quad\hbox{in }\operatorname{BM}_n(D).
\]
Here $\pi_q:N_q\to D$ has rank $m$, and the transposition and the
localization-triangle map just described specify this first path.

It remains to compare with the independently defined absolute class.
Write $a:A\to\mathrm{pt}$ and $d:D\to\mathrm{pt}$.
\cite[Corollary 3.13]{HKRWeilRestrictions} gives the actual cartesian
square
\[
 \begin{array}{ccc}
 \mathcal D_q&\xrightarrow{h}&\mathcal D_d\\
 \downarrow&&\downarrow\\
 A\times\A^1&\xrightarrow{u_a}&\mathcal D_a.
 \end{array}
\]
Its normal deformations are Artin by
\cite[Theorem 3.23]{HKRWeilRestrictions}. The bottom map is induced by
$(A\xrightarrow{\id}A)\to(A\to\mathrm{pt})$. Both component maps
are smooth, so \cite[Proposition 3.26 and Remark 3.27]{HKRWeilRestrictions}
makes $u_a$, and hence $h$, smooth of relative dimension $\dim A=u+v$.
Over $\Gm$, $h$ is $A\times\Gm\to\Gm$. At zero it is
\[
 h_0:N_q\longrightarrow N_d=[N_q/q^*T_A],
\]
the smooth atlas supplied by the cotangent transitivity triangle.

The generic identification includes its parameter-dependent dilation.
In affine coordinates on a smooth chart of $A$, the model for
$\mathcal D_a$ is
$[\A^{u+v}\times\A^1/\mathbf G_a^{u+v}]$ with action
$z\mapsto z+t\xi$. The comparison of the relative tangent of its
atlas with the ordinary generic tangent is multiplication by $t$.
The compact Thom trace above is natural under this bundle automorphism
over $\Gm$, giving an actual commuting square of Thom maps and its
homotopy. Thus this dilation contributes the identity under the oriented
Hodge Thom identification. This uses neither a chosen path from $t$ to $1$
in $\Gm$ nor a scalar check in an arbitrary Borel--Moore space.

Smooth pullback by $h$ gives a map of the closed/open localization
triangles of these two deformations. On their open terms it takes
$\gamma_t(1)$ to $\gamma_t(\eta_A^{\mathrm{sm}})$; on their closed
terms it is $h_0^\sharp$. In particular the boundary comparison is the
homotopy of this map of exact triangles, so
\[
 \operatorname{sp}_q(\eta_A^{\mathrm{sm}})
       \simeq h_0^\sharp\operatorname{sp}_d(1).
\]
Define independently
$\eta_D^{\mathrm{abs}}=(\pi_d^\sharp)^{-1}\operatorname{sp}_d(1)$,
where $\pi_d:N_d\to D$. The preceding vector-stack argument justifies
this inverse, even when $\pi_d$ is nonrepresentable.

The cotangent triangle
\[
 q^*\mathbb L_A\longrightarrow\mathbb L_D
                     \longrightarrow\mathbb L_{D/A}
\]
provides the path
$[\mathbb L_D]\simeq[q^*\mathbb L_A]+[\mathbb L_{D/A}]$ in
$K(D)$. Under the normal-bundle description of
\cite[Proposition 3.16 and Example 3.17]{HKRWeilRestrictions}, this is
the path identifying the smooth twists in
$\pi_q=\pi_dh_0$. Apply the oriented Thom functor to that path.
Composition of smooth purity then gives
\[
 \begin{split}
 \pi_q^\sharp(q^\dagger\eta_A^{\mathrm{sm}})
  &\simeq\operatorname{sp}_q(\eta_A^{\mathrm{sm}})
   \simeq h_0^\sharp\operatorname{sp}_d(1)\\
  &\simeq h_0^\sharp\pi_d^\sharp\eta_D^{\mathrm{abs}}
   \simeq\pi_q^\sharp\eta_D^{\mathrm{abs}}.
 \end{split}
\]
Every term is in $\operatorname{BM}_{u+v}(N_q)$: the relative dimensions
are $m$ for $\pi_q$, $m-u-v=-n$ for $\pi_d$, and $u+v$ for $h_0$.
Only now cancel the equivalence $\pi_q^\sharp$. The resulting path,
preceded by the graph-mate path, is the asserted binary comparison.

All its ingredients are maps of the indicated finite diagrams, units,
counits, localization triangles and cotangent triangles. Inverses are
inverses of equivalences, whose inverse data have contractible choice.
This also proves the stated naturality. To make parameter naturality
explicit, a smooth base change $T'\to T$ of relative dimension $e$
induces smooth maps $U'\to U$, $V'\to V$, $M'\to M$ and $D'\to D$
of relative dimension $e$, and $A'\to A$ of relative dimension $2e$.
The square of ambient closed immersions need not be cartesian.
Nevertheless its normal-deformation comparison is smooth by
\cite[Remark 3.27]{HKRWeilRestrictions}. The two absolute-deformation
comparisons are smooth of relative dimension zero, and the preceding
maps of localization triangles and cotangent triangles form a natural
diagram with these comparisons. Composition of smooth purity identifies
the added twists and supplies the commuting homotopy for the binary paths.
The same argument applies to a common smooth factor. The smooth-section
and graph-mate constructions are natural under the same diagrams by
base-change pasting. Their coherent finite construction therefore descends
on the smooth nerve; no convolution theorem of arbitrary length is used.
\end{proof}

Apply the lemma to the full framed presentations of each word in
\eqref{cmp:hecke-words}. Write
\[
 G=\operatorname{Res}_{D/T}\GL_r,\qquad g_D=\dim G=(\deg D)r^2,
\]
and use a superscript $\mathrm{fr}$ for a full framed presentation.
The smooth total derived enhancements and the total middle endpoint
retain every moving and auxiliary parameter. The common frame is
transported through an elementary modification by its isomorphism along
$D$. Consequently
\[
 U^{\mathrm{fr}}\to U,\quad V^{\mathrm{fr}}\to V,\quad
 M^{\mathrm{fr}}\to M,\quad
 \rho_W:W_\pm^{\mathrm{fr}}\to W_\pm
\]
are $G$-torsors of relative dimension $g_D$. The absolute product
$A^{\mathrm{fr}}=U^{\mathrm{fr}}\times_{\C}V^{\mathrm{fr}}$
has two independent frame and parameter copies. Pullback of the total
framed middle diagonal identifies both copies, as well as the middle
object. Its derived inverse image is $W_\pm^{\mathrm{fr}}$.
Thus, if $q=d_\chi+\dim T-1$, the lemma on this presentation has
\[
 n_{\mathrm{fr}}
 =\dim U^{\mathrm{fr}}+\dim V^{\mathrm{fr}}-\dim M^{\mathrm{fr}}
 =q+g_D.
\]
The unframed word $W_\pm=[W_\pm^{\mathrm{fr}}/G]$ has virtual
dimension $q$. No fixed-root fiber or arbitrary product over a parameter
base is being declared smooth.

Descend the complete class and path diagram before using a proper map
to the unframed carrier. On the $k$th level of the common frame nerve,
write $W_{\pm,k}=W_\pm^{\mathrm{fr}}\times_T G^{\times_T k}$ and
$\rho_k:W_{\pm,k}\to W_\pm$. Smooth purity gives
\[
 \rho_k^*\omega_{W_\pm}
 \simeq\omega_{W_{\pm,k}}\LL^{(k+1)g_D},
 \qquad
 \rho_k^\sharp:
 \operatorname{BM}_q(W_\pm)\longrightarrow
 \operatorname{BM}_{q+(k+1)g_D}(W_{\pm,k}).
\]
These maps are the components of smooth descent, with the indicated
degree and Tate shifts; pullback to one frame atlas is not being called
fully faithful. Construct the independent absolute deformation classes
and the binary paths on this full nerve. Its face comparisons are the
smooth-parameter comparisons of the lemma, together with the
equivalences of endpoint diagrams induced by the frame action.
Their composition cells are the same base-change pastings and
adjunction triangle cells. The degeneracy cells are obtained by
ordinary pullback of the unit and composition identities of this
diagram, without applying smooth purity to a nonsmooth unit section.
Thus it is the entire finite diagram, including the cotangent Thom
identifications and its specified paths, that is descended. The term
absolute class on the unframed word below denotes this descent of the
independently constructed absolute classes.

Now use the nil-invariant equivalence for $t_0W_\pm\to W_\pm$ and
the representable proper morphism $t_0W_\pm\to Z$ from the carrier
construction. Its framed base change is proper over
$\widetilde Z$; the frame torsor itself is not used as a proper map.
The pullback unit and proper counit therefore give the descended paths
$P_\pm$ from the actual raw convolution morphisms to these properly
pushed classes. There is no extra correspondence twist: on the initial
endpoint, smooth purity gives
$\rho_X^*\omega_X\simeq\omega_{X^{\mathrm{fr}}}\LL^{g_D}$, and
\[
 n_{\mathrm{fr}}-\dim X_{\mathrm{initial}}^{\mathrm{fr}}
 =(q+g_D)-(\dim X_{\mathrm{initial}}+g_D)
 =q-\dim X_{\mathrm{initial}}.
\]
The same cancellation holds for each one-step exponent in
\eqref{cmp:bm-map}.

The off-graph stable fiber--pushout equivalence preserves the complete
endpoint maps, the transported common frame, and every parameter.
On each level of the common frame nerve, apply the functorial normal
deformation to its absolute map $W_{\pm,k}\to\mathrm{pt}$.
It identifies the coordinate class, localization triangle, normal stack
and cotangent complex. Its inverse, unit, counit and triangle cells
therefore give the levelwise path between the two properly pushed
absolute classes. The preceding descent datum carries these paths to
a path $Q$ on $Z\setminus\mathfrak D$. This uses equivalences of
absolute deformation diagrams, without comparing the embeddings into
the two smooth absolute products. Restricting the descended paths
$P_\pm$ and concatenating gives
\[
 P_+\cdot Q\cdot P_-^{-1}
\]
from the first raw convolution morphism to the second on that open.
Translation in the mapping spectrum gives the specified nullhomotopy of
their difference. Thus the difference together with this nullhomotopy is
a point of
\[
 \operatorname{fib}\bigl(\operatorname{BM}_q(Z)
           \longrightarrow\operatorname{BM}_q(Z\setminus\mathfrak D)\bigr)
          \simeq\operatorname{BM}_q(\mathfrak D).
\]
The equivalence is the localization fiber sequence, and retains the
chosen path. Smooth purity on the graph identifies its underlying mapping
space with
\[
 \operatorname{Map}(\Q,R\Gamma(\mathfrak D,\Q)).
\]
There is no negative cohomology, so this particular space is discrete,
with components $H^0(\mathfrak D,\Q)$. No discreteness is asserted for
the Borel--Moore mapping spaces in which $P_\pm$ and $Q$ were formed.

On the dense source open where $\Theta(y)$ is regular
semisimple and every eigencomponent of $s(y)$ is nonzero,
removal first is impossible. Creation followed by removal has
one branch for each eigenline. On its $j$th chart the condition
is exactly
\begin{equation}\label{cmp:eigenline-equation}
 (y-x)s_j(y)=0.
\end{equation}
The second factor is a unit, so the branch is smooth of
dimension $q$. Its quasi-smooth virtual dimension is also
$q$; hence the obstruction space vanishes there, and its
fundamental class has complex multiplicity $+1$. Evaluation surjectivity
for the meromorphic bundles makes this open meet every
component of the smooth graph. The eigenline cover has degree
$r$, and its trace is $r$. On this source open, both words are
empty after removing the graph. The specified composition and
bicartesian homotopies consequently factor through the zero
Borel--Moore spectrum of the empty correspondence. Their
restriction is the canonical zero homotopy. The localization
lift on this open is therefore the proper pushforward of the
ordinary fundamental class of the eigenline cover, with scalar
$r$. We conclude
\begin{equation}\label{cmp:bm-relation}
 [W_+]-[W_-]=r[\mathfrak D]
       \quad\hbox{in }\pi_0\operatorname{BM}_q(Z),
\end{equation}
with the specified binary composition paths. The localization lift
is locally constant, so the dense calculation determines it.

\subsection{Lifting the class to the entire arrow}

Let $X\xleftarrow a Z\xrightarrow bY$ be such a carrier with
$b$ proper and $X,Y$ smooth. If $d=\dim X$, dualizing purity
and proper adjunction give
\begin{align}\label{cmp:bm-map}
 \operatorname{BM}_q(Z)
 &\simeq\operatorname{Map}(a^*\omega_X,
                     b^!\omega_Y\LL^{q-d})\nonumber\\
 &\simeq\operatorname{Map}(b_*a^*\omega_X,
                                  \omega_Y\LL^{q-d}).
\end{align}
Pushing a class properly inserts the pullback unit followed
by the proper counit. Thus \eqref{cmp:bm-map} represents the
original convolution maps and their binary paths.

Let $i_X:S_X\into X$ and $i_Y:S_Y\into Y$ be the residue-zero
inclusions, and put $\Gamma_X=i_{X,*}i_X^!$ and
$\Gamma_Y=i_{Y,*}i_Y^!$. Write $K_X,K_Y$ for the ambient dualizing
normalizations, absorbing the indicated Tate factors. Put
$A_0=b_*a^*\Gamma_XK_X$ and $A_1=b_*a^*K_X$.
By \eqref{cmp:carrier-identities}, $A_0$ is supported on $S_Y$.
The mapping spectrum of squares to
$\Gamma_YK_Y\to K_Y$ is
\begin{equation}\label{cmp:arrow-coreflector}
 \operatorname{Map}(A_0,\Gamma_YK_Y)
 \mathop{\times}\limits^h_{\operatorname{Map}(A_0,K_Y)}
 \operatorname{Map}(A_1,K_Y).
\end{equation}
The first map to the base is an equivalence, since $\Gamma_Y$
is the coreflector to supported objects. Consequently
\eqref{cmp:arrow-coreflector} projects equivalently to
$\operatorname{Map}(A_1,K_Y)$. Its inverse produces the
supported map and its square homotopy with contractible choice.
It is additive and preserves the binary composition paths.

Write $\phi_X,\phi_Y,\phi_Z$ for vanishing cycles of the common
function on the three spaces, and $a_0,b_0$ for the restrictions
of $a,b$ to its zero fibers.
Apply vanishing cycles to the entire square. Its source is
$\phi_X\Gamma_XK_X$. The critical
correspondence uses
\[
 b_{0,*}a_0^*\phi_XK_X\longrightarrow
 b_{0,*}\phi_Za^*K_X\xrightarrow{\sim}
 \phi_Yb_*a^*K_X\longrightarrow\phi_YK_Y.
\]
The first exchange is used only in its forward direction; only
the proper exchange along $b$ is inverted.

In the residue presentation, let $V$ be the smooth ambient,
$S=V|_{t_0\cP}$, $i:S\into V$, and $p:S\to t_0\cP$ the
dual-residue vector bundle. Use $\mathscr D_\chi=\omega_V\LL^\chi$.
The supported arrow is
\begin{equation}\label{cmp:ambient-counit}
 \phi_F(i_*i^!\mathscr D_\chi)\longrightarrow\phi_F\mathscr D_\chi.
\end{equation}
Both vertices are supported on $S$, because derivatives in the
dual residue variables are the residue equations. The source
identification uses
\[
 i^!\omega_V=\omega_S=p^*\omega_{t_0\cP}\LL^{-e},
 \qquad\phi_{p^*g}p^*\simeq p^*\phi_g,
 \qquad\id\simeq Rp_*p^*.
\]
If $d_0=B_r+2e$, its pushdown is
\begin{equation}\label{cmp:counit-source-normalization}
 Rp_*\phi_{p^*g}i^!\mathscr D_\chi
 =\phi_g\omega_{t_0\cP}\LL^{\chi-e}
 =\phi_g\Omega_{\cP}\LL^{\chi/2}\LL^{-d_0/2}.
\end{equation}
Its target is
$R\pi_{g,*}\Phi_{\Crit(\cP,g)}
 \LL^{\chi/2}\LL^{-d_0/2}$.
Thus \eqref{cmp:ambient-counit} is the local $\delta$ in
\eqref{cmp:delta}, with the same common factor at both
vertices. Closed base change identifies its supported
correspondence with the ordinary $\Omega_{\cP}$
correspondence after this vector-bundle pushdown.

Finally the nonproper exchange $e_h$ is the right mate of the
forward pullback exchange. If $h:X\to B$ and $h_0:X_0\to B_0$
are the maps before and after the zero fiber, then on $K$ the mate is
\[
 \phi_Bh_*K\longrightarrow h_{0,*}h_0^*\phi_Bh_*K
 \xrightarrow{\operatorname{Ex}_h}
 h_{0,*}\phi_Xh^*h_*K\longrightarrow h_{0,*}\phi_XK.
\]
The outer maps are the pullback unit and counit. Composition of
forward exchanges and the adjunction triangle identities determine
its composition homotopies. For the ordinary action of a
correspondence $u$, use those same homotopies in
\[
 T(u):h_{X,*}K_X\xrightarrow{\eta_a}
 (h_Xa)_*a^*K_X=h_{Y,*}b_*a^*K_X
                   \xrightarrow{u}h_{Y,*}K_Y,
\]
its mate identities give
\[
 e_{h_Xa}=(h_{X,*}e_a)(e_{h_X}a_*),\qquad
 e_a\phi_X(\eta_a)=a_*\operatorname{Ex}_a(\eta_a\phi_X).
\]
They identify the square for $e_h$ with the square already
obtained for the local $\delta$. The complete diagram has rows
\[
 \phi_{g_{\cA}}Rh_*\Omega\longrightarrow
 Rh_*\phi_g\Omega\longrightarrow R(h\pi_g)_*\Phi,
\]
and includes the two square homotopies. Composing the horizontal
arrows is an exact functor on enhanced diagram categories.
It takes \eqref{cmp:bm-relation} to a relation on precisely
$\Delta$, and then on its cofiber.

\subsection{Independence of the auxiliary presentation}

Enlarging the divisor adds an acyclic equation-variable block
$[W\xrightarrow d E]$. On a splitting torsor, a triangular
change of equations and its dual reduce the added potential
to $\langle d(c),\zeta\rangle$ with support $c=0$.
Differences between extensions $\beta_D$ belong to the
residue ideal: the principal-part expansion of
$\Tr\Theta^2$ expresses them as linear combinations of the
residue coordinates. Translating the corresponding dual
variables removes them.

For one hyperbolic pair write
$c=z_2+\mathrm i z_1$, $\zeta=z_2-\mathrm i z_1$.
Then $c\zeta=z_1^2+z_2^2$. Projection of the positive real
thimble to $\zeta$ preserves orientation, whereas projection
to $c$ reverses it. Thus the raw support-counit scalar for a
rank-$k$ block in the compact dimensional-reduction convention
is $(-1)^k$. Equivalently this is
$\binom{2k}{2}\equiv k\pmod2$ in the duality normalization
of \cite[Lemma 3.4]{Kinjo}. The grouped orientation form is
\[
 (-1)^{k(k-1)/2}(-\mathrm i/2)^k
 dc_1\cdots dc_k\,d\zeta_1\cdots d\zeta_k.
\]
For invertible $d$, the contraction root contains $\det d$;
its square is the Hessian determinant with this same parity.
Changes of bundle frame act inversely on the dual half, so
the total determinant is one. In our presentations
$e=mr(r+1)$ and every enlargement rank are even. Hence the
raw stabilization scalar is $+1$.

For clarity, these stabilizations act on whole diagrams.
Put $A=\mathcal End(E)L\oplus E$,
$\mathcal V_D=\pi_*A(D)$ and
$\mathcal R_D=\pi_*(A(D)/A)$.  For $D\subset D'$ the quotient
of $[\mathcal V_D\to\mathcal R_D]$ in
$[\mathcal V_{D'}\to\mathcal R_{D'}]$ is
\[
 [C_{DD'}\xrightarrow{\id}C_{DD'}],\qquad
 C_{DD'}=\pi_*(A(D')/A(D)).
\]
Near $D'$ all Hecke arrows are isomorphisms.  Their quotient
blocks are consequently this same identity complex.
The prescribed evaluation vanishing at
$\Gamma_x+\Gamma_y$ permits compatible polar lifts on the
finite Hecke diagram.  Indeed, for the upper word choose
polar field and section lifts on its common upper bundle
that vanish along $\Gamma_x+\Gamma_y$; they preserve, and
lie in, both lower lattices.  For the lower word choose
such lifts on its common lower bundle; they extend to both
upper lattices.  The same vanishing proves surjectivity
onto the new polar quotient, also when the thick divisor
is $2\Gamma_x$.  On a common affine torsor of such
lifts and splittings, every endpoint and correspondence is
stabilized by the same hyperbolic factor
$H_C=C\oplus C^\vee$, and each correspondence has the
identity correspondence on this factor.

Thom--Sebastiani, the support counit, and proper adjunction
therefore identify the stabilized enhanced diagram with the
original diagram tensored with the hyperbolic block counit.
This identifies the binary normal-deformation paths as well
as the vertices and squares.  After the common normalization,
the block counit is multiplication by $(-1)^{\rk C}=1$ on
the unit object.  Its mapping space is discrete, so this is
an identification of the block morphism used in that natural
diagram transformation.

The orientation contractions are multiplicative.  If $\nu_k$
is the displayed grouped rank-$k$ form, then moving the first
block's $d\zeta$'s past the second block's $dc$'s gives
\[
 \nu_k\wedge\nu_l=\nu_{k+l},\qquad
 \binom{k+l}{2}=\binom{k}{2}+\binom{l}{2}+kl.
\]
Together with $\det(d_1\oplus d_2)=\det(d_1)\det(d_2)$,
this is the contraction identity for successive enlargements.
The associativity and unit coherences of the same tensor
construction provide its higher cells.  Thus, for
$I\subset J\subset K$, the comparison
$u_{JK}u_{IJ}\simeq u_{IK}$ simultaneously carries the
$E$- and $F$-squares and their two binary paths.  Full
faithfulness on mapping spaces of the fixed intrinsic
endpoint diagrams descends these cells from the common
splitting torsor.  The frame action is handled by its smooth
action groupoid; its inverse-dual action preserves the same
orientation contraction.

To compare a previous one-point divisor to
the two-point family, use their sum, which need only avoid
the active mark of that one operator. Descend the one-step
comparison first, then compose on the whole $C\times C$.

Changing bounded bundle opens is handled by supported open
excision of \eqref{cmp:ambient-counit}. Both vertices are
supported on the complete residue-zero window. Restriction
to an open containing it is fully faithful on the objects and
their mapping spaces. On a Hecke diagram first restrict the
proper target, then take its full inverse image. If a further
source excision is needed, delete the proper image of its bad
closed inverse image; that image misses the target residue
support. This gives a common refinement preserving the proper
arm, fundamental class, coreflector square, and binary path.
The three directed presentations consequently define the same
intrinsic arrows and restriction squares.

\begin{proposition}\label{cmp:weyl-relation}
There are degree-zero creation and removal morphisms on the
arrows $\Sigma_\chi(c)$,
\[
 E_\chi^c:\Sigma_\chi(c-1)\longrightarrow\Sigma_{\chi+1}(c),
 \qquad
 F_\chi^c:\Sigma_{\chi+1}(c-1)\longrightarrow\Sigma_\chi(c),
\]
natural for the cutoff restrictions, with relation
\begin{equation}\label{cmp:weyl-buffer}
 F_\chi^c E_\chi^{c-1}
   -E_{\chi-1}^c F_{\chi-1}^{c-1}
      =r\rho_\chi(c-2,c).
\end{equation}
The same holds on $K_\chi(c)$ and on the normalized full
ordinary source, which allows the zero section:
\begin{equation}\label{cmp:ordinary-source}
 \mathcal A_\chi(c)=Rh_*
       \omega_{t_0\cP_{r,\chi}^{\mathrm{all}}(c)}
       \LL^{\chi+B_r/2}.
\end{equation}
\end{proposition}

\begin{proof}
At a fixed mark creation has target
$\Sigma_{\chi+1}\LL^{-1}$; removal already has degree zero.
Indeed the ambient dimensions in \eqref{cmp:ambient} and
\eqref{cmp:bm-map}, together with the common factor
$\LL^{-d_0/2}$ in
\eqref{cmp:counit-source-normalization}, give these twists.
The class relation on $C_x\times C_y$ is therefore
\[
 f_\chi^c(y)e_\chi^{c-1}(x)
 -e_{\chi-1}^c(x)f_{\chi-1}^{c-1}(y)
 =r\rho_\chi(c-2,c)\boxtimes\operatorname{cl}(\Delta_C).
\]
Fix $y$ and integrate the moving mark $x$ by the proper trace
of the whole curve
$R\Gamma(C,\Q)\to\LL$. It cancels $\LL^{-1}$ and sends
$\operatorname{cl}(y)$ to $1$. This gives
\eqref{cmp:weyl-buffer}. The graph term is the inclusion of
the level-zero endpoint into level two, so its action is the
restriction $\rho$. Naturality follows by proper target base change and
the preceding supported excision. The enhanced cofiber functor
gives the same relation on $K_\chi$.

For the ordinary source use the same smooth meromorphic
ambient with $s=0$ allowed. The regular-semisimple open used in
\eqref{cmp:eigenline-equation} is still dense in every
component. Apply the coreflector but not vanishing cycles.
Its pushed coefficient is
$\omega_{t_0\cP}\LL^{\chi-e}$, differing from
\eqref{cmp:ordinary-source} by the single common factor
$\LL^{-B_r/2-e}$. This cancels on every edge. The same trace
gives the ordinary-source relation, without requiring the
holomorphic pair stack itself to be smooth.
\end{proof}

\subsection{Finite-band vanishing}

\begin{lemma}\label{cmp:weyl-nilpotence}
Let $V=\bigoplus_{a\leq\chi\leq b}V_\chi$ in a
$\Q$-linear abelian category. If degree-zero morphisms $E,F$
raise and lower $\chi$ and satisfy $[F,E]=r\id$ for an integer
$r>0$, then $V=0$.
\end{lemma}

\begin{proof}
$E$ is nilpotent, and
$[F,E^m]=\sum_{j=0}^{m-1}E^j[F,E]E^{m-1-j}
=mrE^{m-1}$. Starting with $E^m=0$ and decreasing $m$ gives
$\id=0$.
\end{proof}

\begin{theorem}\label{cmp:comparison}
For every $r,\chi$ and $c\leq c_r$, the normalized comparison
cofiber
\[
 K_\chi(c)=\cofib\bigl(\Delta_\chi(c)\La^\chi\bigr)
\]
formed from \eqref{cmp:delta} belongs to $D_{\cI_r}$.
\end{theorem}

\begin{proof}
Fix a perverse degree $j$, and let
$q_r:\MMHM(\cA_r^L)\to\MMHM(\cA_r^L)/\cI_r$
denote the Serre-quotient functor on the perverse heart. Proposition~\ref{cmp:restrictions} makes every
cutoff restriction an isomorphism. Use its unique
inverse to transport the operators in
Proposition~\ref{cmp:weyl-relation} to
\[
 V_\chi=q_r\pH^jK_\chi(c_r).
\]
Restriction naturality makes their relation $[F,E]=r\id$.
Lemma~\ref{cmp:endpoints} leaves a finite characteristic band,
independent of $j$. Lemma~\ref{cmp:weyl-nilpotence} gives
$V_\chi=0$ for all $\chi$. All cutoffs follow by their
restrictions. Only the finite band and its adjacent values
were needed for the three directed bundle levels; iteration
of $E$ now occurs inside the quotient category.
\end{proof}

\begin{theorem}\label{cmp:source-support}
Every perverse constituent of the normalized split stable-pair
direct image belongs to $\cS_r$.
\end{theorem}

\begin{proof}
We prove by induction on $r$ the support assertion for every full
ordinary window $\mathcal A_\chi(c)$, $c\leq c_r$, and for its
complete chamber and wall coefficients with $t>-1/r$. The rank-zero
framed factor is the vacuum. The positive unframed factors have
allowed supports by Proposition~\ref{source:unframed-support}.
In the full-source Harder--Narasimhan restrictions, every smaller
framed-rank factor has allowed supports by this induction. For
$e<r$, the interval $t>-1/r$ is contained in $t>-1/e$; nested
cutoff restriction compares a lower-rank factor at cutoff $c$
with its own core. Finite spectral
addition sends the concatenated partition supports to the
corresponding $\Sigma_\nu$. The only one-factor rank-$r$
unframed term is exactly the independent positive input.
Thus source restrictions are isomorphisms in the quotient by
$\cS_r$. The lower empty endpoint and the source reflection
of Lemma~\ref{cmp:endpoints} leave the band
$[a_r,-a_r]$. Apply the ordinary-source relation of
Proposition~\ref{cmp:weyl-relation} and
Lemma~\ref{cmp:weyl-nilpotence} in each perverse degree. This proves
support for the full core source, and nested restriction gives it
for every $c\leq c_r$.

For $t>-1/r$, the slope-denominator argument of
Lemma~\ref{cmp:split-reflection} and the cyclic bound place the
complete chamber and wall stacks inside the core. Their restrictions
from the full window are successive closed-stratum costalk triangles
from the proper-receiver wall argument in the proof of
Proposition~\ref{cmp:restrictions}. Each closed term has either
a smaller positive framed rank, or the framed vacuum and a rank-$r$
unframed factor. The former is covered by the induction hypothesis;
the latter by Proposition~\ref{source:unframed-support}. Finite
addition and the Serre property place every closed term in
$D_{\cS_r}$. The triangles therefore give support for these chamber
and wall coefficients, completing the induction.
Dimensional reduction identifies the ordinary source
\eqref{cmp:ordinary-source} with the split physical coefficient.
Taking a sufficiently large positive chamber gives the stable-pair
assertion.
\end{proof}

\begin{corollary}\label{cmp:pt-difference}
Let $R_{0,r,\chi}$ and $R_{1,r,\chi}$ be the normalized
stable-pair direct images from $X_0$ and $X_1$. Then
\begin{equation}\label{cmp:bounded-pt-difference}
 [R_{1,r,\chi}]-[\phi_{g_{\cA}}R_{0,r,\chi}]
                         \in K_0(\cI_r).
\end{equation}
\end{corollary}

\begin{proof}
The available morphisms are the original window comparison
$\phi W_0\to W_1$ and the two restrictions
$\phi W_0\to\phi R_0$, $W_1\to R_1$.
Their cofibers lie in $D_{\cI_r}$ by
Theorem~\ref{cmp:comparison} and
Proposition~\ref{cmp:restrictions}. They form a zigzag of
isomorphisms in each perverse quotient. The stable-pair
endpoints are bounded proper direct images by
Proposition~\ref{fock:properness}. Taking their Grothendieck classes
and applying the Serre localization sequence gives
\eqref{cmp:bounded-pt-difference}.
\end{proof}

\section{The positive source identity}
\label{sec:source}

We first compute the split stable-pair coefficient on $X_0$.
Let $h_{0,r,\chi}:P_{r,\chi}(X_0)\to\cA_r^L$ be the positive
spectral map, and set
\begin{equation}\label{source:R-L}
 R^L_{r,\chi}=R(h_{0,r,\chi})_*
                  (\Phi_{P_{r,\chi}(X_0)}\otimes\La^\chi).
\end{equation}
Dimensional reduction and the ordinary-source argument of
Theorem~\ref{cmp:source-support} put every perverse cohomology object of
\eqref{source:R-L} in $\cS_r$.

Choose any Euler characteristic $\chi_*$ coprime to $r$. Write
$M_L(r,\chi_*)$ for the smooth stable positive Higgs moduli space,
and let $h_L:M_L(r,\chi_*)\to\cA_r^L$ be its Hitchin map. Put
\begin{equation}\label{source:positive-perverse}
 P_i^L=\pH^iR(h_L)_*\Q_{M_L(r,\chi_*)}[B_r+1].
\end{equation}
This Hodge module is independent of $\chi_*$ by
\cite[Theorem 0.4]{MSChi}.
Define
\begin{equation}\label{source:b-gamma}
 b_r=\frac{\ell r(r+1)}2-rh,\qquad
 \gamma_r=1+rh+\frac{\ell r(r-1)}2.
\end{equation}
Thus $\dim\cA_r^L=b_r$, $\gamma_r$ is the arithmetic genus of a
rank-$r$ spectral curve, and $b_r+\gamma_r=B_r+1$.
Let $x$ be the formal variable recording Euler characteristic.

\begin{theorem}\label{source:positive-formula}
The complexes $R^L_{r,\chi}$ are ordinary pure Hodge complexes of
weight zero. In the coefficientwise completed Grothendieck group of
mixed Hodge modules on the positive Hitchin bases,
\begin{equation}\label{source:positive-series}
 \begin{split}
 1+\sum_{r\geq1,\chi}R^rx^\chi[R^L_{r,\chi}]
 =\Exp_{\operatorname{add}}\!\left(
  \sum_{r\geq1}R^r\sum_i\sum_{u,v\geq0}
  x^{i+1+u+v}
  [P_i^L[-i-1-2v]\otimes\TT^{v-B_r/2}]
 \right).
 \end{split}
\end{equation}
Only $u,v$ are constrained to be nonnegative; $i$ runs through the
finite perverse range in \eqref{source:positive-perverse}.
The exponential includes the derived symmetric-group actions.
\end{theorem}

\subsection{The unframed input and its hypotheses}

We begin with the unframed support statement used in
Section~\ref{sec:comparison}.

\begin{proposition}\label{source:unframed-support}
For any fixed Euler slope, every individual perverse direct-image
coefficient of the split semistable unframed moduli stack has strict
supports among the spectral-addition images $\Sigma_\nu$.
The rank-$r$ primitive is the positive coarse intersection complex,
whose proper Hitchin direct image is independent of the Euler
characteristic as an object of $D^b\MHM(\cA_r^L)$.
\end{proposition}

\begin{proof}
Fix an Euler slope $\mu$ and let
\[
 \mathfrak N_\mu=\{0\}\sqcup
   \coprod_{r>0,\,\chi/r=\mu}
             \mathfrak M_L^{\ss}(r,\chi).
\]
We apply the smooth linear-stack integrality theorem
\cite[Theorem 10.2.7]{BDIKP} to this stack and verify its hypotheses.

The objects are compactly supported pure sheaves on
$S=\Tot_C(L)$, or equivalently $L$-Higgs bundles on $C$.
Semistable objects of slope $\mu$ form an abelian category. For
example, if the image of a morphism between two such objects were
not saturated, saturation would strictly raise its slope, while the
quotient inequality for the source gives slope at least $\mu$.
This contradicts semistability of the target. Kernels, images,
cokernels, and extensions therefore remain in the same category.
Direct sum and the scalar action are its coherent operations.

For two objects $E,F$ in this category, the deformation complex is
\[
 R\Gamma\bigl(C,[\mathcal Hom(E,F)
       \longrightarrow\mathcal Hom(E,F)\otimes L]\bigr).
\]
Riemann--Roch and surface duality give
\begin{equation}\label{source:euler-ext}
 \chi_S(E,F)=-\ell\rk(E)\rk(F),\qquad
 \Ext_S^2(E,F)=\Hom_S(F,E\otimes A)^\vee=0.
\end{equation}
The second equality uses $\deg A<0$ and semistability at the same
slope. Hence $\mathfrak N_\mu$ is smooth and its numerical Euler
pairing is symmetric.

We also check the stronger pointwise orthogonality condition.
At a closed polystable point write
$E=\bigoplus_j S_j\otimes V_j$, where the $S_j$ are pairwise
nonisomorphic stable objects of ranks $r_j$. Then
\[
 \dim\Ext_S^1(S_i,S_j)=\delta_{ij}+\ell r_ir_j.
\]
The stabilizer is $\prod_j\GL(V_j)$. The opposite summands
$\Hom(V_i,V_j)\otimes\Ext^1(S_i,S_j)$ and
$\Hom(V_j,V_i)\otimes\Ext^1(S_j,S_i)$ have equal multiplicity
and admit an invariant symmetric cross-pairing, using the trace
pairing on the two Hom spaces. For $i=j$, use trace on
$\operatorname{End}(V_i)$ and any nondegenerate symmetric form on
the multiplicity space. The gauge summands are orthogonal by the
same trace pairing. Thus the stabilizer representation is
pointwise almost orthogonal in the sense of \cite{BDIKP}.

The semistable spectral Quot construction supplies a good moduli
space $p:\mathfrak N_\mu\to M_\mu$, with affine diagonal.
At fixed $(r,\chi)$ the stack is of finite type: consecutive
ordinary Harder--Narasimhan slopes of a semistable $L$-Higgs bundle
differ by at most $\ell$, which bounds the underlying bundles.
Direct sum is quasi-compact. Indeed a decomposition over a fixed
family is a tuple of complementary idempotents in its relative
endomorphism space; the idempotent equations are closed, and at a
fixed target rank there are only finitely many numerical
decompositions. For each fixed finite character-support face, the
graded-object stack is a finite product of these eigensheaf stacks.
Its total-object morphism is therefore quasi-compact. This is the
facewise finiteness condition of \cite[\S 2.3.7]{BDIKP}.
The perfect cotangent complex has finitely many weights on each
such face. The theorem is locally finite in the numerical
components. We keep the union over all ranks when applying it, so
that the stack remains closed under direct sum.

The torus Chern parameters can be chosen on the stack itself.
For $p_0\in C$, the line $\det(E|_{p_0})$ has scalar weight $r$;
its rational Chern class divided by $r$ restricts to the generator
of $H^2(B\Gm,\Q)$. For the induction formula
\eqref{source:cohi}, take $k\geq1$ nonzero numerical components
$\eta_1,\ldots,\eta_k$ and use the face
$\alpha(\eta_1,\ldots,\eta_k)$ of \cite[\S2.4.2]{BDIKP}:
its grading space is $\Q^k$ and its nonzero support is exactly
the coordinate characters $e_1,\ldots,e_k$. Equivalently, the
$i$th factor of $\Gm^k$ scales only the $i$th eigensheaf.
The normalized determinant classes therefore restrict to the
standard basis of $H^2(B\Gm^k,\Q)$. Every positive-dimensional
special face has this form after identifying its character
basis, by \cite[\S2.4.4 and \S10.2.6]{BDIKP}. Finite
automorphisms of the face permute the factors and their
parameters. The empty tuple contributes the unit and uses no
torus parameters.

By \cite[Proposition 2.9]{MSChi}, the rank-$r$ stack is smooth
irreducible of dimension $B_r$ and its coarse space is irreducible
of dimension $B_r+1$, for every $\chi$. On the dense smooth
spectral locus, the stack is the relative Picard stack and has
exactly the scalar stabilizer. Scalar rigidification is generically
an isomorphism onto the coarse moduli space. The BPS identification
in \cite[Corollary 7.2.4 and Theorem 10.2.7]{BDIKP} consequently
identifies the primitive with the coarse intersection complex,
also when $(r,\chi)$ is not coprime.

Let $\eta=(r,\chi)$ run through the nonzero numerical components
with $\chi/r=\mu$, let $M_\eta$ be their coarse moduli spaces,
and let $\Sym_{\oplus}$ denote the symmetric-power operation
formed using direct sum. With
$\IC^{\vir}_Y=\IC_Y\otimes\Th^{-\dim Y}$,
the theorem gives the cohomological induction isomorphism
\begin{equation}\label{source:cohi}
 \Sym_{\oplus}\!\left(
   \bigoplus_{\eta\neq0}\IC^{\vir}_{M_\eta}
         \otimes H^*(B\Gm)_{\vir}\right)
       \xrightarrow{\sim} Rp_*\IC^{\vir}_{\mathfrak N_\mu},
 \quad
 H^*(B\Gm)_{\vir}
       =\La\otimes\bigoplus_{v\geq0}\TT^v[-2v].
\end{equation}
It is formed from the lowest-perverse primitive inclusion, the
specified Chern parameters, and the smooth Hall induction maps.
It supplies object-level support. The
primitive normalized by scalar rigidification differs from the
unnormalized first perverse coefficient by its half-Tate factor.

In the split physical threefold the unframed critical stack is
$T^*[-1]\mathfrak N_\mu$. Negativity in
\eqref{source:euler-ext} makes the ordinary transverse field zero;
the derived statement follows from the physical model in
Section~\ref{sec:physical}. Its half/dual-half triangle identifies
the fixed orientation with the cotangent orientation. Numerical
symmetry and \cite[Lemma 10.2.9]{BDIKP} make this orientation
commutative. Dimensional reduction gives
\[
 \pi_*\Phi_{T^*[-1]\mathfrak N_\mu}
   =\omega_{\mathfrak N_\mu}\otimes\LL^{B_r/2}
   =\IC^{\vir}_{\mathfrak N_\mu}.
\]
Since $\mathfrak N_\mu$ is smooth, this is the zero-function
critical chart. The critical and smooth induction maps agree by
\cite[\S\S 6.2.3 and 8.1.7]{BDIKP}.

The coarse Hitchin maps are proper. Spectral addition is finite,
as proved below, and coarse direct sum is finite as well: its
composite with the Hitchin map is proper, while a polystable
object has only finitely many allocations of its Jordan--H\"older
multiplicities among a fixed list of summands. Properness and
quasi-finiteness give finiteness. Finally
\cite[Theorem 0.4]{MSChi} identifies the positive coarse Hitchin
direct image of $\IC$ with the full-support intermediate
extensions of the exterior-power spectral variations,
independently of $\chi$, in $D^b\MHM$.
Applying the proper Hitchin pushforward to \eqref{source:cohi}
therefore gives precisely the supports $\Sigma_\nu$.
At each fixed perverse degree only finitely many degrees of the
torus factors contribute. The single rank-$r$ unframed
coefficient belongs to $\cS_r$.
\end{proof}

\subsection{Finite spectral addition and reduced spectral curves}

\begin{lemma}\label{source:finite-addition}
For every rank partition $\nu=(r_1,\ldots,r_s)$ of $r$, spectral
addition $\prod_j\cA_{r_j}^L\to\cA_r^L$ is finite. Its image
$\Sigma_\nu$ is irreducible and has a dense locus of reduced
nodal curves with smooth irreducible components of the specified
ranks. The number of cross-component nodes and the codimension
of this image are both
\begin{equation}\label{source:cross-nodes}
 e_\nu=\ell\sum_{i<j}r_ir_j.
\end{equation}
\end{lemma}

\begin{proof}
Give a coefficient of degree $j$ weight $j$. Spectral addition is
equivariant for these positive gradings. Its fiber over the origin
is supported at the origin: over $\C(C)$ a product of monic
polynomials equal to $t^r$ has every factor a power of $t$.
Let $R$ be the positively graded source coordinate ring and
$f_1,\ldots,f_m$ the pullbacks of target coordinates. The quotient
$R/(f_1,\ldots,f_m)$ is finite-dimensional. Choose homogeneous
lifts of a basis. Induction on degree, subtracting a linear
combination of these lifts and then writing the remainder in
$\sum_j f_jR$, proves that the lifts generate $R$ as a module
over $\C[f_1,\ldots,f_m]$. This proves finiteness with the full
scheme structure of the fiber retained.

For the chosen finite rank range and sufficiently positive $L$,
the monic coefficient systems generate the first jets needed to
choose smooth spectral curves, pairwise transverse intersections,
and no triple intersections. These conditions are open and
nonempty by the corresponding incidence conditions in the
coefficient spaces. A smooth spectral curve is connected: its
structure algebra has the filtration with graded terms
$\OO_C,L^{-1},\ldots,L^{-(r_j-1)}$, so its global functions are
$\C$. It is therefore irreducible. Distinct generic factors
produce a reduced nodal union. Two factors of ranks $r_i,r_j$
intersect in $\ell r_ir_j$ points. The source of addition is
irreducible; its generic fiber only orders equal-rank factors.
Using \eqref{source:b-gamma} gives
$b_r-\sum_jb_{r_j}=e_\nu$ and proves the assertions.
\end{proof}

Let $U_r^{\red}\subset\cA_r^L$ be the reduced spectral open.

\begin{lemma}\label{source:restriction-injection}
Restriction to $U_r^{\red}$ is injective on $K_0(\cS_r)$.
Finite spectral addition of external intersection complexes,
followed by rational finite-group projectors, has no strict
supports other than the corresponding image supports.
\end{lemma}

\begin{proof}
A finite morphism is small onto the image of any irreducible
support. The pushforward of an intersection complex is the
intermediate extension of its generically finite pushforward
local system; no constituent is supported only on a smaller
boundary. External products and finite projectors preserve this
assertion, by taking simple perverse constituents.
By Lemma~\ref{source:finite-addition}, every support allowed in
$\cS_r$ meets $U_r^{\red}$. A simple object restricts to a
nonzero simple object and is recovered by Hodge intermediate
extension. Distinct simple objects therefore have distinct
restrictions. Finite-length Grothendieck groups are free on
their simple classes, which proves injectivity.
\end{proof}

\begin{lemma}\label{source:hilbert-reduction}
On $U_r^{\red}$ the split stable-pair problem is the relative
Hilbert scheme of length
\begin{equation}\label{source:hilbert-length}
 m=\chi+\gamma_r-1.
\end{equation}
For $m<0$, the stable-pair locus and the relative Hilbert scheme
are empty, and $R^L_{r,\chi}|_{U_r^{\red}}=0$.
For $m\geq0$, write
$H_{r,m}=\Hilb^m(\mathcal D_r/U_r^{\red})$ and
$h_m:H_{r,m}\to U_r^{\red}$ for the relative Hilbert scheme
of the universal spectral curve and its structure map.
Then $H_{r,m}$ is smooth of dimension $b_r+m=B_r+\chi$,
and the normalized coefficient on $H_{r,m}$ is
$\Q_{H_{r,m}}[B_r]\otimes\TT^{-B_r/2}$.
Consequently
\[
 R^L_{r,\chi}|_{U_r^{\red}}
  \simeq R(h_m)_*
       \bigl(\Q_{H_{r,m}}[B_r]\otimes\TT^{-B_r/2}\bigr).
\]
\end{lemma}

\begin{proof}
For a reduced spectral curve $D$, a physical stable-pair sheaf is
a rank-one torsion-free $D$-module $F$ with a transverse
$A$-valued endomorphism. If $\nu:\widetilde D\to D$ is the
normalization, then
$\mathcal End_D(F)\into\nu_*\OO_{\widetilde D}$.
Every normalization component is finite of positive degree over
$C$. Since $\deg A<0$, one obtains
$\Hom_D(F,F\otimes A)=0$.
This also holds over an arbitrary ordinary base $T$. Let $G$ be
the spectral sheaf on $S_T=\Tot_{C\times T}(L)$, with locally free
curve pushdown $E$. Write $p_T:S_T\to C\times T$ and
$\pi_T:C\times T\to T$. The monic resolution
\[
 [p_T^*(E\otimes L^{-1})\xrightarrow{y-\Theta}p_T^*E]
       \longrightarrow G
\]
computes derived Hom on the smooth relative surface. It identifies
the proper relative complex with
\begin{equation}\label{source:surface-hom}
 R(\pi_Tp_T)_*R\mathcal Hom_{S_T}(G,G\otimes p_T^*A)
 \simeq R\pi_{T,*}
  [\mathcal End(E)\otimes A
       \xrightarrow{[\Theta,-]}
       \mathcal End(E)\otimes A\otimes L].
\end{equation}
The two terms on the right have degrees $0,1$. Since they are
vector bundles on the proper smooth relative curve, this is a
perfect complex of Tor-amplitude in $[0,2]$, compatible with
derived base change. Its degree-zero cohomology on every
geometric fiber is the Hom group just shown to vanish. The
fiberwise Tor-amplitude criterion therefore improves the interval
to $[1,2]$. Pullback to any ordinary base preserves this interval,
so the transverse field is uniquely zero in families. Surface duality for the Gorenstein spectral
curve identifies the remaining stable pair with a length-$m$
subscheme, giving \eqref{source:hilbert-length}.

The smoothness criterion follows from conductor transversality.
Write $p:S\to C$ for the projection. Let $\mathfrak c_D$ be the
conductor and $\mathcal N$ the normal line of $D$ in $S$.
Finite duality and adjunction give
\[
 \mathfrak c_D\otimes\mathcal N
  =\nu_*(\omega_{\widetilde D}\otimes\nu^*K_S^{-1}),
 \qquad
 H^1(D,\mathfrak c_D\otimes\mathcal N)^\vee
       =H^0(\widetilde D,\nu^*K_S)=0.
\]
Here $K_S=p^*A$ is negative on each component.
The monic equation gives
$\mathcal N=p^*L^r|_D$ and
$H^0(D,\mathcal N)=\bigoplus_{j=1}^rH^0(C,L^j)$.
Thus the Hitchin tangent directions surject onto the
conductor quotient. If $K$ is the local Kodaira--Spencer image
and $V_\delta$ is the image of the conductor, then
$K+V_\delta=\bigoplus_pT^1(D,p)$.

We spell out the required all-length implication over the smooth
base $U_r^{\red}$. Fix a finite subscheme $Z\subset D$. At a
singular point of its support, set $R=\C[[x,y]]/(f)$ and
$M=\Hom_R(I_Z,R)$. This is a torsion-free module of rank one
on every branch; no simplicity or stability condition is imposed.
At singular points outside the support, use the free module $M=R$.
By \cite[Proposition A.3, Proposition C.1 and Corollary C.3]{FGS},
$\operatorname{Def}(R,M)$ is smooth and its tangent image $W(M)$ in $T^1(R)$
contains the conductor image. These statements follow by lifting
a square presentation matrix with determinant $f$: its cofactors
generate $\operatorname{Fitt}_1(M)$, which contains the conductor.

Given a small Artin extension with kernel $J$, first choose one
lift of the base point and arbitrary lifts of all the local
module pairs. The differences of the resulting curve lifts form
one element of $\bigoplus_pT^1(D,p)\otimes J$. The equality
$K+\bigoplus_pW(M_p)=\bigoplus_pT^1(D,p)$ lets us adjust the
single base lift and the local matrices simultaneously so that
all modules live on that same curve lift; Jacobian terms are
absorbed by coordinate changes and units.

The canonical section of each local module then lifts as a
module element. The duality used here is relative to the Artin
base: a flat lift of a rank-one torsion-free module has a square
presentation with determinant $f$ up to a unit. Its matrix
factorization and the transposed factorization show that its
dual is flat and commutes with base change, while the original
module is its double dual.
A lifted section with injective central fiber has finite flat
cokernel. Dualizing it therefore gives an ideal with finite flat
quotient of the original length; the quotient is the relative
$\operatorname{Ext}^1$ dual of that cokernel. This does not require
the Artin base itself to be Gorenstein.

At smooth support points the finite subschemes lift over the
already chosen base lift. Finite-support decomposition is
preserved over Artin bases, and the resulting local ideals glue
uniquely to the trivial ideal off their support. Thus every
Hilbert point lifts across every small Artin extension. This
proves smoothness of the total relative Hilbert scheme at every
point for each finite length, including reducible or disconnected
fibers. No common choice of a generic plane for all ideals, or
compactified Jacobian containing all the modules, is needed.
At a nodal curve the conductor quotient gives independent
node-smoothing parameters. Every length-$m$ subscheme of a reduced locally planar
fiber deforms within that fiber to $m$ distinct smooth points
\cite[Proposition~1.4]{BGS}. The assertion is local at the finite
support, so products of disjoint planar neighborhoods cover
reducible or disconnected fibers as well. Near the distinct
smooth points the relative Hilbert scheme is smooth of relative
dimension $m$. Since its total space is smooth, its dimension is
therefore $b_r+m=B_r+\chi$ at every point; for $m=0$ this is
immediate.

This dimension equals the virtual dimension of the
quasismooth surface-pair model, so its restriction here is the
smooth model. The split physical critical model is its oriented
shifted cotangent. Dimensional reduction gives
$\Q[B_r+\chi]\TT^{-(B_r+\chi)/2}$; multiplication by
$\La^\chi$ leaves $\Q[B_r]\TT^{-B_r/2}$, as asserted.
\end{proof}

\subsection{The Hodge calculation at a nodal stratum}

We give the local calculation retaining the Hodge variation and
the finite permutation action. Let $S_\nu$ be a smooth dense
nodal stratum in $\Sigma_\nu$. Labeling its components, nodes,
and branches gives a finite \'etale cover, and every construction
retains the deck action. Let $G$ be the dual graph, $J$ its edge set, and
$V$ the weight-one variation of the smooth normalization
family. For a graph $H$ set
\[
 A_H=H^1(H,\Q)\oplus H_1(H,\Q)\otimes\TT,
 \qquad
 B_H=H^0(H,\Q)\oplus H_0(H,\Q)\otimes\TT.
\]
The graph spaces include their permutation and branch-reversal
actions. For a subset $I\subset J$, let $E_I$ be its signed
oriented-edge representation and $P_I$ its unoriented
permutation representation. Put
\begin{equation}\label{source:edge-character}
 \epsilon_I=\det(E_I)^\vee\otimes\det(P_I).
\end{equation}
When $I$ is not deck-invariant, a sum over its orbit means the
induced object from its stabilizer. Write
$\wedge_{-y}W=\sum_j(-y)^j[\wedge^jW]$.

\begin{lemma}\label{source:cks-image}
Let $H_{\mathrm{sm}}=R^1\pi_{\mathrm{sm},*}\Q$ be the
weight-one variation of the smooth spectral family
$\pi_{\mathrm{sm}}$. After the finite labeling cover, specialize
to the normal bundle of the nodal stratum and pull back to the
product of the frame torsors of the node-smoothing lines.
Let $H_{\lim}$ denote the resulting limiting mixed variation on
this torsor. The weight-graded objects below have their canonical
descent to $S_\nu$, with the labeling action retained. In particular,
\begin{equation}\label{source:limiting-hodge}
 \Gr^WH_{\lim}=H^1(G,\Q)\oplus V
                        \oplus H_1(G,\Q)\otimes\TT.
\end{equation}
For $I\subset J$ and $p=|I|$, view the product of monodromy
logarithms $N_I$ as a map into the $\TT^p$-twisted target.
Its image on $\wedge^jH_{\lim}$ is zero unless deleting $I$
preserves the connected components of $G$. In the latter case
its weight-graded image is
\begin{equation}\label{source:cks-image-formula}
 \det(E_I)^\vee\otimes\TT^p\otimes
       \wedge^{j-p}(V\oplus A_{G\setminus I}).
\end{equation}
Consequently, if $\IC_0$ denotes intermediate extension
normalized to agree with the unshifted variation on the smooth
locus, then
\begin{equation}\label{source:cks-series}
 \sum_j(-y)^j[\IC_0(\wedge^jH_{\mathrm{sm}})|_{S_\nu}]
   =\wedge_{-y}V\,K_G(y),
 \quad
 K_G(y)=\sum_{\substack{I\subset J\\
             \pi_0(G\setminus I)=\pi_0(G)}}
       (y\TT)^{|I|}\epsilon_I\wedge_{-y}A_{G\setminus I}.
\end{equation}
These are identities of Hodge classes with their deck actions.
\end{lemma}

\begin{proof}
Normalization and nearby cycles give
\eqref{source:limiting-hodge} as a weight-graded statement.
For an oriented edge $e$, write $a_e\in H^1(G)$ for its coedge.
On the graded exterior algebra, $N_e$ is wedge multiplication
by $a_e$ followed by contraction against the corresponding
functional on $H_1(G)$, with its target Tate twist. The
contractions vanish on $H^1(G)$ and on $V$. Hence
\[
 N_I=(-1)^{p(p-1)/2}
       (\bigwedge_{e\in I}a_e)\wedge
                \iota_{\wedge_{e\in I}a_e}.
\]
Dependent coedges make this operator zero. The graph
chain sequence identifies independence with
$\pi_0(G\setminus I)=\pi_0(G)$. For independent coedges,
extend them to a basis and use a dual basis of cycles. The
image contains all selected coedges and no selected dual
cycle; the remaining exterior factor is
$V\oplus A_{G\setminus I}$. This description is canonical:
changing a lift from the quotient by the selected coedges
changes it by a term killed by wedging all those coedges.
The selected wedge supplies $\det(E_I)^\vee$ and the target
supplies $\TT^p$. Strictness of monodromy for the weight and
Hodge filtrations identifies the associated graded of its
image with this image on the associated graded. This proves
\eqref{source:cks-image-formula} without splitting the limiting
mixed variation.

The normal-crossing Hodge hypercube has in cochain degree $p$
the sum of these images tensored by $\det(P_I)$. This second
determinant records the ordering of smoothing coordinates.
It cancels the permutation sign in $\det(E_I)^\vee$, while
retaining branch reversal. Setting $j=k+p$, the exterior and
cochain signs give $(-y)^{k+p}(-1)^p=y^p(-y)^k$.
This proves \eqref{source:cks-series} on a product chart.

To justify the relative Hodge statement when smoothing lines
are nontrivial, remove $\overline{S_\nu}\setminus S_\nu$ from
an ambient neighborhood and work on affine opens there.
The smooth stratum is then closed in a smooth ambient base,
so its normal cone is its normal bundle. Specialize to this bundle.
The specialization functor and its zero-section comparison
are in the Hodge category \cite[\S\S 2.30--2.31]{SaitoMHM}.
After labeling, pull back to the product of the frame torsors
of the smoothing lines. The normal bundle is then a literal
product with $\A^{|J|}$. In normal-crossing local coordinates,
the deformation is the simultaneous rescaling $t_e=s\xi_e$.
The underlying specialized perverse sheaf is the intermediate
extension of the limiting local system on the normal torus.
Its Hodge-module restriction there is the limiting variation;
exactness and faithfulness of rational realization exclude
boundary subobjects and quotients, so the Hodge specialization
is the same intermediate extension. The normal-crossing description
\cite[Theorems 4.3, 4.5 and Proposition 4.8]{Wildeshaus}
retains $F,W,N,\mathrm{can},\mathrm{Var}$ and the
coordinate-order compatibility. On an overlap
$t'_e=u_et_{\sigma(e)}$, the logarithmic-frame comparisons
are exponentials of $N_e$, interpreted on local logarithmic
covers; they transport the Hodge filtration. Each $N_e$ lowers
the untwisted weight filtration by two. On the weight graded,
the comparison is therefore independent of the units and of
the choices of logarithms, apart from the recorded graph
permutation and the transition of $V$. The maps
$N_I:\wedge^jH_{\lim}\to\wedge^jH_{\lim}(-|I|)$
are morphisms of mixed variations and are strict for $F$ and
$W$, so their graded images have the same descent. These
images and the coordinate-order determinants give the stated
equivariant descent data. Additivity for the weight filtrations
and the normal-crossing hypercube computes the Grothendieck
class of $\IC_0(\wedge^jH_{\mathrm{sm}})|_{S_\nu}$ from
these descended graded terms.
\end{proof}

\begin{lemma}\label{source:hilbert-node}
Let $\pi_m$ be the relative length-$m$ Hilbert scheme
over $S_\nu$ and set
$\mathcal Z_G(y)=\sum_{m\geq0}y^m[R(\pi_m)_*\Q]$.
Then
\begin{equation}\label{source:graph-hilbert}
 \mathcal Z_G(y)=\wedge_{-y}V
       \sum_{I\subset J}(y\TT)^{|I|}\epsilon_I
          \frac{\wedge_{-y}A_{G\setminus I}}
               {\wedge_{-y}B_{G\setminus I}}.
\end{equation}
Equivalently, if $\tau$ runs over partitions of the graph
vertices obtained as connected components after deleting
edges, and $J_\tau$ is the set of edges between its blocks,
then
\begin{equation}\label{source:graph-grouped}
 \mathcal Z_G(y)=\wedge_{-y}V
     \sum_\tau(y\TT)^{|J_\tau|}\epsilon_{J_\tau}
       \frac{K_{G\setminus J_\tau}(y)}
            {\wedge_{-y}B_{G\setminus J_\tau}}.
\end{equation}
\end{lemma}

\begin{proof}
The punctual Hilbert scheme of length $m\geq2$ at a node is
a chain of $m-1$ projective lines. To see the components,
write the completed node ring as $\C[[x_0,y_0]]/(x_0y_0)$.
For $1\leq i\leq m-1$ the ideals
\[
 (u x_0^{m-i}+v y_0^i,\ x_0^{m-i+1},\ y_0^{i+1}),
                  \qquad [u:v]\in\mathbf P^1,
\]
give one component. The endpoint monomial ideals identify
successive components. Conversely the lowest pure powers
of $x_0,y_0$ in a colength-$m$ ideal leave at most one
relation between the two branches, which gives exactly
these ideals and their endpoints. Its $H^0$ is constant and
its $H^2$ is $\TT$ times the permutation representation on
those lines. Branch reversal reverses the chain; its action
on the top class of a fixed middle component is $+1$.
For the branch character $\epsilon$, with $\epsilon^2=1$,
the resulting series is
\[
 P(y)=\frac1{1-y}+\frac{\TT y^2}{1-y^2}
      +\frac{\TT(1+\epsilon)y^3(1+y)}{(1-y^2)^2}.
\]
Multiplication gives the identity
\begin{equation}\label{source:punctual-ratio}
 P(y)(1-y)(1-\epsilon y)=1-\epsilon y+\TT y^2.
\end{equation}
It remains valid in families: the components may be projective
line bundles, but their relative $H^0,H^2$ and the intersection
sections give the same variations. For an orbit of $d$ nodes
under a deck transformation, with accumulated branch sign
$\epsilon$, the corresponding elementary equality is
\begin{equation}\label{source:node-orbit}
 (1-\epsilon y^d)(1-\epsilon\TT^dy^d)
       +\epsilon\TT^dy^d
          =1-\epsilon y^d+\TT^dy^{2d}.
\end{equation}
This is a polynomial identity using only $\epsilon^2=1$.

Stratify the Hilbert scheme by the lengths at its nodes and
the lengths on its smooth complement. Evaluate this stratification
with compact-support pushforward; properness of the total Hilbert
map then identifies it with the required direct image. Write $W=\Q^{V(G)}$
for the vertex permutation variation. The normalization
Macdonald series is
$\wedge_{-y}V/\wedge_{-y}(W\oplus W\TT)$.
Removing the two preimages of a node multiplies this by
$(1-y)(1-\epsilon y)$, and its punctual Hilbert factor is
$P(y)$. Hence each node contributes the numerator in
\eqref{source:punctual-ratio}. Expand that numerator as
$(1-\epsilon y)(1-\epsilon\TT y)+\epsilon\TT y$.
For a graph $H$ on the same vertex set, its chain sequence
and the dual sequence give
\[
 0\longrightarrow H_1(H)\longrightarrow E_H
   \longrightarrow W\longrightarrow H_0(H)\longrightarrow0,
 \qquad
 [A_H]-[B_H]=[E_H\oplus E_H\TT]-[W\oplus W\TT].
\]
The edge representation is orthogonally self-dual, so this
identity includes the dual cochain sequence as written.
Expanding over the selected node set $I$ now yields
\eqref{source:graph-hilbert}. Formula
\eqref{source:node-orbit} checks the expansion on every
node orbit with every finite deck action. Characters detect
only the finite graph representations here; the common
factor $\wedge_{-y}V$ remains the Hodge variation.
To group the terms, write
uniquely $I=J_\tau\sqcup I'$, where $\tau=\pi_0(G\setminus I)$
and $I'$ does not change the components of
$G\setminus J_\tau$. Substitution of
\eqref{source:cks-series} yields \eqref{source:graph-grouped}.
This argument includes loops, multiple edges, and disconnected
normalizations.
\end{proof}

\subsection{Purity and reconstruction of the source}

\begin{proof}[Proof of Theorem~\ref{source:positive-formula}]
On $U_r^{\red}$, Lemma~\ref{source:hilbert-reduction} gives
a proper direct image of a smooth constant complex of weight
zero. It is therefore pure. The weight pieces of the global
perverse coefficients still belong to $\cS_r$. Any piece
with the wrong weight restricts to zero on $U_r^{\red}$,
hence is zero by Lemma~\ref{source:restriction-injection}.
The same argument using simple intermediate extensions shows
that these pure coefficients are ordinary Hodge modules.
Thus $R^L_{r,\chi}$ is globally ordinary and pure of weight
zero.

We now recover the perverse pieces on the reduced open.
Before the normalization of
Lemma~\ref{source:hilbert-reduction}, the length-$m$ Hilbert
direct image of $\Q[b_r+m]$ has perverse-degree-$i$ piece
pure of weight $b_r+m+i$. On a strict support of codimension
$e$, its generic variation has weight and unshifted degree
\begin{equation}\label{source:weight-separation}
       \wt=m+i+e,\qquad \text{shift }[-m-e-i].
\end{equation}
Descend through the finite collection of supports by
dimension. On a dense nodal stratum of a remaining support,
the larger-support pieces have already been identified.
Their restrictions are given by
Lemma~\ref{source:cks-image}. Subtract them in
\eqref{source:graph-grouped}. The remainder is the
normalization Hilbert term of length $m-e$, with factor
$\TT^e\epsilon_J[-2e]$. Its cohomological degree
$k=m-e+i$ has weight $k+2e=m+i+e$ and total shift
$[-k-2e]=[-m-e-i]$, exactly as in
\eqref{source:weight-separation}. Distinct $i$ have distinct
weights. Equality of the full variation classes consequently
gives equality in each perverse degree, including its sign.
Polarizable pure variations are semisimple; therefore their
classes determine their isomorphism types. Hodge intermediate
extension recovers the corresponding perverse summands.

On a smooth connected spectral curve the Macdonald summand
of exterior degree $j$ is
\[
 \wedge^jH^1[-j-2v]\otimes\TT^v,
       \qquad m=j+u+v,\quad u,v\geq0.
\]
The positive Hitchin support theorem identifies
$P_i^L$ with the intermediate extension of
$\wedge^{\gamma_r+i}H^1[b_r]$.
Setting $j=\gamma_r+i$ and
$\chi=m-\gamma_r+1$ gives precisely the primitive
\[
 x^{i+1+u+v}
       P_i^L[-i-1-2v]\otimes\TT^{v-B_r/2}.
\]
For a spectral partition $\nu=(r_1,\ldots,r_s)$,
\eqref{source:cross-nodes} gives
\begin{equation}\label{source:normalization-cancellation}
 B_r-2e_\nu=\sum_jB_{r_j},\qquad
 \gamma_r-1-e_\nu=\sum_j(\gamma_{r_j}-1).
\end{equation}
Thus the cross-node normalization is exactly the product
of the lower-rank normalizations. Exchanging equal-rank
components of rank $d$ reverses branches at $\ell d^2$
nodes. This sign is $+1$ since $\ell$ is even. The
node-ordering determinants have already canceled in
\eqref{source:edge-character}; the remaining action is the
ordinary derived symmetric action, with its Koszul signs.
The supportwise computation is therefore the right-hand
side of \eqref{source:positive-series} on $U_r^{\red}$.

Both sides have perverse constituents in $\cS_r$: on the
left by Section~\ref{sec:comparison}, on the right by
finite addition and Lemma~\ref{source:restriction-injection}.
That lemma extends the equality globally. In fixed rank and
Euler characteristic the perverse range and the solutions
for $u,v$ are finite, as are the rank partitions. All
operations are consequently coefficientwise finite. The
usual equivariant filtration of tensor powers of a short
exact sequence, followed by the exact rational invariant
projector, shows that these symmetric operations are
well defined on the indicated Grothendieck groups.
\end{proof}

\section{The scalar critical primitive}
\label{sec:scalar}

In this section $(r,\chi_*)=1$. Write
$M_L=M_L(r,\chi_*)$ and $M_K=M_{K_C}(r,\chi_*)$.
Let $h_K:M_K\to\cA_r^{K_C}$ be the canonical Hitchin map.
Its perverse
coefficients are
\begin{equation}\label{source:canonical-perverse}
 P_i^K=\pH^iR(h_K)_*\Q_{M_K}[2N_r].
\end{equation}
They include every strict support of the canonical Hitchin map.

\begin{proposition}\label{source:scalar-primitive}
There is a closed immersion
\begin{equation}\label{source:scalar-base-map}
 f_r:\cA_r^{K_C}\times\A^1\longrightarrow\cA_r^L,
       \qquad (\theta,\lambda)\longmapsto b\theta+a\lambda
\end{equation}
on characteristic coefficients. For the potential
$g_{\cA}$ in \eqref{eq:quadratic-potential}, one has
\begin{equation}\label{source:scalar-vanishing}
 \phi_{g_{\cA}}P_i^L
  \cong(f_r)_*(P_i^K\boxtimes\Q_{\A^1}[1])
                  \otimes\TT^{(B_r-2N_r)/2}.
\end{equation}
The right-hand side is ordinary; its auxiliary semisimple
and nilpotent monodromies are respectively $1$ and $0$.
\end{proposition}

\subsection{The critical scheme on arbitrary ordinary bases}

The derived critical-stack identification
\cite[Theorem 5.6 and Proposition 5.7]{KM}, restricted to
the semistable locus as in \cite[Proposition 3.6]{KK},
uses the function
\begin{equation}\label{source:trace-potential}
 g(E,\Phi)=\frac12\langle\alpha_q,\Tr(\Phi^2)\rangle
                      =g_{\cA}\circ h_L.
\end{equation}
Its ordinary objects are commuting fields
$(E,\theta,z)$ on $\Tot_C(K_C\oplus\OO_C)$, with
$\Phi=b\theta+az$. The sufficiently positive choice of
$L$ in the fixed rank range ensures the required stability
restriction. We record why this gives the full critical
scheme, including nonreduced test bases.

At a geometric point coprimality makes the local-threefold
object stable. Its commuting endomorphism $z$ is scalar by
Schur's lemma. A subbundle is then invariant under both
fields precisely when it is $\theta$-invariant. Hence
$(E,\theta)$ is a stable canonical Higgs bundle on each
geometric fiber.

Let $T$ be an arbitrary ordinary base for such a family and
$\pi:C\times T\to T$. The relative perfect complex
\begin{equation}\label{source:relative-schur}
 \mathcal C_T=R\pi_*
  [\mathcal End(E)\xto{[\theta,-]}
                  \mathcal End(E)\otimes K_C]
\end{equation}
has the two sheaves in degrees $0,1$. Identity and normalized
trace split off $R\pi_*[\OO_C\to K_C]$, with zero
differential. On every geometric fiber, the trace-free
summand $\mathcal C_T^0$ has $H^0=0$ by stability and
$H^2=0$ by canonical Higgs Serre duality. Its only possible
cohomology is therefore in degree one. Perfection and the
fiberwise Tor-amplitude criterion give amplitude $[1,1]$:
locally it is one vector bundle, of rank $2h(r^2-1)$, in
degree one. The formation of \eqref{source:relative-schur}
commutes with derived ordinary base change, so the trace-free
$H^0$ remains zero over every ordinary base. Consequently
\begin{equation}\label{source:scalar-all-bases}
 z=\lambda\id_E,\qquad
 \lambda=\frac1r\Tr(z)\in\Gamma(T,\OO_T).
\end{equation}
Here $\pi_*\OO_{C\times T}=\OO_T$ is used to identify
the scalar. The perfect-base-change and amplitude facts
are the standard criteria recorded in
\cite[Tags 0A1G, 0G99 and 0656]{Stacks}.
Conversely, a stable canonical Higgs family and a scalar
$\lambda$ give the required commuting family. These
constructions are inverse on objects and morphisms and
commute with base change.

The scalar gerbe is the same in both descriptions. Fix $p_0\in C$
and choose integers $u_0,v_0$ with $u_0\chi_*+v_0r=1$. The line
\[
 \mathcal D_E=(\det R\pi_*E)^{u_0}
                     \otimes(\det E|_{p_0})^{v_0}
\]
has scalar weight one and neutralizes the stable
$\Gm$-gerbe. Since the projection changes neither $E$
nor this line, it neutralizes the same gerbe on both sides.
The classical critical scheme on the smooth coarse space
is therefore
\begin{equation}\label{source:critical-scheme}
 Z:=t_0\Crit(g:M_L\to\A^1)\cong M_K\times\A^1.
\end{equation}
One can see the scheme structure directly on a local
neutral chart $U\times B\Gm$. The critical cdga has
degree-$(-1)$ generators $\xi_j$ with
$d\xi_j=\partial_jg$, and a degree-$(-2)$ scalar Lie
generator with zero differential. Its degree-zero
cohomology is $\OO_U/(\partial_jg)$. The scalar Lie
direction adds no degree-zero equation or coordinate.
Thus \eqref{source:critical-scheme} identifies the
gradient ideal.
The extra $\A^1$ in that equation parametrizes the commuting
scalar $\lambda$.

\subsection{The normal Hessian and its determinant root}

The entire scheme $Z$ lies in $g^{-1}(0)$. Indeed Higgs
scaling has weight two on $g$, so $dg(\mathrm{Eu})=2g$
puts $g$ in its critical ideal. The smooth critical scheme
\eqref{source:critical-scheme} has dimension $2N_r+1$ in
the smooth space $M_L$ of dimension $B_r+1$. Its normal
bundle $\mathcal N$ has even rank
\begin{equation}\label{source:normal-rank}
 c=B_r-2N_r=(\ell-2h)r^2-2.
\end{equation}
The kernel of the Hessian is the tangent space of the
critical scheme. It follows that
$\operatorname{Hess}(g):\mathcal N\to\mathcal N^\vee$
is a nondegenerate quadratic form.

Choose a section of $L$ with reduced divisor $D$ and fix
bases in the residual lines at its points. For a spectral
sheaf $\widetilde E$, the monic resolution and
$0\to\OO_C\to L\to L|_D\to0$ give, functorially in
families,
\begin{equation}\label{source:canonical-determinant}
 \begin{split}
 \det\RHom_S(\widetilde E,\widetilde E)
 &=\det R\Gamma\mathcal End(E)\otimes
       \bigl(\det R\Gamma(\mathcal End(E)\otimes L)\bigr)^{-1}\\
 &=\bigotimes_{p\in D}
       \det(\mathcal End(E_p)\otimes L_p)^{-1}.
 \end{split}
\end{equation}
The determinant of $V\otimes V^\vee$ is canonically
trivial: the factors $(\det V)^r$ cancel with their duals.
Equivalently, $\det\operatorname{Ad}(g)=1$ is a
polynomial identity on $\GL_r$, valid over every base.
With the fixed divisor section and residual bases,
\eqref{source:canonical-determinant} gives a nowhere-vanishing
section, functorial in $E$, of the smooth positive canonical bundle.
The scalar Lie generator trivializes the relative
determinant of its gerbe, so the section descends to
$k_L\in\Gamma(M_L,K_{M_L})$. This is also the
determinant construction of \cite[Proposition 3.8]{KK}.

Let $\omega_K$ be the canonical Higgs symplectic form.
On $Z$ use
$k_Z=(\omega_K^{N_r}/N_r!)\wedge d\lambda$.
The cotangent sequence for $Z\into M_L$ gives a
trivialization
\[
 \delta=k_L|_Z/k_Z\quad\hbox{of }\det\mathcal N^\vee.
\]
Consequently
\begin{equation}\label{source:hessian-unit}
 \det\operatorname{Hess}(g)=u_Z\delta^{\otimes2},
          \qquad u_Z\in\Gamma(Z,\OO_Z)^\times.
\end{equation}

The units in \eqref{source:hessian-unit}
are constant. The coprime canonical Hitchin space is smooth
of pure dimension $2N_r$; its Hitchin morphism is proper and
flat of relative dimension $N_r$ and has connected geometric
generic Jacobian fiber \cite[\S 2.2]{CHM}. These facts
also exclude vertical components: smooth irreducible
components are open and closed, and their images under a
proper flat morphism are closed and open in the connected
base. Each would meet the generic fiber, whose connectedness
permits only one. Hence $M_K$ is integral. Its finite Stein
algebra is generically the base algebra and lies in its
function field; normality of the affine Hitchin base gives
\[
 (h_K)_*\OO_{M_K}=\OO_{\cA_r^{K_C}},\qquad
 \Gamma(M_K\times\A^1,\OO)^\times=\C^\times.
\]
Choose a constant square root of $u_Z$.
In the convention of \cite[Theorem 5.1(ii)]{BBDJS},
the normal quadratic form is $q_{\mathcal N}=\tfrac12\operatorname{Hess}(g)$.
Thus $2^{-c/2}\sqrt{u_Z}\,\delta$ trivializes its
determinant square-root torsor, compatibly with base change.
The relative Morse lemma in mixed Hodge modules
\cite[Definition 5.2, Theorem 5.4(d), Example 2.23]{BBDJS}
now gives the full coefficient isomorphism
\begin{equation}\label{source:morse-coefficient}
 \phi_g\Q_{M_L}[B_r+1]
       \cong j_*\Q_Z[2N_r+1]\otimes\TT^{c/2},
       \qquad j:Z\into M_L.
\end{equation}
The even normal rank gives semisimple monodromy $+1$,
and the quadratic model has zero nilpotent monodromy.
Changing the constant square root changes this
isomorphism by a global sign and does not change the Hodge object.
For the symmetric-power substitution in Section~\ref{sec:packets},
fix one such isomorphism in each rank. Their external tensor powers
commute with permutations of equal factors. The physical
packet-product comparison used there is constructed separately.

\subsection{Pushforward and the scalar shift}

Choose a zero $p$ of the nonzero section
$b\in H^0(C,LK_C^{-1})$. Positivity guarantees its
existence, and \eqref{eq:positive-quotient} gives
$a(p)\neq0$. Evaluation of the trace function $\Tr(b\theta+a\lambda)$
at $p$, divided by $ra(p)$,
recovers $\lambda$. After subtracting the scalar
$a\lambda$, the degree-$j$ coefficient belongs to
$b^jH^0(C,K_C^j)\subset H^0(C,L^j)$.
These are closed linear conditions after a polynomial
coordinate change, and multiplication by $b^j$ has a
linear inverse on its image. This proves that
\eqref{source:scalar-base-map} is a closed immersion
over every ordinary base.

Proper vanishing-cycle exchange for $h_L$, followed by
\eqref{source:morse-coefficient}, gives
\eqref{source:scalar-vanishing} on taking perverse
cohomology. External product with $\Q_{\A^1}[1]$
and the finite map $f_r$ are perverse exact.
This proves Proposition~\ref{source:scalar-primitive}.
In particular, the positive primitive in
\eqref{source:positive-series}, after vanishing cycles
and restriction to $\lambda=0$, becomes
\begin{equation}\label{source:nil-primitive}
 x^{i+1+u+v}P_i^K[-i-2v]\otimes\TT^{v-N_r}.
\end{equation}
The shift $[1]$ of the scalar line is retained in this
formula. The Tate exponent is
$v-B_r/2+(B_r-2N_r)/2=v-N_r$.

\section{Scalar packets and the global physical identity}
\label{sec:packets}

Write
\begin{equation}\label{source:R-K}
 R^K_{r,\chi}=R(h_{1,r,\chi})_*
              (\Phi_{P_{r,\chi}(X_1)}\otimes\La^\chi),
\end{equation}
where $h_{1,r,\chi}$ is the positive spectral map defined
by $\Phi=b\theta+az$. The endpoint properness used here
is established independently in Proposition~\ref{fock:properness}.
Corollary~\ref{cmp:pt-difference} gives
\begin{equation}\label{source:comparison-error}
 [R^K_{r,\chi}]-[\phi_{g_{\cA}}R^L_{r,\chi}]
                  \in K_0(\cI_r).
\end{equation}

Let $C_{r,\chi}$ denote the coefficients of
\begin{equation}\label{source:candidate}
 \begin{aligned}
 &1+\sum_{r,\chi}R^rx^\chi[C_{r,\chi}]\\
 &\quad=\Exp_{\operatorname{add}}\!\left(
  \sum_{r\geq1}R^r\sum_i\sum_{u,v\geq0}
   x^{i+1+u+v}
  \left[(f_r)_*(P_i^K\boxtimes\Q_{\A^1}[1])\right.
       \right.\\[-1mm]
 &\hspace{52mm}\left.\left.
       [-i-1-2v]\otimes\TT^{v-N_r}\right]\right).
 \end{aligned}
\end{equation}
This expression is defined in $\MMHM$, with its
symmetric projectors. We will prove
$[R^K_{r,\chi}]=[C_{r,\chi}]$ by induction on rank.

\subsection{Detection of the comparison error}

Rescaled evaluation at $p$ defines
$\operatorname{ev}_{p,r}:\cA_r^L\to\operatorname{Pol}_r$, the affine space
of monic degree-$r$ polynomials. Let $T_r$ be the
single-root locus for $\operatorname{ev}_{p,r}$ and let
$U_r=\cA_r^L\setminus T_r$. On a physical object,
$\operatorname{ev}_{p,r}$ is the characteristic polynomial of $z$.

\begin{lemma}\label{source:error-detection}
Every simple support in $\cI_r$ meets $U_r$, and
\begin{equation}\label{source:error-injection}
 K_0(\cI_r)\longrightarrow K_0(\MMHM(U_r))
\end{equation}
is injective.
\end{lemma}

\begin{proof}
The lift of $a$ in the extension
\eqref{eq:positive-quotient} gives $\alpha_qa=0$.
Consequently scalar translation preserves the function:
\[
 g(\Phi+at\id)-g(\Phi)
   =t\langle\alpha_q,a\Tr\Phi\rangle
       +\frac{rt^2}2\langle\alpha_q,a^2\rangle=0.
\]
The corresponding physical action is $z\mapsto z+t$.
It preserves invariant subbundles, slopes, sections,
coherent flags, and the determinant orientations constructed
from $E$. Thus it acts on the coefficient objects
used to generate $\cI_r$.

Each simple support of such an object is translation
invariant. To justify this without choosing an equivariant
structure on each simple, take the finite collection of
supports of one dimension. The image of $\mathbf G_a\times Z$
for an irreducible member $Z$ is irreducible and lies in
their finite union. It contains $Z$ at the identity and
has no larger dimension, so it is contained in $Z$.
Inverse translation gives equality.

Every generator of $\cI_r$ is a finite-addition convolution
of at least two positive-rank factors. For any points of
their invariant simple supports, their evaluated spectra
are finite nonempty sets. Translate the factors independently.
Outside finitely many affine hyperplanes in the translation
parameters, those sets are disjoint. The image support
therefore meets $U_r$. Finite pushforward of an external
intersection complex has only its image support, by
Lemma~\ref{source:restriction-injection}. Every simple in $\cI_r$
thus restricts nontrivially to $U_r$. Intermediate
extension recovers it, and distinct simples have distinct
restrictions. The free bases of simple classes give
\eqref{source:error-injection}.
\end{proof}

\subsection{The physical product over coprime packets}

\begin{lemma}[From categorical characters to geometric closed forms]
\label{source:cyclic-geometric-comparison}
For a derived stack $V$ over $\C$, there is a natural morphism
\begin{equation}\label{source:cyclic-geometric-map}
 \eta_{V,2}:CC^-(\Perf(V)/\C)\longrightarrow NC^w(V/\C)(2).
\end{equation}
Here the source is categorical negative cyclic homology and the
target is the geometric weight-two complex defined by affine-test
descent. The composite with the categorical Chern character, on
the space of perfect objects, is the geometric
$\operatorname{Ch}_2$. This identification retains the paths from
equivalences of objects and their higher homotopies. For an open
$U\subset V$, the same construction gives a natural map on the
restriction fibers. All complexes and maps are absolute over $\C$.
\end{lemma}
\begin{proof}
For every derived affine test $u:\Spec B\to V$, compose exact
pullback, affine Morita invariance, the natural affine HKR
comparison, and the weight-two projection:
\[
 \begin{split}
 CC^-(\Perf(V)/\C)&\xrightarrow{u^*}
 CC^-(\Perf(B)/\C)\simeq CC^-(B/\C)\\
 &\simeq NC(\operatorname{DR}(B/\C))
        \longrightarrow NC^w(B/\C)(2).
 \end{split}
\]
The affine comparison is natural as a mixed-complex comparison,
as used in \cite[Section 2.3]{PTVV}. The last arrow is the natural
retraction to one weight, described before Definition~1.2 there;
it does not identify the unweighted complex with the direct sum
of all weights. These maps form a coherent cone over all derived
affine tests. Their homotopy limit is
\[
 CC^-(\Perf(V)/\C)\longrightarrow
 \underset{(\Spec B\to V)\in(\mathrm{dAff}/V)^{\rm op}}
           {\operatorname{holim}}NC^w(B/\C)(2)
 \simeq NC^w(V/\C)(2),
\]
where the last equality is affine-test descent
\cite[Corollary 1.4 and Definitions 1.12--1.13]{PTVV}.
No equivalence of the two cyclic theories on $V$ is asserted.

Use the natural categorical character of
\cite[Theorem 6.9, Corollary 6.11 and Remark 6.12]{HSS}.
On each affine test its restriction to perfect-object spaces
refines the same To\"en--Vezzosi pre-character as
\cite[Theorem 6.5]{HSS}. Under the natural comparison above,
its weight-two part is precisely the geometric character in
\cite[Section 2.3]{PTVV}. Thus the identification is one of maps
of spaces, not merely of their cohomology classes. It carries
the path of any specified equivalence to the corresponding
geometric path and retains all higher compatibilities.
Restriction to an open and change of parameter base commute
with the coherent cone. Taking the fiber of the restriction
square proves the supported assertion. In particular a path
trivializing a relative $K$-theory point is not forgotten.
The construction keeps all parameter differentials because
its coefficient base remains $\C$.
\end{proof}

\begin{lemma}[Excision for separated scalar packets]
\label{source:packet-excision}
Work on an ordinary coprime factorization chart for the
characteristic polynomial of $z$, and fix an allocation of the
Euler characteristic to its factors. The B\'ezout decomposition
of a stable pair is induced by an equivalence of the formal
physical enhancements on all connective Artin bases. Under this
same equivalence the closed Calabi--Yau form is the sum of the
forms of its packets, with the original trace normalization
$2\operatorname{Ch}_2$. Consequently the ordinary decomposition
map preserves the algebraic $d$-critical sections.
\end{lemma}

\begin{proof}
Use the projective compactification $Y$ and its boundary framing
from Section~\ref{sec:physical}. At a point of the factorization
chart let $Z_1,\ldots,Z_s\subset Y$ be the disjoint compact curve
supports of its packets. The baseline on their complement is
$\OO_Y$. Put
\[
 U_0=Y\setminus\bigcup_i Z_i,
 \qquad U_i=Y\setminus\bigcup_{j\ne i}Z_j.
\]
The $U_i$ cover $Y$, and $U_i\cap U_j=U_0$ for $i\ne j$.
They contain the boundary divisor. These constructions also
work relatively: on the coprime chart the resultants are units,
so the packet supports remain disjoint over the entire ordinary
base. In a connective Artin deformation the corresponding open
derived subschemes are determined by these underlying open sets.

Keep the fixed determinant and the boundary framing with their
determinant compatibility. More precisely, use the homotopy fiber
\begin{equation}\label{source:compatible-boundary-fiber}
 \mathfrak D(Y,D_\infty)=
 \fib_{(\OO_Y,\OO_{D_\infty},\mathrm{id})}
 \left(\Perf(Y)\longrightarrow
   \Pic(Y)\mathop{\times}\limits^h_{\Pic(D_\infty)}
                                      \Perf(D_\infty)\right),
\end{equation}
where the map is determinant together with restriction. An object
has a determinant trivialization $\tau$ and a boundary framing
$\sigma$, with the specified compatibility
$\det(\sigma)=\tau|_{D_\infty}$. Near $\OO_{D_\infty}$,
determinant identifies the formal perfect-object problem with the
Picard problem. The projective bundle formulas give
$R\Gamma(Y,\OO_Y)\simeq R\Gamma(D_\infty,\OO_{D_\infty})$.
Thus the compatible fiber is the original boundary-framed formal
enhancement. On $U_0$, near $\OO_{U_0}$, derived Nakayama and
Tor-amplitude zero likewise identify every perfect deformation
with an invertible object, whose determinant is itself.
Its compatible fixed-determinant fiber is contractible,
including all higher automorphisms and the overlap trivialization.

Descent for $\Perf$ and $\Pic$ on the displayed open cover now
splits the formal problem as a product. Explicitly, restrict $I$
to $U_i$ and glue it to $\OO_Y$ on $Y\setminus Z_i$ using the
canonical trivialization on $U_0$; call the result $I_i$.
Conversely glue the restrictions of the $I_i$ to the $U_i$.
The two gluing constructions are inverse, because every overlap
problem is the contractible one just identified. Their homotopy
fibers on mapping complexes give the unit, counit, and higher
compatibilities on every connective Artin base. The determinant
trivializations, boundary framings, and their specified compatibility
are retained in each homotopy fiber product. On ordinary families this construction is exactly the
B\'ezout decomposition of the target and of its section; the
framing source stays the specified $\OO$. Thus it induces the
particular algebraic decomposition map in the statement.
The ordinary stable-pair condition is preserved on each packet,
so the equivalence restricts to the physical formal enhancements.

For the closed-form comparison use the strict trace kernel
$\mathscr A_I$ from Lemma~\ref{phys:support-gluing}.
On $U_0$ the supertrace is the identity of $\OO_{U_0}$, so
$\mathscr A_I|_{U_0}=0$. The line-baseline case of
\eqref{phys:supported-projector} applies here without invariants,
and \eqref{phys:supported-framing-bridge} identifies the actual
derivative. Excision therefore gives the following comparison of
its unshifted models:
\[
 R\Gamma(Y,\mathscr A_I)
  \simeq\bigoplus_iR\Gamma_{Z_i}(Y,\mathscr A_I)
  \simeq\bigoplus_iR\Gamma(Y,\mathscr A_{I_i}).
\]
To compute traces, products are first taken in the full
endomorphism complexes and only then restricted to these
trace-kernel inputs. A cyclic word whose inputs belong to
different supports has support in their empty intersection and
is canonically zero. A word supported on $Z_i$ is identified,
by the restriction and localization units, with the same word
for $I_i$. The duality counit used for the volume trace is
natural for these open restrictions and supported excision.
The projector comparison here is a comparison of tangent complexes.
The full closed-form comparison, including the mixed differential
and negative-cyclic homotopies, is produced below from the supported
$K$-theory point with its specified overlap path. The finite direct
sum over support components commutes with Hodge completion.

For the corresponding relative classes, let $A$ be a connective
Artin $\C$-algebra, put $Y_A=Y\times\Spec A$, and write
$Z=\coprod_i Z_i$. Let $\mathrm K$ denote nonconnective algebraic
$K$-theory and put $CC^-(V/\C)=CC^-(\Perf(V)/\C)$ for the
categorical negative-cyclic complex. Define the supported fibers
\begin{equation}\label{source:supported-cyclic-fibers}
 \begin{split}
 \mathrm K_Z(Y_A)
   &=\fib\bigl(\mathrm K(Y_A)\to\mathrm K(U_{0,A})\bigr),\\
 CC^-_Z(Y_A)
   &=\fib\bigl(CC^-(Y_A/\C)\to CC^-(U_{0,A}/\C)\bigr).
 \end{split}
\end{equation}
For a perfect object $J$, write $k(J)$ for its point in the
infinite loop space of $K$-theory. The compatible determinant
fiber gives the trivialization
$\alpha:I|_{U_{0,A}}\simeq\OO_{U_{0,A}}$ and hence the point
\[
 \bigl(k(I)-k(\OO),k(\alpha)\bigr)
      \in\Omega^\infty\mathrm K_Z(Y_A).
\]
The second entry is the specified path trivializing the
restriction of the first entry. For each packet let
$\alpha_i:I_i|_{U_{0,A}}\simeq\OO_{U_{0,A}}$ be the
trivialization induced by the same gluing construction.
The natural spectrum-valued
Chern character
\cite[Theorems 6.5, 6.9, Corollary 6.11 and Remark 6.12]{HSS}
and localization of the
mixed complex \cite[Sections 1.5, 1.12 and 2.4]{Keller} give
the commutative diagram of fiber sequences
\begin{equation}\label{source:cyclic-localization-diagram}
 \begin{CD}
 \mathrm K(\Perf_Z(Y_A)) @>>> \mathrm K(Y_A)
                                      @>>> \mathrm K(U_{0,A})\\
 @VV{\operatorname{Ch}_Z}V @VV{\operatorname{Ch}}V
                                      @VV{\operatorname{Ch}}V\\
 CC^-_Z(Y_A) @>>> CC^-(Y_A/\C) @>>> CC^-(U_{0,A}/\C).
 \end{CD}
\end{equation}
Here $\Perf_Z$ is the category of perfect complexes supported
on $Z$. Supported open descent identifies it with
$\prod_i\Perf_{Z_i}(Y_A)$, and restriction to $U_i$ is its
$i$th projection. This is the same restriction used by the
gluing functor, so it sends the displayed point to the point
defined by $(I_i,\alpha_i)$. The finite product equivalence
and the Chern character therefore give the homotopy
\[
 \operatorname{Ch}(I)-\operatorname{Ch}(\OO_Y)
   =\sum_i\bigl(\operatorname{Ch}(I_i)
                      -\operatorname{Ch}(\OO_Y)\bigr)
\]
in $CC^-_Z(Y_A)$, naturally in $A$, packet refinements, and
permutations. The cyclic complexes are taken over $\C$, so all
parameter differentials are retained. Apply the map on supported
fibers from Lemma~\ref{source:cyclic-geometric-comparison}.
It sends this specified categorical character homotopy to the
geometric relative $\operatorname{Ch}_2$ homotopy, including the
paths from $\alpha$ and $\alpha_i$. The cyclic words above
represent its supported trace. The constant object $\OO_Y$ has
no positive-degree form in the moduli directions. Apply the
fixed geometric boundary and volume transgression to twice
this geometric class. Linearity then shows that the very
gluing equivalence constructed above pulls back the closed
form to the sum of the packet forms, with all its higher
Hodge components.

The passage from a $(-1)$-shifted symplectic enhancement to its
$d$-critical section is functorial for these equivalences;
in critical charts it is the canonical section determined by
the closed form, as in \cite[\S3.3, (3.10) and Theorem 3.23]{KPS}.
The description by differential forms and the critical-ideal
quotient commutes with completion of the local chart rings.
Here we complete the entire algebraic factorization chart at
a closed point, allowing all packet and base parameters to vary
in its Artin test objects. Differential forms on these completions
mean the continuous completions of the algebraic de Rham and
mixed complexes. The preceding formal equivalence
therefore compares the completions of the two existing
algebraic $d$-critical sections under the specified ordinary
B\'ezout map. Their pullbacks agree on the completion of the
whole parameter space.
Faithful flatness of completion detects their equality in the
coherent critical-section quotient $\OO/I^2$, hence gives
their algebraic equality on the chart. The algebraic
determinant line maps used below can be checked by the same
completion argument. The construction is natural in the full
parameter base and under refinement of the coprime factors.
\end{proof}

\begin{lemma}\label{source:packet-product}
Over a base carrying a coprime factorization of the
characteristic polynomial of $z$, the physical stable-pair
coefficient factors into its scalar-packet coefficients
with one common framing object. With the normalization
$\La^\chi$, this factorization is compatible with
refinement and with the ordinary derived permutation
action. It holds over all ordinary bases of that
factorization chart.
\end{lemma}

\begin{proof}
If $P(t)=\prod_jP_j(t)$ with pairwise invertible
resultants, B\'ezout identities produce polynomial
idempotents in $z$. They split $E=\bigoplus_jE_j$,
both fields, and the section. The construction is
functorial over the base, including nilpotent bases.
It decomposes the target of the map
$\OO\to\bigoplus_jF_j$, preserving its single framed source.

Put $S_K=\Tot_C(K_C)$ and let $G_j$ be the surface
projection of $F_j$. Let $T$ be the factorization base and let
$\pi_S:S_K\times T\to T$, $\pi_X:X_1\times T\to T$
be the projections. For two distinct packets set
\[
 C_{ij}=R\pi_{S,*}R\mathcal Hom_{S_K\times T}(G_i,G_j),
 \qquad A_{ij}=z_j(-)-(-)z_i:C_{ij}\to C_{ij}.
\]
The B\'ezout identity contracts the sheaf-level monic
resolution, so $A_{ij}$ is an equivalence of the entire
perfect complex. Thus
\begin{equation}\label{source:cross-contraction}
 D_{ij}:=\fib(A_{ij})
       =R\pi_{X,*}R\mathcal Hom_{X_1\times T}(F_i,F_j)
\end{equation}
is canonically contractible in every degree.

We describe the orientation map explicitly. For the
surface framing half use the determinant of
\[
 \fib\bigl(R\pi_{S,*}R\mathcal Hom_{S_K\times T}(G,G)
                         \longrightarrow R\pi_{S,*}G\bigr).
\]
Its filtration under $G=G_1\oplus G_2$ has the two
framed diagonal terms and the off-diagonal terms
$C_{12},C_{21}$. The filtration retains the section
differential coupling these terms. Surface duality identifies
$C_{21}=C_{12}^\vee[-2]$, and the physical paired
triangle of Section~\ref{sec:physical} identifies
$D_{21}=D_{12}^\vee[-3]$ with the same trace form.
Over the coprime factorization chart, write $\mathfrak P$ and
$\mathfrak P_j$ for the formal physical enhancements of the total
object and its $j$th packet. Let
$\Psi:\mathfrak P_1\times\mathfrak P_2\to\mathfrak P$ be the
gluing equivalence inverse to B\'ezout decomposition.
The product denotes the coprime open in the absolute packet-moduli
product, completed in all deformation and parameter directions.
The relative Hom complexes above are evaluated on the test base $T$.
Let $M,M_j$ be their surface-half determinant lines and
$o,o_j$ their orientation square maps.
The graded determinant double-triangle identity gives
\[
 \Psi^*M\simeq(M_1\boxtimes M_2)\otimes\det D_{12}.
\]
The canonical acyclic trivialization
$\tau_{12}:\det D_{12}\to\OO$ is represented by the graded
determinant $\det A_{12}$ under
$\det D_{12}=\det C_{12}\otimes(\det C_{12})^{-1}$.
The root comparison in the direction of
Proposition~\ref{phys:orientation-square} is therefore
\[
 \gamma_{12}=(\id\otimes\tau_{12})^{-1}:
 M_1\boxtimes M_2\longrightarrow\Psi^*M.
\]
The cross summand of the cotangent complex is
\[
 D_{12}^{\vee}[-1]\oplus D_{21}^{\vee}[-1]
       \simeq D_{12}^{\vee}[-1]\oplus D_{12}[2].
\]
Each summand has determinant $\det D_{12}$, and the derivative
contracts the cross determinant by $\tau_{12}^{\otimes2}$.
In a local free presentation this is the graded comparison for
the cross Hessian
\[
  \begin{pmatrix}0&A_{12}^{\mathsf t}\\ A_{12}&0\end{pmatrix}.
\]
The cohomological shifts are those inherited from $C_{12}$.
Consequently
\begin{equation}\label{source:packet-orientation-square}
 o_1\boxtimes o_2
 =\det(d\Psi^*)\circ\Psi^*o\circ\gamma_{12}^{\otimes2},
 \qquad
 d\Psi^*:\Psi^*\mathbb L_{\mathfrak P}
       \longrightarrow\mathbb L_{\mathfrak P_1\times\mathfrak P_2}.
\end{equation}
Lemma~\ref{source:packet-excision} identifies the original
algebraic $d$-critical sections for this same gluing map.
The paired determinant comparison above is its derivative
comparison, with the algebraic root $\gamma_{12}$ and square
\eqref{source:packet-orientation-square}.
Consequently it identifies the original oriented
vanishing-cycle coefficients.

Refining into more packets uses direct sums of the same
cross complexes. Exact-filtration coherence of graded
determinants and their canonical acyclic trivializations
give all regrouping maps. The triangular changes which
separate the common framing have determinant one on the
chosen half and preserve its trace pairing. This proves
product coherence over the whole factorization chart.

Finally, Riemann--Roch gives
\[
 \chi(C_{ij})=-2hr_ir_j,\qquad
 \kappa_j:=\chi\!\left(
   \fib(\RHom_{S_K}(G_j,G_j)\to R\Gamma G_j)\right)
       =-2hr_j^2-\chi_j\equiv\chi_j\pmod2.
\]
The opposite cross contractions have even parity. The
raw oriented DT interchange has the extra character
$(-1)^{\kappa_i\kappa_j}$. For raw degrees $p,q$,
after the normalization its exponent is
$pq+\kappa_i\kappa_j+\chi_iq+\chi_jp$.
The ordinary derived exchange of the shifted degrees
has exponent $(p+\chi_i)(q+\chi_j)$. These agree
modulo two. The fixed positive-quotient orientation
comparison is the same paired determinant comparison
in Section~\ref{sec:physical}; its opposite residue
blocks have even length and contribute no additional
permutation character. Hence the normalized packet
factorization has exactly the derived symmetric action.
\end{proof}

\subsection{Stratified descent and induction}

\begin{theorem}\label{source:target-formula}
For every rank and Euler characteristic,
\begin{equation}\label{source:physical-equality}
             [R^K_{r,\chi}]=[C_{r,\chi}].
\end{equation}
Thus \eqref{source:candidate} is the full monodromic
Hodge class identity for the original physical
stable-pair coefficients on $X_1$.
\end{theorem}

\begin{proof}
First apply vanishing cycles to
\eqref{source:positive-series}. Spectral addition is
finite and the trace potential is additive, so proper
exchange and monodromic Thom--Sebastiani apply. The
coefficients are equivariant for Higgs scaling, under
which $g_{\cA}$ has weight two. After the Kummer cover
they are locally acyclic in the function direction
away from zero. Hence the sum-function vanishing
cycles on the external product are supported where
every factor value is zero.
Proposition~\ref{source:scalar-primitive} now identifies
the result with \eqref{source:candidate}. In particular,
\eqref{source:comparison-error} becomes
\begin{equation}\label{source:candidate-error}
              [R^K_{r,\chi}]-[C_{r,\chi}]
                           \in K_0(\cI_r).
\end{equation}

Suppose \eqref{source:physical-equality} is known in
all smaller positive ranks. Stratify $U_r$ by the
multiplicities of its distinct evaluated roots. For
a multiplicity partition
$\nu=(r_1,\ldots,r_s)$, $s\geq2$, denote the stratum
by $\mathscr R_\nu$ and its ordered-root cover by
$p_\nu:\widetilde{\mathscr R}_\nu\to \mathscr R_\nu$.
This is a finite \'etale torsor under the group
$G_\nu$ permuting roots of equal multiplicity.
These covers are used separately on the root-multiplicity strata.

On $T_d$ the unique root is the regular trace
coordinate $\lambda$. Let
\[
 W_\nu=\{(x_1,\ldots,x_s)\in\prod_jT_{r_j}:
                         \lambda_i\neq\lambda_j\ (i\neq j)\}.
\]
Spectral addition with the ordered roots defines a
finite map $v_\nu:W_\nu\to\widetilde{\mathscr R}_\nu$.
It is the closed coefficient-matching locus in a
base change of the finite addition map; its image
can be proper. Proper base
change and Lemma~\ref{source:packet-product} give
the $G_\nu$-equivariant expression
\begin{equation}\label{source:packet-descent}
 p_\nu^*(R^K_{r,\chi}|_{\mathscr R_\nu})\cong
 (v_\nu)_*\!\left(
   \bigoplus_{\sum_j\chi_j=\chi}
    \left.\boxtimes_j(R^K_{r_j,\chi_j}|_{T_{r_j}})
      \right|_{W_\nu}\right).
\end{equation}
Every Euler-characteristic allocation is retained,
including summands permuted by $G_\nu$.

The coefficients $C_{r,\chi}$ have the same expression. Each of their
primitive factors lies on one scalar by
\eqref{source:scalar-vanishing}; grouping its symmetric
powers according to distinct scalar roots gives
\eqref{source:packet-descent} with $C$ in place of
$R^K$. This uses the induction identity for
finite symmetric projectors and keeps the within-root
stabilizers. Equalities within a repeated-root packet
are used on reductions, which determine the Hodge modules.

The induction hypothesis is an equality of full
Grothendieck classes, and this is sufficient here.
The tensor power of a short exact sequence has a
finite equivariant filtration whose graded terms
are induced tensor products of the subobject and
quotient. Degree shifts carry their sign
representations. Thus tensor and symmetric powers
preserve the lower-rank equalities with the full
$G_\nu$ action. Rational finite invariants are exact,
so these equalities descend through $p_\nu$.
Finite closed/open localization combines the root
strata and gives equality on all of $U_r$.
By \eqref{source:candidate-error} and
Lemma~\ref{source:error-detection}, the equality
holds globally. The initial rank has $\cI_1=0$,
which starts the induction.

All expressions are finite in each $(r,\chi)$.
Indeed stable pairs and the coefficients $C_{r,\chi}$
vanish for $\chi<a_r$; for a rank partition,
\[
 \sum_ja_{r_j}-a_r
                  =\ell\sum_{i<j}r_ir_j\geq0.
\]
Hence every $\chi_j$ in \eqref{source:packet-descent}
is bounded below and, with fixed sum, bounded above.
There are finitely many partitions and perverse
indices, completing the coefficientwise argument.
\end{proof}

\subsection{Restriction to the original nil coefficient}

Let $J_r=\operatorname{ev}_{p,r}^{-1}(t^r)\subset\cA_r^L$ and let
$N_{r,\chi}\subset P_{r,\chi}(X_1)$ be its
inverse image. It is the characteristic-nil locus
of $z$. Its coefficient is the restriction of the
original ambient coefficient,
\begin{equation}\label{source:nil-coefficient}
 K_{r,\chi}=
     \Phi_{P_{r,\chi}(X_1)}|_{N_{r,\chi}}
                         \otimes\La^\chi.
\end{equation}
The map $h_{K,\nil}$ records the canonical field
$\theta$. On reductions,
$h_{1}|_{N_{r,\chi}}=f_r|_{\lambda=0}\circ h_{K,\nil}$;
simultaneous triangularization of commuting $\theta,z$
proves this equality on geometric points, hence on
the reduced schemes. Hodge modules and their six
operations are unchanged by nilpotent thickenings.
Properness in Proposition~\ref{fock:properness} gives
the required proper base change.

\begin{corollary}\label{source:nil-identity}
Put $R^\nil_{r,\chi}=R(h_{K,\nil})_*K_{r,\chi}$.
In the coefficientwise completed Grothendieck group
of monodromic Hodge modules on the canonical Hitchin
bases,
\begin{equation}\label{source:nil-series-relative}
 \begin{split}
 1+\sum_{r,\chi}R^rx^\chi[R^\nil_{r,\chi}]
  =\Exp_{\operatorname{add}}\!\left(
    \sum_{r\geq1}R^r\sum_i\sum_{u,v\geq0}
       x^{i+1+u+v}
       [P_i^K[-i-2v]\otimes\TT^{v-N_r}]
                          \right).
 \end{split}
\end{equation}
After compact integration, if
\[
 Z_\nil(R,x)=1+\sum_{r,\chi}R^rx^\chi
                  [R\Gamma_c(N_{r,\chi},K_{r,\chi})],
\]
then
\begin{equation}\label{source:primitive-logarithm}
 [R^r]\Log Z_\nil(R,x)
    =\frac{x\TT^{-N_r}}{(1-x)(1-x\TT)}
        \sum_i(-x)^i[R\Gamma_c(\cA_r^{K_C},P_i^K)].
\end{equation}
Once the ordinary nil cohomology theorem
\ref{fock:nil-theorem} is proved, this last equality
is also an equality in the completed $K_0(\MHS)$.
\end{corollary}

\begin{proof}
Under finite addition, the reduced inverse image of
$J_r$ is the product of the lower $J_{r_j}$. Over a
field, each monic factor of $t^r$ is a power of $t$;
this suffices for the assertion about reductions.
Restrict
\eqref{source:candidate} by proper base change,
use \eqref{source:nil-primitive}, and identify its
closed image with the canonical Hitchin base.
This gives \eqref{source:nil-series-relative} with
the ambient restriction \eqref{source:nil-coefficient}.

Compact integration commutes with these external
products, finite proper addition, and finite
projectors. The plethystic logarithm extracts the
primitive. Summing $u,v\geq0$ gives
$x/((1-x)(1-x\TT))$ and the shift $[-i-2v]$
gives $(-1)^i$, proving
\eqref{source:primitive-logarithm} in $K_0(\MMHS)$.
The scalar primitives are ordinary by
Proposition~\ref{source:scalar-primitive}; the nil
cohomology is ordinary by Theorem~\ref{fock:nil-theorem}.
Let $e$ be the inclusion of $1$ in the auxiliary affine line,
and let $\overline J$ be the representative functor from the
monodromic quotient to $\ker R\pi_*$ constructed by the
projector in Section~\ref{phys:mmhm-section}. If
$i:\{0\}\into\A^1$ and $j:\Gm\into\A^1$, the ordinary
object $i_*F$ has representative
$F\boxtimes j_!\Q_{\Gm}[1]$ in this model. Hence
$e^*\overline J[-1]$ sends it back to $F$.
The monodromic condition gives local constancy on $\Gm$,
so the shifted fiber functor is exact, as in \cite[\S 2.1]{DM}.
For these two ordinary endpoints it is therefore a
left inverse to the ordinary embedding. It proves
injectivity of the induced map on their Grothendieck
groups and returns the equality to $K_0(\MHS)$.
The multiplicative operations take place in $\MMHM$,
and the exact fiber functor recovers the two ordinary endpoints.
\end{proof}

\section{The fixed loci and their cohomology}
\label{sec:fock}

We now compute the second endpoint of the comparison. Throughout this
section $X=X_1=\Tot_C(K_C\oplus\OO_C)$, with fiber coordinates
$(\theta,z)$ and the volume-preserving action
\begin{equation}\label{fock:antidiagonal}
 H:\ (\theta,z)\longmapsto(u\theta,u^{-1}z).
\end{equation}
Retain the characteristic-nil locus $N_{r,\chi}$ and its ambient
coefficient $K_{r,\chi}$ from \eqref{source:nil-coefficient}.

For a nonempty partition $\lambda$, denote by $Z_\lambda$ the monomial
thickening of the zero section with basis $z^i\theta^j$ indexed by
the boxes $(i,j)$ of $\lambda$, using zero-based row and column indices.
Put
\begin{equation}\label{fock:dualizing-module}
 \omega_\lambda=\Hom_C(\OO_{Z_\lambda},K_C),\qquad
 D_{\lambda,d}=\Quot^{H}_{Z_\lambda}(\omega_\lambda,d).
\end{equation}
Here $\omega_\lambda$ is the dualizing module of $Z_\lambda$.
The integer $a$ is the $H$-localization index relative to the
baseline pair $\OO_X\to\OO_{Z_\lambda}$.
It is locally constant on $D_{\lambda,d}$.
Write $D_{\lambda,d,a}$ for its pieces,
$f_{d,a}:D_{\lambda,d,a}\to\Sym^d C$ for the support map, and
\begin{equation}\label{fock:relative-object}
 L_{\lambda,d}=\bigoplus_a Rf_{d,a,*}
           \bigl(\Phi_{d,a}\otimes\La^a[d]\bigr).
\end{equation}
Here the enhancement and $\Phi_{d,a}$ are inherited from the fixed
problem for physical stable pairs. The identification with a Quot
scheme in \eqref{fock:dualizing-module} concerns its truncation.
For each fixed pair \((C,\lambda)\), retain the actual baseline
point coefficient \(U_{0,C}\), and fix its unit calibration once
as in \eqref{phys:relative-baseline-root}. Local support comparisons
and factorization are first formed after division by this point
object. Restoring the single fixed calibration gives comparisons
for the inherited coefficients in \eqref{fock:relative-object};
no new baseline choice is made on a coordinate overlap or refinement.

For the empty shape, separately set
$L_{\varnothing,0}=\Q_{\mathrm{pt}}$ and
$L_{\varnothing,d}=0$ for $d>0$. These are formal vacuum coefficients
for the partition series, not coefficients inherited from a
stable-pair fixed locus. The geometric fixed-functor arguments below
use nonempty shapes.

For integers $r_b\geq0$, indexed by $b\in\lambda$, set
\begin{gather}
 d(\mathbf r)=\sum_bh_br_b,\quad R(\mathbf r)=\sum_br_b,\quad
 A(\mathbf r)=\sum_b(a_b+1)r_b,\quad
 L(\mathbf r)=\sum_bl_br_b,\label{fock:occupancy}\\
 e_b=l_b-a_b-1,\qquad E(\mathbf r)=\sum_be_br_b,\qquad
 C_{\mathbf r}=\prod_{b\in\lambda}\Sym^{r_b}C.
 \nonumber
\end{gather}
The map
\begin{equation}\label{fock:finite-support-map}
 \mu_{\mathbf r}:C_{\mathbf r}\longrightarrow\Sym^{d(\mathbf r)}C,
 \qquad (D_b)_b\longmapsto\sum_bh_bD_b
\end{equation}
is finite: it is proper and has only finitely many allocations of each
support multiplicity in a fiber.

\begin{theorem}\label{fock:relative-theorem}
The relative assertion in this theorem holds for every smooth
projective connected complex curve $C$, including genus zero and one,
with the physical coefficients and fixed baseline calibration
specified above. The complex $L_{\lambda,d}$ is pure of intrinsic
weight $d$.
For each $k$ there is a noncanonical isomorphism of pure perverse
monodromic Hodge modules
\begin{equation}\label{fock:perverse-formula}
 \pH^k L_{\lambda,d}\simeq
 \bigoplus_{\substack{d(\mathbf r)=d\\R(\mathbf r)-2A(\mathbf r)=k}}
  (\mu_{\mathbf r})_*\Q_{C_{\mathbf r}}[R(\mathbf r)]
                   \otimes\Th^{E(\mathbf r)}.
\end{equation}
Equivalently, the following identity holds in the full Grothendieck
group with its symmetric-power operations:
\begin{equation}\label{fock:relative-series}
 \sum_{d\geq0}v^d[L_{\lambda,d}]
 =\Sym_{\operatorname{add}}\!\left(
   \sum_{b\in\lambda}v^{h_b}(\delta_{h_b})_*\Q_C
                       \otimes\Th^{e_b}[2(a_b+1)]\right),
\end{equation}
where $\delta_j:C\to\Sym^j C$ sends $p$ to $jp$.
\end{theorem}

\begin{theorem}\label{fock:nil-theorem}
Write $\norm{\lambda}^2=\sum_i\lambda_i^2$ and
$d_\lambda=\chi+h\norm{\lambda}^2$. For every $j$ there is a
noncanonical isomorphism of ordinary pure Hodge structures
\begin{equation}\label{fock:nil-cohomology}
 H_c^j(N_{r,\chi},K_{r,\chi})\simeq
 \bigoplus_{\substack{\lambda\vdash r\\d_\lambda\geq0}}
 \ \bigoplus_{d(\mathbf r)=d_\lambda}
 H^{j-2L(\mathbf r)}(C_{\mathbf r},\Q)(-L(\mathbf r)).
\end{equation}
The weight of each summand is $j$. The auxiliary monodromy is the
identity and its nilpotent part is zero.
\end{theorem}

\subsection{The fixed functor}

The support of a compact pure one-dimensional sheaf on $X$ is finite
over $C$: it is proper and affine over $C$, and a fiber cannot contain
a positive-dimensional proper subscheme of an affine plane. Its
pushdown is a vector bundle, since curve torsion would give a
zero-dimensional subsheaf. The fiberwise vector-bundle criterion gives
the same assertion for flat Artin families.

The section of a stable pair fixes its equivariant structure uniquely.
At the generic point of $C$ it is cyclic, also over an Artin base by
Nakayama's lemma. Its annihilator is a point of
$\Hilb^r(\A^2)^H$. Each difference-weight summand of
$\C[\theta,z]$ is a rank-one module over $\C[\theta z]$.
An $H$-homogeneous ideal of finite colength is supported at the
origin, so each such summand is a power submodule in $\theta z$.
This gives the monomial ideals indexed by partitions.
Let $t_1,t_2$ be the geometric tangent characters of $(z,\theta)$.
At a partition ideal the two tangent characters attached to a box are
\cite[Proposition~3.19]{NakajimaHilbert}
\begin{equation}\label{fock:hilbert-hook-tangent}
 t_1^{-l_b}t_2^{a_b+1},\qquad
 t_1^{l_b+1}t_2^{-a_b}.
\end{equation}
For $(t_1,t_2)=(u^{-1},u)$ their weights are $h_b,-h_b$.
Thus the fixed tangent is zero. A local Artinian ring with
$\mathfrak m/\mathfrak m^2=0$ is the ground field, so this fixed
Hilbert scheme is reduced. The generic annihilator of any Artin
family is consequently one constant partition ideal.

Every element of this ideal annihilates the pushdown after passing to
the generic point of $C$. Multiplication by a nonzero curve function
is injective on a vector bundle over an Artin base. Hence it
annihilates the whole sheaf. We obtain
\begin{equation}\label{fock:pair-extension}
 0\longrightarrow\OO_{Z_\lambda}\longrightarrow F
      \longrightarrow Q\longrightarrow0.
\end{equation}
The quotient is finite and flat over the base, by the fiberwise
injection criterion applied to the two curve bundles. Curve duality
sends \eqref{fock:pair-extension} to a length-$d$ quotient of
$\omega_\lambda$. Conversely, the kernel of a finite flat quotient
of $\omega_\lambda$ is a curve bundle and duality recovers
\eqref{fock:pair-extension}. These operations commute with base
change and identify the fixed functor with
\eqref{fock:dualizing-module} on all ordinary Artin bases.
For fixed $(r,\chi)$ they define a morphism from the finite disjoint
union of the projective schemes $D_{\lambda,d_\lambda}$ to the
separated ordinary fixed locus. It is proper and is an isomorphism
on geometric points and their Artin neighborhoods. Hence it is
\'etale and radicial, and therefore an isomorphism.
Only the ordinary truncation is identified here; the physical
enhancement remains the inherited one specified above.

Use $\mathbf P^1$ as a reference curve and restrict the support of
the defect to its affine coordinate $t$. The second volume-preserving
torus is
\begin{equation}\label{fock:second-torus}
 R:\ (t,\theta,z)\longmapsto(vt,v^{-1}\theta,z).
\end{equation}
The dualizing module has a basis
\begin{gather*}
 M=\bigoplus_{(i,j)\in\lambda}\C[t]e_{ij},\qquad
 \theta e_{ij}=e_{i,j-1},\qquad ze_{ij}=e_{i-1,j},\\
 \wt_{H,R}(t)=(0,-1),\qquad
 \wt_{H,R}(e_{ij})=(j-i,-j-1).
\end{gather*}
The last $-1$ is the dualizing $K_C$ factor. On this affine reference
problem let $T_3=(\Gm)^3$ scale $(z,\theta,t)$ independently.
The subgroup $H\times R$ is its volume-preserving subtorus, and
$T_3/(H\times R)$ is the residual one-dimensional torus.
A $T_3$-fixed kernel has the form
$\bigoplus t^{m_{ij}}\C[t]e_{ij}$, where the nonnegative heights
$m_{ij}$ weakly increase to the right and down.

\begin{lemma}\label{fock:fixed-reduced}
The common $H,R$-fixed points of the length-$d$ Quot scheme are the
finitely many such height arrays of total size $d$. Their physical
fixed tangent complexes are acyclic, and their normalized coefficients
are $\Q$.
\end{lemma}
\begin{proof}
An invariant Quot tangent map $K\to M/K$ must have the form
\begin{equation}\label{fock:quot-tangent}
 t^{m_{ij}}e_{ij}\longmapsto
 \sum_kc_{ij,k}t^{m_{ij}-k}e_{i+k,j+k},
 \qquad 0\leq m_{ij}-k<m_{i+k,j+k}.
\end{equation}
For $k\leq0$ the displayed inequality contradicts monotonicity.
For $k>0$ apply $\theta$. Every target term remains nonzero after
this operation: its new box lies in $\lambda$ and its height is at
least $m_{ij}$. Thus the coefficient propagates to column $j-1$.
At column zero the source has zero $\theta$-image whereas every
target still survives; the coefficient is zero. Induction on $j$
proves $\Hom(K,M/K)^{H,R}=0$.

A common fixed quotient is supported at $d[0]$ and is killed by
$t^d$, by Cayley--Hamilton. It lies in a projective finite-module
Quot fiber. The residual torus has a limit there, which is monomial.
A nonconstant residual orbit would have positive-dimensional closure
through this limit, contradicting the vanishing of its fixed tangent.
This proves the classification and reducedness.

Differentiating the Artin-family identification above identifies the
invariant tangent with $\Ext^1(I,I)_0^{H,R}$. Stability kills the
trace-free $\Ext^0$, and proper-support Calabi--Yau duality kills
the invariant $\Ext^2$ and $\Ext^3$. The derived fixed tangent is
therefore acyclic. For $d=0$ the same assertion follows before taking
curve cohomology: the trace-free local self-Ext complex of the
partition ideal has only the nonzero hook characters in
\eqref{fock:hilbert-hook-tangent}. Its normalized oriented coefficient
is the unit. The orientation comparisons of
Section~\ref{sec:physical} give the unit for every common fixed point.
\end{proof}

\subsection{Closed attracting filtrations and punctual purity}

We use the compact form of oriented hyperbolic localization. For a
torus action $\mu$, write $i^+:Y^+\to Y$ and $p^+:Y^+\to Y^0$.
With the orientation from Section~\ref{sec:physical}, it is
\begin{equation}\label{fock:compact-localization}
 p^+_!(i^+)^*\Phi_Y\simeq\Phi_{Y^0}\otimes\La^{I_\mu}.
\end{equation}
Here $I_\mu$ is the index of
Proposition~\ref{phys:integral-localization}, namely
\[
 (\rk^+H^0T_Y-\rk^-H^0T_Y)
       -(\rk^+H^{-1}T_Y-\rk^-H^{-1}T_Y).
\]
This is the localization theorem for the inverse action in the
convention $p_*\eta^!$ of \cite{KPS}. On a smooth zero-potential chart the index is
$d_+-d_-$. Compact contraction contributes $\La^{2d_+}$, the ambient normalization
contributes $\La^{-d_0-d_+-d_-}$, and the fixed normalization is
$\La^{-d_0}$. Their quotient is exactly the exponent in
\eqref{fock:compact-localization}. The chart maps, orientation
torsors, and their descent in $\MMHM$ were fixed in
Section~\ref{sec:physical}.

\begin{lemma}\label{fock:closed-filtration}
Let $Y$ be a finite-type separated $\Gm$-scheme, let $V$ be an
affine representation of strictly positive weights, and suppose that
$Y\to V$ is proper and equivariant. If $Y$ has a linearized ample
line bundle, it has a finite closed filtration whose differences are
entire attracting schemes over open-and-closed unions of fixed
components. This description holds on arbitrary ordinary bases.
\end{lemma}
\begin{proof}
A power of the ample line gives a relative projective embedding.
Choose homogeneous generators of the finite equivariant module
defining it. Their free cover yields a closed equivariant embedding
$Y\into\mathbf P(W)\times V$ for a finite-dimensional representation
$W$. Order its distinct weights $w_1<\cdots<w_s$ and intersect $Y$
with
$\mathbf P(\bigoplus_{w\geq w_i}W_w)\times V$.
These intersections form a descending closed filtration.
In the $i$th difference, the weight-$w_i$ projective coordinates
generate the unit ideal and the lower coordinates vanish. The
extension of the orbit is explicitly
\begin{equation}\label{fock:orbit-extension}
 ([v_w],v)\longmapsto([t^{w-w_i}v_w],t\cdot v).
\end{equation}
It lies in $Y$ over every ordinary ring: each defining equation
vanishes after inverting $t$, and $R[t]\to R[t,t^{-1}]$ is injective.

Conversely, take an equivariant extension with limit in the
weight-$w_i$ fixed block. Locally on its base a weight-$w_i$
coordinate is nonzero at zero. The inverse image of the complement
of its invariant projective chart is closed, invariant, and disjoint
from zero. Any nonzero geometric orbit in it would specialize to
zero, so it is empty. In this chart a coordinate of relative weight
$k$ is a polynomial $a(t)$ satisfying $a(st)=s^ka(t)$. Comparing
coefficients over $R[t,s,s^{-1}]$ gives $a(t)=t^ka(1)$ for $k\geq0$
and $a(t)=0$ for $k<0$. Thus the extension is exactly
\eqref{fock:orbit-extension}. Separatedness gives uniqueness.
The intersections of the fixed locus with the distinct projective
weight blocks are open and closed. This proves the assertion.
\end{proof}

For the Quot problem on $\A^1$, let $p(t)$ be the characteristic
polynomial of the support. A quotient is killed by $p(t)$ and is
therefore a quotient of the vector bundle $M/p(t)M$. Stability under
$t,\theta,z$ and the characteristic-polynomial condition are closed
incidence equations in a quotient Grassmannian. Consequently its
support map to $\Sym^d\A^1$ is projective. The monomial basis supplies
a linearization; the base weights are $1,\ldots,d$.
Lemma~\ref{fock:closed-filtration} and
Lemma~\ref{fock:fixed-reduced} apply. Each compact attracting layer
has coefficient $\La^{I_R}$, whose only cohomology has degree and
intrinsic weight $I_R$. In the localization long exact sequence the
boundary maps go between pure weights differing by one, and hence
vanish. Strictness of weights gives
\begin{equation}\label{fock:affine-purity}
 H_c^j(D_{\lambda,d,a}(\A^1),\Phi_{d,a})
       \text{ is a sum of copies of }\Th^j.
\end{equation}

The untwisted coefficient $\Phi_{d,a}$ is monodromically Verdier
self-dual. Properness of the support map and the positive-base
contraction adjunction \cite[Proposition 7.2]{KPS}\cite[Lemma 6]{Braden} identify ordinary
cohomology with the cohomology of its punctual fiber at $d[0]$,
with the restricted ambient coefficient. If $D_{\mathrm{punct}}$
denotes that fiber, these identifications are
\[
 R\Gamma(D_{\mathrm{punct}},\Phi_{d,a}|_{D_{\mathrm{punct}}})
 \simeq R\Gamma(D_{\lambda,d,a}(\A^1),\Phi_{d,a})
 \simeq R\Gamma_c(D_{\lambda,d,a}(\A^1),\Phi_{d,a})^\vee.
\]
Thus degree $j$ on the punctual fiber is dual to compact degree
$-j$. Formula~\eqref{fock:affine-purity} makes it a sum of $\Th^j$.

\subsection{Indices and the diagonal hook identity}

We compute the index in arbitrary shape. Let $L_c$ be the number of
boxes of content $c=j-i$. With rows indexed from zero, put
\begin{equation}\label{fock:maya}
 \mathcal B_\lambda=\{\lambda_i-i-1:i\geq0\},\quad
 \sigma(c)=\begin{cases}1&c\in\mathcal B_\lambda,\\-1&c\notin\mathcal B_\lambda,
             \end{cases}\quad
 d_c=\sum_{j-i=c}m_{ij}.
\end{equation}
Use geometric tangent characters $(t_1,t_2,t_3)$ for $(z,\theta,t)$.
Their restrictions to $H,R$ are
$(u^{-1},uv^{-1},v)$, so a monomial
$t_1^{d_1}t_2^{d_2}t_3^{d_3}$ has lexicographic weight
$(d_2-d_1,d_3-d_2)$.
Set
\begin{gather*}
 \kappa=t_1t_2t_3,\quad \mathsf Z_\lambda=\sum_{(i,j)\in\lambda}t_1^{-i}t_2^{-j},\\
 \mathsf Z_m=\sum_{(i,j)\in\lambda}\sum_{\alpha=1}^{m_{ij}}
                   t_1^{-i}t_2^{-j}t_3^\alpha.
\end{gather*}
The bar inverts characters. Put
$P=(1-t_1)(1-t_2)(1-t_3)$. The three-variable Koszul resolution
gives $\chi(A,B)=\overline A BP$ on finite-support differences.
For the stable-pair class $I=\OO-F$, expansion of
$-\chi(I,I)_0$ gives
\[
 V(F)=F-\kappa\overline F-PF\overline F.
\]
Indeed, the trace-free part removes $\chi(\OO,\OO)$, while
$\chi(\OO,F)=F$ and Serre duality gives
$\chi(F,\OO)=-\kappa\overline F$.
The baseline and modified characters are
\[
 F_0=\frac{\mathsf Z_\lambda}{1-t_3^{-1}},\qquad F=F_0+\mathsf Z_m.
\]
Subtracting before evaluating characters gives
\[
 V(F)-V(F_0)=\mathsf Z_m-\kappa\overline{\mathsf Z_m}
 -P\bigl(F_0\overline{\mathsf Z_m}+\overline{F_0}\mathsf Z_m
                         +\mathsf Z_m\overline{\mathsf Z_m}\bigr).
\]
Use $(1-t_3)F_0=-t_3\mathsf Z_\lambda$ and
$(1-t_3)\overline{F_0}=\overline{\mathsf Z_\lambda}$ to obtain the finite
supported character
\begin{align}\label{fock:virtual-character}
 v_m={}&\mathsf Z_m-\kappa\overline{\mathsf Z_m}\\[-2mm]
 &-(1-t_1)(1-t_2)
 \bigl(-t_3\mathsf Z_\lambda\overline{\mathsf Z_m}
       +\overline{\mathsf Z_\lambda}\mathsf Z_m+(1-t_3)\mathsf Z_m\overline{\mathsf Z_m}\bigr).
 \nonumber
\end{align}
Every term is a finite-support difference of Hom complexes.
On $H\times R$, Calabi--Yau duality writes the virtual tangent as
$\Ext^1-(\Ext^1)^\vee$ after removing automorphisms.
Let $\sgn_{\mathrm{lex}}(\omega)$ be the sign of the first nonzero
coordinate of $\omega$, and zero at $(0,0)$. If $c_\omega$
is the coefficient of the weight $\omega=(\omega_1,\omega_2)$
in $v_m$, the changes from the baseline indices are therefore
\begin{align*}
 I_{H,R}(m)-I_{H,R}(0)
   &=\tfrac12\sum_\omega c_\omega\sgn_{\mathrm{lex}}(\omega),\\
 I_H(m)-I_H(0)
   &=\tfrac12\sum_\omega c_\omega\sgn(\omega_1).
\end{align*}
The zero-$H$ part supplies $I_R$, so $I_{H,R}=I_H+I_R$.
In the calculation below all indices are measured relative to the
baseline. Abbreviate $\sgn(D,e)=\sgn_{\mathrm{lex}}(D,e)$ and define
\begin{align*}
 A(D,e)={}&\sgn(D,e)-\sgn(D-1,e)\\
         &-\sgn(D+1,e-1)+\sgn(D,e-1).
\end{align*}
It vanishes outside $D=-1,0,1$; at these
three values it equals, respectively,
$-1-\sgn(e-1)$, $\sgn(e)+\sgn(e-1)$, and $1-\sgn(e)$.
For a legal height increase at $(i,j)$, put $\alpha=m_{ij}+1$,
$c=j-i$, and $q=t_1^{-i}t_2^{-j}t_3^\alpha$.
Replacing $\mathsf Z_m$ by $\mathsf Z_m+q$ in \eqref{fock:virtual-character} gives
\begin{align*}
 \Delta v={}&q-\kappa\overline q\\
 &-(1-t_1)(1-t_2)
 \bigl[-t_3\mathsf Z_\lambda\overline q+\overline{\mathsf Z_\lambda}q
 +(1-t_3)(q\overline{\mathsf Z_m}+\mathsf Z_m\overline q+1)\bigr].
\end{align*}
Pair opposite weights in the half-sign evaluation. For the box
$(l,k)$ put $D=k-l-c$ and $e=\alpha+j-k$. Its baseline contributes
$-A(D,e)$, and its occupied levels contribute
\[
 \sum_{\beta=1}^{m_{lk}}
   \bigl(-A(D,e-\beta)+A(D,e-\beta+1)\bigr)
   =A(D,e)-A(D,e-m_{lk}).
\]
The term $q-\kappa\overline q$ contributes
$\sgn(-c,\alpha+j)$, and the constant term $-P$ contributes $1$.
Adding these contributions gives
\begin{equation}\label{fock:index-increment}
 \Delta I=\sgn(-c,\alpha+j)+1
   -\sum_{(l,k)\in\lambda}A(k-l-c,\alpha+j-k-m_{lk}).
\end{equation}
On diagonal $c$, columns below, equal to, and above $j$ contribute
$2,1,-2$. On diagonal $c+1$, only columns above $j$ contribute,
each $2$; on diagonal $c-1$, only columns below $j$ contribute,
each $-2$. These statements include the endpoint signs $0,1$ and
follow from the legal-increment inequalities for southeast and
northwest heights. If $s=\min(i,j)$, the four counts are
$s,L_c-1-s,L_{c+1}-s-\mathbf1_{c<0},s+\mathbf1_{c>0}$.
Thus the sum in \eqref{fock:index-increment} is
\begin{equation}\label{fock:kernel-sum}
 1+2(L_{c+1}-L_c)+2\mathbf1_{c=0}.
\end{equation}
Counting row endpoints gives
$L_c-L_{c+1}=\mathbf1_{c\in\mathcal B_\lambda}-\mathbf1_{c<0}$.
Since $\alpha+j>0$, \eqref{fock:index-increment} reduces to
$\Delta I=\sigma(c)$.

Restricting \eqref{fock:virtual-character} to $H$ kills its quadratic
term in $\mathsf Z_m$. A legal increment has difference
$F_c(u)-F_c(u^{-1})$, with
\[
 F_c(u)=u^{-c}\bigl(1-(1-u^{-1})(1-u)\overline{\mathsf Z_\lambda}\bigr).
\]
The kernel $2\sgn(D)-\sgn(D-1)-\sgn(D+1)$ is supported at
$D=-1,1$ with values $-1,1$. Therefore
\begin{align}
 \Delta I_H&=\sgn(-c)+L_{c-1}-L_{c+1}
       =\tfrac12\bigl(\sigma(c-1)+\sigma(c)\bigr),\nonumber\\
 I_H&=\tfrac12\sum_cd_c\bigl(\sigma(c-1)+\sigma(c)\bigr),\quad
 I_R=\tfrac12\sum_cd_c\bigl(\sigma(c)-\sigma(c-1)\bigr).
 \label{fock:two-indices}
\end{align}
The first index is constant on each graded-dimension component.
Passing from compact affine cohomology to punctual cohomology changes
$I_R$ to $-I_R$. After the factor $\La^a[d]$ in
\eqref{fock:relative-object}, the punctual exponent and degree are
\begin{equation}\label{fock:punctual-indices}
 J=I_H-I_R=\sum_cd_c\sigma(c-1),\qquad \text{degree}=J-d.
\end{equation}

We use the diagonal-trace rim-hook identity
\cite[Theorem 0.2 and Section 6]{Sulzgruber}. In the present notation
it asserts that reverse plane partitions are enumerated, with their
individual diagonal sums, by independently repeated rim hooks. The
hook of a box of content $c$, arm $a$, and leg $l$ occupies the
diagonal interval $[c-l,c+a]$. That interval contains $l+1$ Maya
members and $a$ nonmembers; its right endpoint is a member and the
preceding left endpoint is a nonmember. Hence
\begin{equation}\label{fock:hook-index}
 \sum_{v=c-l}^{c+a}\sigma(v-1)=l-a-1=e_b,
 \qquad e_b-h_b=-2(a_b+1).
\end{equation}
Equations \eqref{fock:punctual-indices}--\eqref{fock:hook-index}
and the already proved punctual purity give the punctual graded
cohomology object as the symmetric object on the generators
\begin{equation}\label{fock:punctual-generators}
 v^{h_b}\Th^{e_b}[2(a_b+1)],\qquad b\in\lambda.
\end{equation}
The intrinsic weight $k+d$ separates degree $k$ before any global
symmetric-power operation is taken.

\subsection{Moving support and finite symmetric actions}

The punctual calculation must descend with its Hodge structure and
its finite permutation actions. Let $x,y$ be two \'etale
coordinates on an open set $U\subset C$. On a neighborhood $V$ of
the diagonal in $U_t\times U_p$, discard the other sheets of the
two \'etale equivalence relations. Then
\[
 X=x(t)-x(p),\qquad Y=y(t)-y(p)=Xv(t,p),
\]
where $v$ is a unit. Over $B=U_p\times\A^1_s$ form
\begin{equation}\label{fock:coordinate-dnc}
 W=\Spec\bigl(\OO(V)[s,\tau]/(X-s\tau)\bigr),
 \qquad \upsilon=\tau v(t,p).
\end{equation}
It has two \'etale maps to $\A^1_\tau\times B$ and
$\A^1_\upsilon\times B$. At $s=1$ they are the original coordinate
maps; at $s=0$ their ratio is the linear change
$\upsilon=(dy/dx)(p)\tau$. Cotangent lifting preserves the relative
threefold volume and the transverse monomial module.
For a fixed $d$, the support-cycle fiber $d$ times the distinguished
section is the constant punctual Quot scheme over $B$. This holds on nonreduced bases as well.  The characteristic-polynomial
equation for the support cycle implies, by Cayley--Hamilton, that
the quotient is killed by the $d$th power of the section coordinate.
Formal \'etaleness identifies these finite neighborhoods and the
quotient diagrams, and the characteristic-polynomial equations are
retained under this identification.  The annihilation condition
alone is not substituted for the support-cycle condition.
Indeed, the characteristic-polynomial equations give zero positive power
traces.  Since $\upsilon=h(\tau)$ has zero constant term and invertible
linear coefficient, Newton identities give the same equations for
$\upsilon$; the inverse coordinate change proves the converse.

The supported fixed-determinant gluing construction in
Proposition~\ref{phys:parameter-square} applies to these two maps.
Both targets are the same affine reference curve in the same
\(\mathbf P^1\), with the same transverse monomial baseline.
Thus the relative four-Hom comparison is tensored with the identity
of that fixed reference baseline line and point coefficient.
On the completed parameter ring
$R=\C[[p-p_0,s-s_0]]$ its reference branch is constant.
The full-parameter calculation there gives equality of the two
potentials modulo the square of the common critical ideal, for these
same maps. Its algebraic four-Hom line map has square equal to the
determinant of the same cotangent derivative. Faithful flatness of
completion therefore identifies the existing algebraic oriented
critical structures over $B$. Tensor the line map with
$\id_{K_B}$ to retain the smooth-base factor.

Proper pushforward of the punctual comparison gives a map between
pullbacks of one punctual cohomology complex over $U\times\A^1$.
Pullback from $U$ is fully faithful, by the affine-line cohomology
adjunction. The two endpoint maps are equal. At $s=0$ this is the
linear coordinate action. The physical orientation map gives an
action over $\Gm$, and its induced maps on cohomology
objects are morphisms of constant variations. They equal the identity
at $1$, and hence everywhere on the connected group. Thus all moving
coordinate transitions are identity on the punctual Hodge variations.

On an ordered configuration space the finite defect decomposes
canonically by support idempotents, also over nilpotent bases:
$T=\bigoplus_iT_i$. Use a single baseline $G_0$ and the triangles
$G_0\to G_i\to T_i$. Put
\[
 M(G)=\det\fib\bigl(\RHom_{S_K}(G,G)
                         \longrightarrow R\Gamma(S_K,G)\bigr).
\]
Use the equivariant surface and transported orientation of
Lemma~\ref{phys:supported-determinant}. The following grid is
\(H\)-equivariant before taking determinants. Its weight-zero
part compares the fixed orientations; its moving parts supply
the index and permutation factors below.
The supported Hom and section triangles give the line map
\begin{equation}\label{fock:baseline-factorization}
 M(G)M(G_0)^{-1}\simeq
       \bigotimes_i\bigl(M(G_i)M(G_0)^{-1}\bigr).
\end{equation}
The cross complexes $\RHom(T_i,T_j)$ vanish canonically for $i\ne j$;
the volume trace splits by the same idempotents. Taking weight zero
in this grid before determinants gives the oriented fixed-coefficient
comparison, with the determinant functor's regrouping maps.
The merge morphism is \'etale on the labeled branch, since the
idempotents lift uniquely over infinitesimal extensions.
For different reference curves, divide first by their actual
baseline DT point objects, as in \eqref{phys:relative-baseline-root};
do not identify baseline graded lines of different parity.
Fix each baseline unit calibration once. The parity conversion is
a separate fixed choice: \cite[\S7.8, (7.30)--(7.32)]{KPS} chooses
a map \(a:\Phi_{\mathrm{pt},o_{\mathrm{odd}}}\simeq\Q\) satisfying
\(\mathrm{TS}\circ(a^{-1}\otimes a^{-1})=\id_{\Q}\).
The underlying complex orientation-line map for two odd factors
induces a map of \(\mu_2\)-torsors and hence a rational map of
their sign local systems; it is not multiplication of rational
coefficients by \(i\).
For the specified quadratic block,
\cite[Lemma 3.4]{Kinjo} identifies this map with the compact Thom
and product-thimble calibration of scalar \(+1\).
Use the monodromic Hodge realization of these same maps from
Section~\ref{phys:mmhm-section}. Ordered products use the
Thom--Sebastiani products of the already fixed units, so associativity
gives all regrouping and refinement maps. Identity comparisons are
identities, and comparisons through a common reference compose.
This supplies the baseline cancellation in
\eqref{fock:baseline-factorization}; it does not produce a canonical
isometry between arbitrary baseline quadratic lines.
The ordered-configuration variations are consequently constant; their
cohomology still retains the topology of the configuration space.

We check the symmetry used in their descent. In the $J$-model of
monodromic Hodge modules, let $r(x)=x^2$, let
$\iota(x)=-x$ be its deck involution, and put
\[
 \Th=e_-r_*\Q_{\A^1}[1],\qquad
 e_-=(1-\iota)/2.
\]
Its global cohomology vanishes. Its $k$th convolution power is the
full-sign summand of
$(\sum x_i^2)_*\Q_{\A^k}[k]$. A smooth quadratic fiber retracts
equivariantly onto $S^{k-1}$; its vanishing cohomology has determinant
character. A coordinate permutation has its sign on this cohomology,
and the shifted $[1]$ factors have the same Koszul sign. The product
is $+1$. These objects lie in the perverse heart, where rational
realization is faithful. This proves that $\Th$ is even and $\La$
is odd, as stipulated in \eqref{eq:tate-conventions}.

For a relative defect packet, let $m_0,m_+,m_-$ be the Euler ranks
of the surface half in weights zero, positive, and negative. The
four-Hom comparison gives
\begin{equation}\label{fock:packet-parities}
 m_0+m_++m_-=-d,\qquad
 a=m_--m_+,\qquad
 \kappa=m_0+2m_+,\qquad \kappa+a=-d.
\end{equation}
The graded orientation exchange contributes parity $\kappa$.
After the normalization $\La^a[d]=\Th^a[d-a]$, the extra exchange
exponent for two packet colors is
\[
 \kappa_i\kappa_j+(d_i-a_i)(d_j-a_j)
       =2d_id_j+2a_ia_j.
\]
For repeated packets the remaining exponent is
\begin{align*}
 \kappa-a^2+d^2
 &=m_0(m_0+1)+2m_++2m_0(m_++m_-)+4m_+m_-.
\end{align*}
Both are even for all integer Euler ranks. The permutation group
relations themselves come from determinant and Thom--Sebastiani
coherence. The odd finite-defect correction $(-1)^d$ is
multiplicative and has ratio one under exchange and refinement.
Thus the finite symmetric actions are the ordinary derived actions
on \eqref{fock:punctual-generators}. In particular both charge twists
$F_d\mapsto F_d\otimes\Th^{-d}$ and
$F_d\mapsto F_d\otimes\Th^d[-2d]$ are symmetric monoidal.

Thom--Sebastiani products are formed in $\MMHM$. Choose local
critical functions vanishing on their reduced critical loci and
shrink to the zero-critical-value situation of \cite[Theorem 5.3]{SaitoTS}.

\subsection{Global purity and proof of the relative formula}

Write $A_a=Rf_{d,a,*}\Phi_{d,a}$ before twisting by its index.
The global support map is proper, since the dualizing Quot scheme
on the finite thickening of the projective curve is projective.
At a support cycle $\sum d_ip_i$, proper base change and
\eqref{fock:baseline-factorization} identify its coefficient with the
external product of the punctual coefficients, summed over the
compatible local indices. The punctual result shows that every
stalk $H^j(i_x^*A_a)$ is pure of intrinsic weight $j$.
It follows that $\wt(A_a)\leq0$. More explicitly, on a smooth
stratum of dimension $s$, a lisse perverse coefficient is a variation
shifted by $[s]$ and its perverse weight is its fiber weight plus
$s$. Applying this to a stratification adapted to the weight
filtration proves the bound. The untwisted $\Phi_{d,a}$ is
self-dual, and proper pushforward preserves duality. Thus the lower
weight bound also holds:
\begin{equation}\label{fock:relative-purity}
 \wt(A_a)=0,\qquad \wt(L_{\lambda,d})=d.
\end{equation}
We have used self-duality before the twist by $\La^a$.

Pure polarizable monodromic Hodge modules are semisimple. One can see
this directly in the weight-stable Serre quotient defining
$\MMHM$: a pure quotient object of weight $w$ has the pure ambient
lift $\Gr^W_w M$. The latter is semisimple, and its image under an
exact Serre quotient remains semisimple. This also splits the
same-weight extensions used in the punctual purity argument.

Stratify $\Sym^d C$ by support multiplicities. On the ordered finite
cover of a stratum, the preceding coordinate and product comparisons
give the constant punctual objects with their computed stabilizer
actions. The right-hand side of \eqref{fock:relative-series} has the
same description: it assigns box occupancies at each support point,
with total weighted multiplicity $\sum h_br_b$.
Taking finite rational invariants is exact. Equivariant tensor-power
filtrations of short exact sequences show that passage to full
$K_0$ classes preserves these projectors.
For a finite group quotient of $C^s$, the invariant direct image of
its constant object is the constant object of the symmetric product,
including at diagonals: the unit followed by the projector is an
isomorphism on the finite orbit fibers. Therefore finite
closed/open localization on the base gives
\begin{equation}\label{fock:class-before-promotion}
 [L_{\lambda,d}]=
 \left[\bigoplus_{d(\mathbf r)=d}
  (\mu_{\mathbf r})_*\Q_{C_{\mathbf r}}
                    \otimes\Th^{E(\mathbf r)}[2A(\mathbf r)]\right].
\end{equation}

Each box on the right has weight
$e_b+2(a_b+1)=h_b$. Hence both sides of
\eqref{fock:class-before-promotion} are pure of weight $d$.
The component of weight $d+k$ in their classes is exactly
$(-1)^k[\pH^k]$. Semisimplicity identifies the corresponding
perverse objects. A term on the right has perverse degree
$R(\mathbf r)-2A(\mathbf r)$ because $\mu_{\mathbf r}$ is finite
and $C_{\mathbf r}$ is smooth of dimension $R(\mathbf r)$.

We make explicit the genus range of this relative argument.
For every genus one can choose the auxiliary quotient with $L$
of sufficiently large even degree. The quotient to $K_C$ has
even degree $2g-2$, and the kernel transversality and even residue
length used for the supported orientation comparison remain valid.
The monomial thickening is finite over $C$, so its finite-length
Quot schemes are projective in every genus. The punctual purity
and coordinate comparisons use the fixed $\mathbf P^1$ reference
problem, with the same baseline-relative coefficients and their
fixed unit calibrations. No inequality involving $g-1$ is used
in the stalk bound, untwisted self-duality, or weight promotion.
Thus the preceding proof gives the stated relative theorem also
in genus zero and one.

For later use let $U\subset C$ be open and let
$j_d:\Sym^dU\hookrightarrow\Sym^dC$. The Quot problem with
defect supported in $U$ is the inverse image of $\Sym^dU$;
its support map is proper by base change. Restrict the existing
physical coefficient and the same fixed baseline calibration.
Since every hook length is positive,
\[
 \mu_{\mathbf r}^{-1}(\Sym^dU)
       =\prod_{b\in\lambda}\Sym^{r_b}U.
\]
The restricted $\mu_{\mathbf r}$ is consequently finite.
Proper base change and the exact rational permutation projectors
therefore restrict \eqref{fock:relative-series} to the full
$K_0(\MMHM)$ identity on $\bigsqcup_d\Sym^dU$, with the same
finite actions. This open-restriction statement does not assert
purity after compact integration over $U$.
This proves Theorem~\ref{fock:relative-theorem} and its
open-restriction form.

Twisting by the symmetric charge $\Th^{-d}$ changes the box
generator to
\begin{equation}\label{fock:ordinary-charge}
 v^{h_b}(\delta_{h_b})_*\Q_C(a_b+1)[2(a_b+1)].
\end{equation}
Thus the constituents of $\Th^{-d}L_{\lambda,d}$ lie in the
ordinary Hodge-module image, with trivial auxiliary monodromy.
This conclusion retains the $H^1(C)$ and all its exterior
powers under proper integration.

\subsection{Properness of the positive spectral map}

The positive spectral map $P_{r,\chi}(X)\to\cA_r^L$ records the characteristic
polynomial of $az+b\theta$. We will use its properness both for the
comparison endpoint and for a closed filtration of the whole nil
locus.

\begin{proposition}\label{fock:properness}
The positive spectral maps on $P_{r,\chi}(X_0)$ and
$P_{r,\chi}(X_1)$ are proper. The restriction of the latter to
$N_{r,\chi,\red}$ is
equivariant for \eqref{fock:antidiagonal} and the positive grading
on $\cA_r^L$, and admits an $H$-linearized ample line bundle.
\end{proposition}
\begin{proof}
The closed immersions $f_s$ of \eqref{source:scalar-base-map}
and the finite spectral addition of
Lemma~\ref{source:finite-addition} show that, for each rank
partition, the map
\begin{equation}\label{fock:cycle-cover}
 \prod_i(\cA_{r_i}^{K_C}\times\A^1)\longrightarrow\cA_r^L
\end{equation}
is finite.

On every compact irreducible curve in $X$, the function $z$ is
constant, and its projection to $\Tot(K_C)$ is a spectral divisor
finite over $C$. Thus the finitely many maps
\eqref{fock:cycle-cover} parameterize all compact effective cycles
of rank $r$, with their multiplicities.
Choose on $Y=\mathbf P_C(\OO_C\oplus K_C\oplus\OO_C)$
a polarization $\OO_Y(k)\otimes\pi^*M$, with $k>0$ and $M$
sufficiently positive. Its tautological factor is trivial on $X$,
so a compact pair of invariants $(r,\chi)$ has Hilbert polynomial
$r\deg(M)n+\chi$. Given a DVR $R$, a generic stable pair, and an
extension of its positive spectral coefficients over $R$, the
projective stable-pair moduli on $Y$ extend the pair over $R$.
After a finite extension of the fraction field, its generic cycle
lifts to one of the finite maps \eqref{fock:cycle-cover}; choose a
DVR $R'$ extending the valuation. Properness of that finite map
extends the lift over $R'$. Its monic spectral factors, together
with their scalar $z$ coordinates, define a closed family
$Z\subset X_{R'}$, proper over $R'$, containing the generic support.
A power of the ideal of $Z$ annihilates the generic sheaf.
Its image in the extended sheaf vanishes as well: it is generically
zero and the sheaf is $R'$-flat. Thus the whole extended support
lies in $Z$, including every zero-dimensional defect.
Boundary avoidance descends along the faithfully flat map
$\Spec R'\to\Spec R$. The positive coefficients of the extension
are the prescribed ones by separatedness, and uniqueness follows
from the projective moduli. This proves the valuative criterion.

For $X_0=\Tot_C(L\oplus A)$, the pullback of $A$ to the
normalization of any compact irreducible curve has negative degree.
Its transverse coordinate is consequently zero. Every compact cycle
lies in $\Tot_C(L)$ and is a finite spectral divisor. The same DVR
argument, now with the ordinary positive spectral coefficients as
the cycle parameters, proves properness for this row as well.

At a geometric nil point, the commuting $\theta,z$ are
simultaneously triangularizable over the curve's generic field after
extension, and the diagonal entries of $z$ vanish. Hence
\begin{equation}\label{fock:nil-equivariance}
 \operatorname{char}(az+b\theta)=\operatorname{char}(b\theta),\quad
 \operatorname{char}(au^{-1}z+bu\theta)=\operatorname{char}(bu\theta).
\end{equation}
These are identities of regular functions on the reduced nil locus,
and give the asserted positive-base equivariance.
The $H$ action extends to $Y$. An $H$-linearized polarization induces
linearizations on the projective section factor and the Pl\"ucker
line in the stable-pair GIT construction \cite{ST}. It commutes
with the framing linear group. Passing to the invariant graded ring
and a divisible Veronese gives a linearized ample line on the
projective stable-pair compactification. Its restriction gives the
required line on the nil locus.
\end{proof}

\subsection{The whole nil locus}

Proposition~\ref{fock:properness} and
Lemma~\ref{fock:closed-filtration} give a finite closed filtration
of $N_{r,\chi,\red}$ by whole attracting schemes over unions of
complete fixed components. These are the reductions of the ambient
attractors. Indeed, on an arbitrary ordinary ring the $j$th
characteristic coefficient of $z$ in an attracting family has
Laurent form $u^{-j}c_j$. Extension through zero forces $c_j=0$,
by injectivity of $R[u]\to R[u,u^{-1}]$.
On a reduced test base the orbit extension is reduced and therefore
factors through $N_{r,\chi,\red}$; the converse is immediate.
The universal reduced attractors and their limit maps consequently
agree. Hodge modules and their six operations are insensitive to
nilpotent thickenings, so \eqref{fock:compact-localization} computes
the layers with exactly the coefficient
\eqref{source:nil-coefficient}.

The baseline Euler characteristic and $H$-index are
\begin{align}
 \chi_0(\lambda)
 &=\chi\!\left(\bigoplus_{(i,j)\in\lambda}K_C^{-j}\right)
   =-h\sum_{(i,j)\in\lambda}(2j+1)
   =-h\norm{\lambda}^2,\label{fock:baseline-chi}\\
 I_0(\lambda)
 &=\sum_{b\in\lambda}\chi(K_C^{a_b+1})
   =h\sum_{b\in\lambda}(2a_b+1)
   =h\norm{\lambda}^2=-\chi_0(\lambda).
 \label{fock:baseline-index}
\end{align}
The positive transverse hook line is $K_C^{a_b+1}$, explaining
the second formula. For fixed $\lambda$, the defect is
$d=\chi-\chi_0(\lambda)$. The corresponding complete attracting
layer has compact cohomology
\begin{align}
 &R\Gamma(D_{\lambda,d,a},\Phi_{d,a}\otimes\La^{\chi+I_0+a})
       =R\Gamma(D_{\lambda,d,a},\Phi_{d,a}\otimes\La^{d+a}),
       \nonumber\\
 &\hspace{22mm}\bigoplus_aR\Gamma(D_{\lambda,d,a},
                         \Phi_{d,a}\otimes\La^{d+a})
       =R\Gamma(\Sym^dC,\Th^d[-2d]L_{\lambda,d}).
       \label{fock:whole-layer}
\end{align}
The latter is pure of complex weight zero by
\eqref{fock:relative-purity}. The symmetric charge changes each
generator of \eqref{fock:relative-series} to
\begin{equation}\label{fock:normalized-box}
 \Th^{h_b+e_b}[2(a_b+1)-2h_b]
      =\TT^{l_b}[-2l_b].
\end{equation}
Hence the perverse cohomology and the proper cohomology of the
normalized layer are ordinary pure Hodge objects, with summands
$(\mu_{\mathbf r})_*\Q_{C_{\mathbf r}}(-L(\mathbf r))[-2L(\mathbf r)]$.

For fixed $r,\chi$ there are finitely many partitions, and each
partition fixes $d$. Each remaining projective Quot scheme has
finitely many connected components; its index and the weight of the
linearized ample line are locally constant. Every filtration layer
therefore selects an open-and-closed union of complete components.
Its proper cohomology is a direct summand of
\eqref{fock:whole-layer}, so has the same purity and ordinary
coefficient properties.
In the compact-cohomology sequences of successive closed
filtration steps, the boundary maps join weights differing by one
and vanish. The remaining extensions of a fixed weight split in
the pure polarizable heart. This gives
\eqref{fock:nil-cohomology}, including its degree and auxiliary
monodromy assertions, and proves Theorem~\ref{fock:nil-theorem}.

\begin{remark}\label{fock:grading-distinction}
The perverse degree in \eqref{fock:perverse-formula} belongs to the
defect support map to $\Sym^d C$. The Hitchin perverse degree
is extracted from the source primitive using $x$ in
Section~\ref{sec:recovery}. Theorem~\ref{fock:nil-theorem} supplies
the ordinary Hodge cohomology and its purity in each degree.
\end{remark}

\section{Hodge recovery and the character-variety formula}
\label{sec:recovery}

We combine the two calculations before taking any numerical
realization. All formal variables in this section are even.
For a bounded Hodge complex $K$, its class is
$[K]=\sum_j(-1)^j[H^j(K)]$.
Let $q_m:C^m\to\Sym^mC$ be the finite quotient by $S_m$.
For the unshifted constant Hodge complexes, the adjunction map gives
\[
 \Q^H_{\Sym^mC}\simeq
       \bigl(Rq_{m,*}\Q^H_{C^m}\bigr)^{S_m}.
\]
Indeed, the finite direct image $Rq_{m,*}\Q^H_{C^m}[m]$
is a Hodge module. Its averaging idempotent
$e_m=(m!)^{-1}\sum_{\sigma\in S_m}\sigma$ splits in this abelian
category. The rational realization of $\operatorname{im}e_m$ is
$\Q_{\Sym^mC}[m]$: each fiber is one $S_m$-orbit and has no higher
rational cohomology. The shifted adjunction map induces this
isomorphism on rational realizations. Conservativity of rational
realization, followed by shifting back, proves the displayed
isomorphism. Consequently, Hodge K\"unneth and the geometric
permutation action give
\[
 H^j(\Sym^mC,\Q)\simeq
 \bigoplus_{\substack{a,b,c\geq0\\a+b+c=m\\b+2c=j}}
       \bigwedge^bH^1(C,\Q)\otimes\TT^c
\]
as rational Hodge structures
\cite[Theorem~1 and \S1.12]{MSSymmetric}. Here the action on the K\"unneth
factors uses the Koszul sign, so the degree-one factor contributes
an exterior power. With the alternating-class convention above,
and with
$\bigwedge_{-y}H^1(C):=\sum_{b=0}^{2g}(-y)^b[\bigwedge^bH^1(C)]$,
this yields
\begin{equation}\label{rec:curve-zeta}
 \zeta_C(y)=\sum_{m\geq0}[H^*(\Sym^mC)]\,y^m
       =\frac{\bigwedge_{-y}H^1(C)}{(1-y)(1-\TT y)}.
\end{equation}

\subsection{The identity in full Hodge classes}

Define the series of the original restricted physical coefficients by
\begin{equation}\label{rec:nil-series-definition}
 Z_{\nil}(R,x)=1+\sum_{r\geq1}\sum_\chi
       R^rx^\chi[R\Gamma_c(N_{r,\chi},K_{r,\chi})].
\end{equation}
Theorem~\ref{fock:nil-theorem} gives
\begin{equation}\label{rec:nil-fock-series}
 Z_{\nil}(R,x)=\sum_\lambda R^{|\lambda|}
        x^{-h\norm{\lambda}^2}
        \prod_{b\in\lambda}\zeta_C(x^{h_b}\TT^{l_b}).
\end{equation}
The degreewise ordinariness and purity proved above place these
classes in $K_0(\MHS)$.

Choose an integer $d$ coprime to $r$ with
$\zeta=\exp(2\pi i d/r)$, and set $\chi_*=d-r(g-1)$.
Let $M_K$ be the smooth moduli space of stable $K_C$-Higgs
bundles of rank $r$ and degree $d$, equivalently of Euler
characteristic $\chi_*$. This is the degree matching the fixed
twist in \eqref{eq:character-variety}. The source formula permits
this choice of its coprime parameter. Let
$h_K:M_K\to\cA_r^{K_C}$ be its Hitchin map, and put
\begin{equation}\label{rec:hitchin-perverse-objects}
 P_i^K=\pH^i Rh_{K,*}\Q_{M_K}[2N_r],\qquad
 A_i=[R\Gamma_c(\cA_r^{K_C},P_i^K)].
\end{equation}
The scalar primitive of Section~\ref{sec:scalar}, restricted to
the characteristic-nil locus, is
\begin{equation}\label{rec:scalar-primitive}
 x^{i+1+u+v}P_i^K[-i-2v]\otimes\TT^{v-N_r},
 \qquad u,v\geq0.
\end{equation}
Proper base change and compact integration of the finite spectral
addition maps preserve its symmetric-power operations.
Taking the plethystic logarithm of the source identity, summing $u,v$,
and using the shift in \eqref{rec:scalar-primitive} give
\begin{equation}\label{rec:primitive-identity}
 [R^r]\Log Z_{\nil}(R,x)
    =\frac{x\TT^{-N_r}}{(1-x)(1-x\TT)}
                 \sum_i(-x)^iA_i.
\end{equation}
Both sides are now ordinary. The exact left inverse to the ordinary
embedding into the monodromic category gives an injection on their
Grothendieck groups, so the source identity gives
\eqref{rec:primitive-identity} in $K_0(\MHS)$.

Equivalently, define
\begin{equation}\label{rec:recovered-series}
 F_r(x)=x^{-1}\TT^{N_r}(1-x)(1-x\TT)
                  [R^r]\Log Z_{\nil}(R,x).
\end{equation}
Then
\begin{equation}\label{rec:perverse-class-identity}
 F_r(x)=\sum_i(-x)^i
            [R\Gamma_c(\cA_r^{K_C},P_i^K)].
\end{equation}
The variable $x$ records Euler characteristic; the source primitive
identifies its exponent $i$ with the Hitchin perverse coefficient in
\eqref{rec:perverse-class-identity}.

All these operations are coefficientwise finite. For the finite
rank range chosen at the start, the positive-source coefficients
and the stable-pair endpoints vanish below $a_r$. For
$r=\sum r_i$,
\begin{equation}\label{rec:lower-bound-addition}
 \sum_i a_{r_i}-a_r=\ell\sum_{i<j}r_ir_j\geq0.
\end{equation}
At a fixed $(r,\chi)$, lower bounds on every $\chi_i$ consequently
give upper bounds as well. Each primitive has a finite perverse
range, and its fixed sum $u+v$ has finitely many choices.
The geometric series in \eqref{rec:curve-zeta} have positive
$x$-degrees after their baseline shift, and there are finitely many
partitions in fixed rank. This defines the positive-rank and
lower-bounded-characteristic completion in which
\eqref{rec:nil-fock-series}--\eqref{rec:perverse-class-identity}
hold.

\subsection{Recovering perverse-graded Hodge structures}
\label{rec:degree-recovery}

Let $h_M:M\to\mathcal A$ be proper, with $M$ smooth semiprojective
of dimension $2N$, and put $P_i=\pH^iRh_{M,*}\Q_M[2N]$.
If $F(x)=\sum_i(-x)^i[R\Gamma_c(\mathcal A,P_i)]$, the extraction
and duality below apply to these data.  For the present application
we retain the notation $(M_K,\cA_r^{K_C},N_r,P_i^K,F_r)$ from
\eqref{rec:perverse-class-identity}.

The moduli space $M_K$ is smooth semiprojective: properness of
$h_K$ and positive scaling of its base give a limit of every scaling
orbit, and the fixed locus lies in the projective nil fiber.
Thus $H^D(M_K)$ is pure of weight $D$ by
\cite[Corollary 1.3.2]{HRVPurity}. Smooth duality gives the same
purity for $H_c^D(M_K)$. This is independent of the stable-pair
purity proved in Section~\ref{sec:fock}.
The proper decomposition theorem in Hodge modules makes
$H_c^j(\cA_r^{K_C},P_i^K)$ a direct summand of
$H_c^{j+2N_r+i}(M_K)$. It is therefore pure of weight
$2N_r+i+j$. Distinct $j$ have distinct weights, so
\eqref{rec:perverse-class-identity} implies
\begin{equation}\label{rec:weight-recovery}
 [H_c^j(\cA_r^{K_C},P_i^K)]
   =(-1)^{i+j}\Gr^W_{2N_r+i+j}\bigl([x^i]F_r(x)\bigr).
\end{equation}
The right side belongs to the Grothendieck group of pure polarizable
Hodge structures of that weight. This category is semisimple, so
its class determines its isomorphism class. Formula
\eqref{rec:weight-recovery} recovers the pure Hodge structure
$H_c^j(\cA_r^{K_C},P_i^K)$ for every $i,j$.

Normalize the perverse Leray filtration by
$Rh_{K,*}\Q[N_r]$, so its index $k$ corresponds to the
perverse object $P_{k-N_r}^K$. The ordinary piece in degree $D$ is
\begin{equation}\label{rec:ordinary-piece}
 V_{D,k}=H^{D-N_r-k}(\cA_r^{K_C},P_{k-N_r}^K).
\end{equation}
Duality gives
$\mathbb D P_i^K=P_{-i}^K(2N_r)$, whence
\begin{equation}\label{rec:compact-ordinary-duality}
 V_{D,k}\simeq
  H_c^{N_r+k-D}(\cA_r^{K_C},P_{N_r-k}^K)^\vee
                                     \otimes\TT^{2N_r}.
\end{equation}
In particular the compact indices and weight corresponding to
$(D,k)$ are
\begin{equation}\label{rec:index-table}
 i_c=N_r-k,\qquad j_c=N_r+k-D,\qquad
 2N_r+i_c+j_c=4N_r-D.
\end{equation}
Write $\beta_{D,k}=\dim V_{D,k}$. Equations
\eqref{rec:nil-fock-series}, \eqref{rec:weight-recovery}, and
\eqref{rec:compact-ordinary-duality} determine these dimensions as
well as the underlying pure Hodge structures.

\subsection{The hook expression}

Apply the weight character only at this point. Write $s$ for the
character of $\Th$, so $\TT$ has character $s^2$. Since
$H^1(C)$ has weight one and dimension $2g$,
\begin{equation}\label{rec:curve-weight-character}
 \zeta_C(y;s)=\frac{(1-sy)^{2g}}{(1-y)(1-s^2y)}.
\end{equation}
Write $Z_{\nil}(R,x;s)$ for the weight character of
$Z_{\nil}(R,x)$. Formula \eqref{rec:nil-fock-series} gives
\begin{equation}\label{rec:weight-fock-series}
 Z_{\nil}(R,x;s)=\sum_\lambda R^{|\lambda|}
    x^{-h\norm{\lambda}^2}
    \prod_{b\in\lambda}
      \zeta_C(x^{h_b}s^{2l_b};s).
\end{equation}
Let $E_c(P_i^K;s)$ denote the alternating weight character of
$R\Gamma_c(\cA_r^{K_C},P_i^K)$. Then
\eqref{rec:primitive-identity} says
\begin{equation}\label{rec:weight-primitive}
 [R^r]\Log Z_{\nil}(R,x;s)
   =\frac{x s^{-2N_r}}{(1-x)(1-xs^2)}
                  \sum_i(-x)^iE_c(P_i^K;s).
\end{equation}
At each fixed rank all expressions are rational functions in these
variables. An identity in the indicated Laurent completion is thus
an identity of rational functions. We may now substitute
\begin{equation}\label{rec:hook-substitution}
 x=z^{-2},\qquad s=zw.
\end{equation}
The substitution is taken in the field of rational functions.

For a box with arm $a$ and leg $l$, its zeta argument is
$x^{a+l+1}s^{2l}=w^{2l}/z^{2a+2}$. Its contribution is
\begin{equation}\label{rec:box-cancellation}
 z^{-2h(2a+1)}
 \frac{(z^{2a+1}-w^{2l+1})^{2g}}
      {(z^{2a+2}-w^{2l})(z^{2a}-w^{2l+2})}.
\end{equation}
The baseline contributes $z^{2h\norm{\lambda}^2}$.
The identity $\sum_{b\in\lambda}(2a_b+1)=\norm{\lambda}^2$
cancels these powers for every partition. Hence
$Z_{\nil}(R,z^{-2};zw)=\Omega(R;z,w)$ from \eqref{eq:omega}. Multiplying
\eqref{rec:weight-primitive} by $(z^2-1)(1-w^2)$ gives
\begin{equation}\label{rec:barh-perverse}
 \overline H_r(z,w)=(zw)^{-2N_r}
                \sum_i(-z^{-2})^iE_c(P_i^K;zw).
\end{equation}
The signs are additive inverses in the lambda ring. The Adams
operations fix $-1$, so $\psi_d(-s)=-s^d$.

The compact indices in \eqref{rec:index-table} have total sign
$(-1)^{i_c+j_c}=(-1)^D$ and weight $4N_r-D$.
Substitution in \eqref{rec:barh-perverse} gives the finite formula
\begin{equation}\label{rec:barh-betti}
 \overline H_r(z,w)=
    \sum_{D,k}\beta_{D,k}(-1)^D z^{2k-D}w^{2N_r-D}.
\end{equation}
\subsection{Proof of Theorem~\ref{thm:hrv}}

Under nonabelian Hodge theory, the $P=W$ theorem
\cite[Theorem 0.2]{MSPW} identifies the normalized filtration with
\begin{equation}\label{rec:pw}
 P_kH^D(M_K,\Q)=W_{2k}H^D(\cM_{g,r},\Q)
                    =W_{2k+1}H^D(\cM_{g,r},\Q).
\end{equation}
This equality of filtrations under the cohomological
identification implies
$\dim\Gr^W_{2k}H^D(\cM_{g,r})=\beta_{D,k}$.
The normalized tautological-generator argument in the following paragraph gives the Hodge--Tate assertion, and hence
$H(\cM_{g,r};q,t)=\sum_{D,k}\beta_{D,k}q^kt^D$.
For each summand of \eqref{rec:barh-betti},
\begin{align*}
 &(t\sqrt q)^{2N_r}(-1)^D
       (\sqrt q)^{2k-D}
       \left(-\frac1{t\sqrt q}\right)^{2N_r-D}
       =q^kt^D.
\end{align*}
This proves Theorem~\ref{thm:hrv}.

The argument also determines the multiplicities in the rational
Tate decomposition of \cite[Corollary 1]{Shende}.
We recall its Hodge-theoretic explanation. Shende's theorem places each rational
tautological generator of weight $2k$ in
$F^k\cap\overline F^k\cap W_{2k}$. Tautological generation for
coprime Higgs moduli \cite[Theorem 7]{Markman}, including the determinant
factor for $\GL_r$, shows that products of these classes span
cohomology. They give a surjection of Hodge structures from a finite
direct sum of $\Q(-k)$ to $H^D(\cM_{g,r})$.
A quotient of this semisimple object is semisimple. Consequently
\begin{equation}\label{rec:split-tate}
 H^D(\cM_{g,r},\Q)\simeq
       \bigoplus_k\Q(-k)^{\oplus\beta_{D,k}}.
\end{equation}
Formula~\eqref{rec:weight-recovery} supplies the multiplicities
in this splitting.

\begin{corollary}\label{rec:polynomial-symmetry}
The rational function $\overline H_r(z,w)$ is a polynomial,
$\overline H_r(z,-w)$ has nonnegative integer coefficients, and
\[
 \overline H_r(z,w)=\overline H_r(w,z).
\]
\end{corollary}
\begin{proof}
The smooth affine variety $\cM_{g,r}$ has dimension $2N_r$.
Artin vanishing applied to $\Q[2N_r]$ gives $H^D=0$ for
$D>2N_r$ \cite[Section 4.1]{BBD}. The ordinary weight bound
for smooth varieties gives $2k\geq D$ whenever
$\beta_{D,k}\ne0$. Both exponents in
\eqref{rec:barh-betti} are nonnegative; replacing $w$ by $-w$
cancels the displayed sign. Relative hard Lefschetz for the proper
Hitchin map gives
\[
 \beta_{D,k}=\beta_{D+2(N_r-k),\,2N_r-k}.
\]
It interchanges the two exponents in \eqref{rec:barh-betti} and
preserves the parity of $D$.
\end{proof}

\providecommand{\End}{\operatorname{End}}
\section{Root curves and the positive comparison}\label{root:geometry}

\subsection{Numerical classes and a positive length}

Let $C$ be a smooth projective connected complex curve of genus $g$,
let $p_1,\ldots,p_m$ be distinct points, and let $s_1,\ldots,s_m$
be positive integers.  Throughout this section
\[
 \nu:\mathcal X=C[\sqrt[s_1]{p_1},\ldots,\sqrt[s_m]{p_m}]
       \longrightarrow C
\]
is the tame root stack, $E_p$ is its reduced root divisor, and
$K=K_{\mathcal X}$.  Thus $\nu^*p=s_pE_p$.  A local chart at $p$
is $[\Spec\C[t]/\mu_{s_p}]$, with coarse parameter $u=t^{s_p}$.
All equivariant complexes below are formed on this chart and then
passed to invariants.  In particular, invariants are taken before
determinants, traces, or cohomology of a complex.

Choose the character convention for which a bundle $E$ has profile
$\boldsymbol\mu=(\mu_{p,c})_{p,0\leq c<s_p}$ and age
\[
 a(\boldsymbol\mu)=\sum_p\sum_{c=0}^{s_p-1}
                      \frac{c}{s_p}\mu_{p,c}.
\]
Every row of a rank-$r$ profile has sum $r$.  With this convention
the age of the canonical character at $p$ is $(s_p-1)/s_p$.
Put
\[
 \kappa=\sum_p\left(1-\frac1{s_p}\right),\qquad
 k=\deg_{\rm orb}K=2g-2+\kappa.
\]
The numerical class retained in all Hall constructions is
$(r,\chi,\boldsymbol\mu)$.  The
root-curve Riemann--Roch formula reads
\begin{equation}\label{root:rr}
 \deg_{\rm orb}E=\chi(E)-r(1-g)+a(\boldsymbol\mu).
\end{equation}
It follows either by writing a root line locally as an ordinary
line times a fractional divisor, or by filtering a parabolic bundle
by its character eigenspaces and applying ordinary Riemann--Roch
to the successive elementary modifications.

The additive charge used to choose bounded windows is
\begin{equation}\label{root:centered-charge}
 q(E)=\deg_{\rm orb}E-\frac{k}{2}\rk E
      =\chi(E)+a(\boldsymbol\mu)-\frac{r\kappa}{2}.
\end{equation}
For a finite sheaf $T$, this means
$q(T)=\deg_{\rm orb}T$.  A nonzero finite sheaf has strictly
positive charge: a simple at a root of order $s$ has charge $1/s$,
whatever its character.  Its ordinary Euler characteristic can be
zero.  In particular, ordinary Euler characteristic alone cannot
be used as a length function for a root Quot scheme.

\begin{lemma}\label{root:positive-mass}
Fix a bundle $E_0$, an endpoint profile $\boldsymbol\mu$, and an
integer $\chi$. With $E$ required to be a bundle, the finite
quotients, or finite extensions,
\[
 0\longrightarrow E_0\longrightarrow E\longrightarrow T
       \longrightarrow0,
 \qquad \chi(E)=\chi,\quad \operatorname{profile}(E)
                          =\boldsymbol\mu,
\]
have a fixed nonnegative modified length, positive when $T\ne0$.
They form a bounded projective Quot problem. In families, $T$ is
finitely presented and flat over the parameter scheme, with proper
zero-dimensional fibers, and projectivity is relative to that scheme.
Nonreduced finite modules are included.
\end{lemma}

\begin{proof}
At a root point use the character convention in which an endpoint
line has character $z^{-\gamma}$, $z^s=1$.  Derived restriction of
the exact sequence gives
\begin{equation}\label{root:representation-difference}
 [E|_p]-[E_0|_p]=(1-z)[T_p]
          \quad\hbox{in }\Z[z]/(z^s-1).
\end{equation}
The kernel of multiplication by $1-z$ is
$\Z(1+z+\cdots+z^{s-1})$.  The invariant multiplicity of the
displayed regular representation is one.  Hence the endpoint
characters and the invariant Euler increment determine the full
representation class of a punctual defect, once its support is
fixed.  For an arbitrary distribution of support, additivity gives
\begin{equation}\label{root:length-age}
 \deg_{\rm orb}T
   =\chi(T)+\sum_p
         \bigl(a(E|_p)-a(E_0|_p)\bigr).
\end{equation}
This formula can also be checked on a local interval of length
$m$: if $\gamma=(m+j)\bmod s$ and $r_0=\lfloor(m+j)/s\rfloor$,
then
\[
 \frac{m}{s}=r_0-\left\lfloor\frac{j}{s}\right\rfloor
                  +\frac{\gamma-(j\bmod s)}{s}.
\]
Every finite module has a filtration by such simple intervals,
so additivity gives the formula for every finite module.

For a global integral measure of orbifold length, set
$S=\prod_p s_p$ and use the generating bundle
\begin{equation}\label{root:generating-bundle}
 \mathcal G=
 \bigoplus_{0\leq a_p<s_p}
                  \bigotimes_p\OO_{\mathcal X}(a_pE_p).
\end{equation}
It has rank $S$ and contains every character at $p$ exactly
$S/s_p$ times.  Consequently
\begin{equation}\label{root:modified-length}
 N(T):=\chi(T\otimes\mathcal G^\vee)
       =S\deg_{\rm orb}T
       =S\left(\chi(T)+\sum_p
          (a(E|_p)-a(E_0|_p))\right).
\end{equation}
It is a nonnegative integer and is zero only for $T=0$.
The right side is fixed in the statement.  The root Quot
construction, using $\mathcal G$ and a coarse ample line,
therefore gives a projective parameter space with fixed modified
Hilbert polynomial \cite[Proposition 4.20]{rootNironi}.
Equivariance, a fixed character class, and invariance of the kernel
under a fixed algebra action on the source are closed conditions,
with the character class selecting open and closed components.
This can be seen directly on an affine chart: a finite cover module
is killed by the characteristic polynomial of multiplication by
$t$ on the whole module, and its quotients are closed subschemes
of a finite-module Grassmannian.  Taking invariants is exact, so
all the assertions commute with base change. To pass from extensions
to quotients, apply $\mathcal Hom(-,K)$ to the displayed exact
sequence. With $T^\dagger=\mathcal Ext^1(T,K)$ this gives
\[
 0\longrightarrow E^\vee K\longrightarrow E_0^\vee K
      \longrightarrow T^\dagger\longrightarrow0.
\]
Local duality preserves the cover length at each root point and
hence the orbifold length. Serre duality gives
$\chi(E^\vee K)=-\chi(E)$, so
$\chi(T^\dagger)=\chi(T)$. The endpoint character $c$ becomes
$s_p-1-c$. For base change, work on an equivariant curve chart over
a base ring $R_0$. Let $M$ be the finite locally free $R_0$-module
representing $T$, with coordinate action $t_M$. It has the
equivariant resolution
\[
 0\longrightarrow R_0[t]\otimes_{R_0}M\,dt
   \xrightarrow{d}R_0[t]\otimes_{R_0}M
   \longrightarrow M\longrightarrow0,
 \qquad d(m\,dt)=tm-t_Mm.
\]
Injectivity and exactness follow by division by the monic matrix
$t-t_M$. Dualizing into the relative canonical line identifies
the sole cohomology, in degree one, with
$M^\vee=\Hom_{R_0}(M,R_0)$, with coordinate action $t_M^\vee$.
It is finite locally free and commutes with arbitrary base change.
Exact invariants preserve these identifications on the root chart.
Thus Serre duality identifies the extension problem with the
fixed-length quotient problem for $E_0^\vee K$ in families.
\end{proof}

Serre duality has to retain the profile.  Write
$\mu^\vee_{p,c}=\mu_{p,s_p-1-c}$.  Then
\begin{equation}\label{root:duality-charge}
 \chi(E^\vee K)=-\chi(E),\qquad
 a(\boldsymbol\mu)+a(\boldsymbol\mu^\vee)=r\kappa,
 \qquad q(E^\vee K)=-q(E).
\end{equation}
The last equality is why the centered charge is useful.  The
formal variable $x$ will nevertheless always record $\chi$.

\subsection{A coarse positive quotient and bounded windows}

Fix a rank bound $R$.  Choose a line bundle $L_0$ on $C$ of
sufficiently large even degree $\ell$, put $L=\nu^*L_0$, and
choose a surjection
\begin{equation}\label{root:positive-quotient}
 0\longrightarrow A=KL^{-1}\longrightarrow K\oplus\OO_{\mathcal X}
    \xto{(b,a)}L\longrightarrow0.
\end{equation}
Here $a$ and $b$ have no common zero, and $a$ is chosen nonzero
at every root point. If $s_p>1$, the map $b:K\to L$ vanishes on
the residual gerbe because its source and target inertia characters
differ. Away from the roots a general choice has disjoint zero divisors.
We also arrange that $b$ has an ordinary zero. Indeed,
\[
 \nu_*(LK^{-1})=
 L_0K_C^{-1}\Bigl(-\sum_{s_p>1}p\Bigr).
\]
For sufficiently large $\ell$ this line bundle is basepoint-free
of positive degree, so a general section has a zero away from the
roots. The section $a$ can be chosen nonzero at all zeros of $b$
and at the root points. Enlarge $\ell$ so that
$\deg_{\rm orb}A<0$ and every vanishing assertion below holds in
ranks at most $R$.
The regular-character elementary correspondence below imposes
that the $L$-field act by one common scalar on all character lines
of the quotient. Since $L$ is a coarse pullback, its inertia is
trivial and this condition is equivariant; it is an additional
condition on the correspondence.

Let $S_0$ be a common multiple of the root orders and define
\[
 H=\max(k/2,0),\quad
 \alpha_r=-H-\frac{\ell(r-1)}2,\quad
 A_r=r\alpha_r,\quad
 \epsilon_r=\frac1{4S_0r},\quad
 c_r=\alpha_r-\epsilon_r.
\]
All centered charges lie in $(2S_0)^{-1}\Z$.  Thus replacing a
weak lower slope bound $\alpha_r$ by the strict cutoff $c_r$
does not alter the allowed numerical classes.

In the following window and nilpotence arguments the full ordinary
source means the normalized object $\mathcal A_\chi(c)$ of
\eqref{cmp:ordinary-source}, with the full root class retained.
Likewise the comparison cofiber means
\[
 K_\chi(c)=\cofib\Sigma_\chi(c),\qquad
 \Sigma_\chi(c)=\Delta_\chi(c)\otimes\La^\chi,
\]
with the profile suppressed from the notation. All quotient-category
statements below concern these normalized objects.

\begin{lemma}\label{root:windows}
The bounded comparisons of
Lemmas~\ref{cmp:cyclic-bound} and~\ref{cmp:finite-types} hold on
$\mathcal X$ with the full numerical class and the charge
\eqref{root:centered-charge}.  In particular:
\begin{enumerate}
\item a rank-$r$ cyclic object has $q\geq A_r$;
\item the cutoffs are nested under positive-rank factors;
\item for each fixed profile, the normalized full ordinary framed
source $\mathcal A_\chi(c_r)$ modulo $\cS_r$ and the normalized
comparison cofiber $K_\chi(c_r)$ modulo $\cI_r$ vanish
outside finite intervals of $q$ in every perverse degree, with
endpoints independent of that degree. Here $\cS_r$ and $\cI_r$
are the allowed-support and lower-rank Serre categories with the
full root numerical class retained.
\end{enumerate}
\end{lemma}

\begin{proof}
Filter a cyclic quotient by normal monomials, as in
Lemma~\ref{cmp:cyclic-bound}.  If $r_j$ are its consecutive
positive multiplicities, then $\sum_jr_j=r$ and
$\sum_jjr_j\leq r(r-1)/2$.  A monomial of index $j$ contributes
degree at least $-j\ell$.  Hence
$\deg_{\rm orb}E\geq-\ell r(r-1)/2$, and subtracting $rk/2$
gives $q(E)\geq A_r$.  The same argument applies to a final
positive Higgs quotient: the negative $A$-field preserves its
projected Harder--Narasimhan filtration.  In a fixed profile this
implies the concrete lower bound
\[
 \chi(E)\geq A_r-a(\boldsymbol\mu)+r\kappa/2.
\]
For $e<r$,
\[
 c_e-c_r=(r-e)\left(\frac\ell2-\frac1{4S_0er}\right)>0,
\]
which proves the required nesting.

There is one additional point for coherent wall factors.  If
$T_0$ is their torsion and the positive-rank factors have slopes
$\mu_j\geq\lambda$, equality at the wall gives
\[
 \lambda f=q(T_0)+\sum_j f_j\mu_j
             \geq q(T_0)+\lambda f.
\]
Lemma~\ref{root:positive-mass} forces $T_0=0$.  Thus the argument
eliminates also the nontrivial-character simples with zero ordinary
Euler characteristic.  A finite-rank-zero framed factor at finite
framing parameter is the vacuum: on a smooth surface chart a
finite sheaf $T$ has
$\Hom(T,K_S^{-1})=\Ext^1(T,K_S^{-1})=0$; exact finite-group
invariants preserve these vanishings.

The source statement is established simultaneously with the
source-support argument of Corollary~\ref{root:hall-comparison},
by induction on the framed rank. The induction includes every
Euler characteristic and profile, every cutoff $c\leq c_r$, and
the complete chamber and wall coefficients with
$t>-1/(2S_0r)$. For $0<e<r$, this parameter interval is contained
in $t>-1/(2S_0e)$, and the nesting already proved compares a
rank-$e$ factor at the present cutoff with its own core.

The same-rank unframed input is independent of this induction:
Lemma~\ref{root:unframed-support} applies the smooth
linear-stack integrality theorem to all ranks at fixed centered
slope before extracting the desired coefficient. Together
with finite spectral addition, it places every positive
unframed coefficient in the allowed-support category,
without using Corollary~\ref{root:hall-comparison}.

The proper coherent receivers and their costalk triangles now
transport the full ordinary source, after split dimensional
reduction, to any of the stated chamber coefficients modulo
$\cS_r$. A closed term either contains a framed factor of rank
$0<e<r$, covered by the induction hypothesis, or is the framed
vacuum with its rank-$r$ semistable unframed complement, covered
by the preceding independent input. Finite spectral addition
preserves the allowed partition supports. Torsion at the zero
wall is absent by the positive-mass calculation above. The
bounded lists and projective receivers are supplied by the
root versions of Lemma~\ref{cmp:finite-types} and
Lemma~\ref{root:positive-mass}. Thus all of these restriction
maps become isomorphisms after perverse cohomology and passage
to the quotient by $\cS_r$.

For the source endpoint only classical chamber duality is
needed. The field transformation \eqref{cmp:reflection-fields}
is equivariant on a root chart, preserves the boundary framing,
and reverses centered charge by \eqref{root:duality-charge}.
The saturated-subobject and pure-quotient argument therefore gives
\[
 t_0X^t_{r,\chi,\boldsymbol\mu}
   \simeq t_0X^{-t}_{r,-\chi,\boldsymbol\mu^\vee}.
\]
Choose $0<\varepsilon<1/(2S_0r)$. In the coherent projection
sequence, the cyclic part satisfies the lower bound already
proved. Every positive-rank HN quotient of the other part has
centered slope at least $t$. A finite slope of rank at most $r$
which is at least $-\varepsilon$ is nonnegative, by the charge
lattice. Hence both complete immediate chambers lie in their
cores. If $q>-A_r$, the reflected class has charge
$-q<A_r$, and its positive immediate chamber is empty. Classical
duality makes the negative immediate chamber of the original
class empty. The preceding Hall transport modulo $\cS_r$ then
puts the full ordinary source in $D_{\cS_r}$. Together with the
empty lower core this gives the band $[A_r,-A_r]$ for its image
in the quotient, uniformly in the perverse degree. No comparison
of coefficients on two nonempty chambers is used. Duality changes
the profile unless that profile is self-dual.

For the upper endpoint of the comparison cofiber, a semistable
positive $L$-Higgs bundle $E$ of rank $f$ satisfies
\[
 \mu_{\min}^{\rm orb}(E)
   \geq \frac{q(E)}f+\frac{k}{2}-(f-1)\ell.
\]
Indeed a gap greater than $\ell$ in its underlying bundle HN
filtration would make the upper part Higgs invariant. Serre
duality therefore gives $H^1(E)=0$ when
$q(E)/f>k/2+(f-1)\ell$. Choose $M_r$ larger than
$\max\{0,k/2+(r-1)\ell\}$ and the projective-framing threshold,
and take $t=q/r+\delta$ with
$0<\delta<1/(4S_0r^2)$. If the projected Higgs bundle of a
$t$-semistable physical object with $q>rM_r$ were unstable, its
highest Higgs HN factor $H$ would have centered slope greater
than $q/r$ by at least $1/(2S_0rf)$, where $f=\rk H\leq r$.
Thus its slope is greater than $t$. The displayed estimate,
applied to the semistable factor $H$, gives $H^1(H)=0$ and hence
zero dual framing on $H$. The moment relation makes its
off-diagonal $A$-field a Higgs morphism, which vanishes by
negativity of $A$ and decreasing HN slopes. It would therefore
be an unframed physical subobject of slope greater than $t$, a
contradiction.

The underlying positive Higgs bundle is consequently semistable,
its dual framing vanishes, and its section is nonzero. Its
remaining framed stability is the Joyce--Song condition. The
resulting ordinary pair scheme is smooth, its forgetful morphism
to the positive semistable moduli is projective, and the
comparison on this chamber is an isomorphism.

Here is the root justification of the Joyce--Song endpoint.
Put \(S=\prod_p s_p\), and use the generating bundle
\(\mathcal G\) of \eqref{root:generating-bundle}. Averaging the ages
over its character summands gives, for every root bundle \(E\),
\[
 \chi(E\otimes\mathcal G^\vee)
   =S\bigl(\deg_{\rm orb}E+r(1-g)-r\kappa\bigr)
   =S\bigl(q(E)-r\kappa/2\bigr).
\]
Compactify \(S_L\) to the fixed smooth projective root surface
\(\overline S=\mathbf P_{\mathcal X}(\mathcal O\oplus L)\), with
projection \(\pi\) and infinity divisor \(D_\infty\). Use
\(\pi^*\mathcal G\) as generating sheaf and a coarse ample
polarization \(\mathcal O(D_\infty)\otimes\pi^*\nu^*H\), where
\(\deg H=d\) is sufficiently large. For a spectral sheaf \(F\)
whose support avoids infinity, with \(\pi_*F=E\), its modified
Hilbert polynomial is
\[
 P_{\pi^*\mathcal G}(F)(m)
       =Srd\,m+S\bigl(q(E)-r\kappa/2\bigr).
\]
The reduced modified slope is therefore
\((q(E)/r-\kappa/2)/d\); this holds also for every spectral
subsheaf. For a sufficiently small generic positive constant
\(\eta\), the \(\eta\)-pair inequality is consequently equivalent
to centered-slope semistability of \(E\), together with the
condition that no proper equal-slope Higgs subbundle contain
the nonzero section. Indeed the discrete slope gaps preserve
all strict inequalities, while an equal-slope subobject
containing the section has the larger term \(\eta/(Sfd)\)
when its rank is \(f<r\).

Apply \cite[Theorem 4.24]{rootLin}, in its nondegenerate-pair
scope, on this fixed \(\overline S\), with fixed source
\(\mathcal O_{\overline S}\). Its family convention is
\cite[Definition 2.40]{rootLin}. Choosing \(\eta\) in the first
positive chamber makes semistability equal stability, as in
\cite[Theorems 4.4 and 4.26]{rootLin}. For sufficiently small
\(\eta\), all underlying sheaves are semistable, so forgetting
the section maps this projective pair scheme to the separated
coarse sheaf moduli and is projective. The locus of sheaves
whose support avoids \(D_\infty\) is saturated for
S-equivalence: support is the union of the supports of the
Jordan--H\"older factors. Restrict to this open and to the
specified root class. Its inverse image is precisely the
Joyce--Song pair space above. Thus its morphism to
\(M^L_{r,\chi,\boldsymbol\mu}\) is projective by base change.
This uses no relative version of Lin's theorem.

Finally, on the positive semistable stack,
\[
 \operatorname{Ext}^2_{S_L}(F,F)
       =\operatorname{Hom}_{L}(E,E\otimes A)^\vee=0,
\]
so that stack is smooth. In the charge range already established,
\(H^1(\mathcal X,E)=0\) on every fiber. Proper perfect base change
on the root curve makes \(R\pi_{\mathrm{univ},*}E\) a vector
bundle in degree zero, compatible with arbitrary ordinary base
change. The stack of sections is its total space, and the
Joyce--Song locus is open. An endomorphism killing the nonzero
section cannot be invertible. If it were nonzero, semistability
would make its nonzero proper kernel an equal-slope Higgs
subbundle containing the section, contradicting the Joyce--Song
condition. Thus the fixed-section stabilizers are trivial.
The pair scheme is therefore smooth. Its Hitchin map
is proper, since the positive coarse Hitchin map is proper.
With the physical presentations and orientations of
Proposition~\ref{root:physical-descent}, the local comparison
and proper vanishing-cycle exchange on this chamber are
isomorphisms.

The root
proper-receiver argument transports the comparison cofiber from
the core to this chamber modulo $\cI_r$: all intervening walls
have $\lambda>\max\{q/r,0\}$, so a rank-zero framed factor is
excluded and every positive-rank factor has rank less than $r$.
The resulting cofiber belongs to $D_{\cI_r}$ for $q>rM_r$.
Thus its image in the quotient has the band $[A_r,rM_r]$.
Both endpoint constructions concern objects and restriction maps,
so their bounds are independent of the perverse degree.
\end{proof}

\subsection{Physical maps and their orientations on a root curve}

We spell out the root descent of the physical construction,
because descent of determinant lines alone would not identify
the maps used in the comparison.  For $S_L=\Tot_{\mathcal X}L$
and a compactly supported spectral sheaf $G$, let
\begin{equation}\label{root:surface-half}
 B_{\mathcal X}(G)=
 \fib\bigl(\RHom_{S_L}(G,G)\longrightarrow R\Gamma(S_L,G)\bigr),
 \qquad M_{\mathcal X}(G)=\det B_{\mathcal X}(G).
\end{equation}
The arrow is composition with the section.  The same definition
with two entries gives the off-diagonal halves.

\begin{proposition}\label{root:physical-descent}
The critical equivalence, paired deformation triangle, orientation
square, supported determinant comparison, and parameter square
of Proposition~\ref{phys:critical-equivalence} are valid over
$\mathcal X$. They are equivalences and commutative diagrams
of the enhanced complexes, compatible with arbitrary Artin base
change, direct sums and the indicated finite exact diagrams.
The global full-framing statements retain their stated scope.
The finite-defect supported determinant and parameter comparisons
concern the specified rank-one $H$-fixed enhancements and use
\eqref{phys:supported-projector} and
\eqref{phys:supported-framing-bridge}; the line-baseline packet
case retains its separate full scope. Their physical orientation
is $M_{\mathcal X}$ in \eqref{root:surface-half}. The supported
comparisons inherit \eqref{phys:relative-baseline-root}:
take the relevant torus invariants,
divide the half-line by its actual baseline half-line, and divide the
coefficient by its actual baseline DT point object. A common fixed
reference baseline is restored by its identity. Comparisons between
different root or ordinary curves use the separately fixed coefficient
units, or specified same-parity baseline isometries when an absolute
graded root comparison is wanted. No different-parity graded baseline
lines are identified.
\end{proposition}

\begin{proof}
The construction first uses the intrinsic incidence blow-up of
$\mathbf P(\ker q)$, the full-framing descent and open extension
of Lemma~\ref{phys:full-framing-compactification}, and their
actual adjunction and descent units and counits. It then uses
the relative diagonal of $\mathbf P^1$, the monic spectral
resolution, and the monad identification of
Lemma~\ref{phys:geometric-monad-identity}. These operations are
functorial for equivariant sheaves on every root-curve chart;
the blow-up theorem used above is itself a theorem for derived
Artin stacks and quasi-smooth centers. Thus the full enhanced
functors and their inverse data descend before taking any
invariant summands. In characteristic zero, finite-group
invariants are exact and commute with extension of a parameter
algebra on which the root group acts trivially. For perfect
complexes over that algebra, averaging identifies the dual of
the invariant summand with the invariant summand of the dual.
Evaluation against the framing, composition, and relative Serre
duality with its canonical twist and proper trace supply the
paired diagram; the invariant-summand identity applies to its
parameter-perfect terms.
In particular the triangle is
\[
 B_{\mathcal X}(G_j,G_i)^\vee[-3]
       \longrightarrow C_{\mathcal X}(G_i,G_j)
       \longrightarrow B_{\mathcal X}(G_i,G_j).
\]
This establishes the pairing and the equivalence of derived
mapping spaces, including maps between objects over nonreduced
Artin bases.  The local Calabi--Yau coordinates $(t,y,z)$ have
root weights $(1,-1,0)$, so $dt\wedge dy\wedge dz$ is invariant.

The trace has exactly the ordinary normalization.  With
$u=t^s$, the pullback of $F(u)du$ is
$sF(t^s)t^{s-1}dt$.  Stack integration contributes $1/s$ times
cover integration.  These two factors cancel, giving
\begin{equation}\label{root:trace-normalization}
 \nu_*K_{\mathcal X}=K_C
\end{equation}
with its Serre trace, and residue one for the pullback
$s\,dt/t$ of $du/u$.  No scalar square root of a root order
enters this construction.

The global closed-form construction is
Proposition~\ref{phys:framed-trace-form}, applied intrinsically
to the fixed tame curve $\mathcal X$ and fixed physical bundle
$N$, with $\det N=K_{\mathcal X}$. It verifies the mapping
stack, finiteness, all-base framing and duality hypotheses
also for the nonreduced boundary thickenings. Its two
specified paths and class $2\operatorname{Ch}_2$ are the
ones just used in the proper trace calculation. The monad
projection and its morphism map are equivariant, so they
realize the same full framing lift. With
\eqref{root:trace-normalization}, its leading pairing is the
root Serre pairing above. Thus an intrinsic global closed
form has been constructed before the following Cartan
comparison; it is not inferred from invariance of a leading
pairing.

The closed-form comparison is equally equivariant.  The normal
Euler vector field commutes with the root group.  In the notation
of the proof of~\ref{phys:parameter-square}, the Cartan homotopy is
\[
 H_0=h_0+\tfrac12\iota_{\rm Eu}(\delta-Dh_0).
\]
It may be taken before invariants.  The derivative of this same
cotangent equivalence gives the determinant-square map after
invariants.  This proves compatibility with the specified maps
in the square.  The virtual dimension is
recomputed on the invariant complex.

For $0\to G_0\to G\to T\to0$, use the four-Hom grid with entries
$\RHom(T,G_0)$, $\RHom(T,T)$, $\RHom(G_0,T)$, and
$R\Gamma T$.  Its cones, traces, and derivative determinant maps
are again equivariant.  Take proper sections on
$\overline Y=\mathbf P_{\mathcal X}(\OO_{\mathcal X}\oplus N)$,
where $N=L\oplus A$ or $N=K\oplus\OO_{\mathcal X}$ is the
physical rank-two bundle.  Over a parameter base $B$, write
$p_B:\overline Y\times B\to B$ and let
$J=\widetilde T[-1]$ be the finite-support physical cofiber.
Both
\[
 Rp_{B*}\OO_{\overline Y\times B},\qquad
 Rp_{B*}R\mathcal Hom_{\overline Y\times B}(J,J)
\]
are perfect.  The first is
$R\Gamma(\mathcal X,\OO_{\mathcal X})\otimes\OO_B$; the
second is a proper pushforward of a relative perfect complex
with finite support.  The unit $u$ from the first complex to
the second and the graded supertrace $v$ in the reverse
direction satisfy $vu=\rk(J)\id=0$ already in the sheaf-level
trace diagram.  Finite free presentations therefore give
\[
 \det(1-uv)=\det(1-vu)=1.
\]
The unit, trace and supported-to-proper counit commute with
base change and exact root-group invariants. The actual maps
$a$, $\vartheta$ and the framed bridge
\eqref{phys:supported-framing-bridge} are equivariant as well.
After root-group invariants and $H$-invariants they identify the
same supported gluing derivative, with tangent shift $[1]$ and
cotangent dual shift $[-1]$. The displayed Sylvester homotopy is
therefore its determinant correction, proving the baseline-relative
supported comparison with the original physical square maps.
The four-Hom identity compares \(M_{\mathcal X}(G)/M_{\mathcal X}(G_0)\),
and, after taking torus invariants in each entry, the corresponding
relative fixed half-lines. Acyclicity of the fixed physical baseline
trivializes its full determinant, not its half root. Use only the
common-baseline identity or the separately specified baseline data
from \eqref{phys:relative-baseline-root} to restore absolute objects.

Two sign points require retaining more information than in the
ordinary curve.  First, on the canonical surface the Euler form
is symmetric and its self-pairings are even, since the
$\Ext^1$ pairing is symplectic.  Hence
\begin{equation}\label{root:supported-parity}
 \chi(B(G)) -\chi(B(G_0))
   =2\chi_{S_K}(G_0,T)+\chi_{S_K}(T,T)-\chi(T)
   \equiv-\chi(T)\pmod2.
\end{equation}
Individual surface pairings need not vanish at a root.  The
Euler characteristic on the right is computed after invariants.

Second, for two distinct scalar packets write
$C_{21}=C_{12}^\vee[-2]$ and $A_{21}=-A_{12}^\vee$ for their
cross differential.  Put $L_{12}=\det C_{12}$, of parity
$c=\chi(C_{12})\bmod2$.  The two cross cones have determinant
lines $L_{12}\otimes L_{12}^\vee$ and
$L_{12}^\vee\otimes L_{12}$.  Graded interchange contributes
$(-1)^c$, while
$\det(-A_{12}^\vee)=(-1)^c\det A_{12}$.  Consequently their
acyclic trivializations satisfy
\[
 \tau_{21}\circ\beta=\tau_{12}.
\]
This identity is functorial over the parameter ring; it follows
degree by degree for free complexes and then from determinant
coherence for exact filtrations.  Taking inverses gives precisely
the comparison of the two specified orientation roots.  Thus
there is no extra character in packet permutations even when a
cross-profile Euler pairing is odd.

Finally, a change of positive quotient has residual quadratic
space $(\End(V)\otimes R_{\rm res})^{\mu_s}$.  Its equivariant
change-of-frame group has reductive part $\prod_c\GL(V_c)$ and
connected unipotent radical.  Its determinant character into
$\{1,-1\}$ is trivial.  The residual orientation line is
therefore constant for a fixed profile; ordered color blocks
and the graded determinant functor give its direct-sum
compatibility.  Ordinary elementary modifications preserve this
profile.  Root modifications use the ratio of the two constant
lines together with the same determinant maps. For the
comparison with the canonical projection, the residual module is
$K/(aA)=K|_{D_a}$, where $D_a=(a=0)$ avoids the root points and
has even length $\ell$. The ordinary even-residue interchange
calculation therefore applies directly. These constructions
glue by equivariant descent, completing the proof.
\end{proof}

\subsection{The moving root Hecke correspondence}

Fix an ordinary point $y\in C$.  The creation point $x$ moves on
the whole coarse curve $C$.  An elementary quotient is annihilated
by the pullback of the ideal of its coarse graph, has invariant
Euler characteristic one, and has regular character at a root.
More explicitly, over a base algebra $R$ near a root of order $s$
it is an $R$-flat module over
\begin{equation}\label{root:hecke-local-algebra}
 R[t]/(t^s-a)
\end{equation}
whose character summands all have rank one; $a$ is the moving
coarse coordinate.  Multiplication by $t$ need not be zero when
$a=0$.  Require that the $L$-field act as a scalar $\lambda$ on
this quotient and that the section vanish in it.  Its kernel is
locally free by the fiberwise torsionfree criterion on the
regular root chart.  Moreover
\[
 [E_+|_p]-[E_-|_p]=(1-z)[\mathrm{Reg}]=0,
\]
so the profile is unchanged and both $q$ and $\chi$ increase by
one.  The correspondence is the schematic closure of this
incidence over ordinary $x$, with the fundamental multiplicities
of that dense incidence.

\begin{lemma}[The enhanced moving regular quotient at a root]
\label{root:hecke-regular-model}
Fix an equivariant curve chart at a root of order $s$ and a bundle
of character multiplicities $\mu_c$, with $\sum_c\mu_c=r>0$.
The moving regular-character quotient problem used in
\eqref{root:hecke-local-algebra} has a smooth total space.  On the
meromorphic presentations with the jet vanishings used below, its
one-step field-and-section correspondence has a canonical smooth
derived presentation.  It restricts to the ordinary correspondence
away from the root.  Its description and its identification with the
exact-triangle correspondence commute with arbitrary derived base
change; subsequent fiber products are taken as derived fiber products.
\end{lemma}

\begin{proof}
Relabel the character indices cyclically so that multiplication by
the chart coordinate $t$ sends the $c$th character to the $(c+1)$st.
Write the equivariantly trivialized bundle as
$E=\bigoplus_c\OO[t]\otimes V_c$, where $\dim V_c=\mu_c$.
A regular quotient consists of character lines $T_c$, maps
\[
 z_c:T_c\longrightarrow T_{c+1},\qquad
 q_c:V_c\longrightarrow T_c,
 \qquad c\in\Z/s\Z.
\]
The maps $q_c$ must generate $T=\bigoplus_cT_c$ as an
$\OO[t]$-module.  This is an open condition: the vectors
$t^jq_c(v)$, $0\leq j<s$, must span its finite locally free
underlying base module.  In frames for the $T_c$, the equation
$t^s=a$ is the single equation
\[
                 a=\prod_{c\in\Z/s\Z}z_c.
\]
Thus, after eliminating $a$, the framed quotient space is the
generating open $U$ in
\[
            \A^s_{(z_c)}\times\bigoplus_cV_c^*.
\]
It is smooth and irreducible.  The group $G=(\Gm)^s$ changes the
frames of the character lines.  Its action on $U$ is free: an
automorphism which fixes all $z_c$ and all $q_c$ fixes every
generator of $T$, and is consequently the identity over the base
ring.  The quotient $U/G$, identified with the fine quotient
functor, is therefore smooth.  The locus where every $z_c$ is
invertible is nonempty and dense in $U$, and hence in $U/G$.
Consequently the schematic closure of the ordinary-moving-point
incidence is this whole regular-quotient space, with multiplicity
one.  This also applies when some $V_c$ are zero.

For $s=1$ this presentation is
$\A^1_a\times\mathbf P(V_0^*)$.  At $a=0$, several $z_c$ may
vanish, and $T$ may split into several character intervals; all
these quotients are included by the generating-open condition.
The fiber $\prod z_c=0$ can be singular.  The construction above
uses its smooth total space.  The kernel $E_-\to E$ is locally
free on every geometric curve fiber, since a submodule of a free
module over the regular curve local ring is free.  The quotient
is flat over the parameter base.  Equivalently, the monic
resolution
\[
  [\,\OO[t]\otimes T\,dt\xrightarrow{\,t-Z\,}
                       \OO[t]\otimes T\,]
\]
is a relative perfect resolution of $T$ as a curve module;
the symbol $dt$ retains the character of $t$ in the first term.
The resulting kernel is perfect and has vector-bundle fibers;
the fiberwise Tor-amplitude criterion makes it a relative vector
bundle.  This argument retains kernels whose finite quotient has
torsion or nonzero nilpotent $t$-action.

We next specify the enhancement, rather than infer it from
classical smoothness.  Put $S_D=\Tot_{\mathcal X}L(D)$ and
$R_D=p^*\OO_{\mathcal X}(-D)$.  The smooth exterior-object stack
on this chart is
\[
 P^{\mathrm{reg}}_D=
 [\,\A^s_{(z_c)}\times\A^1_\lambda\,/\,G\,],
 \qquad a=\prod_cz_c,
\]
with its universal curve module $T$ and scalar spectral action
$w=\lambda$.  It has a canonical morphism to the derived stack
of perfect spectral sheaves.  Define the one-step enhancement
by the exact triangles in the stable arrow category with
cofiber $(0\to T)$, base changed along this specified morphism,
and with the open condition that the curve pushdowns at the
two ends are bundles.  The source $R_D$ and its identity map are fixed by homotopy
fibers over the specified source object and map; automorphisms
of the source are not included.  In the following calculation,
the monic spectral resolution is
\[
 [\,p^*(E\otimes L(D)^{-1})
       \xrightarrow{\,w-\Phi\,}p^*E\,].
\]
This is a different resolution from the monic curve resolution
above.  Here $L(D)$ has trivial root inertia.  The scalar
condition on the quotient is imposed as part of the exterior
object; trivial inertia alone does not force a common scalar
on distinct character intervals.

On the chart above, this is the derived
zero locus of
\begin{equation}\label{root:hecke-regular-equations}
                    q\Phi-\lambda q=0,
                    \qquad q\sigma=0.
\end{equation}
Here $\sigma$ denotes the meromorphic section, to distinguish it
from the root order $s$.

To check this assertion as an assertion about derived functors,
use the monic spectral resolution of the upper spectral sheaf
$F_+$ and apply $R\mathcal Hom_{S_D}(-,T)$.  Proper sections
and exact invariants identify its mapping complex with
\[
 [\,\operatorname{Hom}_{\mathcal X}(E,T)
       \xrightarrow{\ q\mapsto q\Phi-\lambda q\ }
       \operatorname{Hom}_{\mathcal X}(E,T\otimes L(D))\,]
\]
in degrees zero and one.  The finite support makes these Hom
spaces vector bundles on the parameter chart, and there are no
higher curve-cohomology terms.  Moreover
\[
 R\operatorname{Hom}_{S_D}(R_D,T)
             =\Gamma(\mathcal X,T(D))
\]
is concentrated in degree zero and has rank one.  Taking the
fiber of composition with $\sigma$ adds the second equation in
\eqref{root:hecke-regular-equations} in degree one.  A morphism
of stable arrows with this specified cofiber determines its
exact triangle by the functorial fiber construction.  This
proves the displayed derived zero-locus presentation, including
mapping spaces and the section homotopy.  Both monic resolutions,
these fibers, and the invariant projector are defined before
base change, so the identification holds after arbitrary
connective derived base change.

The jet restriction map for $\Phi$ surjects onto
$\operatorname{Hom}_{\mathcal X}(E,T\otimes L(D))$.
Indeed, locally $E$ is equivariantly free, $q$ is surjective,
and the chosen jet vanishing makes the global restriction onto
the relevant finite jet surjective.  The independent section
restriction surjects onto $\Gamma(T(D))$.  The derivative of
the two equations in these field and section directions is
therefore surjective.  Their derived zero locus is smooth and
has the expected dimension.  Adding the dual-residue variables
adds smooth factors, because $D$ avoids the active graph.
In fact these solutions form affine and vector bundles over
the quotient chart with its scalar $\lambda$.  Hence the
ordinary-moving-point locus is still dense after imposing the
field and section equations and after restricting a nonempty
window open.  The prescribed schematic closure with its
fundamental multiplicities is the classical truncation of this
specified smooth enhancement.

The asserted smoothness is that of the total moving
correspondence over $\C$.  The morphism to the moving coarse
coordinate $a=\prod_cz_c$ need not be smooth.  All presentations
and exact-triangle identifications commute with derived base
change, but no smoothness of the fixed-root fiber is asserted.
For the two words considered here, the other mark $y$ is fixed
and ordinary.  Thus the product over the moving-curve base of
the moving correspondence and the constant $y$-correspondence
is smooth, and its derived pullback along the regular diagonal
of the smooth framed endpoint is quasi-smooth.

Changes of equivariant frames and curve coordinates act on the
universal exact triangle and its monic resolutions.  The
identifications just made consequently descend from these
charts.  Under the ordinary-point identification the exterior
stack is $S_D\times B\Gm$ and the construction is precisely
\eqref{cmp:hecke-derived-definition}.
\end{proof}

\begin{proposition}\label{root:hecke}
With these elementary quotients the whole-arrow Weyl relation of
Proposition~\ref{cmp:weyl-relation} holds on the root curve:
\begin{equation}\label{root:weyl}
 F_\chi^c E_\chi^{c-1}-E_{\chi-1}^cF_{\chi-1}^{c-1}
       =r\,\rho_\chi(c-2,c).
\end{equation}
It holds before taking a cone, perverse cohomology, or a
Grothendieck class, and is compatible with the physical
orientation of Proposition~\ref{root:physical-descent}.
\end{proposition}

\begin{proof}
Use the three bounded bundle levels of the ordinary construction,
with a one-unit buffer in $q$.  For their finite collection of
Harder--Narasimhan types choose a coarse divisor $D$ disjoint
from the active graphs and large enough that
\[
 H^1(\End(E)L(D)(-J))=H^1(E(D)(-J))=0
\]
for the thick union $J$ of the graphs.  Exact $\nu_*$ and
ordinary Serre vanishing give this uniformly.  The framed bundle
stack maps smoothly to its $J$-jets: the obstruction lies in
$H^2$ on a curve.  A moving root jet has frame group the units
in an invariant finite locally free endomorphism algebra, an
open smooth group scheme.  The two displayed vanishings make
the field and section restrictions jointly surjective vector
bundle maps.  The residue variables at $D$ are independent of
the active jets.  Hence every correspondence chart is a smooth
pullback from the local jet incidence.

For $x\ne y$, the two ordered Hecke words have a common
four-bundle receiver.  If $U\to T_x,T_y$ are their quotients,
put
\[
 E_1=\ker(U\to T_x),\quad E_2=\ker(U\to T_y),\quad
 J_0=\ker(U\to T_x\oplus T_y).
\]
Then $U=E_1\amalg_{J_0}E_2$.  The derived cross-Homs of the two
quotients vanish, so this bicartesian diagram and its fields and
sections are unique up to a contractible space of choices.
The trace functions agree as functions on the whole scheme.
The residue support equations agree as well, since they are
restrictions along relative Cartier divisors.

Lemma~\ref{root:hecke-regular-model} supplies smooth total derived
one-step enhancements. At the moving root mark this means the derived
zero locus in \eqref{root:hecke-regular-equations}, whose equation map
has the stated surjective derivative; it does not mean smoothness of its
fixed-root fiber. The other mark $y$ is fixed and ordinary and has the
ordinary smooth one-step enhancement. The framed total middle endpoint
is smooth. Retain its moving coarse coordinate and all auxiliary
parameters and apply Lemma~\ref{cmp:finite-binary-path} to the absolute
product of these two total enhancements. Pullback of the total middle
diagonal identifies the two copies of the parameters as well as the
middle endpoint, so it is exactly the derived word used here. This gives
the path from its actual mixed-mate convolution to its properly pushed
absolute fundamental morphism, on the total moving family including its
root fibers. No relative product or fixed-root fiber is assumed smooth.

On $x\ne y$, the coarse supports of $T_x$ and $T_y$ are disjoint.
Their derived cross-Homs vanish. The stable fiber and pushout functors,
with their units and counits, give inverse equivalences of the specified
words over every derived base, preserving endpoints, parameters and
exterior-object maps. Apply the absolute-deformation construction to
this equivalence to obtain $Q$. The off-graph convolution comparison is
the restriction of $P_+\cdot Q\cdot P_-^{-1}$ from
Lemma~\ref{cmp:finite-binary-path}, including over the root fibers.
No identification with a two-center double deformation is used.

Here the fixed removal point $y$ is ordinary.  Choose an
ordinary open neighborhood $V$ of $y$.  Over $x\in V$,
both active quotients are length-one quotients at ordinary
points.  The argument of Section~\ref{sec:hecke} therefore
gives the same derived fiber--pushout equivalence on the
whole complement of the endpoint graph, including the locus
$x=y$ with unequal complete endpoints.  The opens
$C\setminus\{y\}$ and $V$ cover the moving curve.  On
their overlap both constructions are the same functorial
stable fiber and pushout construction; their universal-property
coherence identifies the fundamental morphisms and the
specified binary paths.  They consequently define the
off-graph homotopy on the entire carrier.  Localization can
now be taken with support on the endpoint graph itself.

For clarity, the proper carrier on which this comparison is
made can be constructed without using a special-fiber cycle.
For a fixed final meromorphic endpoint, write
$\Phi:E\to E\otimes L(D)$ and $s\in H^0(E(D))$.
Let $H=\nu^*(x+y)$ and let $\sigma_H$ be its canonical section.
Consider the intermediate kernels
\begin{equation}\label{root:hecke-carrier}
 E(-H)\subset G\subset E(H),\quad
 \chi(G)=\chi(E),\quad\operatorname{profile}(G)=\boldsymbol\mu,
 \quad\Phi(G)\subset G\otimes L(D),
\end{equation}
with $\sigma_Hs$ factoring through $G(D)$. Near $D$, multiplication
by $\sigma_H$ identifies $E$ with $G$; use this identification for
the full frame and the dual-residue variables. The field and section
residues then agree. Relative to
$\mathcal G$ the finite module $E(H)/E(-H)$ has modified
length $4rS$ and $E(H)/G$ has length $2rS$.  These lengths
are constant also at a root and on the collision diagonal.
Lemma~\ref{root:positive-mass} makes this Quot receiver projective;
the last conditions are closed. Each Hecke word maps properly to it
by multiplying its initial bundle by $\sigma_H$: the intervening
bundles form flags in the same finite module, with closed field
and section conditions.

Use the actual endpoint carrier of Section~\ref{sec:hecke}: in the
framed product of the level-two initial and level-zero final
ambients, take the scheme-theoretic closed union of the two word
images and the complete-endpoint graph, retaining their common
parameters. The directed levels contain all word endpoints.
Full framing makes the initial ambient separated, so the word
maps to this product and their images are proper over the final
ambient. Descend the union by the common diagonal frame group.
This supplies both endpoint maps on the carrier. Off $H$ the
fields coincide; cancellation of its relative Cartier equation
on the locally free curve modules proves equality of the trace
potentials over every base. Together with the transported full
frame and dual-residue variables, this gives equality of the
functions and of the residue-zero closed schemes. These identities
descend to the scheme-theoretic images and their union, giving
\eqref{cmp:carrier-identities} for this root carrier.

The difference of their cycles is supported on the endpoint
graph $x=y$, $G=\sigma_HE$.  The prescribed degree makes its
coefficient a degree-zero class on each graph component.
At a dense point with regular semisimple $\Phi_y$ and nonzero
section in each eigenline, removal first is absent and creation
then removal has $r$ transverse branches, each of multiplicity
$+1$.  Thus the coefficient is $r$.  Jet surjectivity proves
that this computation meets every graph component.  The
collision takes place at the ordinary point $y$, so its
orientation is exactly the local orientation computed in
Proposition~\ref{cmp:weyl-relation}.

The preceding equality is obtained in the enhanced Hodge
Borel--Moore mapping spectrum, with its localization lift and
specified binary paths.  Smooth purity on the endpoint graph
reduces that lift to a degree-zero locally constant class, as
in Section~\ref{sec:hecke}; the ordinary collision calculation
determines it to be $r$.  Apply the identification
\eqref{cmp:bm-map}, the supported coreflector
\eqref{cmp:arrow-coreflector}, and then the forward
vanishing-cycle exchange and the proper exchange.  These are
the same exact functors on the enhanced diagrams as in
Section~\ref{sec:hecke}.  They carry the fundamental morphisms
and their specified paths to the physical comparison arrow
and its cofiber.  Proposition~\ref{root:physical-descent}
identifies their orientation maps.  This proves the full-arrow
relation with the indicated supported square homotopy.

To descend from a chosen residue divisor, choose two sufficiently
large ordinary divisors $D_1,D_2$ with disjoint supports, both
avoiding the roots and $y$. Their admissible chart opens cover
the moving curve.  Compare both
with $D_1+D_2$.  The same $H^1$ vanishings choose splittings
zero on the active jets, with an affine space of choices.
The added hyperbolic block has rank
$\deg(D'-D)r(r+1)$, which is even, and its counit is $+1$.
Full frame changes are handled by smooth descent.  The
enhanced coherences glue before taking proper trace over $C$.
That trace cancels the $\LL^{-1}$ factor and takes the class of
$y$ to one.  This proves \eqref{root:weyl}.
\end{proof}

\begin{corollary}\label{root:hall-comparison}
The conclusions of Theorems~\ref{cmp:comparison}
and~\ref{cmp:source-support} hold for the full root numerical
class.  All their arrows retain the specified physical
orientations and finite permutation actions.
\end{corollary}
\begin{proof}
For the normalized ordinary source, proceed by the framed-rank
induction specified
in Lemma~\ref{root:windows}, including all profiles, Euler
characteristics, cutoffs, and complete chamber and wall
coefficients with $t>-1/(2S_0r)$. The rank-zero framed factor is
the vacuum. All same-rank unframed coefficients have the
independent support input identified in that lemma.

Fix a profile and a perverse degree. Pass to the quotient by
$\cS_r$ for $\mathcal A_\chi(c)$, or by $\cI_r$ for
$K_\chi(c)=\cofib(\Delta_\chi(c)\otimes\La^\chi)$. The proper-receiver restrictions become
isomorphisms in the relevant quotient; their unique inverses
transport the operators of \eqref{root:weyl} to the core cutoff.
Restriction naturality gives $[F,E]=r\id$. The regular elementary
quotient preserves the profile and increases both $q$ and $\chi$
by one, while Lemma~\ref{root:windows} leaves a finite band.
Lemma~\ref{cmp:weyl-nilpotence} therefore makes every such
perverse quotient object zero. This proves the comparison
assertion and source support for the core windows, and nested
restriction gives all $c\leq c_r$.

The complete chamber and wall coefficients in the induction
range lie in the core by the same charge-lattice and cyclic-bound
argument. Their proper-receiver triangles have only smaller
positive framed ranks or the framed vacuum and a rank-$r$
unframed factor. The induction hypothesis and the independent
unframed input place all closed terms in $D_{\cS_r}$, so these
triangles complete the source-support induction. A sufficiently
large positive chamber gives the stable-pair conclusion.
Lemma~\ref{root:positive-mass} supplies the finite graded-face
and projective-receiver data, and
Proposition~\ref{root:physical-descent} retains the specified
orientation and finite permutation maps throughout. The dual
profile is needed only to obtain an empty endpoint; the operators
and the nilpotence argument each preserve the original profile.
\end{proof}

\section{Positive root Hitchin support and canonical primitives}
\label{root:support-section}

\subsection{Full support at fixed markings in every genus}

Keep the marked points fixed.  For a profile $\boldsymbol\mu$ write
$M^L_{r,\chi,\boldsymbol\mu}$ for the coarse moduli of semistable
$L$-Higgs bundles and
\[
 h_L:M^L_{r,\chi,\boldsymbol\mu}\longrightarrow
 \cA_r^L=\bigoplus_{j=1}^r H^0(C,L_0^j)
\]
for the positive Hitchin map.  The weights are rational; common
multiples of the root orders realize these weights while retaining
the ordered character labels.  We use perverse normalization for $\IC$.
Set
\begin{equation}\label{root:positive-dimensions}
 \begin{split}
 b_r&=\dim\cA_r^L=\frac{\ell r(r+1)}2+r(1-g),\\
 \gamma_r&=1+r(g-1)+\frac{\ell r(r-1)}2,
 \qquad B_r=\ell r^2.
 \end{split}
\end{equation}
Use the same formulas with $n$ in place of $r$ for a lower rank.
Thus $b_r+\gamma_r=B_r+1$.  The character contributions to
$\chi(\End E)$ and $\chi(\End E\otimes L)$ cancel because
$L$ has trivial inertia.

\begin{theorem}\label{root:positive-support}
For sufficiently large $\ell$, in every genus and for every profile
and Euler characteristic, $M^L_{r,\chi,\boldsymbol\mu}$ is irreducible
with a dense stable locus.  Every simple constituent of
\[
 \pH^iRh_{L*}\IC_{M^L_{r,\chi,\boldsymbol\mu}}
\]
has support $\cA_r^L$.  These perverse Hodge modules are independent
of $\chi$: the identifications of the Jacobian cohomology variations
over smooth spectral curves etale at all the fixed marks extend by
intermediate extension.  The statement includes rational weight
walls, with $\IC$ on the possibly singular coarse space.
\end{theorem}

Here sufficiently large includes the positivity conditions of
Section~\ref{root:geometry}, negativity of $KL^{-1}$, and existence of
the reduced auxiliary divisors below, also after adding one ordinary
marked point.  We further impose $\ell>0$ and $\ell\geq2g$.  The new
spectral argument itself only needs
\begin{equation}\label{root:fixed-positivity}
 e_n:=n(\ell-2g+2)\geq4\qquad(n\geq2).
\end{equation}
These inequalities do not replace the other positivity requirements.

\begin{lemma}[The full spectral deformation family]
\label{root:fixed-complete-family}
Let $S=\Tot_C(L_0)$ and let $\overline S$ be its smooth projective
ruled compactification, with infinity section $S_\infty$.  The space
$\cA_n^L$ is the open locus, in the scheme of effective divisors of
the spectral Neron--Severi class on $\overline S$, consisting of
divisors disjoint from $S_\infty$.
\end{lemma}
\begin{proof}
Disjointness is open in the proper universal divisor family.
A divisor in this open locus contains no ruling fiber, since every
such fiber meets $S_\infty$.  Its projection to $C$ is therefore
finite of degree $n$, and is flat: a Cartier curve on the smooth
surface is Cohen--Macaulay and has no component in a ruling fiber.
For a flat family of such divisors over $T$, the local criterion
for flatness gives finite flatness of rank $n$ over $C\times T$.
Locally on $C$ its algebra is a quotient of $\OO_{C\times T}[y]$.
The characteristic polynomial of multiplication by $y$ is monic of
degree $n$; Cayley--Hamilton gives a surjection from its monic
polynomial algebra onto the given algebra.  Both are locally free
of rank $n$, so this is an isomorphism.  Changing the trivialization
of $L_0$ transforms its $j$th coefficient as a section of $L_0^j$.
The construction is inverse, in families, to the universal equation
$y^n+a_1y^{n-1}+\cdots+a_n=0$.  In particular, a spectral equigeneric
component is open in a component of the full equigeneric family
in this Neron--Severi class, even when $g>0$.
\end{proof}

\begin{lemma}[The extra codimension at a fixed mark]
\label{root:fixed-marked-severi}
Let $\cA_n^{\rm int}$ be the integral spectral locus and put
\[
 \delta(a)=\gamma_n-g(\widetilde\Sigma_a),\qquad
 V_{n,d}=\{a\in\cA_n^{\rm int}:\delta(a)=d\}.
\]
Under \eqref{root:fixed-positivity}, every nonempty irreducible
component of $V_{n,d}$ has codimension $d$ in $\cA_n^L$ and contains
a dense nodal open subset.  If $B_p$ is the closed locus where
$\Sigma_a\to C$ is not etale above a fixed point $p\in C$, then
\begin{equation}\label{root:fixed-marked-bound}
 \operatorname{codim}_{\cA_n^L}(V_{n,d}\cap B_p)\geq d+1.
\end{equation}
The same bound holds for the union of the $B_p$ over finitely many
fixed points.  For $n=1$, every spectral curve is a section, so
$\delta=0$ and all the $B_p$ are empty.  Codimension of a
constructible subset means codimension of its closure.
\end{lemma}
\begin{proof}
Let $V$ be a component and $\varphi:T\to\overline S$ the normalization
map of its general member, with $h=g(T)=\gamma_n-d$.  Since this
curve avoids infinity,
\[
 K_{\overline S}|_S=\pi^*(K_C\otimes L_0^{-1}),\qquad
 -K_{\overline S}\cdot\Sigma_a=e_n.
\]
The line bundle $N=\omega_T\otimes\varphi^*\omega_{\overline S}^{-1}$
has degree $2h-2+e_n\geq2h+2$, hence is nonspecial and globally
generated.  Dedieu--Sernesi's published Corollary~2.7 applies:
for a component of the full equigeneric family on a smooth
projective complex surface, these conditions and this degree bound
make its general member nodal.\footnote{T.~Dedieu and E.~Sernesi,
\emph{Equigeneric and equisingular families of curves on surfaces},
Publ.~Mat.\ \textbf{61} (2017), 175--212, Corollary~2.7, p.~190;
\href{https://doi.org/10.5565/PUBLMAT_61117_07}
{doi:10.5565/PUBLMAT\_61117\_07}.
The author preprint numbers this result Corollary~2.11.}
Lemma~\ref{root:fixed-complete-family} verifies the full-family
hypothesis.  No normal-bundle interpretation of $N$ is assumed
before this application.

On the nodal open subset, $\varphi$ is an immersion and its normal
bundle is $N_\varphi=N$.  Deformations of this map, with its smooth
source allowed to vary, have tangent and obstruction spaces
$H^0(T,N_\varphi)$ and $H^1(T,N_\varphi)$.  The second is zero.
The map has no automorphisms, since it is birational onto its image.
Near a nodal curve its image identifies this deformation space with
the nodal equigeneric family: transverse double intersections
persist, and normalization gives the inverse.  Consequently
\[
 \dim V=h^0(T,N_\varphi)=h-1+e_n=b_n-d.
\]
For every effective divisor $D_T$ of length at most three,
\begin{equation}\label{root:fixed-normal-jets}
 H^1(T,N_\varphi(-D_T))^\vee
   =H^0(T,\varphi^*\omega_{\overline S}(D_T))=0,
\end{equation}
because the last bundle has negative degree $-e_n+\deg D_T$.
Thus two normal values, or a first normal jet at one point, can
be prescribed independently and extend to actual deformations.
These are deformations in the spectral base by
Lemma~\ref{root:fixed-complete-family}.

Label a node and its two normalization preimages $q_1,q_2$, a finite
etale choice on the nodal family.  Its distinct tangent lines make
the map from the ambient tangent plane to
$(N_\varphi)_{q_1}\oplus(N_\varphi)_{q_2}$ an isomorphism.
Surjectivity of two-point evaluation in
\eqref{root:fixed-normal-jets} therefore moves the node in any
ambient direction, allowing its preimages to move along their
branches.  Its projection to $C$ is a submersion.  The condition
that this labeled node lie above $p$ has codimension one.

For a smooth ramification point, take surface coordinates $(x,y)$
with $x$ a base coordinate.  Its tangent is vertical; using $z=y$
on the branch writes the map as $z\mapsto(x(z),z)$.  On the
universal normalized curve over the nodal family, ramification
above $p$ is given by
\[
 x(z)=x(p),\qquad x'(z)=0.
\]
First-jet evaluation in \eqref{root:fixed-normal-jets} varies the
constant and linear terms of $x$ independently.  These equations
therefore have independent differentials, including at higher
ramification.  Their incidence has codimension two in a space of
dimension $\dim V+1$, and its image has dimension at most
$\dim V-1$.  Nodes and these incidences exhaust failure of
etaleness on the nodal locus.  The nonnodal complement has smaller
dimension as well.  Since $B_p$ is closed (the evaluated monic
discriminant vanishes), it cannot contain $V$.  This proves
\eqref{root:fixed-marked-bound}.  There are finitely many
equigeneric components and finitely many prescribed marks; taking
their union retains the bound.  No additivity for several marked
conditions is asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{root:positive-support}]
First assume the given weights make semistability equal stability.
A divisible partial-flag type may admit no such weights; the
auxiliary flag below treats that case without this assumption.
Put $A=KL^{-1}$.  The obstruction space is dual to
$\Hom_{\rm Higgs}(E,E\otimes A)$, which vanishes by semistability
and $\deg_{\rm orb}A<0$.  Rigidifying the scalar stabilizer gives
a smooth coarse space of pure dimension $B_r+1=b_r+\gamma_r$.
The spectral construction and semistable reduction, with the tame
root generating bundle \eqref{root:generating-bundle} and the
projective-stack moduli construction of \cite[Section~6]{rootNironi},
give a quasi-projective coarse moduli space and a proper Hitchin map.
It is projective: its graph is closed in the product of the
quasi-projective source with the affine base, and a proper
quasi-projective morphism is projective.

\emph{Fiber dimensions.}
Choose a reduced divisor $D'\in|L_0K_C^{-1}|$ containing all the
marks.  In the nilpotent fiber the weakly parabolic residues are
nilpotent and preserve the partial flags.  Refine each to a full
flag strictly lowered by its residue, and add such flags at the
remaining points of $D'$.  Small generic perturbations preserve
old stable objects: the finitely many subprofiles and rational
weights put nonzero slope differences in a discrete set bounded
away from zero.  The locus of refined stable strongly parabolic
nilpotent objects whose old object is stable therefore surjects
onto the original nilpotent fiber.

The refined nilpotent cone has dimension at most
\begin{equation}\label{root:nil-dimension}
 1+r^2(g-1)+\deg(D')\frac{r(r-1)}2=\gamma_r.
\end{equation}
Indeed, stratify by nilpotent filtration types and lift to the
corresponding filtered-bundle spaces.  Bundle deformations preserve
the filtration and the field strictly lowers it, so their trace
pairing is zero.  The pullback of the Liouville one-form and hence
of its symplectic differential vanishes.  Each image is isotropic
at a general smooth point, giving half the stable strongly
parabolic dimension, namely \eqref{root:nil-dimension} by
Riemann--Roch.  Boundedness gives finitely many filtration types.
This is the filtration proof in \cite[Section~3.2]{rootBGL}; its
parabolic statement explicitly permits $g=0,1$ whenever stable
objects exist.  Properness, upper semicontinuity of fiber dimension,
and the contracting scaling action on the Hitchin base now give
$\dim h_L^{-1}(a)\leq\gamma_r$ for every $a$.

\emph{The weak abelian support inequality.}
Let $P=\Pic^0(\Sigma/\cA_r^L)$ be the ordinary connected spectral
Picard.  The universal finite flat spectral curve has direct image
$\bigoplus_{j=0}^{r-1}L_0^{-j}$ on $C\times\cA_r^L$.
Thus $h^0(\OO_{\Sigma_a})=1$, $h^2(\OO_{\Sigma_a})=0$, and
$h^1(\OO_{\Sigma_a})=\gamma_r$.  The relative Picard is a smooth
commutative group scheme with connected fibers of dimension
$\gamma_r$, including at nonreduced curves; see
\cite[Section~5]{rootCL}.  Tensor product preserves every
subobject slope and every root profile because a member of $P$
has degree zero on every reduced component and has trivial inertia.
Its stabilizers are affine: after restriction to each normalized
reduced component, the spectral sheaf modulo torsion has positive
rank.  Taking determinants makes a stabilizing line bundle torsion
on that component.  Its image in the product of normalization
Jacobians is finite, and the kernel of the Picard map is affine.
The relative Tate module of this same ordinary spectral Picard
is polarizable on the whole base, not just fiberwise.\footnote{
M.~A.~A.~de Cataldo, \emph{A support theorem for the Hitchin
fibration: the case of $\mathrm{SL}_n$}, Compos.~Math.\
\textbf{153} (2017), 1316--1347, Theorem~3.3.1;
\href{https://arxiv.org/abs/1601.02589}{arXiv:1601.02589}.
The theorem concerns the ordinary $\mathrm{GL}_n$ spectral Picard
over its entire base; the induced form on the product of
normalization Jacobians is weighted by the positive component
multiplicities.  It therefore applies unchanged to the present
Picard group scheme.}

We have verified the hypotheses of \cite[Section~1.1 and
Theorem~1.8]{MSChi}: a proper morphism with quasi-projective source,
a smooth connected relative group of dimension $\gamma_r$,
$\dim M=b_r+\gamma_r$, affine stabilizers, and a polarizable Tate
module.  Its additional truncation hypothesis follows here from
smoothness and the fiber bound:
\[
 \tau_{>2\gamma_r}Rh_{L*}
       \bigl(\IC_M[-\dim M]\bigr)
   =\tau_{>2\gamma_r}Rh_{L*}\Q_M=0.
\]
Consequently every strict support $Z$ satisfies
\begin{equation}\label{root:fixed-support-bound}
 \operatorname{codim}Z\leq\delta_Z^{\rm aff},\qquad
 \beta_Z\leq\gamma_r-b_r+\dim Z,
\end{equation}
where $\beta_Z$ and $\delta_Z^{\rm aff}=\gamma_r-\beta_Z$ are the
generic abelian and affine dimensions of $P$.

\emph{Integral support and the fixed marks.}
At the generic point of $Z$ factor the spectral polynomial into
distinct integral factors of degrees $n_i$, with multiplicities
$m_i$, so that $r=\sum_{i=1}^s m_i n_i$.  The finite spectral
multiplication map gives a finite cover of $Z$, whose projections
have closures $Z_i$ in the integral rank-$n_i$ bases.  The abelian
part is the product of their normalization Jacobians.  The
unmarked codimension assertion in
Lemma~\ref{root:fixed-marked-severi}, including its rank-one case,
gives the usual integral $\delta$-regularity inequality on each
$Z_i$.  Together with \eqref{root:fixed-support-bound}, this gives
\begin{equation}\label{root:support-inequalities}
 \sum_i(\gamma_{n_i}-b_{n_i}+\dim Z_i)
 \leq\beta_Z\leq\gamma_r-b_r+\dim Z
 \leq\gamma_r-b_r+\sum_i\dim Z_i.
\end{equation}
Only $\dim Z\leq\sum_i\dim Z_i$ is used here, precisely the
finite-factor dimension inequality of \cite[Section~1]{rootCLAdd}.
Since $\gamma_n-b_n=1+n(2g-2-\ell)$, cancellation yields
\begin{equation}\label{root:support-numerical}
 1-s\geq\left(r-\sum_i n_i\right)(\ell-2g+2).
\end{equation}
Its left side is nonpositive and its right side nonnegative;
$\ell>2g-2$ forces $s=1$ and $m_1=1$.  Thus $Z$ is generically
integral.  If its generic $\delta$ is $d$, then
\eqref{root:fixed-support-bound} gives $\operatorname{codim}Z\leq d$.
If $Z$ were contained in the union of the fixed $B_p$,
Lemma~\ref{root:fixed-marked-severi} would instead give
$\operatorname{codim}Z\geq d+1$.  Hence every support meets
\[
 \cA_r^{\rm good}=\cA_r^{\rm int}\setminus\bigcup_p B_p.
\]

\emph{Compactified Jacobians on an actual open set.}
Over $\cA_r^{\rm good}$, allocation of the prescribed characters
to the distinct marked branches is a finite etale cover with fiber
\begin{equation}\label{root:allocation-cover}
 \prod_p\mathfrak S_r\big/\prod_c\mathfrak S_{\mu_{p,c}}.
\end{equation}
After this cover, tensoring by the prescribed fractional divisors
removes inertia and descends the spectral sheaf to an ordinary
rank-one torsion-free sheaf.  This identifies each sheet, locally
etale, with an ordinary compactified Jacobian family.  Its Euler
characteristic differs by a constant determined by the profile;
integral spectral support makes every such sheaf stable.

We use \cite[Sections~2 and~4, Theorem~7.1]{rootCL} in its precise
scope: a smooth connected projective base curve of any genus,
an effective twist of degree $>2g-2$, characteristic zero, the
integral spectral locus, and arbitrary integer degree.  Its
compactified Jacobian has smooth total space and its perverse
direct image is the intermediate extension from smooth spectral
curves.  The coprimality condition is imposed only later for the
all-base Theorem~9.1, corrected in \cite{rootCLAdd}.
Alternatively, its arbitrary-degree use follows etale locally by
choosing a section of the smooth locus of the universal integral
curve, away from the marked branches.  Its degree-one divisor
allows tensoring to an Euler characteristic coprime to $r$,
equivalently an underlying ordinary Higgs-bundle degree coprime
to $r$, where that all-base theorem applies.  There is no stability
wall on the integral locus.

Trivialize the allocation cover etale locally.  On each sheet the
preceding ordinary theorem applies; etale pullback and finite
etale pushforward preserve intermediate extension.  Therefore
no proper support can meet $\cA_r^{\rm good}$.  Every support does
meet it, so all supports equal $\cA_r^L$.  The same assertion holds
for pure Hodge modules by their decomposition theorem and the
faithful underlying rational-perverse-sheaf functor.

\emph{Irreducibility for arbitrary weights.}
The stack of root bundles of fixed rank, Euler characteristic and
profile is an iterated partial-flag fibration over the ordinary
bundle stack, hence is irreducible.  For an underlying bundle
Harder--Narasimhan type with semistable pieces $E_1,\ldots,E_v$ in
strictly descending slopes, the stratum has codimension
\begin{equation}\label{root:hn-codimension}
 c=\sum_{i<j}-\chi_{\mathcal X}(E_i,E_j)
   =\sum_{i<j}h^0(\Hom(E_j,E_i)K)\geq0.
\end{equation}
Here $\Hom(E_i,E_j)=0$ for $i<j$ and Serre duality gives the equality.
The excess dimension of the Higgs fiber is bounded by
\[
 h^1(\End(E)L)=\dim\Hom(E,E\otimes A)
       \leq\sum_{i<j}h^0(\Hom(E_j,E_i)A).
\]
For each nonzero summand on the right of
\eqref{root:hn-codimension}, choose an ordinary point where a
$K$-valued section is nonzero and a nonzero section of $L_0$
vanishing there.  Positivity guarantees the latter.  Multiplication
embeds the corresponding $A$-valued space into a proper subspace
of the $K$-valued space.  The excess is therefore $<c$ if $c>0$,
and zero if $c=0$.

Only finitely many such types meet Higgs semistability: a successive
slope gap $>\ell$ makes the upper piece Higgs invariant, so all
gaps are at most $\ell$; fixed total degree and finitely many
subprofiles then bound the factor degrees.  The semistable Higgs
stack is smooth of pure dimension $B_r$, by the same obstruction
vanishing, also at strictly semistable objects.  Every positive
codimension bundle stratum contributes dimension $<B_r$.
Every component therefore meets the unique open
Harder--Narasimhan stratum.  Over that stratum $h^1(\End(E)L)=0$,
so the Higgs stack is a vector bundle and its nonempty semistable
open is irreducible.  The entire semistable stack and its coarse
space are consequently irreducible.  Stable objects exist in every
class: take a smooth connected spectral curve etale at the marks,
allocate the characters, and choose a spectral line of the required
Euler characteristic.  Integral support excludes a proper invariant
generic subspace.  The stable locus is thus dense.  This argument
allows the open bundle stratum to be unstable in genus zero.

\emph{Weight walls.}
Add one ordinary marked point $q$ with a full invariant flag and
rational weights $0<\epsilon_1<\cdots<\epsilon_r$ sufficiently
small.  For the old fixed class, nonzero slope differences are
uniformly separated from zero.  Choose the new weights so that
their possible contribution is smaller than this gap.  New
semistability then implies old semistability, and every old stable
object stays stable under every invariant full-flag refinement.
For a rank-$r'$ subobject the auxiliary wall has normal vector
$r\mathbf1_I-r'\mathbf1$, where $|I|=r'$; this is nonzero for
$0<r'<r$.  Only finitely many walls meet the small weight chamber,
so rational weights can be chosen off all of them.  The new moduli
is smooth and all its semistable objects are stable.

Forgetting the flag defines
$\pi:M_{\rm new}\to M_{\rm old}$ over the same Hitchin base.
Both Hitchin maps are projective and the old space is separated;
the closed graph of $\pi$ therefore proves it projective.
Over smooth spectral curves etale also at $q$, the map is finite
etale of degree $r!$, the orderings of distinct eigenlines.
Its closed image contains a dense open subset of the irreducible
old space, hence is all of it.  Both spaces have dimension $B_r+1$.
The trivial summand of the generic permutation local system,
split by trace divided by $r!$, and the decomposition theorem give
\[
 \IC_{M_{\rm old}}
   \quad\text{as a direct summand of}\quad
 R\pi_*\Q_{M_{\rm new}}[B_r+1].
\]
The generic-weight proof applies to this enlarged fixed set of
marks.  Its full-support direct image contains the old IC direct
image as a direct summand; full support follows at the wall.

Finally, on the smooth spectral allocation cover the fibers are
torsors for the same Jacobian family.  Translation acts trivially
on cohomology, so their variations of Hodge structure are the
exterior powers of the same $H^1$ variation, independently of
degree.  The allocation local system depends only on the profile.
Full support and uniqueness of intermediate extension extend
these identifications in each perverse degree over $\cA_r^L$.
No splitting of the entire derived direct image is required.
\end{proof}

\subsection{The independent unframed support input}

\begin{lemma}\label{root:unframed-support}
At any fixed centered slope, every perverse direct-image
coefficient of the split semistable unframed root stack belongs
to the allowed-support category $\cS_r$, with its full numerical
class retained. Its rank-$r$ primitive is the positive coarse
intersection complex of Theorem~\ref{root:positive-support}.
This assertion does not use a framed-source comparison.
\end{lemma}
\begin{proof}
Fix a centered slope $\lambda$ and keep the entire linear stack
\[
 \mathfrak N_\lambda=\{0\}\sqcup
  \coprod_{q(E)/\rk(E)=\lambda}
       \mathfrak M_L^{\ss}(r,\chi,\boldsymbol\beta)
\]
over all positive ranks and full root numerical classes.
It is closed under direct sum. The same-slope category is
abelian: the image of a morphism has slope at least $\lambda$
by the quotient inequality, whereas its saturation has slope
at most $\lambda$ by semistability of the target. Nonzero
torsion in the saturation quotient would strictly increase
centered degree by Lemma~\ref{root:positive-mass}.
Thus images are saturated; kernels, cokernels and extensions
remain in this category.
Direct sum and scalar multiplication are coherent operations;
objects graded by a finite-rank torus split into their
finitely supported eigensheaves. Thus this is a linear moduli
stack in the sense of \cite[\S2.4.2]{BDIKP}.

For two objects $E,F$, the Higgs Hom complex and root
Riemann--Roch give
\[
 \chi_{\Tot_{\mathcal X}L}(E,F)=-\ell\rk(E)\rk(F),
 \qquad
 \Ext^2(E,F)=\Hom(F,E\otimes KL^{-1})^\vee=0.
\]
The first identity holds because the character corrections
cancel under the coarse twist $L=\nu^*L_0$; the second uses
the negative orbifold degree of $KL^{-1}$. Hence the stack is
smooth. The extension fiber is $\Ext^1/\Ext^0$, so the same
bilinear formula is its Euler pairing in
\cite[\S2.4.7]{BDIKP}. At a polystable
point $\bigoplus_i S_i\otimes V_i$, with pairwise distinct
stable factors of ranks $r_i$,
\[
 \dim\Ext^1(S_i,S_j)=\delta_{ij}+\ell r_ir_j.
\]
Pair the opposite $\Hom(V_i,V_j)$ blocks by trace and their
equal-dimensional multiplicity spaces by a perfect pairing;
use a symmetric form on each diagonal multiplicity space.
The gauge blocks have the same invariant trace pairing.
This verifies pointwise almost-orthogonality exactly as in
Proposition~\ref{source:unframed-support}.

The generating-bundle spectral Quot construction supplies the
good moduli space with affine diagonal. For each numerical
class, successive underlying Harder--Narasimhan gaps are at
most $\ell$; otherwise the upper subbundle is Higgs invariant.
Fixed total centered degree and finitely many subprofiles then
bound the underlying bundles. Each component is of finite type.
At fixed rank and slope only finitely many full numerical
classes occur, since the profile determines $\chi$ from
\eqref{root:centered-charge}. A decomposition over a bounded
family is a tuple of complementary idempotents in its relative
endomorphism space. Their equations give a quasi-compact
direct-sum map. The same argument on each fixed finite
character-support face gives quasi-compact graded points,
with finitely many cotangent weights, as in
\cite[\S2.3.7]{BDIKP}. At an ordinary point $p_0$, the class
$c_1(\det E|_{p_0})/r$ is the scalar torus parameter; the
analogous normalized classes give the parameters on the faces
defined by independent scalar multiplication on the $k$
nonzero eigensheaves, as in
Proposition~\ref{source:unframed-support}. Their grading space
is $\Q^k$ and their support is exactly $e_1,\ldots,e_k$.
The classes restrict to the coordinate basis of
$H^2(B\Gm^k,\Q)$, permuted by the finite face automorphisms.

Theorem~\ref{root:positive-support} proves irreducibility and
a dense stable locus in every component. Over smooth spectral
curves etale at the marks, the objects are spectral lines with
their allocated characters, and their only automorphisms are
scalars. Scalar rigidification is therefore generically an
isomorphism onto the coarse space. The hypotheses of
\cite[Theorem 10.2.7 and Corollary 7.2.4]{BDIKP} are now
verified. Apply the theorem to the whole $\mathfrak N_\lambda$
before extracting a rank coefficient. It gives the analogue
of \eqref{source:cohi} with the positive coarse IC primitives,
the same $H^*(B\Gm)_{\rm vir}$, and the actual smooth Hall
induction maps with their derived finite permutation actions.

In the split physical unframed stack, the negative field
preserves the positive-Higgs Harder--Narasimhan filtration.
Total semistability therefore forces positive-Higgs
semistability, and the negative field vanishes by the same
Hom inequality. The surface Hom calculation and the
equivariant construction of
Proposition~\ref{root:physical-descent}, now without the
section arrow, give the derived identification
$T^*[-1]\mathfrak N_\lambda$. Its half is the surface Hom
complex and its paired triangle gives the standard cotangent
orientation. This physical comparison precedes and does not
use root Hall comparison. The symmetric Euler pairing and
\cite[Lemma 10.2.9]{BDIKP} make the orientation commutative.
Dimensional reduction, with the normalization of
Proposition~\ref{source:unframed-support}, identifies its
coefficient and induction maps with those of the smooth
stack; the map compatibility is
\cite[\S\S6.2.3 and 8.1.7]{BDIKP}.

The coarse Hitchin maps are proper by
Theorem~\ref{root:positive-support}. Spectral addition is
finite by Lemma~\ref{source:finite-addition}; retaining the
finite root-profile allocations preserves finiteness.
Coarse direct sum is also finite: it is proper over the
Hitchin base and a polystable object has only finitely many
allocations of its stable factors to fixed numerical classes.
Proper Hitchin pushforward of the cohomological induction
isomorphism therefore has only allowed partition supports.
At any fixed perverse degree, only finitely many degrees of
the torus factors contribute. The single rank-$r$ unframed
coefficient is included. The degree-independent perverse IC
identification is the one in
Theorem~\ref{root:positive-support}. No framed chamber,
window or source-comparison conclusion enters this proof.
\end{proof}

\subsection{Active profiles and the target Euler characteristic}

Fix a target profile $\boldsymbol\mu$ of rank $n$.
A profile $\boldsymbol\beta$ of specified rank $0\leq r\leq n$
is called active if $\beta_{p,c}\leq\mu_{p,c}$ for all $p,c$
and $\sum_c\beta_{p,c}=r$ at every marked point.
The active set is finite and is
closed under taking summands of an active total.

\begin{lemma}\label{root:active-weights}
Let $H=\{\boldsymbol\mu\mathbin{\cdot}\boldsymbol\alpha=-d_0\}$,
where $d_0\in\Z$, and let $U\subset H$ be a nonempty relatively
open part of a bounded admissible ordering chamber, with fixed
auxiliary identity coordinates omitted. One can choose rational
weights in $U$ for which every positive-rank active profile is
stable whenever it is semistable at ordinary Euler characteristic
$\chi_*=1$.
\end{lemma}
\begin{proof}
Let the weights be $\alpha_{p,c}$ and write the
target hyperplane as
$\sum_{p,c}\mu_{p,c}\alpha_{p,c}=-d_0$.
For an active rank-$r$ profile $\boldsymbol\beta$
and a proper rank-$r'$ subprofile
$\boldsymbol\beta'$, the slope wall at $\chi_*=1$
is
\begin{equation}\label{root:active-wall}
 (r\boldsymbol\beta'-r'\boldsymbol\beta)
                  \mathbin{\cdot}\boldsymbol\alpha
                  =r'-r\chi'.
\end{equation}
In a bounded weight chamber only finitely many
integers $\chi'$ occur.  The sum of the entries
of its normal at each marked point is zero,
whereas that of the target normal is $n$.
Consequently a nonzero wall normal is not
proportional to the target normal.  If the
wall normal is zero, its right side is nonzero
because $0<r'<r$.  No wall contains the target
hyperplane. Their finitely many proper rational intersections
cannot cover the nonempty relatively open set $U$; rational
points are dense in the complement. If $H$ is zero-dimensional,
each wall misses it. The chosen point has the claimed property.
\end{proof}

The auxiliary ordinary Euler characteristic need not equal the
ordinary Euler characteristic of the parabolic-degree-zero target.
For the generic finite-order unitary target monodromies
$\exp(-2\pi i\alpha_{p,c})$, the latter is
\begin{equation}\label{root:actual-chi}
 \chi_{\rm target}=n(1-g)
              -\sum_{p,c}\mu_{p,c}\alpha_{p,c}.
\end{equation}
It is an integer by the determinant condition.
The use of $\chi_*=1$ below is followed by the
perverse-Hodge-module transport of
Theorem~\ref{root:positive-support}.  Applying
the same vanishing-cycle functor to that
isomorphism transports the canonical primitive
to \eqref{root:actual-chi}.  Receiver profiles
and dual profiles occurring in a comparison
need not be active.  They use the all-profile
positive support theorem; no simultaneous
genericity assertion for this infinite set
is required.

\subsection{The root and coarse surface halves}

\begin{lemma}\label{root:coarse-half}
On the reduced nodal spectral locus whose nodes
avoid the marks and whose marked fibers are
unramified with distinct eigenvalues, passage
to the allocation cover identifies the root
stable-pair deformation half with its ordinary
coarse counterpart.  This is an identification
of the section arrow, the Serre pairing, and
the physical determinant-square maps.
\end{lemma}
\begin{proof}
Fix the character on each marked spectral
branch.  A rank-one torsionfree spectral sheaf
is a line near these branches.  Removing its
fixed fractional divisor makes its inertia
trivial, hence gives a unique coarse
torsionfree sheaf $G$.  Conversely pullback
and tensor with this fractional divisor
recover the root sheaf $F$.  With residues
in $0,\ldots,s_p-1$, its divisor line pushes
forward to $\OO$.  Sections $\OO\to F$
therefore correspond exactly to sections
$\OO\to G$.  Purity and finite cokernel
are preserved, as is ordinary Euler
characteristic.  Exact root descent makes
these statements valid over every Artin base.

This equivalence also identifies the
deformation half, a stronger assertion than
equivalence of the stable-pair schemes.
Near a branch $y=f(u)$ with character $c$
the monic resolution is
\[
 [\OO\chi^c L^{-1}\xto{y-f(u)}\OO\chi^c].
\]
The characters cancel in self-Hom, giving
the ordinary monic Hom complex after
invariants.  The Hom complex between two
different branches is contractible, since
their eigenvalue difference is a unit.
Thus
\[
 \RHom_{\Tot_{\mathcal X}L}(F,F)
       \simeq\RHom_{\Tot_C L_0}(G,G).
\]
Moreover $R\Gamma(\mathcal X,F)=R\Gamma(C,G)$,
and the map induced by the section agrees.
Use the actual surface-pair functor $\mathcal D=R\nu_{S,*}$.
The monic comparison and composition with the section identify its
derivative on the fibers in \eqref{root:surface-half}; the exact
invariant projector commutes with derived Artin base change.
The dual map is its Serre-dual cotangent map. Locally, for
$e_c=t^{-c}$, the invariant section generator $t^ce_c$ pairs with
$t^{s-1-c}e_c^\vee dt$ to give $t^{s-1}dt=du/s$ under
\eqref{root:trace-normalization}. This canonical-twisted comparison
is independent of $c$; it is not raw pushforward of an untwisted
dual Hom block.

For the nonsplit row use the ordinary quotient obtained by exact
pushforward of \eqref{root:positive-quotient}. Its extension class
$\alpha_0\in H^1(C,K_CL_0^{-2})$ is the image of $\alpha$ under
the same trace-compatible identification. The two functions then
satisfy $g_{\mathcal X}=\mathcal D^*g_C$; both split functions are
zero. Through the specified physical critical equivalences, use
the critical lift $\Crit(\mathcal D)$ as the physical comparison.
Its derivative identifies the paired triangles, so
Proposition~\ref{phys:orientation-square} gives the same derivative
square map. The equivalent half complexes have equal virtual
dimension and parity. There is no additional character-dependent
half-Tate factor.

At a node the curve is ordinary.  The
node deformation, edge orientation, graph
contraction, and punctual Hilbert factor
are consequently the ones proved in
\ref{source:cks-image} and
\ref{source:hilbert-node}.  Allocations
restrict to spectral components and their
profiles add.  Taking the finite
allocation-group projectors preserves the
identified maps.  This proves the claim
with all finite actions retained.
\end{proof}

\begin{proposition}\label{root:positive-primitive}
The positive source formula of
Theorem~\ref{source:positive-formula} holds
profile by profile on $\mathcal X$.  Its
primitive is the positive perverse IC
object of Theorem~\ref{root:positive-support},
and its scalar denominator is
$x/((1-x)(1-x\TT))$.
\end{proposition}
\begin{proof}
Lemma~\ref{root:unframed-support} supplies the smooth-stack
integrality input, its actual induction maps and finite
permutation actions. Its primitive is the coarse IC object
of Theorem~\ref{root:positive-support}.

On the good nodal open,
Lemma~\ref{root:coarse-half} identifies
the relative Hilbert source including
its Hodge variation and determinant
maps.  The fractional root zeros have
ordinary Euler increment zero.  The
Hilbert length is therefore still
$\chi+\gamma_r-1$, and the two ordinary
free directions give the same
denominator $x/((1-x)(1-x\TT))$.
The finite-addition restriction
injection of~\ref{source:restriction-injection}
and~\ref{source:finite-addition} applies
to the allocation covers.  Together
with full support it extends the
identity from this open to the whole
base.  Only the finite set of active
profiles enters a fixed target
coefficient.  The degreewise reconstruction uses the same purity and
weight separation as \eqref{source:weight-separation}, on each
allocation sheet and then under its finite-group projectors.

Scalar error detection in~\ref{source:error-detection}
extends to the root curve as follows.
Coprime polynomial idempotents split
the spectral bundles over every base,
so their profiles add componentwise.
Independent translations of at least
two positive-rank packets give the
same detecting family.  The unique
one-factor rank-$r$ unframed vacuum
is removed by the complete receiver
before forming the error.  Let
$\alpha\in H^1(\mathcal X,KL^{-2})$ be the extension
class of \eqref{root:positive-quotient}. The translation
$\Phi\mapsto\Phi+ac\id$ preserves its trace potential:
the lift of $a$ to the $\OO$ summand gives $\alpha a=0$.
The
cross-profile determinant comparison
in Proposition~\ref{root:physical-descent}
identifies its permutation maps.
Corollary~\ref{root:hall-comparison}
therefore supplies the source
comparison needed for this extension.
\end{proof}

\subsection{The critical scheme and the quadratic normal bundle}

For the extension class $\alpha$ of \eqref{root:positive-quotient},
define on the smooth stable positive space
\begin{equation}\label{root:trace-potential}
 g(E,\Phi)=\tfrac12\langle\alpha,\Tr(\Phi^2)\rangle
                       =g_{\cA}\circ h_L.
\end{equation}
For a stable numerical class put
\begin{equation}\label{root:canonical-dimension}
 d_{\boldsymbol\mu}=2N_{\boldsymbol\mu}
   =2(g-1)r^2+2+\sum_p
           \left(r^2-\sum_c\mu_{p,c}^2\right).
\end{equation}
The following assertion includes the case of an empty canonical
moduli space.

\begin{proposition}\label{root:critical-scheme}
If semistability is stability in the given class, the full
classical critical scheme of \eqref{root:trace-potential} is
\begin{equation}\label{root:critical-product}
 \Crit(g)=M^K_{r,\chi,\boldsymbol\mu}\times\A^1.
\end{equation}
The isomorphism sends $(E,\theta,\lambda)$ to
$(E,b\theta+a\lambda\id)$.  It is an isomorphism on arbitrary
ordinary test schemes, including nonreduced schemes.  If the
right side is nonempty, it is smooth of dimension
$d_{\boldsymbol\mu}+1$ and its normal Hessian has even rank
$B_r-d_{\boldsymbol\mu}$.
\end{proposition}

\begin{proof}
We verify the gradient ideal directly.  On a smooth local universal
chart of the stable positive moduli use the following two-term
complexes, with displayed terms in degrees zero and one:
\[
 \begin{split}
 C_\Phi&=[\End E\xto{[\Phi,-]}\End E\otimes L],\\
 D_\Phi&=[\End E\otimes A\xto{[\Phi,-]}\End E\otimes K],\\
 B_\Phi&=[\End E\otimes(K\oplus\OO)
               \xto{[\Phi,-]}\End E\otimes(K\oplus\OO)L],\\
 C^L_\Phi&=[\End E\otimes L
               \xto{[\Phi,-]}\End E\otimes L^2].
 \end{split}
\]
There is an exact sequence of these complexes
\begin{equation}\label{root:critical-complex-sequence}
 0\longrightarrow D_\Phi\longrightarrow B_\Phi
        \longrightarrow C^L_\Phi\longrightarrow0.
\end{equation}
The tautological $\Phi$ is a closed degree-zero section of
$C^L_\Phi$.  Choose local splittings of
\eqref{root:positive-quotient}.  Their differences represent
$\alpha$, and the connecting class of $\Phi$ is
\[
 \delta\Phi=[\alpha\Phi,0]\in\mathbb H^1(D_\Phi).
\]
The Serre trace pairing identifies this class with $dg$.
Represent a tangent class by a Cech hypercocycle $(u_{ij},v_i)$,
where $u_{ij}$ varies the bundle transitions and $v_i$ the field.
In compatible frames $v_j-v_i=[\Phi,u_{ij}]$, so
$\Tr(\Phi(v_j-v_i))=\Tr(\Phi[\Phi,u_{ij}])=0$.
Thus $\Tr(\Phi_i v_i)$ glues. Pairing $[\alpha\Phi,0]$ with
this full cocycle gives
\[
 \langle\alpha,\Tr(\Phi v)\rangle
  =d\!\left(\tfrac12\langle\alpha,\Tr(\Phi^2)\rangle\right)(u,v).
\]
This computes the differential on all bundle and field
deformations; a pure transition deformation with $v=0$
contributes zero on both sides.

On every geometric fiber stability and negativity give
\[
 H^0(C_\Phi)=\C\id,\quad H^2(C_\Phi)=0,\qquad
 H^0(D_\Phi)=0,\quad H^2(D_\Phi)=\C.
\]
The middle dimensions are constant by Riemann--Roch.
The relative complexes are perfect.  On this smooth universal
chart, represent them locally by finite free complexes.
Constant fiber dimensions give constant-rank differentials
on this reduced parameter space; elementary row and column
reduction splits off their acyclic summands.  The remaining
complexes have zero differentials and locally free terms.
Pulling these split complexes back to any ordinary test scheme
shows that their cohomology is locally free and commutes with
arbitrary ordinary base change.  In particular
\begin{equation}\label{root:relative-critical-duality}
 H^0(C_\Phi)=\OO\id,\quad H^1(C_\Phi)=T_{M^L},
 \qquad H^1(D_\Phi)=\Omega_{M^L}.
\end{equation}
The assertion $H^0(D_\Phi)=0$ remains true over nonreduced
bases.

Let $T\to\Crit(g)$ be affine.  Its gradient is zero, so
$\delta\Phi=0$ in the relative hypercohomology.  The exact
sequence \eqref{root:critical-complex-sequence} gives a
unique closed lift $(\theta,z)\in H^0(B_\Phi)$; uniqueness
uses $H^0(D_\Phi)=0$.  The same construction on affine
opens glues over an arbitrary $T$.  Closedness says
$[\Phi,\theta]=[\Phi,z]=0$, and
$\Phi=b\theta+az$.  Since $a,b$ generate the unit ideal,
these equations imply $[\theta,z]=0$.  By
\eqref{root:relative-critical-duality}, $z=\lambda\id$
over $T$.

A saturated subbundle is $\Phi$-invariant if and only if
it is $\theta$-invariant.  The nontrivial implication
follows from $\Phi=b\theta+a\lambda\id$: multiplication
by the nonzero section $b$ kills the image of $\theta$
in the torsionfree quotient, hence that image is zero.
Thus stability is preserved.  Conversely a stable
canonical Higgs family and a scalar give a closed lift
and hence a family in the gradient zero scheme.  These
constructions are inverse on objects and morphisms and
commute with base change.

The scalar gerbe does not alter the degree-zero
critical equations.  On a neutral chart its scalar
Lie generator has degree $-2$ and zero differential;
the degree $-1$ generators have differentials
$\partial_jg$.  Hence degree-zero cohomology is the
ordinary quotient by the gradient ideal.  At
$\chi_*=1$ the line $\det R\pi_*E$ has scalar weight
one and neutralizes the gerbe globally.  More generally,
if
$\gcd(r,\chi,(\mu_{p,c})_{p,c})=1$, an integral tensor
combination of $\det E|_{p_0}$, $\det R\pi_*E$, and
the determinants of the character eigenspaces does
the same.  Their respective scalar weights are
$r,\chi,\mu_{p,c}$.  Even without this global choice,
the End complexes and all the preceding isomorphisms
descend from the local charts.  Thus
\eqref{root:critical-product} holds on the coarse
scheme.

The canonical Higgs deformation complex is Serre
self-dual.  Stability makes its tracefree $H^0$ and
$H^2$ zero, so the coarse space is smooth symplectic.
Riemann--Roch gives its dimension
\eqref{root:canonical-dimension}.  Since
\eqref{root:critical-product} identifies the entire
critical scheme, the kernel of the Hessian is its
tangent bundle.  The induced normal quadratic form
is nondegenerate.  Its rank is $B_r-d_{\boldsymbol\mu}$,
which is even: $\ell$ is even and
$r^2-\sum_c\mu_{p,c}^2\equiv r-\sum_c\mu_{p,c}=0$
modulo two.  If the canonical moduli is empty, the
same functorial construction proves that the
critical scheme is empty, so its vanishing-cycle
object is zero.
\end{proof}

\begin{lemma}\label{root:morse-orientation}
In the situation of Proposition~\ref{root:critical-scheme},
with $j$ denoting the closed critical inclusion,
\begin{equation}\label{root:morse-object}
 \phi_g\Q_{M^L}[B_r+1]
   \simeq j_*\Q_{M^K\times\A^1}
                  [d_{\boldsymbol\mu}+1]
           \otimes\TT^{(B_r-d_{\boldsymbol\mu})/2}.
\end{equation}
The auxiliary semisimple monodromy is one and its
nilpotent logarithm is zero.  The object on the right
is understood to be zero when $M^K$ is empty.
\end{lemma}

\begin{proof}
Choose a section of $L_0$ with reduced divisor $D$
disjoint from the marks and fix bases in the residual
lines.  The monic resolution gives
\[
 \det\RHom_{S_L}(\widetilde E,\widetilde E)
   =\det R\Gamma\End E\otimes
          (\det R\Gamma(\End E\otimes L))^{-1}
   =\bigotimes_{p\in D}
           \det(\End(E_p)\otimes L_p)^{-1}.
\]
Each factor is canonically trivial in its $E_p$
dependence: $\det(V\otimes V^\vee)=1$, equivalently
$\det\operatorname{Ad}(g)=1$ as a polynomial identity
over every base.  With the chosen residual bases
this trivializes $K_{M^L}$, compatibly with the
scalar gerbe.  The canonical Higgs symplectic form
and $d\lambda$ trivialize $K_{M^K\times\A^1}$.
Their ratio is a section $\delta$ of the determinant
of the conormal bundle.  Thus
\[
 \det\operatorname{Hess}(g)=u\,\delta^{\otimes2}
\]
for a regular unit $u$ on the critical scheme.

This unit is constant on every connected component.
The algebraic closed-immersion calculation in
\eqref{root:canonical-base-map} is independent of this Morse argument.
Since $h_L\circ j=f_{r,\boldsymbol\mu}\circ(h_K\times\id)$ is proper,
base change along this closed immersion makes $h_K\times\id$ proper.
Its base has positive scaling weights. Thus scaling $(\theta,\lambda)$
extends every orbit morphism across zero. A unit pulled back along
this morphism from $\A^1$ is constant, and its value lies among the
finitely many constant values on the connected
components of the proper zero fiber.  The image of
a connected component under $u$ lies in this finite
set and hence consists of one value.
Choose a constant square root of $u$ on each connected component.
Put $c=B_r-d_{\boldsymbol\mu}$. With the usual second-derivative
convention, the normal quadratic form in
\cite[Theorem 5.1(ii), Definition 5.2]{BBDJS} is
$q=\tfrac12\operatorname{Hess}(g)$, so
$2^{-c/2}\sqrt u\,\delta$ is a square root of $\det q$.
This trivializes the determinant square-root torsor of the
normal quadratic bundle. The relative Morse lemma
\cite[Theorem 5.4(d), Example 2.23]{BBDJS} proves
\eqref{root:morse-object}. Changing a chosen root changes
this isomorphism by a locally constant sign. Even normal rank
gives semisimple monodromy $+1$, and the quadratic model has
zero nilpotent logarithm.

Fix these isomorphisms for the finitely many profiles used in a
given target coefficient and use their external tensor products.
Naturality of the derived symmetry makes these identifications
compatible with packet permutations; interchanging the even-rank
normal quadratic blocks contributes no further orientation sign.
This assertion concerns external products of the scalar primitive
objects. The actual physical product on a coprime scalar-factorization
chart is the separate enhanced gluing map of
Lemmas~\ref{source:packet-excision} and~\ref{source:packet-product},
with its root descent and cross-profile derivative determinants
supplied by Proposition~\ref{root:physical-descent}.
\end{proof}

Let $\cA_{\boldsymbol\mu}^K$ denote the canonical
Hitchin base with the pole and vanishing conditions
determined by the profile.  On characteristic
coefficients the map
\begin{equation}\label{root:canonical-base-map}
 f_{r,\boldsymbol\mu}:\cA_{\boldsymbol\mu}^K\times\A^1
       \longrightarrow\cA_r^L,\qquad
        (\theta,\lambda)\longmapsto b\theta+a\lambda
\end{equation}
is a closed immersion. To see this on the coefficient
space, evaluate the trace at an
ordinary zero of $b$ at which $a$ is nonzero;
this recovers $\lambda$.  Subtracting $a\lambda$
makes the degree-$j$ coefficient belong to the
closed linear subspace $b^jH^0(\mathcal X,K^j)$,
with its profile conditions.  Multiplication by
$b^j$ has a linear inverse on this image. This
argument works over arbitrary complex base algebras.

Normalize
\[
 P_i^L=\pH^iRh_{L*}\Q_{M^L}[B_r+1],\qquad
 P_i^K=\pH^iRh_{K*}\Q_{M^K}[d_{\boldsymbol\mu}].
\]
Proper vanishing-cycle exchange and
\eqref{root:morse-object} give
\begin{equation}\label{root:scalar-primitive}
 \phi_{g_{\cA}}P_i^L
     \simeq(f_{r,\boldsymbol\mu})_*
            (P_i^K\boxtimes\Q_{\A^1}[1])
             \otimes\TT^{(B_r-d_{\boldsymbol\mu})/2}.
\end{equation}
External product with $\Q_{\A^1}[1]$ and the finite
map $f_{r,\boldsymbol\mu}$ are perverse exact.
If $M^K$ is empty this equation says the whole
left side is zero.

\begin{theorem}\label{root:primitive}
Let $Z_{\nil}^{\mathcal X}$ be the normalized nil
series of the framed physical coefficient, with
$R$ recording rank, $x$ recording ordinary Euler
characteristic, and $X_p$ recording the ordered
root characters. For each positive-rank active profile one has
\begin{equation}\label{root:primitive-identity}
 [R^rX^{\boldsymbol\mu}]\Log Z_{\nil}^{\mathcal X}
   =\frac{x\TT^{-N_{\boldsymbol\mu}}}
              {(1-x)(1-x\TT)}
       \sum_i(-x)^i
            [R\Gamma_c(\cA_{\boldsymbol\mu}^K,P_i^K)].
\end{equation}
Initially take the $P_i^K$ at the auxiliary Euler characteristic
$\chi_*=1$. For the prescribed target profile with generic determinant
data, they may instead be taken at its integral Euler characteristic
\eqref{root:actual-chi}. They are zero if the corresponding
canonical moduli is empty.
The identity is an identity of classes of
ordinary graded Hodge objects with their finite
allocation actions, obtained from
perverse-Hodge-module identities.
\end{theorem}

\begin{proof}
Apply Proposition~\ref{root:positive-primitive}
at the simultaneous generic auxiliary value
$\chi_*=1$ of Lemma~\ref{root:active-weights}.
We first recover the full nonsplit physical coefficient, by the
rank induction of Theorem~\ref{source:target-formula}, now retaining
the root profile. Fix the target and the finite active set above;
choose its simultaneous auxiliary weights at $\chi_*=1$. The
induction is over all active profiles and all integer $\chi$.
Every packet profile remains active. Receiver and dual profiles
need not be active: only their all-profile support and comparison
inputs are used, without requiring simultaneous genericity for them.
Write $R^K_{r,\chi,\boldsymbol\mu}$ for that
coefficient and $C_{r,\chi,\boldsymbol\mu}$ for the candidate
obtained from the positive source by vanishing cycles and
\eqref{root:scalar-primitive}. Finite spectral addition and the
weight-two scaling argument used in that theorem justify
Thom--Sebastiani at zero. Corollary~\ref{root:hall-comparison}
and the bounded-endpoint argument of Corollary~\ref{cmp:pt-difference}
give only
\[
 [R^K_{r,\chi,\boldsymbol\mu}]-[C_{r,\chi,\boldsymbol\mu}]
       \in K_0(\cI_r).
\]
On the locus of at least two distinct evaluated scalar roots,
polynomial idempotents commute with inertia and split the full
numerical class. We need the actual packet gluing, not only its
map on numerical classes. Here is the root-stack version of
Lemmas~\ref{source:packet-excision} and
\ref{source:packet-product}.

Use $\overline Y=\mathbf P_{\mathcal X}
(\OO_{\mathcal X}\oplus K_{\mathcal X}\oplus\OO_{\mathcal X})$
and its boundary divisor $D_\infty$. The packet supports $Z_i$
are disjoint over the whole coprime factorization chart, since
all pairwise resultants are units. Put
$U_0=\overline Y\setminus\bigcup_i Z_i$ and
$U_i=\overline Y\setminus\bigcup_{j\ne i}Z_j$.
These are open substacks, with $U_i\cap U_j=U_0$, and all
contain $D_\infty$. Use the compatible determinant-and-boundary
homotopy fiber \eqref{source:compatible-boundary-fiber} on this
stack. The projective bundle formulas give
\[
 R\Gamma(\overline Y,\OO)\simeq
 R\Gamma(D_\infty,\OO)\simeq R\Gamma(\mathcal X,\OO).
\]
Thus, as in that fiber's proof, fixing the compatible determinant
does not change the boundary-framed formal deformation problem.
On $U_0$ a perfect Artin deformation of the baseline $\OO$
is invertible, and determinant is the identity on this formal
Picard problem. Its compatible fixed-determinant fiber is
contractible, including the overlap trivialization and its
higher automorphisms. Descent for perfect complexes and line
bundles on this open cover therefore gives mutually inverse
formal gluing functors on every connective Artin base. Their
ordinary truncations are the polynomial-idempotent decomposition
and its inverse. Each packet is glued to the same baseline
$\OO$ on its complement: the original section has one common
framed source, never a direct sum of independent framing sources.
These restrictions and gluing units preserve the stable-pair
open condition, the complete ordered inertia profile, and all
parameter and packet-permutation maps.

The closed-form comparison follows under this same gluing map.
In \eqref{source:cyclic-localization-diagram} use categorical
$CC^-(\Perf(V)/\C)$ and its restriction fiber. Perfect complexes
on these quasi-compact tame root stacks satisfy open localization,
up to idempotent completion. Compact generation with supports
and Thomason localization apply to their finite linearly reductive
quotient charts and glue; the same argument works after the
connective Artin base changes here, whose small etale topoi
are unchanged \cite[Theorem A, Theorem 3.12, Lemma 4.10
and Example 9.4]{HallRydhPerfect}. Keller's mixed-complex
localization and then homotopy $S^1$-fixed points give the
categorical negative-cyclic fiber sequence.

Write $Z=\coprod_iZ_i$. Supported open descent identifies
$\Perf_Z(\overline Y_A)$ with
$\prod_i\Perf_{Z_i}(\overline Y_A)$, with projections given by
the very restrictions in the gluing functor. They send the
relative point $(k(I)-k(\OO),k(\alpha))$ to the points
$(k(I_i)-k(\OO),k(\alpha_i))$. The natural categorical character
therefore gives their additive homotopy in the supported fiber,
including its specified paths and all refinement and permutation
compatibilities. Apply
Lemma~\ref{source:cyclic-geometric-comparison} to
$\overline Y_A$ and $U_{0,A}$. Its map on restriction fibers
carries that homotopy to the geometric relative
$\operatorname{Ch}_2$ homotopy with the same paths. This uses
perfect complexes on the root stack itself and a natural map
to geometric cyclic theory, without a coarse-invariant
identification. All complexes remain over $\C$, so parameter
differentials are retained; the finite support sum commutes
with Hodge completion.

Now apply the geometric boundary transgression and proper
Serre trace of Proposition~\ref{root:physical-descent} to twice
this geometric class. The overlap trivializations restrict to
the fixed boundary framing, and
\eqref{root:trace-normalization} retains $2\operatorname{Ch}_2$.
Linearity gives the sum of the actual closed packet forms under
the specified gluing map. The strict trace kernel is zero on
$U_0$; its supported summands also identify the leading trace
pairing and make every mixed-support cyclic word zero.
Completion of the whole algebraic factorization chart,
followed by faithful flatness in its coherent critical-section
quotient, compares the algebraic $d$-critical sections as in
Lemma~\ref{source:packet-excision}.

For the orientation, form the cross complexes $C_{ij}$ and
$A_{ij}=z_j(-)-(-)z_i$ on the canonical root surface.
The sheaf-level B\'ezout contraction makes
$D_{ij}=\fib(A_{ij})$ canonically acyclic on all parameter bases.
Root Serre duality and the paired deformation triangle identify
the opposite cross complexes. The determinant double-triangle
calculation in \eqref{source:packet-orientation-square} is
therefore the derivative comparison for this gluing functor,
with the same canonical acyclic trivialization. Its opposite
cross Euler characteristic can be odd; the graded interchange
sign and the sign of $-A_{ij}^{\vee}$ cancel exactly as proved
in Proposition~\ref{root:physical-descent}. The self-Euler form
of a compactly supported object on the canonical root surface
is even, by its symplectic $\Ext^1$ pairing. Hence the framed
half has parity $\chi_i\bmod2$, and normalization by
$\La^{\chi_i}$ gives precisely the ordinary derived packet
permutation action. Exact-filtration coherence gives all
refinements and stabilizers, with the common-baseline identity
used throughout. Thus the original oriented coefficient has
the root-profile version of \eqref{source:packet-descent}.
The positive-source candidate has the same decomposition by
finite spectral addition, vanishing cycles and the scalar
calculation, with both Euler and character-profile allocations
retained on both sides.
Each packet has smaller positive rank. The equivariant tensor
filtration in the proof of Theorem~\ref{source:target-formula}
therefore carries the lower-rank class identities to the same
finite allocation-group class, including repeated-packet
stabilizers. Exact finite invariants and finite closed/open
localization give equality on this whole many-root locus.
The scalar error-detection argument in the last paragraph of
Proposition~\ref{root:positive-primitive} is injective on
$K_0(\cI_r)$; it uses $\alpha a=0$ and the removal of the
one-factor rank-$r$ unframed vacuum. Hence the error is zero
globally. The induction starts with $\cI_1=0$ and is finite
coefficientwise by Lemmas~\ref{root:positive-mass} and
\ref{root:windows}.

Now use the ambient nil restriction, finite addition and proper
base change as in Corollary~\ref{source:nil-identity}. On geometric
points, a product of monic characteristic polynomials equals $t^r$
only if every factor is the corresponding power of $t$. Hence the
reduced inverse image is the product of the reduced nil loci. This identifies the actual
nil series with the symmetric exponential of the scalar candidate.
On restricting the scalar line to zero, the
terms are exactly
\[
 x^{i+1+u+v}P_i^K[-i-2v]\otimes
                   \TT^{v-N_{\boldsymbol\mu}},
       \qquad u,v\geq0.
\]
The scalar shift $[1]$ in
\eqref{root:scalar-primitive} is retained.
Taking compact cohomology and summing $u,v$
gives \eqref{root:primitive-identity}; the only
cohomological sign is $(-1)^i$.  Root-character
variables are even.  Symmetric powers and
Adams operations are the ones on the
Hodge category, as in \eqref{rec:primitive-identity}.
This calculation first lies in $K_0(\MMHS)$.
Proposition~\ref{root:global-purity}, proved from punctual geometry
and the closed index independently of this primitive formula,
makes the actual nil cohomology ordinary. The exact ordinary
retraction used in Corollary~\ref{source:nil-identity} then returns
the equality of these ordinary endpoints to $K_0(\MHS)$.

For the prescribed target class, use
Theorem~\ref{root:positive-support} to identify
the positive perverse IC objects at $\chi_*=1$
and at \eqref{root:actual-chi}.  Apply the same
base vanishing-cycle functor and use
\eqref{root:scalar-primitive} on both sides.
Generic determinant data make semistability
stability at the target degree.  This also
follows numerically: a proper subprofile of
parabolic degree zero would give the forbidden
proper product of monodromy eigenvalues equal
to one. Apply the left inverse $i_0^*f_{r,\boldsymbol\mu}^*[-1]$
and undo the common Tate twist, where $i_0$ is the scalar zero
section. This identifies the two canonical perverse objects
with their allocation actions. If the target is
empty, \eqref{root:scalar-primitive} makes
both primitives zero.  This proves the formula
without a coprimality assumption on $(r,\chi)$.
\end{proof}

\section{The global root Fock calculation}\label{root:fock-section}

\subsection{Fixed objects as finite quotients}

On the physical threefold
$Y=\Tot_{\mathcal X}(K\oplus\OO)$ let
$H=\Gm$ act by $(\theta,z)\mapsto(u\theta,u^{-1}z)$.
For a partition $\lambda$, write its boxes as
$b=(i_b,j_b)$ with indices beginning at zero, with
$j_b$ the column index.  Let $a_b,l_b,h_b=a_b+l_b+1$
be its arm, leg, and hook.  The fixed monomial
thickening has baseline pushdown
\begin{equation}\label{root:baseline-bundle}
 E_{0,\lambda}=\bigoplus_{b\in\lambda}K^{-j_b}.
\end{equation}
We use the same framed complex and physical
normalization as in \eqref{fock:relative-object}.

\begin{lemma}\label{root:fixed-functor}
For $\lambda\ne\varnothing$, the $H$-fixed stable-pair functor of shape
$\lambda$ is the $H$-equivariant finite-quotient functor of
$\omega_{Z_\lambda}
 =\Hom_{\mathcal X}(\OO_{Z_\lambda},K)$.
The quotient functor carries the enhancement and orientation
inherited from the physical fixed-pair problem.  The equivalence
holds in Artin families with these structures.  Its
components of fixed Euler characteristic and
endpoint profile are projective over their coarse
support cycles.
\end{lemma}

\begin{proof}
A compact one-dimensional support in $Y$ is finite
over $\mathcal X$.  Otherwise a positive-dimensional
proper fiber would give, after a finite root-chart
pullback, a complete curve in an affine plane,
which is impossible.  Purity implies that the
pushdown is torsionfree, hence locally free on
the regular curve chart.  Flat families satisfy
the same conclusion by the fiberwise locally
free criterion.

The section fixes the $H$-linearization.  At the
generic point its cyclic annihilator is a
monomial partition ideal.  This remains true
over an Artin base: the anti-diagonal Hilbert
tangent weights are the nonzero weights
$\pm h_b$, so there is no invariant infinitesimal
deformation of that ideal.  A nonzero coarse
curve function is a nonzerodivisor on the
pulled-back free bundle over an Artin algebra.
Generic annihilation consequently implies
global annihilation.  Thus the pair is the
extension
\begin{equation}\label{root:fixed-extension}
 0\longrightarrow\OO_{Z_\lambda}
       \longrightarrow F\longrightarrow T
       \longrightarrow0
\end{equation}
with finite $H$-equivariant $T$.  Curve duality converts this
to an $H$-equivariant finite quotient of $\omega_{Z_\lambda}$;
dualizing back is inverse and commutes with
base change.  The equivariant monic resolutions
and section maps identify the physical
complexes as in Proposition~\ref{root:physical-descent}.

The baseline and endpoint characters with
$\chi(T)$ determine the nonnegative modified
length \eqref{root:modified-length}.  Therefore
Lemma~\ref{root:positive-mass} supplies a
projective finite Quot problem.
The support map records the cycle of
$\nu_*(T\otimes\mathcal G^\vee)$ in
$\Sym^{N(T)}C$.  At an ordinary point its
multiplicity is $S$ times the ordinary length;
at a root point it is $(S/s_p)$ times the
cover length.  Fixing this cycle and the
endpoint profile determines the possible
local representation classes by
\eqref{root:representation-difference}.
Its fiber is a finite union of products of
the precise ordinary and root punctual
Quot problems.
\end{proof}

There is a useful local refinement of the
last proof.  In a root chart the full cover
module is killed by the characteristic
polynomial of multiplication by $t$.
Equivariance can force coefficients of that
polynomial to vanish but cannot remove its
monic leading term.  Quotients of the finite
module obtained by imposing this polynomial
form a Grassmannian with closed conditions
for multiplication, the partition relations, the root action,
and equality with the prescribed full-cover characteristic polynomial.
The last equations retain the exact support fiber over nonreduced
bases; annihilation alone does not replace them. Hence the affine
support map is projective.  Its support
coordinates have strictly positive weights
for the second torus $R$ of
\eqref{fock:second-torus}, and its Plucker
line is linearized.  It is the full cover
characteristic polynomial which is used
here, not the characteristic polynomial
on the invariant summand.

\subsection{Local indices, coordinate changes, and purity}

At a root of order $s$ a monomial quotient is
specified by an allowed height array
$\mathbf m=(m_b)_{b\in\lambda}$, with the
monotonicity conditions imposed by the two
partition-module multiplications.  Define
\begin{equation}\label{root:root-array-data}
 \begin{aligned}
 \gamma_b&=(m_b+j_b)\bmod s,
 &r_b&=\left\lfloor\frac{m_b+j_b}{s}\right\rfloor,\\
 d_s(\mathbf m)&=
   \sum_b\left(r_b-\left\lfloor\frac{j_b}{s}\right\rfloor\right),
 &d_0(\lambda,s)&=
   \sum_b\left(j_b-\left\lfloor\frac{j_b}{s}\right\rfloor\right).
 \end{aligned}
\end{equation}
Here $d_s$ is the ordinary Euler increment.
The full orbifold length, which bounds this
array, is
\[
 \sum_b\frac{m_b}{s}
 =d_s(\mathbf m)+\sum_b\frac{\gamma_b}{s}
                       -\sum_b\frac{j_b\bmod s}{s}.
\]
Both indices below are measured relative to the zero-height baseline;
$I_R$ is the second-torus index on the $H$-fixed physical problem.
Thus $I_{\mathrm{lex}}=I_H+I_R$. Let $J(\mathbf m)=I_H-I_R$
be the finite index difference of the invariant physical
tangent complex. The finite character calculation in
Proposition~\ref{vert:closed-index}, carried
out on this Quot problem, gives
\begin{equation}\label{root:local-parity}
 d_s(\mathbf m)+J(\mathbf m)
       =2\mathcal L(\mathbf m)\in2\Z.
\end{equation}
For reference, in the column formulation of
that calculation,
\[
 J=-d_0+\sum_b\sigma_b(r_b-j_b)
                      +2\operatorname{dinv}_\lambda(\boldsymbol\gamma),
 \qquad
 \mathcal L=\operatorname{dinv}_\lambda(\boldsymbol\gamma)
                  +\sum_{\sigma_b=1}(r_b-j_b).
\]

For comparison with a local root reference or an ordinary reference
curve, first divide by the actual baseline DT point object, with its
fixed root profile. Retain the once-for-all unit calibration of that
baseline and use its Thom--Sebastiani products for ordered
factorizations, as in \eqref{phys:relative-baseline-root}.
This convention changes no Euler-characteristic or half-Tate
normalization and makes no identification of different-parity graded
baseline roots.

\begin{proposition}\label{root:punctual-purity}
After integration over the exact punctual Quot fiber, the
normalized inherited coefficient has ordinary cohomology,
pure in each cohomological degree. The generating class
of these cohomology groups is
\begin{equation}\label{root:V-definition}
 V_{\lambda,s}(x,\TT;X)
   =\sum_{\mathbf m}x^{d_s(\mathbf m)}
              \TT^{\mathcal L(\mathbf m)}
                  \prod_{b\in\lambda}X_{\gamma_b}.
\end{equation}
After a noncanonical splitting of the graded cohomology,
each allowed array contributes
$\TT^{\mathcal L(\mathbf m)}[-2\mathcal L(\mathbf m)]$.
The local variations and their orientation
maps are independent of root coordinates.
\end{proposition}

\begin{proof}
The common $H,R$ tangent space is the
root-invariant part of the ordinary
tangent $\Hom(K_0,T)$, where $K_0$
and $T$ are the kernel and quotient.
The column propagation in
Lemma~\ref{fock:fixed-reduced} proves
that this latter tangent has no common
weight-zero vector, for every allowed
height array.  The residual torus has a
limit in the projective finite-module
fiber, so these exhaust the fixed locus.
Tracefree $\Ext^0$ vanishes by the
framing, and threefold duality then
annihilates the fixed $\Ext^2$ and
$\Ext^3$ as well.  The fixed derived
tangent is acyclic and its normalized
oriented coefficient is the unit.

The positive $R$-weights on the affine
support base, its projectivity, and its
linearized Plucker line give the closed
attracting filtration of
Lemma~\ref{fock:closed-filtration}.
Compact oriented localization assigns
one half-Tate object to each layer;
its cohomological degree equals its
intrinsic weight.  Connecting maps
between adjacent layers join different
pure weights and vanish.  The full
compact cohomology is therefore
degreewise pure.  Verdier self-duality
of the untwisted coefficient and
contraction of the positive support
base identify ordinary cohomology of
the punctual fiber with the dual
compact cohomology.  This applies to
the whole punctual fiber and its
ambient coefficient.

For clarity, let $d=\chi-\chi_0^{\mathcal X}(\lambda)$ and let
$a$ be the relative $H$-index on a fixed component $D$, so its
absolute $H$-index is $I_0+a$. On a punctual root packet,
$a=I_H$ with the relative convention of \eqref{vert:indices}.
The ambient nil coefficient is the restricted physical coefficient
tensored with $\Lambda^\chi$, as in
\eqref{source:nil-coefficient}.  Compact $H$-localization gives
\[
 R\Gamma(D,\Phi_D\otimes\Lambda^{\chi+I_0+a})
   =R\Gamma(D,\Phi_D\otimes\Lambda^{d+a}),
 \qquad I_0=-\chi_0^{\mathcal X}(\lambda).
\]
The baseline equality is proved in \eqref{root:baseline-chi}.
On a punctual root packet the preceding compact-to-ordinary
duality changes its relative $R$-index from $I_R$ to $-I_R$.
Its exponent is consequently
\[
 d_s+a-I_R=d_s+J,
\]
and its normalized derived summand is
$\vartheta^{d_s+J}[-d_s-J]$.

Equation~\eqref{root:local-parity}
turns it into the ordinary object
stated in the proposition, with
trivial auxiliary monodromy.  Its
integer Tate exponent can be negative;
neither purity nor the bound
\eqref{root:modified-length} requires
it to be nonnegative.  Taking classes
gives \eqref{root:V-definition}.

A root-coordinate change has the form
$f(t)=at+\sum_{j\geq1}c_jt^{1+js}$.
On every required finite jet it has
an algebraic deformation
\[
 f_v(t)=v^{-1}f(vt)
       =at+\sum_{j\geq1}c_jv^{js}t^{1+js}
\]
to its linear part.  It lifts to the
volume-preserving transformation
$(t,y,z)\mapsto(f(t),y/f'(t),z)$.
By Proposition~\ref{root:physical-descent}
this is a family of oriented maps of the baseline-normalized
complexes. Both ends use the same fixed local root reference
baseline, so its identity restores the absolute coefficient map.
The induced maps of
proper punctual cohomology are maps
between constant variations over
the parameter line, so the endpoint
maps agree.  The linear part belongs
to a connected volume-preserving
torus and acts trivially on
cohomology, with the specified
orientation action.  The root deck
rotation belongs to the same torus.
The local-system monodromy around a root
is therefore trivial.  Only ordinary movable
packets are permuted; root packets
sit at fixed marked points.  Their
possible cross-profile signs are
already identified in
Proposition~\ref{root:physical-descent}.
\end{proof}

Let $G_\lambda$ denote the normalized
punctual series of Definition~\ref{vert:definition}.
The variables are related by
\begin{equation}\label{root:G-normalization}
 q=x^{-1},\qquad t=x\TT,\qquad
 V_{\lambda,s}(x,\TT;X)
       =x^{d_0(\lambda,s)}G_\lambda[X;q,t].
\end{equation}
One first retains the finite root alphabet
and its root order in this notation.
The normalized series $G_\lambda=x^{-d_0(\lambda,s)}V_{\lambda,s}$
depends on the used character labels only through their order.
Increasing embeddings into a larger root alphabet, with unused
letters set to zero, therefore preserve $G_\lambda$.
The raw series $V_{\lambda,s}$ retains its displayed factor
$x^{d_0(\lambda,s)}$. We use the stability of $G_\lambda$
below when passing through finite degree bounds.

\begin{proposition}\label{root:global-purity}
For each shape, endpoint profile, and Euler
characteristic, the complete normalized
fixed component has ordinary degreewise
pure compact cohomology.  The same is
true for the complete nil coefficient.
\end{proposition}

\begin{proof}
First fix a locally constant $H$-index.
Push the untwisted self-dual physical
coefficient along the proper support
map of Lemma~\ref{root:fixed-functor}.
Its fibers are finite unions of
products of the exact punctual
problems.  Proper base change,
Proposition~\ref{root:punctual-purity},
and the disjoint-support
factorization show that every stalk
$H^j$ is pure of intrinsic weight $j$.
The stalk criterion gives complex
weights at most zero.  Proper
self-duality gives weights at least
zero.  Hence this direct image is
pure of complex weight zero on the
proper symmetric power of $C$.
This reasoning is made before
stratifying the support into the
punctured curve and the root points.
The coordinate argument in
Proposition~\ref{root:punctual-purity}
identifies the movable punctual
variations, so it is valid over all
support strata. The index and Euler
twist $\Lambda^k=\vartheta^k[-k]$
preserves complex weight zero.
For this normalized direct image,
\eqref{root:local-parity} and the movable
packet calculation make the auxiliary
semisimple monodromy one on every
cohomology stalk. Its non-unit
semisimple-monodromy summand is therefore
the zero object. Proper integration
gives weight $j$ in degree $j$; the
nilpotent logarithm
$N:H^j\to H^j(-1)$ has target weight
$j+2$ and hence vanishes. Thus the
normalized complete-component cohomology
is ordinary \cite[Section 2.9]{BBDJS}.

We record also why the entire
physical spectral map is proper,
which is needed to include complete
attracting components.  A compact
irreducible curve in
$\Tot_{\mathcal X}(K\oplus\OO)$ has
constant $z$ and projects to a finite
root spectral divisor in
$\Tot_{\mathcal X}K$.  The closed
immersion \eqref{root:canonical-base-map}
and finite spectral addition give
finite parameter covers of all its
compact cycle types.  Compactify in
$\mathbf P_{\mathcal X}(\OO\oplus K\oplus\OO)$.
A coarse polarization and the
pullback of \eqref{root:generating-bundle}
give a fixed modified Hilbert
polynomial for fixed rank, ordinary
Euler characteristic, and root
profiles.  The projective stable-pair
moduli with this polynomial exists:
the projective Deligne--Mumford
stable-pair theorem asserts that,
for a generating bundle, coarse
ample polarization, fixed source
$\OO$, and stability parameter of
degree at least one, the pure
one-dimensional pairs with
zero-dimensional cokernel form a
projective fine moduli space
\cite[Lemmas 2.24 and 2.26,
Theorems 4.24 and 5.20]{rootLin}.
These are precisely the conditions
here.

Given a generic pair over a DVR $R$ with prescribed
positive spectral coefficients, first extend it over $R$
in the projective fine stable-pair moduli just constructed.
Write $\overline F$ for its $R$-flat sheaf. Independently,
after a finite extension of the fraction field and passage
to a dominating DVR $R'$, lift the generic compact cycle
to one of the finite spectral parameter covers. Finiteness
of that cover extends the lift over $R'$. No finiteness
assertion about a normalization is needed here.

Over $R'$, the lifted monic canonical spectral polynomials,
placed at their lifted scalar $z$-values, define a finite
union $Z$ of root spectral curves. This union is finite over
$\mathcal X_{R'}$, hence proper over $R'$; its immersion
in the projective compactification is therefore closed,
and it lies entirely in the affine chart. Let $\mathcal J_Z$
be its coherent ideal in that compactification. The generic
support of $\overline F_{R'}$ is contained in $Z$, so coherence
gives an integer $M>0$ with
$\mathcal J_Z^M\overline F_{\operatorname{Frac}(R')}=0$.
The image of the multiplication map
$\mathcal J_Z^M\otimes\overline F_{R'}\to\overline F_{R'}$
is therefore $R'$-torsion. Since $\overline F_{R'}$ is
$R'$-flat, this image is zero. Thus
$\mathcal J_Z^M\overline F_{R'}=0$ on the whole family,
including its nonreduced transverse structure. In particular
no support, of any dimension, can appear at infinity.

Boundary avoidance descends along the faithfully flat map
$R\to R'$, so the original extended pair is supported in the
affine chart. Its support is finite over $\mathcal X_R$;
purity on each fiber and the fiberwise locally free criterion
make its curve pushdown locally free. Its rank and root
profile are unchanged. Flatness preserves ordinary Euler
characteristic, and the extended spectral coefficients agree
with the prescribed ones: both are morphisms from the
original DVR to the separated affine coefficient space and
agree on its generic point. This proves properness over the
original DVR. For the split row, negativity of $A$
gives the same argument.

On the characteristic-nil locus,
simultaneous triangularization
on reductions gives
$\operatorname{char}(az+b\theta)
 =\operatorname{char}(b\theta)$.
The $H$-weights on this base are
positive.  The projective
linearized polarization gives a
finite closed filtration by entire
attractors over complete projective
fixed components, exactly as in
Lemma~\ref{fock:closed-filtration}.
A term $u^{-j}c_j$ extends at
$u=0$ only when $c_j=0$, so these
are precisely the reduced ambient
attractors.  Applying the first
part of the proof to each complete
component and the parity
\eqref{root:local-parity} makes
all normalized layers ordinary
and pure of weight zero.  Their
boundary maps vanish by weights.
The resulting degree-$j$ groups remain
pure, with semisimple auxiliary monodromy
one; the same weight argument kills $N$.
This proves ordinary degreewise purity
for the whole nil coefficient.
\end{proof}

\subsection{Baseline and the global series}

The pushdown formula is
\begin{equation}\label{root:baseline-pushdown}
 \nu_*K^{-j}=K_C^{-j}\otimes
     \OO_C\left(-\sum_p
               \left(j-\left\lfloor\frac{j}{s_p}\right\rfloor\right)p
           \right).
\end{equation}
Writing $h=g-1$, ordinary Riemann--Roch gives
\begin{equation}\label{root:baseline-chi}
 \chi_0^{\mathcal X}(\lambda)
       =-h\norm\lambda^2-\sum_p d_0(\lambda,s_p),
 \qquad I_0(\lambda)=-\chi_0^{\mathcal X}(\lambda).
\end{equation}
For the second equality compute
$I_0=\sum_b\chi(K^{a_b+1})$.  Locally its correction is
\[
 \left\lfloor\frac{(a+1)(s-1)}s\right\rfloor
       =a-\left\lfloor\frac as\right\rfloor.
\]
In each row the multiset of arm lengths equals
that of column indices.  Together with
$\sum_b(2a_b+1)=\norm\lambda^2$ this proves both
identities in \eqref{root:baseline-chi}.

For a curve or an open curve $V$ let
\[
 \zeta_V(v)=\sum_{d\geq0}[R\Gamma_c(\Sym^dV,\Q)]v^d
\]
be its derived compact-cohomology zeta function
in the Hodge lambda ring.  If
$U=C\setminus\{p_1,\ldots,p_m\}$, then
\begin{equation}\label{root:zeta-punctures}
 \zeta_U(v)=\zeta_C(v)(1-v)^m.
\end{equation}
This is the symmetric-power identity for
$[R\Gamma_c(U)]=[R\Gamma(C)]-m$; it retains
cohomological signs and all Adams operations.

\begin{theorem}\label{root:nil-series}
The normalized nil series is
\begin{equation}\label{root:nil-series-raw}
 Z_{\nil}^{\mathcal X}
  =\sum_\lambda R^{|\lambda|}
       x^{\chi_0^{\mathcal X}(\lambda)}
       \prod_{b\in\lambda}
            \zeta_U(x^{h_b}\TT^{l_b})
       \prod_{p=1}^m V_{\lambda,s_p}(x,\TT;X_p).
\end{equation}
Equivalently, with the punctual series $G_\lambda$,
\begin{equation}\label{root:nil-series-G}
 Z_{\nil}^{\mathcal X}
  =\sum_\lambda R^{|\lambda|}x^{-h\norm\lambda^2}
       \prod_{b\in\lambda}
           \zeta_U(x^{h_b}\TT^{l_b})
       \prod_{p=1}^m G_\lambda[X_p;x^{-1},x\TT].
\end{equation}
Both identities are coefficientwise identities
of ordinary graded Hodge classes, with their
specified finite actions. Every positive-rank coefficient
has a finite-type moduli interpretation; the rank-zero term
is the adjoined unit.
\end{theorem}

\begin{proof}
For $\lambda=\varnothing$, the empty array gives
$V_{\varnothing,s}=G_{\varnothing}=1$, and both formulas give
exactly the adjoined unit. For nonempty $\lambda$, the fixed
functor is the Quot functor of Lemma~\ref{root:fixed-functor}.
Split its support into ordinary movable points in $U$
and the fixed root points. Disjoint support
idempotents lift uniquely over nilpotent
bases, all cross-Hom complexes vanish, and
the trace splits with the same idempotents.
Thus its baseline-normalized physical coefficient factors by
the supported maps of
Proposition~\ref{root:physical-descent}.
Retain the global baseline point object once, and restore it with
its fixed unit calibration after forming the relative products.
The local root and ordinary reference comparisons use the same
fixed calibrations as in \eqref{phys:relative-baseline-root};
they do not identify the graded baseline roots of different curves.
On $U$ use the open-restriction form of
Theorem~\ref{fock:relative-theorem}, valid in every genus,
with its ordinary symmetric-group projectors. Compact integration
of that full Hodge-class identity gives
$\prod_b\zeta_U(x^{h_b}\TT^{l_b})$.
At $p$ it gives
\eqref{root:V-definition}.  Equation
\eqref{root:baseline-chi} supplies the
baseline exponent.  This proves
\eqref{root:nil-series-raw}.  The complete fixed components
are pure by Proposition~\ref{root:global-purity}, proved
before this support stratification.
Substituting \eqref{root:G-normalization}
cancels exactly the root contribution
to the baseline and gives
\eqref{root:nil-series-G}.

All operations are performed coefficientwise
in rank, endpoint profiles, and ordinary
Euler characteristic.  The rank bounds the
number of partitions, and
\eqref{root:modified-length} fixes a
nonnegative modified length for each
coefficient.  Consequently the sums and
symmetric operations involve finite-type
projective support problems.  This also
specifies the completion in which the
plethystic logarithm in
Theorem~\ref{root:primitive} is taken.
\end{proof}

\begin{corollary}\label{root:nil-series-macdonald}
After the local identification of
Theorem~\ref{vert:macdonald}, the series is
\begin{equation}\label{root:nil-series-identified}
 Z_{\nil}^{\mathcal X}
  =\sum_\lambda R^{|\lambda|}x^{-(g-1)\norm\lambda^2}
     \prod_{b\in\lambda}\zeta_C(x^{h_b}\TT^{l_b})
     \prod_{p=1}^m
         \widetilde H_\lambda[X_p;x^{-1},x\TT].
\end{equation}
\end{corollary}
\begin{proof}
That theorem gives, with
$D_\lambda=\prod_b(1-x^{h_b}\TT^{l_b})$,
$G_\lambda=D_\lambda^{-1}\widetilde H_\lambda$.
Each puncture contributes one inverse
$D_\lambda$, which cancels its factor
in \eqref{root:zeta-punctures}.  Equation
\eqref{root:nil-series-G} now gives the
claim.
\end{proof}

\section{The football calculation and the Cauchy identity}
\label{root:football-section}

The local recognition will use a pairing identity.
We obtain it from a genus-zero geometry in which
the canonical primitive can be calculated directly.
This section uses the series $G_\lambda$
of Definition~\ref{vert:definition}, before its
identification with a Macdonald function.

\subsection{Vanishing of higher-rank canonical primitives}

Take the football
\[
 \mathcal F_s=\mathbf P^1[\sqrt[s]{0},\sqrt[s]{\infty}]
                   \simeq[\mathbf P^1/\mu_s].
\]
Its canonical degree is $-2/s$.  All positive
comparison and moving-Hecke constructions use
$L=\nu^*\OO_{\mathbf P^1}(\ell)$ with $\ell$
sufficiently large and even.  The noncoarse
canonical line is introduced only through
\eqref{root:positive-quotient} and the trace
potential.

\begin{lemma}\label{root:football-vanishing}
A stable canonical Higgs bundle on
$\mathcal F_s$ has rank one and zero Higgs
field.  Consequently, for generic active
weights at $\chi_*=1$, every positive
primitive of rank greater than one has
zero vanishing-cycle image.
\end{lemma}

\begin{proof}
If the underlying bundle of a semistable
canonical Higgs bundle is unstable, its
highest Harder--Narasimhan subbundle is
Higgs invariant: its slope is strictly
larger than every slope of the quotient
tensored with the negative line $K$.
It would destabilize the Higgs bundle.
Thus the underlying bundle is semistable,
and negativity gives
$\Hom(E,E\otimes K)=0$.  Its field is zero.

Pull the bundle back to $\mathbf P^1$.
The splitting type and the
Harder--Narasimhan filtration are
preserved by the finite group.  Split
successive extension retractions
and average them over $\mu_s$; hence
the decomposition by line degree is
equivariant.  An equal-degree piece
is $\OO(d)\otimes V$, where the
finite-dimensional $\mu_s$ representation
$V$ splits into characters.  It is
therefore a direct sum of equivariant
lines of the same root slope.  A
semistable bundle of rank greater
than one has a proper summand of
equal slope and cannot be stable.
This proves the first assertion.

In any fixed total rank bound choose
rational weights generic for the
finite active set at $\chi_*=1$,
using the wall avoidance of
Lemma~\ref{root:active-weights},
without a prescribed determinant
hyperplane.  Clear their denominators
to obtain $s$.  Semistability is
then stability in the required
classes.  The canonical moduli in
rank greater than one is empty.
Proposition~\ref{root:critical-scheme}
identifies the entire positive
critical scheme with its product
with $\A^1$, so the critical
scheme is empty as well.  Its vanishing-cycle
object is therefore zero.
\end{proof}

\begin{lemma}\label{root:football-rank-one}
For each rank-one endpoint profile and
fixed Euler characteristic the canonical
moduli on $\mathcal F_s$ is a point.
Summing over the endpoint profiles, the
normalized rank-one primitive is
\begin{equation}\label{root:football-one-primitive}
 Rp_1[X]p_1[Y]\frac{x}{(1-x)(1-x\TT)}.
\end{equation}
\end{lemma}

\begin{proof}
The endpoint characters and ordinary
Euler characteristic determine one
root line bundle on $\mathbf P^1$.
Its canonical field is zero because
$H^0(K)=0$.  The positive moduli
is the affine space
$H^0(\mathcal F_s,L)$ of dimension
$\ell+1$.  The function
\eqref{root:trace-potential} on it
is a symmetric quadratic form.
The connecting map of
\eqref{root:positive-quotient} is
\[
 H^0(L)\longrightarrow H^1(A)
                  =H^0(L)^\vee.
\]
Since $H^0(K)=0$ and $H^0(\OO)=\C$,
its kernel is exactly $\C a$.
The critical line is $\A^1$ and
the nondegenerate normal rank is
$\ell$.  It is even, so its
vanishing cycles are the ordinary
$\TT^{\ell/2}$-twist, with
semisimple monodromy one and
nilpotent monodromy zero.  The
determinant root is a fixed
constant root of this quadratic
space and is independent of
both endpoint characters.

Here $d_{\boldsymbol\mu}=0$.
Theorem~\ref{root:primitive} and
the two free Euler directions
therefore give
$x/((1-x)(1-x\TT))$ for each
pair of characters.  Summing
these pairs gives
$p_1[X]p_1[Y]$, proving
\eqref{root:football-one-primitive}.
\end{proof}

Fix finite ordered alphabets $X,Y$ and a rank bound $N$.
Choose rational weights avoiding the slope walls at $\chi_*=1$
for every profile on these alphabets of rank at most $N$, and
then clear denominators to obtain a common root order $S$.
Only these selected characters are active; set all unused
root-character variables to zero.  Here
Theorem~\ref{root:primitive} is used at the auxiliary
$\chi_*=1$, without prescribed-target determinant transport.
The preceding lemmas give the exponential identity below
modulo $R^{N+1}$ on these active alphabets.

The ordered formula \eqref{vert:G-series} is unchanged by
inserting unused letters or increasing the gaps between selected
characters.  In passing to \eqref{root:nil-series-G}, the two local factors
$x^{d_0(\lambda,S)}$ cancel the root correction in
$\chi_0^{\mathcal F_S}(\lambda)=\norm\lambda^2-2d_0(\lambda,S)$.
Thus the normalized Fock expression is independent of $S$ after
the stated specialization.  It follows that the same identity
holds for arbitrary finite alphabets, including the full
character alphabets of any fixed football $\mathcal F_s$:
\begin{equation}\label{root:football-exp}
 Z_{\nil}^{\mathcal F_s}
  =\Exp\left[
       Rp_1[X]p_1[Y]\frac{x}{(1-x)(1-x\TT)}
          \right].
\end{equation}
Taking all rank bounds, and using compatibility with deletion
of letters and the independent symmetry in
Proposition~\ref{vert:llt}, gives the identity in the completed
symmetric-function ring.  No genericity assertion is made for
all characters of one fixed root order.

\subsection{The exact kernel and its signs}

On the football, $U=\Gm$ and
\[
 \zeta_{\Gm}(v)=\frac{1-v}{1-\TT v}.
\]
Since $g-1=-1$, the geometric Fock
identity \eqref{root:nil-series-G} gives
\begin{equation}\label{root:football-fock}
 Z_{\nil}^{\mathcal F_s}
  =\sum_\lambda R^{|\lambda|}x^{\norm\lambda^2}
     \prod_{b\in\lambda}
       \frac{1-x^{h_b}\TT^{l_b}}
            {1-x^{h_b}\TT^{l_b+1}}
     G_\lambda[X;x^{-1},x\TT]
     G_\lambda[Y;x^{-1},x\TT].
\end{equation}
Thus both sides of the required pairing
identity have been calculated from the
same physical coefficient. The baseline-relative comparison and
once-for-all unit restoration of
Proposition~\ref{root:physical-descent} are used on both sides:
the actual football baseline point object is retained once per
global object, with ordered product calibrations inherited by
Thom--Sebastiani. Passing from an ordinary reference curve to the
football does not identify their graded baseline orientation lines.

\begin{theorem}\label{root:cauchy}
Put $q=x^{-1}$, $t=x\TT$, and
\[
 D_\lambda(q,t)=
       \prod_{b\in\lambda}(1-q^{-a_b-1}t^{l_b}),
 \qquad F_\lambda[X;q,t]=D_\lambda(q,t)G_\lambda[X;q,t].
\]
For the normalized punctual series,
\begin{equation}\label{root:cauchy-identity}
 \sum_\lambda R^{|\lambda|}
       \frac{F_\lambda[X;q,t]F_\lambda[Y;q,t]}
       {\displaystyle\prod_{b\in\lambda}
                  (q^{a_b+1}-t^{l_b})(q^{a_b}-t^{l_b+1})}
 =\Exp\left[
       \frac{Rp_1[X]p_1[Y]}{(q-1)(1-t)}
       \right].
\end{equation}
\end{theorem}

\begin{proof}
Equate \eqref{root:football-exp} and
\eqref{root:football-fock}, and substitute
$F_\lambda=D_\lambda G_\lambda$.  The
coefficient of $F_\lambda[X]F_\lambda[Y]$
on the resulting left side is
\begin{equation}\label{root:cauchy-coefficient}
 c_\lambda=
 \frac{x^{\norm\lambda^2}}
      {\displaystyle\prod_{b\in\lambda}
            (1-x^{h_b}\TT^{l_b})
            (1-x^{h_b}\TT^{l_b+1})}.
\end{equation}
For each box,
\[
 \begin{split}
 q^{a+1}-t^l&=x^{-a-1}(1-x^{a+l+1}\TT^l),\\
 q^a-t^{l+1}&=x^{-a}(1-x^{a+l+1}\TT^{l+1}).
 \end{split}
\]
The identity $\sum_b(2a_b+1)=\norm\lambda^2$
therefore gives
\[
 c_\lambda^{-1}
     =\prod_b(q^{a_b+1}-t^{l_b})(q^{a_b}-t^{l_b+1}).
\]
Also
$x/((1-x)(1-x\TT))=1/((q-1)(1-t))$.
This proves \eqref{root:cauchy-identity}
with its powers and signs.

For clarity, the power-sum form of its
pairing is
\begin{equation}\label{root:football-pairing}
 \langle p_\rho,p_\tau\rangle_{\mathcal F}
  =\delta_{\rho\tau}z_\rho
          \prod_i(q^{\rho_i}-1)(1-t^{\rho_i}).
\end{equation}
Expanding the plethystic exponential
indeed gives the reciprocal of these
diagonal entries.  If
\[
 \widetilde w_\lambda
       =\prod_b(q^{a_b}-t^{l_b+1})
                   (t^{l_b}-q^{a_b+1}),
\]
then $c_\lambda^{-1}=(-1)^{|\lambda|}
\widetilde w_\lambda$.  On homogeneous
degree $n$, \eqref{root:football-pairing}
is $(-1)^n$ times the usual modified
star pairing.  Accordingly the
standard star Cauchy identity is
converted to this one by the ordinary
replacement $R\mapsto-R$ in homogeneous
degree.  This is ordinary scalar
negation of the rank variable, not
additive plethystic negation of an
alphabet.  These observations fix the
pairing convention used in the local
triangular recognition.
\end{proof}

\providecommand{\RPP}{\operatorname{RPP}}
\providecommand{\dinv}{\operatorname{dinv}}
\providecommand{\Inv}{\operatorname{inv}}
\providecommand{\ind}{\mathbf 1}
\providecommand{\outdeg}{\operatorname{out}}
\providecommand{\indeg}{\operatorname{in}}

\section{The punctual root vertex}\label{vert:section}

We compute the punctual contribution before identifying it with a
symmetric function. All Young diagrams in this section use zero-based
coordinates: a box is $b=(i,j)$, its content is $c_b=j-i$, and
$\lambda_i$ is the length of row $i$. Its arm and leg are denoted by
$a_b$ and $l_b$. A reverse plane partition is a nonnegative integer
array weakly increasing to the right and down. Write $\RPP(\lambda)$
for the set of such arrays.

\subsection{A finite character and its root-invariant index}

Let $s\geq1$ be the order of the root stabilizer. The three geometric
tangent characters and their two-torus restrictions are
\[
 (t_1,t_2,t_3)=(u^{-1},uv^{-1},v).
\]
Thus $t_1^{d_1}t_2^{d_2}t_3^{d_3}$ has weight
$(d_2-d_1,d_3-d_2)$, and root invariants are precisely the terms
whose second coordinate is divisible by $s$. For $m\in\RPP(\lambda)$,
put
\[
 \mathsf Z_\lambda=\sum_{(i,j)\in\lambda}t_1^{-i}t_2^{-j},\qquad
 \mathsf Z_m=\sum_{(i,j)\in\lambda}\sum_{\alpha=1}^{m_{ij}}
                    t_1^{-i}t_2^{-j}t_3^\alpha,
 \qquad \kappa=t_1t_2t_3.
\]
The bar inverts characters. The Koszul resolution gives
$\chi(A,B)=\overline A B(1-t_1)(1-t_2)(1-t_3)$ on finite-support
differences. For the stable-pair complex $I=\OO-F$, removal of the
trace and Serre duality give
\[
 V(F)=F-\kappa\overline F
             -(1-t_1)(1-t_2)(1-t_3)F\overline F.
\]
Subtract the character of
$F_0=\mathsf Z_\lambda/(1-t_3^{-1})$ from that of
$F=F_0+\mathsf Z_m$. Since
$(1-t_3)F_0=-t_3\mathsf Z_\lambda$, this subtraction is finite and
equals
\begin{align}\label{vert:finite-character}
 v_m={}&\mathsf Z_m-\kappa\overline{\mathsf Z_m}\\
 &-(1-t_1)(1-t_2)
 \bigl(-t_3\mathsf Z_\lambda\overline{\mathsf Z_m}
       +\overline{\mathsf Z_\lambda}\mathsf Z_m
       +(1-t_3)\mathsf Z_m\overline{\mathsf Z_m}\bigr).
 \nonumber
\end{align}
In particular, the invariant operation below is applied to a finite
Laurent character; it does not require a choice of expansion of $F_0$.

If $n_{D,e}$ is the coefficient of $u^Dv^e$ in
\eqref{vert:finite-character}, define the relative indices
\begin{equation}\label{vert:indices}
 \begin{gathered}
 I_{\rm lex}(m)=\frac12\sum_{D,e\,:,s\mid e}
             n_{D,e}\sgn_{\rm lex}(D,e),\qquad
 I_H(m)=\frac12\sum_{D,e\,:,s\mid e}n_{D,e}\sgn(D),
 \\
 J(m)=2I_H(m)-I_{\rm lex}(m).
 \end{gathered}
\end{equation}
The lexicographic sign is the sign of the first nonzero coordinate,
and is zero at the origin. These indices are measured from $m=0$.
The root character of the generator at $b=(i,j)$ is the residue of
$m_b+j$. Accordingly set
\begin{equation}\label{vert:quotient-residue}
 \begin{gathered}
 \ell_b=m_b+j_b=sr_b+\gamma_b,\quad 0\leq\gamma_b<s,
 \\
 d_s(m)=\sum_b\left(r_b-\left\lfloor\frac{j_b}{s}\right\rfloor\right),
 \quad
 d_0(\lambda,s)=\sum_b\left(j_b-\left\lfloor\frac{j_b}{s}\right\rfloor\right).
 \end{gathered}
\end{equation}

The Maya set and its signs are
\begin{equation}\label{vert:maya}
 \mathcal B_\lambda=\{\lambda_i-i-1:i\geq0\},\qquad
 \sigma(c)=2\ind_{c\in\mathcal B_\lambda}-1,\qquad
 \sigma_b=\sigma(c_b-1).
\end{equation}
Zero rows are included in this definition. Let $S_\lambda$ consist
of ordered pairs $(a,b)$ in which $b$ is strictly southeast of $a$
and $c_b=c_a$. Let $A_\lambda$ consist of pairs in which $b$ is
strictly below and weakly to the right of $a$, and $c_b=c_a-1$.
Define
\begin{equation}\label{vert:dinv}
 \dinv_\lambda(\gamma)=
 \sum_{(a,b)\in S_\lambda}\ind_{\gamma_b>\gamma_a}
 +\sum_{(a,b)\in A_\lambda}\ind_{\gamma_b<\gamma_a}.
\end{equation}

\begin{proposition}[Closed index]\label{vert:closed-index}
For every partition, every root order, and every legal height array,
\begin{equation}\label{vert:closed-index-equation}
 J(m)=-d_0(\lambda,s)+\sum_{b\in\lambda}\sigma_b(r_b-j_b)
                         +2\dinv_\lambda(\gamma).
\end{equation}
\end{proposition}

\begin{proof}
Write $\epsilon(e)=\ind_{s\mid e}$. The finite-difference kernel
obtained by applying the first expression in \eqref{vert:indices}
to \eqref{vert:finite-character} is
\begin{align*}
 A_s(D,e)={}&\epsilon(e)
       \bigl(\sgn_{\rm lex}(D,e)-\sgn_{\rm lex}(D-1,e)\bigr)\\
 &+\epsilon(e-1)
       \bigl(-\sgn_{\rm lex}(D+1,e-1)+\sgn_{\rm lex}(D,e-1)\bigr).
\end{align*}
It is zero outside $D=-1,0,1$. At these three values it is,
respectively,
\begin{equation}\label{vert:kernel}
 \begin{split}
 A_s(-1,e)&=-\epsilon(e-1)(1+\sgn(e-1)),\\
 A_s(0,e)&=\epsilon(e)(1+\sgn(e))
                      +\epsilon(e-1)(\sgn(e-1)-1),\\
 A_s(1,e)&=\epsilon(e)(1-\sgn(e)).
 \end{split}
\end{equation}
The $H$-kernel $A_s^H$ is obtained by replacing every
$\sgn_{\rm lex}(D,e)$ by $\sgn(D)$; its three values are
$-\epsilon(e-1)$, $\epsilon(e)-\epsilon(e-1)$, and $\epsilon(e)$.

Here is the finite-character calculation leading to this kernel.
Raise the height at $a=(i,j)$ by one, and let $\alpha=m_a+1$.
Set $z=t_1^{-i}t_2^{-j}t_3^\alpha$. Replacing
$\mathsf Z_m$ by $\mathsf Z_m+z$ in
\eqref{vert:finite-character} gives
\begin{align*}
 \Delta v={}&z-\kappa\overline z\\
 &-(1-t_1)(1-t_2)
 \bigl[-t_3\mathsf Z_\lambda\overline z+
       \overline{\mathsf Z_\lambda}z
       +(1-t_3)(z\overline{\mathsf Z_m}
                    +\mathsf Z_m\overline z+1)\bigr].
\end{align*}
For another box $(l,k)$ put $D=k-l-(j-i)$ and
$e=\alpha+j-k$. Its baseline contributes $-A_s(D,e)$;
its occupied levels contribute the telescoping sum
\[
 \sum_{\beta=1}^{m_{lk}}
       \bigl(-A_s(D,e-\beta)+A_s(D,e-\beta+1)\bigr)
       =A_s(D,e)-A_s(D,e-m_{lk}).
\]
The source contributes
$\epsilon(\alpha+j)\sgn_{\rm lex}(-c_a,\alpha+j)$.
The constant $-P=-(1-t_1)(1-t_2)(1-t_3)$ contributes $1$
if $s=1$, and $-1$ otherwise. The corresponding $H$-constants
are $0$ and $-1$. The moving self term always has $(D,e)=(0,1)$;
its kernel is exactly the relevant constant, so the two cancel
before summing the other boxes. This also treats $s=1$.

Construct $m$ from zero in reverse row-major order. During the
construction of the height at $(i,j)$, every southeast box has
its final height and every northwest box still has height zero.
Every box on one of the three contributing diagonals is comparable
to $(i,j)$. Substitution in $2A_s^H-A_s$ gives the following
contributions to $\Delta J$, in addition to the source
$f(c_a)\epsilon(\alpha+j)$, where
$f(c)=1$ for $c<0$ and $f(c)=-1$ for $c\geq0$:
\[
\begin{array}{c|cc}
 D&\text{northwest box }(l,k)&\text{southeast box }(l,k)\\ \hline
 0&2\epsilon(\alpha+j-k-1)&-2\epsilon(\alpha+j-k-m_{lk})\\
 1&-2\epsilon(\alpha+j-k)&0\\
 -1&0&2\epsilon(\alpha+j-k-m_{lk}-1).
\end{array}
\]
The endpoint signs in this table follow directly from legality.
For $D=0$, the northwest and southeast kernel arguments are
at least $2$ and at most $-1$, respectively. For $D=1$ they are
at least $1$ and at most $-1$, and for $D=-1$ at least $2$
and at most $0$. Thus the possible zero argument occurs precisely
where the accompanying sign factor vanishes.

Using
$\sum_{\alpha=1}^{M}\epsilon(\alpha+a)
=\lfloor(M+a)/s\rfloor-\lfloor a/s\rfloor$ and combining the
two appearances of each pair yields
\begin{align}\label{vert:floor-index}
 J(m)={}&\sum_b f(c_b)
      \left(\left\lfloor\frac{\ell_b}{s}\right\rfloor
                       -\left\lfloor\frac{j_b}{s}\right\rfloor\right)\\
 &+2\sum_{(a,b)\in S_\lambda}
      \left(\left\lfloor\frac{\ell_b-\ell_a-1}{s}\right\rfloor
                       -\left\lfloor\frac{j_b-j_a-1}{s}\right\rfloor\right)
 \nonumber\\
 &-2\sum_{(a,b)\in A_\lambda}
      \left(\left\lfloor\frac{\ell_b-\ell_a}{s}\right\rfloor
                       -\left\lfloor\frac{j_b-j_a}{s}\right\rfloor\right).
 \nonumber
\end{align}
We identify both its linear part and its constant. Give the
attacking graph the directed edges $b\to a$ for $(a,b)\in S_\lambda$
and $a\to b$ for $(a,b)\in A_\lambda$. For a box $b=(i,j)$,
\begin{equation}\label{vert:graph-maya}
 \sigma_b=f(c_b)+2\bigl(\outdeg(b)-\indeg(b)\bigr).
\end{equation}
Indeed, northwest same-diagonal boxes number $\min(i,j)$,
and northwest boxes of content $c_b+1$ number $\min(i,j+1)$.
Their difference is $-\ind_{i>j}$. The difference between the
numbers of southeast boxes of content $c_b-1$ and $c_b$ is
\[
 \#\{h\geq1:\lambda_{i+h}=j+h\}
       =\ind_{c_b-1\in\mathcal B_\lambda}.
\]
There is at most one such $h$, since row lengths decrease while
$j+h$ increases; a Maya equality with row index at most $i$
is impossible because $(i,j)$ lies in the diagram. These two
differences prove \eqref{vert:graph-maya}. Hence the coefficient
of $r_b$ in \eqref{vert:floor-index} is exactly $\sigma_b$.

For the constant use the legal array $m_b^0=(s-1)j_b$, for
which $r_b=j_b$ and all $\gamma_b$ vanish. Put
$A_s(k)=k-\lfloor k/s\rfloor$. Substitution in
\eqref{vert:floor-index} gives
\begin{equation}\label{vert:baseline-sum}
 \frac{J(m^0)+d_0}{2}
 =\sum_{c_b<0}A_s(j_b)
  +\sum_{(a,b)\in S_\lambda}A_s(j_b-j_a-1)
  -\sum_{(a,b)\in A_\lambda}A_s(j_b-j_a).
\end{equation}
In the last sum, move the northwest box one step left whenever
its column is positive. This is a bijection onto $S_\lambda$,
and preserves the displayed argument of $A_s$. Its inverse is
legal because the southeast box forces the requisite box in
the longer northwest row. The remaining pairs have northwest
column zero and correspond bijectively to boxes of negative
content, with argument $j_b$. Thus \eqref{vert:baseline-sum}
vanishes. Finally,
\[
 \left\lfloor\frac{\ell_b-\ell_a-1}{s}\right\rfloor
   =r_b-r_a-\ind_{\gamma_b\leq\gamma_a},\qquad
 \left\lfloor\frac{\ell_b-\ell_a}{s}\right\rfloor
   =r_b-r_a-\ind_{\gamma_b<\gamma_a}.
\]
Subtracting the baseline in \eqref{vert:floor-index} proves
\eqref{vert:closed-index-equation}.
\end{proof}

\subsection{Stable alphabets and the normalized series}

The inequalities on $m$ have a useful equivalent form. The integers
$\ell_b=m_b+j_b$ increase strictly in rows and weakly in columns.
Consequently $r$ is a reverse plane partition; within an equal-$r$
level, $\gamma$ increases strictly in rows and weakly in columns.
Conversely these conditions imply the inequalities on $\ell$ and
hence on $m=\ell-j$. Nonnegativity follows from the first column
and the successive strict row increments. Thus this description
depends only on the order of the alphabet, not on its cardinality.

Let $q,t$ be algebraically independent. For an ordered alphabet
$X_s=x_0+\cdots+x_{s-1}$ set $X_s^\gamma=\prod_bx_{\gamma_b}$.

\begin{definition}[Punctual vertex]\label{vert:definition}
The normalized root vertex is the stable homogeneous series
whose value on $X_s$ is
\begin{equation}\label{vert:G-series}
 G_\lambda[X_s;q,t]=
 \sum_{\substack{r\in\RPP(\lambda),\ 0\leq\gamma_b<s\\
       \gamma\text{ row-strict and column-weak on equal-}r\text{ levels}}}
 X_s^\gamma(qt)^{\dinv_\lambda(\gamma)}
 \prod_{\sigma_b=-1}q^{j_b-r_b}
 \prod_{\sigma_b=1}t^{r_b-j_b}.
\end{equation}
We use the scalars and normalized functions
\begin{equation}\label{vert:D-and-F}
 D_\lambda(q,t)=\prod_{b\in\lambda}(1-q^{-a_b-1}t^{l_b}),
 \qquad F_\lambda[X;q,t]=D_\lambda(q,t)G_\lambda[X;q,t].
\end{equation}
For the empty diagram every expression is $1$.
\end{definition}

Here $v,\Theta$ denote independent bookkeeping variables for the
Euler increment and the index, respectively.
Set
$q=\Theta/v$ and $t=v\Theta$. By
Proposition~\ref{vert:closed-index}, a summand satisfies
\begin{equation}\label{vert:physical-weight}
 v^{d_s-d_0}\Theta^{J+d_0}
 =(qt)^{\dinv_\lambda(\gamma)}
 \prod_{\sigma_b=-1}q^{j_b-r_b}
 \prod_{\sigma_b=1}t^{r_b-j_b}.
\end{equation}
In the geometric variables $v=x\Theta$, $\TT=\Theta^2$, the
punctual exponent is $\mathcal L=(d_s+J)/2$. Therefore
\begin{equation}\label{vert:physical-G}
 V_{\lambda,s}(x,\TT;X_s)
   =x^{d_0(\lambda,s)}G_\lambda[X_s;x^{-1},x\TT],\qquad
 D_\lambda(x^{-1},x\TT)=\prod_b(1-x^{a_b+l_b+1}\TT^{l_b}).
\end{equation}

\begin{lemma}[Rationality and stability]\label{vert:rationality}
For each finite alphabet, the coefficients of $G_\lambda$ belong
to $\Q(q,t)$. Specialization of an alphabet variable to zero
deletes that letter. The rational expressions are compatible
with the height completion in \eqref{vert:physical-weight}.
\end{lemma}

\begin{proof}
Fix a color assignment and divide its legal $r$-height arrays into
their finitely many total weak-order types. On one type the
distinct levels are $h_1<\cdots<h_m$, where
$h_1=u_1\geq0$ and $h_i-h_{i-1}=1+u_i$ with $u_i\geq0$.
Equalities or strictness forced by a neighboring color either
exclude the type or are automatic on it. Increasing $u_i$
translates a nonempty union $U_i$ of its last height blocks.
The weight ratio is
\[
 q^{-a_i}t^{b_i},\qquad
 a_i=\#\{b\in U_i:\sigma_b=-1\},\quad
 b_i=\#\{b\in U_i:\sigma_b=1\}.
\]
Since $a_i+b_i>0$, this is not $1$. The sum on the type is a
monomial divided by $\prod_i(1-q^{-a_i}t^{b_i})$. There are
finitely many types and color assignments. Every increase of
$u_i$ raises the Euler degree $d_s$ by $|U_i|$.
Under $q=\Theta/v$, $t=v\Theta$, each denominator has the form
$1-v^{a_i+b_i}\Theta^{b_i-a_i}$, with $a_i+b_i>0$.
Thus the same sums converge in $\Q(\Theta)((v))$, and the
injective rational-field substitution identifies their rational
expressions with these expansions. Deletion of a letter retains
the order of the others and all defining comparisons, proving stability.
\end{proof}

\subsection{The LLT expansion and the one-letter value}

For $r\in\RPP(\lambda)$ put
$\lambda_{\leq h}=\{b:r_b\leq h\}$ and
$\rho_h=\lambda_{\leq h}/\lambda_{<h}$. These are skew diagrams.
Transpose each nonempty level diagram, retain its coordinates,
and list these diagrams in decreasing order of $h$; call the resulting
tuple $\nu(r)$. Let $\mathcal G_\nu[X;T]$ denote the inversion
LLT polynomial of this tuple. Specifically, for components
$i<j$ an equal-content pair is inverted if the entry in component
$i$ is larger; for $i>j$ a pair with the first content one larger
is inverted under the same comparison. The content of a
transposed box is measured so that it equals the original $j-i$.
This is the row-minus-column content convention of
\cite[Section 3]{HHLVertex} on the transposed diagrams.

\begin{proposition}\label{vert:llt}
With
\[
 W_\lambda(r;q,t)=\prod_{\sigma_b=-1}q^{j_b-r_b}
                         \prod_{\sigma_b=1}t^{r_b-j_b},\qquad
 \kappa(r)=\#\{(a,b)\in S_\lambda:r_a=r_b\},
\]
one has
\begin{equation}\label{vert:llt-expansion}
 G_\lambda[X;q,t]=\sum_{r\in\RPP(\lambda)}
             W_\lambda(r;q,t)(qt)^{\kappa(r)}
                          \mathcal G_{\nu(r)}[X;qt].
\end{equation}
In particular $G_\lambda\in\Q(q,t)\otimes\Lambda_{|\lambda|}$.
Furthermore,
\begin{equation}\label{vert:one-letter}
 G_\lambda[1;q,t]=D_\lambda(q,t)^{-1},\qquad
 F_\lambda[1;q,t]=1.
\end{equation}
\end{proposition}

\begin{proof}
Transposition changes the levelwise row-strict, column-weak
condition into the ordinary semistandard condition. On different
levels the southeast member of a same-content pair lies in the
earlier component, and gives exactly the first term in
\eqref{vert:dinv}. For an adjacent-content pair the northwest
member lies in the later component and has content one larger;
its inversion is the second term. All possible attacks on these
diagonals are comparable, so this list is exhaustive. On the
same level a same-content southeast box has a strictly larger
entry: an order-convex path inside that level contains a
horizontal step. Every such pair contributes one. A same-level
pair in $A_\lambda$ contributes zero. Hence
$\dinv=\Inv_{\rm LLT}+\kappa(r)$ and
\eqref{vert:llt-expansion} follows.

The symmetry theorem for inversion LLT polynomials
\cite[Theorem 3.3]{HHLVertex} gives symmetry term by term in
the height completion. Lemma~\ref{vert:rationality} then
places the stable symmetric function in the stated field.

For one letter, the equal-level strict row condition says
$r_b=j_b+u_b$ for a unique $u\in\RPP(\lambda)$, and
$\dinv=0$. Thus the one-letter sum is the ordinary
diagonal-weighted reverse-plane-partition series. Under the
rim-hook insertion bijection
\cite[Theorem 6.6 and proof of Theorem 0.2]{Sulzgruber},
each box supplies an independent nonnegative multiplicity;
its hook traverses $a_b+1$ negative
Maya signs and $l_b$ positive signs. The diagonal-hook
calculation \eqref{fock:hook-index}, applied to the weights
$q^{-1}$ and $t$, gives the factor
$(1-q^{-a_b-1}t^{l_b})^{-1}$ for this multiplicity. Multiplying
the independent geometric series proves \eqref{vert:one-letter}.
\end{proof}

\section{Supersymmetrization at fixed paired heights}\label{vert:paired-section}

We next prove the complete dominance condition for
$G_\lambda[(t-1)X;q,t]$. It is useful to make the finite
polynomial at each paired height explicit. Put $T=qt$ and
write $E_\lambda$ for the directed graph used in
\eqref{vert:graph-maya}.

\subsection{Signed letters and the finite polynomial}

For $X=x_1+\cdots+x_s$, use the signed residue order
\[
 \bar1<\bar2<\cdots<\bar s<s<\cdots<2<1.
\]
A positive letter $\eta$ contributes $t x_\eta$ and a negative letter
$\bar\eta$ contributes $-x_\eta$. At a fixed height, positive
equalities are permitted in columns and negative equalities
in rows. On an attacking edge, a larger letter is an inversion,
and an equal negative pair is also an inversion. These are
the signed standardization rules for the plethystic difference
$tX-X$.

For each fixed $r$, the color sum in
\eqref{vert:llt-expansion} is symmetric. Apply
\cite[Proposition 4.2 and Section 10, (81)--(82)]{HHLVertex}
to its fundamental quasisymmetric expansion. Standardizing
equal positive letters in content reading order and equal negative
letters in the opposite order gives, after transposition, the
column and row equality rules above. Superization sends
$f[X]$ to $\omega_B f[A+B]$; the ordinary variable assignments
$a_i=t x_i$, $b_i=-x_i$ then send
\[
 p_m\longmapsto t^m p_m[X]+(-1)^{m-1}(-1)^m p_m[X]
                 =(t^m-1)p_m[X].
\]
The cited rule permits the chosen total order of signed letters.
Standardization fixes every box position, so each factor
$W_\lambda(r;q,t)$ is retained.

If $\varepsilon_b$ is $1$ for a positive letter and $0$ for a
negative letter, introduce the paired height
$p_b=r_b+\varepsilon_b$. The full ordered integer position of
the letter is
\begin{equation}\label{vert:signed-position}
 v_b=\begin{cases}
  2sp_b-\eta_b,&\varepsilon_b=1,\\
  2sp_b+\eta_b-1,&\varepsilon_b=0,
 \end{cases}
\end{equation}
where $\eta_b\in\{1,\ldots,s\}$ is its absolute color.
Different $p$-blocks are strictly ordered. Thus
$p\in\RPP(\lambda)$, a box with $p=0$ is negative, and all
remaining restrictions concern adjacent boxes of the same
paired height.

For fixed $p$ and absolute colors, form the forced-positive
set $P$, forced-negative set $N$, and the set $U$ of unforced
boxes by the following rules:
\begin{equation}\label{vert:unary-rules}
\begin{array}{c|c|c}
 \text{adjacent boxes of equal }p&\text{color comparison}&\text{forced sign}\\ \hline
 L,R\text{ in one row}&\eta_L\leq \eta_R&R\text{ negative}\\
 L,R\text{ in one row}&\eta_L>\eta_R&L\text{ positive}\\
 U,D\text{ in one column}&\eta_U<\eta_D&D\text{ negative}\\
 U,D\text{ in one column}&\eta_U\geq \eta_D&U\text{ positive}.
\end{array}
\end{equation}
All zero-height boxes are added to $N$. A conflicting pair of
forced signs means that the contribution is zero.

Write $\outdeg_{>\eta_b}(b)$ for the number of outgoing neighbors
whose absolute color exceeds $\eta_b$, and similarly for other
inequalities and incoming neighbors. Define
\begin{align}\label{vert:fixed-p-data}
 D_0(\eta)&=\#\{u\to v\text{ in }E_\lambda:\eta_u\geq \eta_v\},\nonumber\\
 B_b(\eta)&=\ind_{\sigma_b=-1}
          +\outdeg_{>\eta_b}(b)-\indeg_{\geq \eta_b}(b)\\
       &=\ind_{c_b\geq0}
          -\outdeg_{\leq \eta_b}(b)+\indeg_{<\eta_b}(b),\nonumber\\
 M_\lambda(p;q,t)&=\prod_{\sigma_b=-1}q^{j_b-p_b}
                                  \prod_{\sigma_b=1}t^{p_b-j_b}.
 \nonumber
\end{align}
The equality of the two formulas for $B_b$ is
\eqref{vert:graph-maya}.

\begin{definition}\label{vert:K-definition}
For a nonnegative reverse plane partition $p$, put
\begin{equation}\label{vert:K-sign-sum}
 K_{\lambda,p}[X;T]=
 \sum_{\eta:\lambda\to\{1,\ldots,s\}}
 X^\eta T^{D_0(\eta)}
 \prod_{b\in P}T^{B_b(\eta)}
 \prod_{b\in N}(-1)
 \prod_{b\in U}\bigl(T^{B_b(\eta)}-1\bigr),
\end{equation}
where $X^\eta=\prod_b x_{\eta_b}$, with the convention
just stated for conflicting forced signs.
This is a finite homogeneous polynomial in the $x_i$ with
coefficients in $\Z[T,T^{-1}]$.
\end{definition}

\begin{lemma}\label{vert:paired-identity}
The exact plethystic identity is
\begin{equation}\label{vert:paired-identity-equation}
 G_\lambda[(t-1)X;q,t]
       =\sum_{p\in\RPP(\lambda)}M_\lambda(p;q,t)
                                  K_{\lambda,p}[X;qt].
\end{equation}
Equivalently, put all positive letters before all negative
letters, in the order
\begin{equation}\label{vert:boundary-alphabet}
 s<\cdots<1<\bar1<\cdots<\bar s.
\end{equation}
Then $K_{\lambda,p}$ is the signed-tableau sum on the equal-$p$
skew components with weight
\begin{equation}\label{vert:boundary-weight}
 X^\eta(-1)^{\#\{b:\varepsilon_b=0\}}
 T^{D'(\eta,\varepsilon)+\#\{b:c_b\geq0,\ \varepsilon_b=1\}},
\end{equation}
where $D'$ is the inversion count on $E_\lambda$ in
\eqref{vert:boundary-alphabet}, including equal negative pairs.
The zero-height component is entirely negative.
\end{lemma}

\begin{proof}
Inspection of the intervals with endpoints
$2sp-\eta$ and $2sp+\eta-1$ proves \eqref{vert:unary-rules}.
For example, if $\eta_L\leq \eta_R$, a positive letter at $R$
lies at or below either allowed letter at $L$, with the
positive equality forbidden in a row; hence $R$ is negative.
If $\eta_L>\eta_R$, the analogous obstruction forces $L$ positive.
The column argument reverses the equality rule. These are
all restrictions, since the tableau conditions are adjacent
conditions. Consequently every unforced sign may be chosen
independently.

For an edge $u\to v$, its old inversion indicator is
$\varepsilon_u$ if $\eta_u<\eta_v$, and $1-\varepsilon_v$ if
$\eta_u\geq \eta_v$. Thus
\[
 D=D_0+\sum_b
       \bigl(\outdeg_{>\eta_b}(b)-\indeg_{\geq \eta_b}(b)\bigr)
                                                        \varepsilon_b.
\]
Replacing $r_b$ by $p_b-\varepsilon_b$ in the height weight
and including the letter factor $t^{\varepsilon_b}$ gives
\[
 M_\lambda(p;q,t)(-1)^{\#\mathrm{negative}}
             T^{D+\sum_{\sigma_b=-1}\varepsilon_b}.
\]
The exponent of each positive sign is exactly $B_b(\eta)$.
Summing a forced positive, forced negative, or free sign gives,
respectively, $T^{B_b}$, $-1$, or $T^{B_b}-1$. This proves
\eqref{vert:paired-identity-equation}.

For an edge $u\to v$, its inversion indicator in the old
residue order minus its indicator in \eqref{vert:boundary-alphabet}
is $\varepsilon_u-\varepsilon_v$. Therefore
\[
 D+\sum_{\sigma_b=-1}\varepsilon_b
   =D'+\sum_b\bigl(\ind_{\sigma_b=-1}
                    +\outdeg(b)-\indeg(b)\bigr)\varepsilon_b
   =D'+\sum_{c_b\geq0}\varepsilon_b.
\]
The equal-$p$ order in \eqref{vert:signed-position} is already
\eqref{vert:boundary-alphabet}, proving the last assertion.
The completion can be made explicit by setting $z=q^{-1}$ and
$T=qt$.  The factor $M_\lambda(p;q,t)$ has $z$-degree
$|p|-\sum_{b\in\lambda}j_b$, while $K_{\lambda,p}$ depends only
on $T$ and the alphabet.  Each $z$-coefficient therefore involves
finitely many nonnegative arrays $p$.  The rearrangement is valid coefficientwise in the alphabet
variables over $\Q(T)((z))$, and Lemma~\ref{vert:rationality} identifies it
with the corresponding rational expression.
\end{proof}

\section{The signed lattice and its intertwiners}\label{vert:lattice-section}

In this section $\tau=T^{-1}$ is the vertex parameter; it is
distinct from the Macdonald parameter $t$. There are finitely
many ordered path colors. A state is a subset of these colors,
identified with its zero-one vector. Sums and differences of
states in an exponent are vector sums and differences. Define
\[
 \phi(U,V)=\sum_{i<j}U_iV_j,\qquad
 (z;\tau)_d=\prod_{r=0}^{d-1}(1-z\tau^r).
\]
All vector spaces below have the subset states as a basis and
are defined over a rational function field in $\tau$ and the
row parameters. We use $P_a$ for a positive row of parameter
$a$ and $N_b$ for a negative row of parameter $b$.

\subsection{The five matrices}

At an ordinary vertex let $A,C$ be the vertical input and
output, and $I,K$ the horizontal input and output. The two
local weights are
\begin{align}\label{vert:L-weights}
 L_a(A,I;C,K)
   &=\ind_{A+I=C+K}\ind_{A\cap I=\varnothing}
                       a^{|K|}\tau^{\phi(K,A+I)},\\
 L'_b(A,I;C,K)
   &=\ind_{A+I=C+K}\ind_{I\subset C}
                       b^{|K|}\tau^{\phi(K,C-I)}.
 \nonumber
\end{align}
At a crossing write the incoming states from bottom to top as
$(I,J)$, and the outgoing states from bottom to top as $(L,K)$.
The following notation includes the parameters of the incoming
lower and upper rows:
\begin{align}\label{vert:R-weights}
 R_{x,y}(I,J;L,K)
  ={}&\ind_{I+J=K+L}\ind_{K\subset J}
       (-1)^{|J|-|K|}(x/y)^{|J|}
       (y/x;\tau)_{|J|-|K|}\tau^{\phi(J,K-J)},\\
 R'_{b,a}(I,J;L,K)
  ={}&\ind_{I+J=K+L}\ind_{I\cap J=\varnothing}
       \frac{(a/b)^{|L|}\tau^{\phi(L,I+J)}}
            {(-a/b;\tau)_{|I|+|J|}},\nonumber\\
 R''_{b,c}(I,J;L,K)
  ={}&\ind_{I+J=K+L}\ind_{J\subset K}
       (c/b)^{|L|}(c/b;\tau)_{|K|-|J|}
                             \tau^{\phi(L,K-J)}.\nonumber
\end{align}
Their types are, respectively,
\[
 P_xP_y\longrightarrow P_yP_x,\qquad
 N_bP_a\longrightarrow P_aN_b,\qquad
 N_bN_c\longrightarrow N_cN_b.
\]
An inadmissible state has weight zero. These formulas are the
five signed LLT matrices of \cite[Section 3]{GKVertex}, with
the lower-to-upper convention displayed explicitly.

For a word $w=\epsilon_1(z_1)\cdots\epsilon_m(z_m)$ in row
types, write $M_w(A,C)$ for its one-column operator: sum over
all intermediate vertical subsets and multiply the $L$ or
$L'$ weights from bottom to top. This definition makes every
statement about moving a crossing past a column an equality
of finite matrices.

\begin{lemma}[Local intertwining and the auxiliary braid]
\label{vert:YB}
Let $\mathscr R_{\epsilon\eta}$ be the appropriate matrix
in \eqref{vert:R-weights}. For the types $++,-+,--$,
\begin{equation}\label{vert:RLL}
 \mathscr R_{\epsilon\eta}M_{\epsilon\eta}(A,C)
   =M_{\eta\epsilon}(A,C)\mathscr R_{\epsilon\eta}
\end{equation}
for every $A,C$. Crossings on disjoint factors commute.
The two three-crossing paths in each of the following displays
are equal, with all row parameters retained:
\begin{equation}\label{vert:RRR-types}
\begin{gathered}
 N_bP_aP_c\longrightarrow P_aN_bP_c
       \longrightarrow P_aP_cN_b\longrightarrow P_cP_aN_b,\\
 N_bP_aP_c\longrightarrow N_bP_cP_a
       \longrightarrow P_cN_bP_a\longrightarrow P_cP_aN_b;\\[1mm]
 N_cN_bP_a\longrightarrow N_bN_cP_a
       \longrightarrow N_bP_aN_c\longrightarrow P_aN_bN_c,\\
 N_cN_bP_a\longrightarrow N_cP_aN_b
       \longrightarrow P_aN_cN_b\longrightarrow P_aN_bN_c.
\end{gathered}
\end{equation}
The same assertion holds for the three-positive paths
\begin{equation}\label{vert:RRR-positive}
\begin{gathered}
 P_aP_bP_c\longrightarrow P_bP_aP_c
       \longrightarrow P_bP_cP_a\longrightarrow P_cP_bP_a,\\
 P_aP_bP_c\longrightarrow P_aP_cP_b
       \longrightarrow P_cP_aP_b\longrightarrow P_cP_bP_a.
\end{gathered}
\end{equation}
Furthermore, as typed maps on $P_xP_y$,
\begin{equation}\label{vert:R-unitarity}
 R_{y,x}\,R_{x,y}=\id_{P_xP_y}.
\end{equation}

The same-sign matrices are generically invertible and take
the two-row vacuum to itself. The mixed matrix has, in each
binary total-color sector $B$, one-dimensional image.
\end{lemma}

\begin{proof}
The finite identities \eqref{vert:RLL} are the three
Yang--Baxter identities for the five displayed matrices
\cite[Propositions 3.2--3.4]{GKVertex}. To specify also the
auxiliary braid required here, we record its common
degeneration. The colored fermionic weights
$W_z(A,B;C,D\mid r,s)$ satisfy the full finite identity
\cite[Proposition 5.1.4]{ABWVertex}
\begin{align}\label{vert:W-YB}
 &\sum_{I_2,J_2,K_2}
 W_{\chi/\gamma}(I_1,J_1;I_2,J_2\mid r,s)
 W_{\chi/z}(K_1,J_2;K_2,J_3\mid r,h)
 W_{\gamma/z}(K_2,I_2;K_3,I_3\mid s,h)\nonumber\\
 &\quad=\sum_{I_2,J_2,K_2}
 W_{\gamma/z}(K_1,I_1;K_2,I_2\mid s,h)
 W_{\chi/z}(K_2,J_1;K_3,J_2\mid r,h)
 W_{\chi/\gamma}(I_2,J_2;I_3,J_3\mid r,s).
\end{align}
All six exterior states are arbitrary binary vectors and every
sum is finite. The precise degeneration to
\eqref{vert:R-weights} is as follows. Put $\alpha=-S^2$.
To $P_x$ assign evaluation parameter $x$ and spin
$(x/\alpha)^{1/2}$; to $N_y$ assign evaluation parameter
$\alpha$ and spin $(-y/\alpha)^{-1/2}$. As $S\to0$, the
positive-positive, negative-positive, and negative-negative
crossings tend to $R,R',R''$, respectively
\cite[Lemma 3.1]{GKVertex}. These three limits have no
state-dependent gauge. The gauges used for a vertical
$L$-line are unnecessary in this auxiliary identity.
Substitute these assignments simultaneously in
\eqref{vert:W-YB}. Taking its finite sums term by term gives
the first and second pair of paths in
\eqref{vert:RRR-types}. In particular, each mixed crossing
has the displayed type $NP\to PN$.

For \eqref{vert:RRR-positive}, assign to every positive strand $P_x$
the evaluation parameter $x$ and spin $(x/\alpha)^{1/2}$, with the
same $\alpha$ on all three strands. Apply
\cite[Proposition 5.1.4, equation (5.1.7)]{ABWVertex} and take
$\alpha\to0$. The third limit in \cite[Lemma 3.1]{GKVertex}
is precisely the positive-positive matrix in
\eqref{vert:R-weights}, in the displayed lower-to-upper convention.
There is no state-dependent scalar in this limit. All internal
states are binary and the sums are finite, so the limit gives
\eqref{vert:RRR-positive} term by term, initially over the rational
function field in the independent row parameters.

For completeness, \eqref{vert:R-unitarity} also follows directly
from \eqref{vert:R-weights}. Put $r=x/y$. If $J$ and $N$ are the
upper input and final upper output, a nonzero composite requires
$N\subset J$. Write $W=J-N$, $d=|W|$, and write its intermediate
upper state as $K=N\sqcup U$, $U\subset W$. Summing over $U$ of
each cardinality $e$ gives the composite coefficient
\[
 (-1)^d\tau^{-\phi(N,W)-\binom d2}
 \sum_{e=0}^d \genfrac{[}{]}{0pt}{}{d}{e}_{\tau}
    r^{d-e}(r^{-1};\tau)_{d-e}(r;\tau)_e.
\]
Here $\genfrac{[}{]}{0pt}{}{d}{e}_{\tau}=\sum_{|U|=e}
\tau^{\phi(W-U,U)}$. The elementary finite $\tau$-binomial
convolution identifies the sum with $(1;\tau)_d$.
It vanishes for $d>0$ and equals $1$ for $d=0$.
Conservation then fixes the lower output, proving the identity.
The calculation allows a color to occur in both incoming rows.

For the remaining assertions one can read the matrices
directly. On a conserved block, $R$ has $K\subset J$ and
$R''$ has $J\subset K$. Ordering the upper states by inclusion
makes these matrices triangular; their diagonal entries are
nonzero powers of a spectral ratio. Their vacuum entries are
$1$. In the mixed case $B=I\sqcup J$ is binary and the
coefficient depends on the output split but not on the input
split. Its image is therefore one dimensional in each such
sector, as asserted. These observations also fix the
normalizations in \eqref{vert:RLL}.
\end{proof}

\subsection{The exact finite path model}

For fixed $p$, let
$\alpha_h=\{b:p_b<h\}$ and $\beta_h=\{b:p_b\leq h\}$.
Use one path color for each nonempty plateau, in decreasing
order of $h$. The lowest plateau, when it has height zero,
is consequently the last path color. In original column $j$,
the path for plateau $h$ starts at the Maya site
$\alpha'_{h,j}-j$ and ends at $\beta'_{h,j}-j$.
Its step for box $(i,j)$ crosses site
\begin{equation}\label{vert:site}
 u=i-j=-c_b.
\end{equation}
For consecutive heights the endpoints sew because
$\beta_h=\alpha_{h+1}$; empty levels may be inserted.
Thus in original column $j$ the colored segments concatenate
from $-j$ to $\lambda'_j-j$.

Read the alphabet \eqref{vert:boundary-alphabet} from bottom
to top. A positive letter $a$ uses row $P_a$ and a negative
letter $\bar a$ uses row $N_a$, so the row order is
\begin{equation}\label{vert:nested-order}
 P_s\cdots P_1N_1\cdots N_s.
\end{equation}
In a positive row use $L$, and in a negative row use $L'$.
These rules follow directly from the ordinary path encoding
of a transposed tableau: the positive part is row-weak and
column-strict after transposition, whereas the negative part
is row-strict and column-weak. The binary constraints in
\eqref{vert:L-weights} express exactly these two strip rules.
The vertical boundary consists of the just-specified Maya
states; both horizontal boundaries are empty. Only finitely
many sites differ from the constant tails, whose weights are
$1$.

We recall explicitly the normalization between inversion
and these local weights. If $C(f)$ denotes the sum of the
$\phi$-exponents in \eqref{vert:L-weights} for a signed
filling $f$, then
\begin{equation}\label{vert:coinv-normalization}
 D'(f)+C(f)=m_{\lambda,p},
\end{equation}
where the right side depends only on the boundary diagrams.
Here the within-component same-content contribution is
included in $D'$. One way to compute $m_{\lambda,p}$ without
any normalization choice is to use $|\lambda|$ distinct
negative labels in row-major order; then
$D'=|S_\lambda|$ and
$m_{\lambda,p}=|S_\lambda|+C(f)$.

The pointwise identity \eqref{vert:coinv-normalization}
can be checked directly, including signed ties. Write
$\rho_h=\beta_h/\alpha_h$ for a plateau. Fix two heights
$h>h'$; their path colors occur in this order in $\phi$.
Fix a box $b\in\rho_h$ at site $u=i_b-j_b$, and let $r$
be the row of its signed letter in
\eqref{vert:boundary-alphabet}. For the lower plateau put
\[
 a_0(u)=\ind_{u\in\{\alpha'_{h',j}-j:j\geq0\}},\qquad
 n_v^{<r}=\#\{a\in\rho_{h'}:i_a-j_a=v,\ f(a)<r\},
\]
where the comparison is in the row order of the signed
alphabet; define $n_v^{\leq r}$ similarly and let $n_v$
count all boxes of $\rho_{h'}$ at site $v$. Conservation
$A+I=C+K$ through the preceding rows shows that the
incoming vertical bit of this lower color at site $u$ is
$a_0(u)+n_{u-1}^{<r}-n_u^{<r}$, its outgoing vertical bit
is $a_0(u)+n_{u-1}^{\leq r}-n_u^{\leq r}$, and its
incoming horizontal bit is
$n_{u-1}^{\leq r}-n_{u-1}^{<r}$. The contribution of
$b$ and this lower color to the local exponent is therefore
\[
 C_{b,h'}=
 \begin{cases}
 a_0(u)+n_{u-1}^{\leq r}-n_u^{<r},&r\text{ positive},\\
 a_0(u)+n_{u-1}^{<r}-n_u^{\leq r},&r\text{ negative}.
 \end{cases}
\]
Every relevant cross-plateau pair is comparable in the
original diagram, so the lower-height box is northwest.
The same-content attacks have the higher box as source;
the adjacent-content attacks have the lower box, at site
$u-1$, as source. Consequently their signed inversion
contribution is
\[
 D'_{b,h'}=
 \begin{cases}
 n_u^{<r}+n_{u-1}-n_{u-1}^{\leq r},&r\text{ positive},\\
 n_u^{\leq r}+n_{u-1}-n_{u-1}^{<r},&r\text{ negative}.
 \end{cases}
\]
Thus $D'_{b,h'}+C_{b,h'}=a_0(u)+n_{u-1}$ in both cases,
a quantity determined entirely by the plateau boundaries.
Summing over all $b$ and all pairs $h>h'$ accounts for
every summand of $C$ and every cross-plateau attack.
Within one plateau, signed strip monotonicity makes each
same-content pair contribute one to $D'$ and each
adjacent-content pair contribute zero; there is no
same-color summand in $\phi$. Hence $D'(f)+C(f)$ is
independent of the signed filling. Evaluation on the
all-negative row-major filling identifies this constant
with the specified $m_{\lambda,p}$ and proves
\eqref{vert:coinv-normalization}.

\begin{proposition}[Lattice realization]\label{vert:lattice}
Let $Z_{\lambda,p}(X;\tau)$ be the above finite path partition
function with row parameters
\begin{equation}\label{vert:step-parameters}
 a_i(u)=\begin{cases}x_i/\tau,&u\leq0,\\x_i,&u>0,
             \end{cases}
 \qquad b_i(u)=-x_i.
\end{equation}
When $p=0$ occurs, impose the vacuum Maya state of that last
color between the positive and negative row blocks. Then
\begin{equation}\label{vert:K-lattice}
 K_{\lambda,p}[X;T]=T^{m_{\lambda,p}}
                                  Z_{\lambda,p}(X;T^{-1}).
\end{equation}
\end{proposition}

\begin{proof}
The path encoding is a bijection with the signed fillings
in Lemma~\ref{vert:paired-identity}. The product of the row
monomials supplies $X^\eta(-1)^{\#\mathrm{negative}}$.
The local exponent is $\tau^{C(f)}=T^{D'(f)-m_{\lambda,p}}$
by \eqref{vert:coinv-normalization}. A positive box has
$c_b\geq0$ precisely when its site is $u\leq0$; the extra
factor $\tau^{-1}$ in \eqref{vert:step-parameters} supplies
the remaining $T$ for that box. This proves
\eqref{vert:K-lattice}. The zero-height restriction says
that its positive skew shape is empty, which is exactly
the imposed midpoint vacuum.
\end{proof}

\begin{proposition}[Fixed-height symmetry]\label{vert:fixed-p-symmetry}
For every $p$, the polynomial $K_{\lambda,p}(X;T)$ is
symmetric in $X$. A chosen set of $k$ variables can be moved
to the innermost $k$ matched pairs in
\eqref{vert:nested-order}, while retaining all other rows.
\end{proposition}

\begin{proof}
Exchange two neighboring variable pairs by exchanging their
positive rows with $R$ and their negative rows with $R''$.
Equation~\eqref{vert:RLL} moves these crossings through
every column. On the left all positive parameters are
multiplied by the same $\tau^{-1}$; hence their ratios are
unchanged. The positive crossing is therefore identical
on the two sides of the parameter cut. The negative crossing
is identical there as well. The empty horizontal boundaries
are fixed, with coefficient $1$, so the complete partition
function is unchanged.

If a zero-height color is present, the positive rows must
preserve its vacuum state. Equivalently, their horizontal
occupations of that color all vanish. A same-sign positive
crossing preserves the sum of these occupations in the
two rows, and a negative crossing does not act on them.
Thus the paired permutation commutes with this restriction
and the same argument applies. The boundary scalar in
\eqref{vert:K-lattice} is independent of the variables.
Adjacent pair exchanges generate all variable permutations,
including one that places any chosen set innermost.
\end{proof}

\section{Fusion with its full null submodule}\label{vert:fusion-section}

\subsection{A rank-one identity for arbitrary incoming states}

For a binary set $B$ define
\begin{equation}\label{vert:fused-vector}
 v_B(a,b)=\sum_{I\subset B}
       a^{|I|}b^{|B-I|}\tau^{\phi(I,B)}\,|I,B-I\rangle,
 \qquad
 Z_d(a,b)=\prod_{r=0}^{d-1}(b+a\tau^r).
\end{equation}
The coefficient sum of $v_B$ is $Z_{|B|}$: each color in
$B$ contributes $b+a\tau^r$, where $r$ is the number of
larger colors of $B$. Let $\mathcal K(a,b)$ be the vector
space with basis $e_B$, embedded in $P_aN_b$ by
$e_B\mapsto v_B(a,b)$. This embedding is defined whenever
$b\ne0$, including all specializations below, because its
all-negative coordinate is $b^{|B|}$.

\begin{lemma}[Raw two-row identity]\label{vert:raw-all}
The incoming horizontal states $I,J$ need not be disjoint.
Every nonzero product
$L_a(A,I;M,K)L'_b(M,J;C,L)$ has $K\cap L=\varnothing$.
Writing $D=K\sqcup L$, for every $K\subset D$ one has
\begin{align}\label{vert:RAW-ALL}
 &\sum_M L_a(A,I;M,K)L'_b(M,J;C,D-K)\nonumber\\
 &\qquad=\ind_{A\cap I=\varnothing}\ind_{J\subset C}
        \ind_{A+I+J=C+D}\,
        \tau^{\phi(D,C-J)}
        a^{|K|}b^{|D-K|}\tau^{\phi(K,D)}.
\end{align}
Thus every fixed incoming split has its outgoing vector on
the line spanned by $v_D(a,b)$.
\end{lemma}

\begin{proof}
The negative rule gives $L\subset M$, while the positive
rule gives $M\cap K=\varnothing$, proving disjointness.
The intermediate state is forced to be $M=A+I-K$.
Under the three displayed conditions it is binary for
every $K\subset D$. Indeed if $D_i=1$, conservation and
$J_i\leq C_i$ force $A_i+I_i=1$ and $C_i=J_i$; if
$D_i=0$, there is no split choice at that color. The
two exponents satisfy
\[
 \phi(K,A+I)+\phi(D-K,C-J)
   =\phi(D,C-J)+\phi(K,A+I-C+J)
   =\phi(D,C-J)+\phi(K,D).
\]
The monomial factors are $a^{|K|}b^{|D-K|}$, proving
\eqref{vert:RAW-ALL} in every number of colors.
\end{proof}

\begin{lemma}[Parameter jump]\label{vert:jump}
Suppose $A+B=C+D$ with $A,B,C,D$ binary. A two-row column of
parameters $(a,b)$, applied to the incoming vector
$v_B(a_0,b_0)$, has outgoing $D$-component
$\mathcal J(A,B;C,D)v_D(a,b)$. Put
$F=B\setminus C$, $E=B\setminus D$, and $N=B\cap A$.
Then
\begin{align}\label{vert:JUMP}
 \mathcal J(A,B;C,D)
  ={}&a_0^{|F|}b_0^{|N|}
       \tau^{\phi(D,C\setminus B)+\phi(F,B)}
       \prod_{i\in E}(b_0+a_0\tau^{h_i}),\\
 h_i={}&\#\{j\in B:j>i\}+\#\{j\in D:j<i\}.
 \nonumber
\end{align}
If conservation fails, the coefficient is zero. Set differences
in this formula are regarded as their binary vectors in $\phi$.
\end{lemma}

\begin{proof}
Apply \eqref{vert:RAW-ALL} with $J=B-I$ and sum the
coefficient of $|I,B-I\rangle$ in $v_B(a_0,b_0)$.
Binary conservation partitions $B$ into the disjoint sets
$F$, $E$, and $N$: their colors are respectively forced into
$I$, free, and excluded from $I$. Thus the allowed splits are
$I=F\sqcup S$ for $S\subset E$. After removing the common
output factor, the exponent is
\[
 \phi(D,C-B)+\phi(D,I)+\phi(I,B)
       =\phi(D,C-B)+\sum_{i\in I}h_i.
\]
Here $C-B$ is a vector difference. Since
$C-B=(C\setminus B)-F$ and
$\sum_{i\in F}h_i=\phi(F,B)+\phi(D,F)$, the forced colors
give the exponent displayed in \eqref{vert:JUMP}.
Their scalar factor is $a_0^{|F|}$, the excluded colors give
$b_0^{|N|}$, and summing each free choice gives
$b_0+a_0\tau^{h_i}$. This proves the polynomial identity
without division by $b_0$.
\end{proof}

\begin{proposition}[Finite capacity as a quotient]
\label{vert:one-pair-quotient}
At $b=-a\tau^\ell$ with $a\ne0$, where $\ell$ is a
nonnegative integer,
the span
\[
 \mathcal H^{>\ell}(a,b)
       =\operatorname{span}\{e_B:|B|>\ell\}
       \subset\mathcal K(a,b)
\]
is preserved by every vertical matrix element of a paired
column. Its quotient is spanned by $|B|\leq\ell$.

More precisely, take nonnegative integers $\ell_1\leq\ell_0$
and parameters $b_i=-a_i\tau^{\ell_i}$ with $a_i\ne0$.
For fixed vertical input $A$ and output $C$, the identity
gluing followed by the first paired
column with parameters $(a_1,b_1)$ defines a map
\[
 T^{A,C}_{1\leftarrow0}:\mathcal K(a_0,b_0)
       \longrightarrow\mathcal K(a_1,b_1),\qquad
 e_B\longmapsto
 \sum_{\substack{D\text{ binary}\\A+B=C+D}}
       \mathcal J_{a_0,b_0}(A,B;C,D)e_D,
\]
where $\mathcal J_{a_0,b_0}$ denotes the coefficient $\mathcal J$ in
\eqref{vert:JUMP}. This map descends to
\[
 \mathcal K(a_0,b_0)/\mathcal H^{>\ell_0}(a_0,b_0)
       \longrightarrow
 \mathcal K(a_1,b_1)/\mathcal H^{>\ell_1}(a_1,b_1).
\]
\end{proposition}

\begin{proof}
Write $\iota_i(e_B)=v_B(a_i,b_i)$. The parameter-jump
identity gives the equality of raw two-row maps
\[
 \iota_1 T^{A,C}_{1\leftarrow0}
       =M_{P_{a_1}N_{b_1}}(A,C)\iota_0.
\]
Here the matrix entry of the one-column operator on the right,
from $|I,J\rangle$ to $|K,L\rangle$, is
\[
 \sum_M L_{a_1}(A,I;M,K)L'_{b_1}(M,J;C,L).
\]

For a transition with $|B|>\ell_0$ and $|D|\leq\ell_1$,
scan the ordered colors from smallest to largest. The integer
\[
 \#\{\text{unscanned colors in }B\}
       +\#\{\text{scanned colors in }D\}
\]
starts above $\ell_0$ and ends at or below $\ell_0$.
It therefore has a downward crossing to height $\ell_0$.
Such a crossing occurs at a color $i\in B\setminus D$, and its
new height is $h_i=\ell_0$. At
$b_0=-a_0\tau^{\ell_0}$ the corresponding factor
$b_0+a_0\tau^{h_i}$ in \eqref{vert:JUMP} is zero. Hence
$T^{A,C}_{1\leftarrow0}(\mathcal H^{>\ell_0})
 \subset\mathcal H^{>\ell_1}$, proving descent.
Taking identical input and output parameters proves
invariance at a fixed capacity. The argument uses the
unnormalized vectors $v_B$, including when $Z_{|B|}=0$.
\end{proof}

\begin{corollary}[An innermost pair]\label{vert:inner-invisible}
For an adjacent unprojected matched pair with left parameters
$(x/\tau,-x)$ and
right parameters $(x,-x)$, every left fused state of degree
at least two is annihilated by the cut-and-right-tail observer
with empty horizontal boundary. This is an identity for each
choice of vertical boundary states, including when further rows
surround the pair.
\end{corollary}

\begin{proof}
The left capacity is one, and its high submodule is invariant
up to the cut. If the right word is empty, the empty horizontal
covector kills it directly. Otherwise its first column realizes
Proposition~\ref{vert:one-pair-quotient} with
$(a_0,b_0)=(x/\tau,-x)$, $\ell_0=1$, and
$(a_1,b_1)=(x,-x)$, $\ell_1=0$. Thus \eqref{vert:JUMP}
sends a high state into the new capacity-zero high submodule,
which remains invariant through the right tail and is killed
by the empty horizontal boundary. This argument fixes each
pair column's exterior vertical states and sums its internal
state between the two rows. Fixing any surrounding-row history
therefore gives the same zero; summing those histories preserves it.
\end{proof}

\subsection{Moving an external row past a fused pair}

The positive train and negative train are the
two-crossing maps
\begin{equation}\label{vert:trains}
\begin{split}
 \mathcal B^+_{a,b;c}:\quad
 P_aN_bP_c&\xrightarrow{\,R'_{b,c}\,}P_aP_cN_b
                         \xrightarrow{\,R_{a,c}\,}P_cP_aN_b,\\
 \mathcal B^-_{c;a,b}:\quad
 N_cP_aN_b&\xrightarrow{\,R'_{c,a}\,}P_aN_cN_b
                         \xrightarrow{\,R''_{c,b}\,}P_aN_bN_c.
\end{split}
\end{equation}
Their possible mixed-crossing denominators are
$(-c/b;\tau)_d$ and $(-a/c;\tau)_d$, respectively.
For an independent outside parameter $c$, neither is forced
to vanish at either inner-pair specialization below.

\begin{lemma}[Image preservation at resonance]
\label{vert:fused-image}
The trains restrict to maps
\[
 \mathcal K(a,b)P_c\longrightarrow P_c\mathcal K(a,b),\qquad
 N_c\mathcal K(a,b)\longrightarrow\mathcal K(a,b)N_c.
\]
At fixed row parameters they intertwine columns, also at
$b=-a\tau^\ell$ for $\ell\in\{0,1\}$ and $a\ne0$, with a generic
independent outside parameter $c$. Transport across the parameter cut
below uses the same-sign permutation $\Xi$, whose ratios are unchanged.
\end{lemma}

\begin{proof}
For generic $a,b$, the image of $R'_{b,a}$ is exactly
$\mathcal K(a,b)$: on total set $B$ its output is
$v_B(a,b)/Z_{|B|}(a,b)$. The two auxiliary braid identities
\eqref{vert:RRR-types} show that both trains preserve this
image. Equation~\eqref{vert:RLL} gives column intertwining.

To specialize, use the unnormalized generators
$v_B(a,b)$. Different $B$ occupy different total-color
sectors, and the all-negative coefficient $b^{|B|}$ is
nonzero at either specialization. More precisely, the map
\[
 p|I,J\rangle=\ind_{I=\varnothing}b^{-|J|}e_J
\]
is a regular left inverse to $e_B\mapsto v_B(a,b)$.
The fused module is therefore a split subbundle of constant rank.
The external trains are regular there over the rational
function field in $c$. For each fixed outside output, extract
the scalar of a binary inner sector $D$ from its all-negative
coordinate by dividing by $b^{|D|}$. Proportionality of all other
coordinates is a regular rational identity and thus specializes;
nonbinary inner sectors vanish by the same identity principle.
Applying the left inverse to the raw column-intertwining identity
gives the restricted identity at both specializations.
Only unnormalized $v_B$ and regular external trains are used;
the normalized own-pair crossing may have a pole there.
\end{proof}

\begin{lemma}[High-submodule descent for both trains]
\label{vert:train-high}
At $b=-a\tau$, both maps in Lemma~\ref{vert:fused-image}
preserve the high submodule
$\mathcal H=\operatorname{span}\{e_B:|B|\geq2\}$ of the
inner pair. At $b=-a$, they preserve the nonempty-state
submodule and induce the identity on the inner vacuum
quotient.
\end{lemma}

\begin{proof}
By Lemma~\ref{vert:fused-image}, it suffices to prove that
every high input has zero coefficient in the vacuum and
singleton output sectors. Rescaling the inner basis permits
$a=1$. First take $b=-\tau$ and positive outside parameter
$c=z$. Write the input split as $I\subset B$,
$J=B-I$, and the outside state as $H$. To read the output
inner set $D$, of degree $d\leq1$, choose its positive
component empty. Its negative component is then $D$, whose
coefficient in $v_D$ is nonzero. The intermediate outside
positive state is $L=H+J-D$. The two crossing formulas give,
before dividing by that nonzero output coefficient,
\begin{equation}\label{vert:positive-train-sum}
 (-1)^{|J|}\tau^{d-|H|}
 \tau^{\phi(I,B)+\phi(L,D)}
 \frac{(z;\tau)_{|H|+|J|-d}}
      {(z/\tau;\tau)_{|H|+|J|}}.
\end{equation}
The nonzero-state restrictions are
$J\cap H=\varnothing$, $I\cap H\subset D$, and binary
$L$. They will also be used in the cases below.

For $d=0$, conservation forces $B\cap H=\varnothing$,
and all $I\subset B$ are allowed. The Pochhammer ratio is
\[
 \frac{1-z\tau^{|H|+|J|-1}}{1-z/\tau}.
\]
Consequently the split sum is a linear combination of
\[
 \prod_{j\in B}(\tau^{r_j}-1),\qquad
 \prod_{j\in B}(\tau^{r_j}-\tau),\qquad
 r_j=\#\{b\in B:b>j\}.
\]
The largest color kills the first product; since $|B|\geq2$,
the second-largest kills the second.

For $D=\{i\}$ the Pochhammer ratio in
\eqref{vert:positive-train-sum} is $1/(1-z/\tau)$,
independent of the split. Up to a constant, the exponent
assigned to a free color $j\in I$ is
$r_j-\ind_{j<i}$. If $i\in H-B$ and $B\cap H=\varnothing$,
all colors of $B$ are free. If the largest lies above $i$,
its exponent is zero; otherwise the second-largest has
exponent zero. If $i\in B-H$, it is forced into $J$;
if $B\cap H=\{i\}$, it is forced into $I$. In either case
the exponents on the other colors are exactly the numbers
of larger colors in $B-\{i\}$, so the largest remaining
color has exponent zero. The free split product therefore
vanishes. Two repeated colors are incompatible with a
singleton output. This proves the positive assertion.

For the negative train put $c=-u\tau$. Use the same input
split and again read output positive component empty and
negative component $D$. The intermediate state is $H+I$;
the restrictions are $H\cap I=\varnothing$,
$D\subset H+I$, and binary outside output $H+B-D$.
For the low outputs under consideration, $d=|D|\leq1$, so
$\phi(D,D)=0$. The summand obtained from \eqref{vert:R-weights} is
\begin{equation}\label{vert:negative-train-sum}
 (-\tau)^{|J|}\tau^{\phi(I,B)+\phi(D,H+I)}u^{-d}
 \frac{(u^{-1};\tau)_{|H|+|I|-d}}
      {(u^{-1}/\tau;\tau)_{|H|+|I|}}.
\end{equation}
For $d=0$ the two resulting products have factors
$\tau^{r_j}-\tau$ and $\tau^{r_j+1}-\tau$.
The second-largest and largest colors, respectively,
make them zero. For $D=\{i\}$ the Pochhammer ratio is
constant, and each free color has exponent
$r_j+\ind_{j>i}$, with factor
$\tau^{r_j+\ind_{j>i}}-\tau$. If $i$ is outside $B$,
the largest color above $i$, or the second-largest if
all are below $i$, has exponent one. If $i\in B$, its
split is forced and the remaining exponents are the
numbers of larger colors in $B-\{i\}$ plus one. Their
largest color again has exponent one. The free set is
nonempty because $|B|\geq2$. This proves negative descent.

For capacity zero put $b=-a$ instead. Only a vacuum
output is visible. In either train the two Pochhammer
factors cancel, leaving, up to a nonzero common factor,
\[
 \sum_{I\subset B}(-1)^{|B-I|}\tau^{\phi(I,B)}
       =\prod_{j\in B}(\tau^{r_j}-1).
\]
This vanishes for $B\ne\varnothing$. For $B=\varnothing$
the surviving coefficient is $1$ and the outside state
is unchanged. This proves the final assertion.
\end{proof}

We record an explicit quotient matrix, which will also make
the genericity of the positive train transparent. Let the
inner pair have $a=1,b=-\tau$ and let the outside positive
parameter be $z$. On a binary total set
$S=\{i_1<\cdots<i_d\}$ use basis $0$ for inner vacuum
and outside $S$, and basis $j$ for inner $\{i_j\}$ and
outside $S-\{i_j\}$. If $B_S(z)$ is the induced train and
$C=(1-z/\tau)B_S(z)$, its entries are
\begin{equation}\label{vert:fundamental-braid}
\begin{aligned}
 C_{00}&=\tau^{-d}-z/\tau,&
 C_{0j}&=z(\tau-1)/\tau,\\
 C_{i0}&=-\tau^{i-1-d},&
 C_{ii}&=\tau^{i-d},\\
 C_{ij}&=(\tau-1)\tau^{i-1-d}\quad(j<i),&
 C_{ij}&=0\quad(j>i).
\end{aligned}
\end{equation}
For $d=0$, $B_\varnothing(z)=(1)$ and
$C=(1-z/\tau)$. To verify the formula, choose
output inner positive state empty in the two terms of the
input singleton in \eqref{vert:positive-train-sum}, and divide by
$b^{|D|}$: this is $1$ for vacuum output and $-\tau$ for singleton
output. The other output split has the same scalar by
Lemma~\ref{vert:fused-image}.
Factoring $\tau^{i-d}$ from row $i>0$ leaves lower-right
block $Q=I+(1-\tau^{-1})N$, where $N$ has entries $1$
strictly below the diagonal. Since
$Q^{-1}(1,\ldots,1)^{\mathsf t}
 =(1,\tau^{-1},\ldots,\tau^{-(d-1)})^{\mathsf t}$,
its Schur complement is $\tau^{-d}(1-z/\tau)$. Hence
\begin{equation}\label{vert:fundamental-determinant}
 \det B_S(z)=\tau^{-d(d+1)/2}(1-z/\tau)^{-d}.
\end{equation}
If one color $i$ is repeated in the total charge, the block
is one dimensional and has coefficient
$\tau^{\#\{h\in H:h<i\}-|H|+1}/(z-\tau)$, where $H$
is the outside set. These formulas are consequences of the
trains and do not require an inverse mixed matrix.

\section{The capacity of an arbitrary nested block}\label{vert:left-section}

For $k=0$, use empty row words and tensor products, with
$E_0=\id$ and $\Pi=\id$ on the tensor unit. Its horizontal
degree is zero, so all capacity bounds below are immediate.
Now fix $k\geq1$ matched variables and use the nested order
$P_k\cdots P_1N_1\cdots N_k$. The left parameters are
$a_i=x_i/\tau$, $b_i=-x_i=-\tau a_i$; the right parameters
are $a_i=x_i$, with $b_i$ unchanged. The horizontal degree
of a state is the sum of its occupations over these $2k$
rows. A right observer is a linear functional obtained by
applying a finite word of right-column matrices
and then the empty horizontal covector. Each column's exterior
vertical input and output may be fixed; its vertical states
between rows are summed. Additional left columns before the cut
are allowed as part of the observer.
All statements below hold before summing any fixed outer
row data.

\subsection{The raw embedding and its kernel}

Let $\mathcal K_i=\mathcal K(a_i,b_i)$,
$\mathcal H_i=\operatorname{span}\{e_B:|B|\geq2\}$, and
$\mathcal F_i=\mathcal K_i/\mathcal H_i$. Define a
map
\begin{equation}\label{vert:E-domain}
 E_k:\mathcal K_1\otimes\cdots\otimes\mathcal K_k
                 \longrightarrow P_k\cdots P_1N_1\cdots N_k
\end{equation}
recursively. Write $\iota_i(e_B)=v_B(a_i,b_i)$ for the
embedding \eqref{vert:fused-vector}; thus $E_1=\iota_1$.
For $k>1$, expand the last factor by $\iota_k$ as $P_kN_k$,
move $P_k$ successively to the left of
$\mathcal K_{k-1},\ldots,\mathcal K_1$ using
$\mathcal B^+$, and apply $E_{k-1}$ to the remaining
$k-1$ fused factors. In formulas, with neighboring positions
followed through the successive swaps,
\begin{equation}\label{vert:E-recursion}
\begin{aligned}
 E_k={}&(\id_{P_k}\otimes E_{k-1}\otimes\id_{N_k})\\
 &\quad\circ(\mathcal B^+_{1,k}\cdots\mathcal B^+_{k-1,k}
                 \otimes\id_{N_k})\circ(\id\otimes\iota_k).
\end{aligned}
\end{equation}
The rightmost indicated train acts first. The final expansion
of each remaining $\mathcal K_i$ is part of $E_{k-1}$;
thus \eqref{vert:E-recursion} is an equality of typed
linear maps, with the tensor positions changing at
each successive train.

\begin{lemma}\label{vert:E-intertwining}
The map $E_k$ preserves total color charge, takes tensor
vacuum to raw vacuum, and intertwines every left-column
matrix of the adjacent-pair and nested models. Every
left-vacuum reachable vector of the nested model lies
in $\im E_k$.
\end{lemma}

\begin{proof}
Conservation holds at every local weight and crossing.
Their vacuum entries are $1$.
Lemma~\ref{vert:fused-image} and \eqref{vert:RLL} allow
each crossing in \eqref{vert:E-recursion} to pass through
a left column, giving the typed identity
$M_{\rm nested}E_k=E_kM_{\rm adjacent}$ by induction, where
$M_{\rm adjacent}$ acts on the tensor product of fused pairs.
Apply it successively to a word of left columns and
use the vacuum assertion. This expresses the raw
vector as $E_k$ of the corresponding adjacent-pair
vector; no injectivity is required.
\end{proof}

\begin{proposition}[Kernel of the right pairing]
\label{vert:E-kernel}
Every cut-and-right-tail observer annihilates
\begin{equation}\label{vert:high-tensor-ideal}
 E_k\left(\sum_{i=1}^k
 \mathcal K_1\otimes\cdots\otimes\mathcal H_i
                       \otimes\cdots\otimes\mathcal K_k\right).
\end{equation}
The assertion holds for each vertical matrix element,
with arbitrary surrounding positive and negative rows.
\end{proposition}

\begin{proof}
Induct on $k$. For $k=1$ use
Corollary~\ref{vert:inner-invisible}. For an old factor
$i<k$, the positive trains in \eqref{vert:E-recursion}
preserve $\mathcal H_i$ by Lemma~\ref{vert:train-high}.
The inductive $E_{k-1}$ therefore has invisible image in
the inner nested block. This vanishing is an identity
for all its vertical boundary states, so the outer
$P_k,N_k$ rows preserve it after those states are summed.

For the new factor $\mathcal H_k$, simultaneously permute
the matched variable $k$ to the innermost position. Denote
the same-sign intertwiner by $\Xi$. Its positive and
negative components are generically invertible by
Lemma~\ref{vert:YB}. Their spectral ratios are unchanged
at the cut, so $\Xi$ intertwines the entire left-and-right
network and fixes the empty horizontal boundary.

An equivalent expression for $E_k$ first applies
$E_{k-1}$ and expands $\mathcal K_k$, then moves $P_k$
left through the old negative block and subsequently
through the old positive block. Its equivalence with \eqref{vert:E-recursion} follows by moving
the new positive strand through the crossing word defining
$E_{k-1}$. Moving it through an old mixed crossing uses the first
identity in \eqref{vert:RRR-types}; moving it through an old
positive-positive crossing uses \eqref{vert:RRR-positive}.
Crossings on disjoint strands commute. This proves equality of
the two typed maps one crossing of $E_{k-1}$ at a time.
Choose the positive component of $\Xi$ to use the inverse
crossings in \eqref{vert:R-unitarity}, so that the stated
positive-positive cancellation is exact, with scalar $1$.

The crossings of $\Xi$ that move $P_k$ back through
the positive block cancel the last positive-positive
crossings of this expression. Write $M_j$ for the crossing of $N_j,P_k$ and $D_j$ for that
of $N_j,N_k$. The remaining chronological word is
\[
 M_{k-1},\ldots,M_1,D_{k-1},\ldots,D_1.
\]
Move $D_j$ left past $M_{j-1},\ldots,M_1$; these pairs of crossings
have disjoint strands. The resulting word consists of the adjacent
pairs $M_{k-1},D_{k-1},\ldots,M_1,D_1$, each acting as
\[
 N_jP_kN_k\longrightarrow P_kN_jN_k
                    \longrightarrow P_kN_kN_j.
\]
These are precisely the negative trains
$\mathcal B^-_{b_j;a_k,b_k}$. Every one preserves
$\mathcal H_k$. The resulting high pair is adjacent
and innermost, hence invisible by
Corollary~\ref{vert:inner-invisible}. For the correspondingly permuted
observer, $O=O^\Xi\Xi$, so the original image is invisible as well. This proves the induction.
\end{proof}

\begin{theorem}[Left capacity]\label{vert:left-capacity}
At any section in the left region, the pairing of a
left-vacuum reachable state with its cut-and-right
observer is zero in horizontal degree greater than $k$.
More generally the same vanishing holds on $\im E_k$ over the
generic rational coefficient field of this section.
\end{theorem}

\begin{proof}
By Proposition~\ref{vert:E-kernel}, the pullback of each
right observer along $E_k$ factors through
\[
 \bigotimes_{i=1}^k\mathcal K_i
 \bigg/\sum_i\mathcal K_1\otimes\cdots\otimes\mathcal H_i
                            \otimes\cdots\otimes\mathcal K_k
       =\bigotimes_{i=1}^k\mathcal F_i.
\]
Each factor has degree zero or one, so this quotient has no
degree greater than $k$. Since $E_k$ preserves degree, every
homogeneous vector in its image has a homogeneous preimage
of the same degree. Its pairing therefore vanishes above
degree $k$. Lemma~\ref{vert:E-intertwining} places every
reachable state in that image.
The image assertion uses the generic rational function field.
Coefficients of a fixed finite raw network are polynomial
in the row parameters over $\Q[\tau^{\pm1}]$. Their vanishing
therefore extends to every matched specialization with
$\tau$ invertible: $b_i=-x_i$, with positive parameters $x_i/\tau$
on the left and $x_i$ on the right.
\end{proof}

\subsection{The zero-height boundary}

Suppose the last path color $g$ has height zero. Its
positive part is the vacuum Maya diagram. Its vertical
bit below the positive block is one for $u\leq0$ and
zero for $u>0$. Let $\Pi$ project onto the subspace
in which every positive horizontal $g$-bit vanishes.
Since these bits are nonnegative, this is also the
projection onto total positive $g$-occupation zero.

\begin{lemma}[One projected pair]\label{vert:projected-pair}
With the physical last-color boundary just specified, the adjacent
pair has outgoing fused lines $\widehat v_D=\Pi v_D$.
At left capacity one their
degree-at-least-two part is invariant and invisible
to the right observer. Write $\epsilon$ for the sum of basis
coefficients; the empty horizontal covector selects only vacuum.
The coefficient sums are
\begin{equation}\label{vert:projected-norm}
 \epsilon(\widehat v_D)=
 \begin{cases}
  Z_{|D|}(a,b),&g\notin D,\\
  b\,Z_{|D|-1}(a\tau,b),&g\in D.
 \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Apply \eqref{vert:RAW-ALL} and then $\Pi$. If $g\in D$,
it is forced into the negative component. As the largest
color, it gives
\[
 \widehat v_D(a,b)
   =b\,v_{D-\{g\}}(a\tau,b)
       \quad\text{with a negative }g\text{-bit appended}.
\]
This proves \eqref{vert:projected-norm}. At $b=-a\tau$
the remaining colors see capacity zero.

On a left column the vertical input $g$-bit is one.
For a projected incoming vector containing $g$, the
positive rule forces its intermediate bit to one,
and negative conservation forces the outgoing
horizontal $g$-bit to remain one. The other colors
have effective parameters $(a\tau,b)$;
Proposition~\ref{vert:one-pair-quotient} keeps every
nonempty set of them in its capacity-zero high
submodule. If the input omits $g$, ordinary high-to-low
vanishing applies and survives output projection.

At the first right column the positive vertical
$g$-bit is zero. An incoming negative $g$-arrow can
only be absorbed vertically, and $C_g-J_g=0$.
When the old high vector contains $g$, its remaining
colors form a nonempty capacity-zero vector
$v_{D-\{g\}}(a\tau,b)$. Its effective old parameters
$(a\tau,b)=(x,-x)$ equal the new right parameters, so its
vacuum coefficient vanishes by \eqref{vert:JUMP}.
Positive-degree right output is an ordinary capacity-zero high
vector and is killed by the empty boundary.
When the old vector omits $g$, the ordinary jump
proof applies. This proves the assertion pointwise
in the other vertical colors.
\end{proof}

\begin{proposition}[Postponing the single projection]
\label{vert:postponed-projection}
The left-capacity theorem holds with the
zero-height restriction. Its raw comparison map is
\begin{equation}\label{vert:projected-E}
 \widehat E_k=\Pi E_k
\end{equation}
on the full tensor product of unprojected
$\mathcal K_i$. For the right pairing it
factors through $\bigotimes_i\mathcal F_i$.
\end{proposition}

\begin{proof}
Let $M_L(A,C)$ be the unprojected nested left-column
operator and $m$ the vertical $g$-bit at the midpoint.
Conservation through the positive block gives
\[
 \text{positive output count}
   =\text{positive input count}+1-m
   \ \geq\ \text{positive input count}.
\]
Thus
\begin{equation}\label{vert:Pi-column}
 \Pi M_L=\Pi M_L\Pi.
\end{equation}
On the $\Pi$-space, a surviving output forces $m=1$,
which is exactly the midpoint vacuum constraint.
The projected column is $\widehat M_L=\Pi M_L\Pi$.
Intertwining gives
\[
 \widehat M_L\widehat E_k
   =\Pi M_L\Pi E_k=\Pi M_LE_k
   =\Pi E_k M_{\rm adjacent}.
\]
The projected map takes vacuum to vacuum, hence
contains every projected reachable state in its image.

The kernel induction of Proposition~\ref{vert:E-kernel}
survives the final projection. For an old high factor
apply the full positive trains first; they preserve
that factor. The final projector factors into its
parts on the new outer positive row and on the old
positive block. On a surviving left history each outer positive
row has zero incoming and outgoing horizontal $g$-bit, so it passes
the physical vertical bit $1$ to the inner positive block. On the
right it similarly passes the bit $0$. The inductive projected
inner vanishing therefore applies with its required $g$-boundary,
for every value of the other vertical colors.

For the new high factor use the simultaneous
same-sign permutation $\Xi$ before $\Pi$.
It preserves total positive $g$-occupation, so
\begin{equation}\label{vert:Pi-Xi}
 \Xi\Pi=\Pi\Xi,
\end{equation}
where the projector on each side acts on the corresponding permuted
row word. Cancel its positive-positive crossings as in the
unprojected proof. The remaining full negative
trains preserve the ordinary high submodule.
Only at the end apply $\Pi$; the surviving outer positive rows
pass the same physical vertical bit to the innermost pair.
Its vectors become $\widehat v_B$ with $|B|\geq2$, invisible by
Lemma~\ref{vert:projected-pair}. Equation~\eqref{vert:Pi-Xi}
transfers this vanishing to the original pairing.
Thus the same tensor quotient proves capacity $k$.

On the right the bottom $g$-bit is zero. An incoming
$\Pi$-state has positive output count $-m$, forcing
$m=0$ and that count zero. The ordinary right column
on this subspace is the projected right column,
as required for all observers in the proof.
\end{proof}

The proof applies with a translated vacuum: if its occupied
sites are $u\leq s$ and the parameter cut is translated
to $s$, the same statements hold on that left region.
It also applies to any initial state in $\im(\Pi E_k)$;
reachability from an earlier vertical boundary was used
only to establish membership in this image.

\section{The right ramp and all dominance inequalities}\label{vert:ramp-section}

Let $h(u)$ denote the total horizontal occupation of the
chosen $k$ pairs immediately after site $u$. We prove
the observable bound
\begin{equation}\label{vert:ramp}
 h(u)\leq r_k(u):=\max\{k-\max(u,0),0\}.
\end{equation}
Here a bound means that the corresponding complete
coefficient, with fixed outside data, is zero when
the inequality fails. For $u\leq0$ this is
Theorem~\ref{vert:left-capacity} and
Proposition~\ref{vert:postponed-projection}.

\subsection{Successive disappearance on the right}

\begin{lemma}\label{vert:peeling}
On the right tail, the innermost pair is
observably vacuum after the first column and is the
vertical identity thereafter. The next pair has this
property after the second column, and pair $i$ after
column $i$. In particular, all nonempty horizontal
states beyond column $k$ are annihilated by the
right boundary. Here columns are numbered from the first right
site, and the states are outputs of the preceding right columns.
The assertion includes the zero-height restriction.
\end{lemma}

\begin{proof}
At the first right site, the adjacent inner pair has
parameters $(x_1,-x_1)$. Equation~\eqref{vert:RAW-ALL}
puts every incoming raw state on its fused output
lines. Their positive-degree span is the invariant
capacity-zero submodule and is killed by the empty
right boundary. Thus its observable output is
vacuum. With both input and output vacuum the
pair has coefficient $\ind_{A=C}$, so it is the
vertical identity at each subsequent site. At site
two the next pair is consequently adjacent. Repeat
the same argument.

For the zero-height color, a right positive row has
input vertical bit zero and horizontal bit zero;
both its outputs are therefore zero. In the
negative row an incoming horizontal bit can only
be deposited vertically, giving $C_g=J_g$ and
horizontal output zero. The last-color contribution
to $\phi(D,C-J)$ vanishes. The same argument
applies on all other colors and at each successive
pair. Since every step is an identity for each
vertical matrix element, surrounding rows are
retained throughout.
\end{proof}

\subsection{A last auxiliary color when no zero plateau is present}

\begin{proposition}\label{vert:ghost-ramp}
If there is no zero-height plateau, the bound
\eqref{vert:ramp} holds at every positive site.
\end{proposition}

\begin{proof}
Fix $1\leq s\leq k$. Adjoin one last path color $g$.
Before the first right site its horizontal state
and all its vertical bits are zero. Thus extending
the earlier left network has no effect, and its
state lies in $\im E_k$ with no $g$-occupation.
Encode the first $s$ original right columns as
extended left columns. At each encoded column
give $g$ bottom vertical bit one and top bit zero,
and require its positive horizontal occupations
to vanish. The projection can be postponed until
the end by \eqref{vert:Pi-column}. The projected
left-capacity argument applies to this initial
state in $\im(\Pi E_k)$.

We give a right observer that selects the
required auxiliary path history. Number the negative
rows $1,\ldots,k$ from bottom to top. At a negative
vertex its single-color equations are
\[
 A_g+J_g=C_g+L_g,\qquad J_g\leq C_g.
\]
For a column with bottom bit one and top bit zero,
let $J=\{j_1<\cdots<j_m\}$ and
$L=\{l_1<\cdots<l_{m+1}\}$ be the incoming and
outgoing horizontal row positions. Propagating
the vertical bit through the rows gives exactly
\begin{equation}\label{vert:ghost-interlace-one}
 l_1\leq j_1<l_2\leq j_2<\cdots<l_m\leq j_m<l_{m+1}.
\end{equation}
To see both necessity and sufficiency, the incoming
vertical one can first exit horizontally at $l_1$;
the next vertical one must enter from $j_1$, so
$l_1\leq j_1<l_2$, and the argument repeats.
When an exit and entry share a row the full binary
vertex is allowed. This also proves uniqueness
of the intervening vertical bits.
If the output is $\{1,\ldots,m+1\}$, the input
is forced to be $\{1,\ldots,m\}$. Hence a final
prefix $\{1,\ldots,s\}$ forces the successive
prefixes after all encoded columns.

Append $k$ true extended right columns with bottom
$g$-bit zero, top word $0^{k-s}1^s$, and final
empty horizontal boundary. Positive $g$-bits
remain zero automatically. For a bottom-zero,
top-zero column with $s$ particles, the same
binary equations give
\begin{equation}\label{vert:ghost-interlace-zero}
 j_1<l_1\leq j_2<l_2\leq\cdots\leq j_s<l_s.
\end{equation}
Every particle advances at least one negative row.
After $k-s$ such columns, the last particle fits
in row $k$ only if its initial row is at most $s$.
Since there are $s$ distinct particles, the initial set is
$\{1,\ldots,s\}$. The same bound at intermediate times, followed
by the $s$ top-one exits, forces the complete history
\[
 S_t=\{i:1\leq i\leq k,\ i\leq t\leq i+s-1\}
       \qquad(0\leq t\leq s+k),
\]
where $t$ counts all encoded and observer columns. This also
satisfies the two interlacing rules, proving existence and uniqueness.

Along the unique selected history, each positive
encoded vertex has $A_g+I_g=1$, and every negative
vertex, in the encoded region and observer, has
$C_g=J_g$. As $g$ is last, its positive contribution
to the exponent is exactly $|K_{\rm old}|$,
changing the parameter $x_i/\tau$ into $x_i$.
The negative exponent on old colors is unchanged.
The new color contributes a nonzero monomial;
in the complete encoded-and-observer rectangle
each negative row has $s$ new horizontal steps,
so that monomial is $\prod_{i=1}^k b_i^s$.
Thus the extended coefficient is this nonzero
multiple of the original coefficient, for every
choice of the old vertical and horizontal states.

An arbitrary original right observer may be used
in these $k$ columns. If it has fewer columns,
append vacuum identity columns. If it has more,
Lemma~\ref{vert:peeling} makes the portion after
the first $k$ columns the vertical identity on
the observable quotient; it contributes
its prescribed Kronecker factors. Consequently
the construction proves the identity for every
original observer.

At the section after the encoded columns, the
extended degree is $h(s)+s$. Left capacity gives
$h(s)+s\leq k$ for a nonzero coefficient. This
proves \eqref{vert:ramp} for $1\leq s\leq k$;
Lemma~\ref{vert:peeling} proves it for $s\geq k$.
\end{proof}

\subsection{A rectangle merged into the zero-height color}

\begin{proposition}\label{vert:rectangle-ramp}
The same right ramp holds when the zero-height plateau
is present, with its positive-vacuum restriction.
\end{proposition}

\begin{proof}
Fix the intermediate vertical boundary just above
the chosen $k$ negative rows, and let $\nu$ be the
zero-height partition at that boundary in original,
untransposed coordinates. Its negative-only filling
is an ordinary semistandard tableau with entries
$1,\ldots,k$. Hence $\ell(\nu)\leq k$ whenever
its coefficient is nonzero. After row $i$ its
partial shape $\nu(i)$ has at most $i$ rows.
Its transposed Maya state therefore has no occupied
site greater than $i$; its outgoing horizontal
sites in row $i$ are at most $i-1$.

For an integer $s>0$, translate the positive
vacuum of this one last color to charge $s$,
with occupied sites $u\leq s$. At the top of the
$k$ negative rows add the occupied sites
$k+1,\ldots,k+s$. They are disjoint from the
old state. After subtracting the charge $s$,
the transposed target partition is
$(k^s,\nu'_0,\nu'_1,\ldots)$; its untransposed
partition is
\begin{equation}\label{vert:rectangle-shape}
 \widetilde\nu=\nu+(s^k).
\end{equation}
The first $s$ full-height columns of a semistandard
tableau of this shape in $k$ letters are forced
to contain $1,2,\ldots,k$ from top to bottom.
Deleting them gives a tableau of $\nu$.
Conversely every entry in one-based row $i$ of a tableau
of $\nu$ is at least $i$, so prefixing these
forced columns respects the row inequalities.
This is a bijection, including every partial
shape and every original label.

We now track its physical edges. Transposition
gives partial shapes $(i^s,\nu(i)')$. The charge
translation cancels the row-index shift of every
old transposed box. Thus every old box remains
at the same physical Maya site. After negative
row $i$, the extra vertical sites are
\begin{equation}\label{vert:rectangle-sites}
 \{i+1,\ldots,i+s\};
\end{equation}
the extra outgoing horizontal sites in that row
are $\{i,\ldots,i+s-1\}$. These sets are disjoint
from the old vertical and horizontal sites,
respectively. Their incoming horizontal sites
are shifted one step to the right, so at every
negative vertex the added occupations satisfy
$\delta C_g=\delta J_g$. Merging them with the old zero-height
paths therefore leaves every edge binary. A
meeting of the two paths can give the allowed
full state $A_g=J_g=C_g=L_g=1$.

Use auxiliary positive parameters $x_i/\tau$
through site $s$, and $x_i$ afterward; keep
negative parameters $b_i=-x_i$. The last color
is projected to its charge-$s$ positive vacuum.
This is the one-projected-color left-capacity
model with its cut translated to $s$.
At sites $1,\ldots,s$ the extra positive vertical
bit is one and its horizontal bits vanish.
Its contribution to $\phi(K,A+I)$ on old colors
is $|K_{\rm old}|$, converting $x_i/\tau$
into the original right parameter $x_i$.
At every negative vertex, $\delta C_g=\delta J_g$
leaves the second argument of $\phi(L,C-J)$
unchanged. The new horizontal bit is last in
color order, so it contributes no further
term to $\phi$. Each negative row has exactly
$s$ added boxes. The auxiliary coefficient is
therefore exactly
\begin{equation}\label{vert:rectangle-weight}
 \left(\prod_{i=1}^k b_i^s\right)
                   \times\text{the original coefficient}.
\end{equation}
This is a bijection of path configurations and
a pointwise equality of their weights.

At the section after site $s$, the added
horizontal arrows occupy the rows $i$ for which
$i\leq s\leq i+s-1$, namely
$1,\ldots,\min(k,s)$. The translated left
capacity gives
\[
 h(s)+\min(k,s)\leq k.
\]
This is \eqref{vert:ramp} for every $s>0$.
The multiplier in \eqref{vert:rectangle-weight}
is nonzero over the generic field, so division
is legitimate. If further variables surround
the selected block, hold its boundary $\nu$
fixed, apply this inner coefficient identity,
and then multiply and sum the original outside
coefficients. The changed auxiliary boundary
is used only inside that identity.
\end{proof}

\subsection{Every prefix and dominance support}

\begin{theorem}[All-prefix capacity]\label{vert:all-prefix}
For every partition $\lambda$, every nonnegative
$p\in\RPP(\lambda)$, and every choice of $k$ alphabet
variables, with all other variables retained,
\begin{equation}\label{vert:all-prefix-equation}
 \deg_{\{x_{i_1},\ldots,x_{i_k}\}}
                K_{\lambda,p}[X;T]
                  \leq\lambda_0+\cdots+\lambda_{k-1}.
\end{equation}
Equivalently, $K_{\lambda,p}$ is supported on
$m_\mu$ with $\mu\unlhd\lambda$.
\end{theorem}

\begin{proof}
Proposition~\ref{vert:fixed-p-symmetry} places the
selected variables in the innermost $k$ pairs.
Fix the intermediate shapes on the boundary
of this block for each plateau. They determine
which skew subsets of the original diagram
carry selected letters. Conservation fixes
their total horizontal flux $h(u)$ on each
Maya diagonal before any internal signs are
summed. Thus the preceding coefficientwise
vanishings apply to each such contribution.

Let $d_\lambda(u)$ be the number of boxes of
$\lambda$ with $i-j=u$. Necessarily
$h(u)\leq d_\lambda(u)$. The boxes on this
diagonal start in row $\max(u,0)$; hence its
intersection with the first $k$ rows has size
\[
 \min\{d_\lambda(u),\max(k-\max(u,0),0)\}.
\]
Every box carrying a selected letter contributes
one to precisely one such horizontal flux.
The left capacity and
Propositions~\ref{vert:ghost-ramp}--\ref{vert:rectangle-ramp}
therefore give
\begin{align*}
 \deg_{\rm selected}
   &=\sum_u h(u)\\
   &\leq\sum_u\min\{d_\lambda(u),r_k(u)\}
    =\lambda_0+\cdots+\lambda_{k-1}.
\end{align*}
This proves \eqref{vert:all-prefix-equation}
with every outside variable retained.
For a monomial sort its exponents in decreasing
order and apply these inequalities to its
$k$ largest exponents. Fixed-$p$ symmetry
then gives all dominance inequalities
$\sum_{i=1}^k\mu_i\leq\sum_{i=1}^k\lambda_i$,
where the latter display uses the conventional
one-based notation for parts. This is exactly
$\mu\unlhd\lambda$.
\end{proof}

\begin{corollary}[Complete one-sided triangularity]
\label{vert:triangularity}
Over $\Q(q,t)$,
\begin{equation}\label{vert:triangle}
 F_\lambda[(t-1)X;q,t]\in
           \operatorname{span}\{m_\mu[X]:\mu\unlhd\lambda\}.
\end{equation}
The same statement holds with Schur functions in place
of monomial symmetric functions.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{vert:all-prefix} to each finite
polynomial in \eqref{vert:paired-identity-equation}.
Its scalar $M_\lambda(p;q,t)$ and the factor
$D_\lambda$ change no alphabet exponents.
For completeness, put $z=q^{-1}$, $T=qt$ and
$J_\lambda=\sum_{(i,j)\in\lambda}j$. The paired summand has
$z$-degree $|p|-J_\lambda$, and its remaining coefficient is in
$\Q(T)$; hence only finitely many heights occur in each degree.
The embedding $\Q(q,t)\simeq\Q(z,T)\hookrightarrow\Q(T)((z))$
is injective. Rationality from Lemma~\ref{vert:rationality}
therefore carries the coefficientwise vanishing back to $\Q(q,t)$. The Kostka matrix is
unitriangular for dominance, so a downward
dominance ideal has the same span in the
monomial and Schur bases.
\end{proof}

\section{Identification with the modified Macdonald polynomial}
\label{vert:identification-section}

We combine the full two-alphabet Cauchy identity of
Theorem~\ref{root:cauchy} with the complete triangle
\eqref{vert:triangle}.

\begin{theorem}\label{vert:macdonald}
For every partition $\lambda$,
\begin{equation}\label{vert:macdonald-equation}
 D_\lambda(q,t)G_\lambda[X;q,t]
                       =\widetilde H_\lambda[X;q,t].
\end{equation}
Consequently the root vertex is
\begin{equation}\label{vert:root-vertex-final}
 V_{\lambda,s}(x,\TT;X_s)
  =x^{d_0(\lambda,s)}
       \frac{\widetilde H_\lambda[X_s;x^{-1},x\TT]}
            {\displaystyle\prod_{b\in\lambda}
                              (1-x^{a_b+l_b+1}\TT^{l_b})}.
\end{equation}
\end{theorem}

\begin{proof}
All functions are over $K=\Q(q,t)$.
Use the full two-alphabet identity \eqref{root:cauchy-identity}
for the functions of Definition~\ref{vert:definition}, and write
\begin{equation}\label{vert:cauchy-norm}
 c_\lambda^{-1}
   =\prod_{b\in\lambda}
                  (q^{a_b+1}-t^{l_b})(q^{a_b}-t^{l_b+1}).
\end{equation}
The right side of \eqref{root:cauchy-identity} is the reproducing
kernel for the nondegenerate pairing \eqref{root:football-pairing}.

Fix degree $n$. Let $A$ be the square matrix whose
columns are the power-sum coordinates of the
$F_\lambda$, and let $B$ be the diagonal matrix
of \eqref{root:football-pairing}. If
$C=\operatorname{diag}(c_\lambda)$, comparison
of coefficients in \eqref{root:cauchy-identity} gives
\begin{equation}\label{vert:cauchy-matrices}
 ACA^{\mathsf t}=B^{-1}.
\end{equation}
Both $B$ and $C$ are invertible. Taking
determinants proves $A$ invertible, so the
$F_\lambda$ form a basis. Inversion of
\eqref{vert:cauchy-matrices} then gives
$A^{\mathsf t}BA=C^{-1}$. Thus they are
orthogonal, with nonzero norms $c_\lambda^{-1}$.

Let $U$ be the invertible plethystic map
$Uf[X]=f[(t-1)X]$. Transport the pairing by
$U^{-1}$. Since $Up_r=(t^r-1)p_r$, the new
pairing in degree $n$ is
\begin{align}\label{vert:transported-pairing}
 \langle p_\rho,p_\sigma\rangle_U
 &=\delta_{\rho\sigma}z_\rho
              \prod_{r\in\rho}\frac{-(1-q^r)}{1-t^r}\nonumber\\
 &=t^{-n}\delta_{\rho\sigma}z_\rho
              \prod_{r\in\rho}\frac{1-q^r}{1-t^{-r}}.
\end{align}
It is a nonzero degreewise scalar multiple of
the ordinary Macdonald pairing with parameters
$(q,t^{-1})$. The vectors $UF_\lambda$ are
orthogonal and, by \eqref{vert:triangle},
triangular in dominance.

To verify their leading terms, order the
partitions of $n$ by any total order extending
dominance, from smaller to larger. Their
monomial coefficient matrix is triangular
and invertible. Every diagonal coefficient
$[m_\lambda]UF_\lambda$ is consequently
nonzero. Divide each vector by that coefficient
to obtain a monic family $f_\lambda$.
Compare it with the monic Macdonald family
$P_\lambda[X;q,t^{-1}]$ in
\eqref{main:macdonald-convention}. Its existence, dominance
triangularity and full orthogonality, including incomparable
partitions, are recalled and proved in
\cite[\S2]{HaimanMacdonald}. Induct in
the chosen total order. The difference
$f_\lambda-P_\lambda$ lies in the span of
earlier monomials and therefore of earlier
$f_\mu$, whose triangular block is invertible.
By induction those earlier vectors are the
corresponding $P_\mu$. Both terms in the
difference are orthogonal to them. Their
span has nonzero orthogonal norms and is
nondegenerate, so the difference is zero.
This argument includes incomparable partitions,
since the total order only enlarges the
collection of earlier terms.

Under the modified convention of the statement,
homogeneity gives
\begin{equation}\label{vert:modified-conversion}
 U\widetilde H_\lambda[X;q,t]
     =t^{n+n(\lambda)}J_\lambda[X;q,t^{-1}].
\end{equation}
The integral form $J_\lambda$ is a nonzero
scalar multiple of $P_\lambda$. Therefore
$UF_\lambda$ and $U\widetilde H_\lambda$
span the same line. Inverting $U$ gives
$F_\lambda=a_\lambda\widetilde H_\lambda$.
The one-letter calculation
\eqref{vert:one-letter} gives $F_\lambda[1]=1$,
and the modified normalization gives
$\widetilde H_\lambda[1]=1$. Hence
$a_\lambda=1$. This proves
\eqref{vert:macdonald-equation}; substituting
\eqref{vert:physical-G} proves
\eqref{vert:root-vertex-final}.
\end{proof}

\providecommand{\Loc}{\operatorname{Loc}}
\providecommand{\ParEnd}{\operatorname{ParEnd}}
\providecommand{\SParEnd}{\operatorname{SParEnd}}
\providecommand{\ch}{\operatorname{ch}}
\providecommand{\Td}{\operatorname{Td}}
\providecommand{\Alt}{\operatorname{Alt}}
\providecommand{\End}{\operatorname{End}}

\section{The Chern and perverse filtrations for arbitrary flags}
\label{betti:pc-section}

We establish the comparison needed for the Betti realization.  Throughout
this section, $C$ is a smooth projective complex curve of genus $g\geq0$,
$D$ is a nonempty reduced divisor, and
$\mu^p=(\mu^p_1,\ldots,\mu^p_{\ell_p})$ is a composition of $n$ at
each $p\in D$.  Ordering the parts amounts to ordering the parabolic
weights; the final statements depend only on the associated partitions.
Let $M_{\mathrm{Dol},\mu}$ be the moduli space of stable strongly
parabolic Higgs bundles of rank $n$, fixed degree $d_0$, these flag
types, and numerically generic rational weights.  Thus semistability
coincides with stability.  We work with rational cohomology.

Put
\begin{equation}\label{betti:Nmu}
 N_\mu=(g-1)n^2+1+\frac12\sum_{p\in D}
       \left(n^2-\sum_a(\mu^p_a)^2\right).
\end{equation}
When the moduli space is nonempty, it is smooth of dimension $2N_\mu$.
Its Hitchin morphism is projective by Lemma~\ref{betti:projectivity}.
In each comparison below we use the indicated common coefficient base.
The full ordered-residue coefficient base has a finite forgetful map
to the ordinary characteristic-coefficient space. Its integral locus
with distinct marked residues is finite over the corresponding ordinary
open locus. Fixed-residue coefficient slices are closed subspaces of
the respective full or open coefficient bases. Direct image under a
finite map or a closed embedding is perverse exact; composing a Hitchin
map with either therefore preserves its centered perverse filtration.

\begin{lemma}[Projectivity for rational parabolic weights]
\label{betti:projectivity}
Fix a smooth projective curve, a reduced marking divisor, a line
bundle $L$, a rank, a degree, and rational parabolic weights and
multiplicities. The characteristic-coefficient map on the GIT
moduli space of S-equivalence classes of semistable weakly
parabolic $L$-Higgs bundles is projective. For numerically generic
weights this is the stable coarse moduli space.
The strongly parabolic locus has a projective Hitchin map as well.
The same holds when the induced map on each graded block is
prescribed to equal $\lambda_{p,a}\id$, with fixed
$\lambda_{p,a}\in L|_p$. For $L=K_C(D)$ these are scalar graded
residues via the residue identification $L|_p\simeq\mathbb C$.
No genus or coprimality hypothesis is required.
\end{lemma}

\begin{proof}
Choose denominators $s_p$ for the weights, and write
$\nu:\mathfrak C=C[\sqrt[s_p]{p}:p\in D]\to C$, with root divisors
$q_p$. A parabolic bundle is equivalently a bundle $E$ on
$\mathfrak C$: its filtration is
$\nu_*(E(-lq_p))$, and a character-$c$ summand has weight $c/s_p$.
Weakly parabolic fields correspond to maps
$E\to E\otimes\nu^*L$. These assertions follow by writing the
invariant modules in each root chart and their filtration-preserving
transition matrices.

Put
\[
 a=\prod_p s_p,\qquad
 \mathcal G=\bigoplus_{0\leq b_p<s_p}
       \OO_{\mathfrak C}\!\left(\sum_p b_pq_p\right),\qquad
 \kappa=1-g-\sum_p\frac{s_p-1}{s_p}.
\]
Every inertia character occurs in $\mathcal G$, so it is a
generating bundle. For a rank-$r$ bundle $E$ the local formula
$\nu_*\OO((c-b)q_p)=\OO_C(\lfloor(c-b)/s_p\rfloor p)$ gives
\begin{equation}\label{betti:modified-euler}
 \chi(E\otimes\mathcal G^\vee)
       =a\bigl(\operatorname{pardeg}E+r\kappa\bigr).
\end{equation}
Indeed, among $b=0,\ldots,s_p-1$ exactly $s_p-1-c$ floors are
negative. This also covers zero weights and unused characters.

Use the fixed smooth projective root ruled surface
$\overline{\mathfrak S}=\mathbf P_{\mathfrak C}(\OO\oplus\nu^*L)$,
and pull $\mathcal G$ back to it. Choose a very ample coarse
polarization $H=C_\infty+\pi_C^*B$, with $b=\deg B>0$ sufficiently
large. On $\Tot(\nu^*L)$ its restriction is $\pi_C^*B$.
A pure one-dimensional spectral sheaf $F$ finite over $\mathfrak C$
has locally free pushforward $E$; its modified Hilbert polynomial is
\[
 P_{\mathcal G}(F,m)
       =a\bigl(rb m+\operatorname{pardeg}E+r\kappa\bigr).
\]
Spectral subsheaves correspond to invariant subsheaves of $E$.
After division by the leading coefficient their slopes differ from
parabolic slopes by the same constant and positive factor.
Saturation preserves invariance and increases slope; a proper
full-rank subsheaf has a positive-length quotient and strictly
smaller polynomial. Thus the two notions of (semi)stability agree.

Apply the projective pure-sheaf GIT construction of
\cite[Proposition 6.17 and Theorems 6.20--6.22]{rootNironi} on this
fixed surface. Over the affine coefficient space
$A=\bigoplus_{i=1}^nH^0(C,L^i)$, require the universal monic
spectral equation to annihilate the universal quotient. This is a
closed invariant condition on the projective Quot construction.
Its support misses infinity and is finite over $\mathfrak C$.
The resulting relative quotient is therefore projective over $A$,
and its semistable objects are precisely pure spectral sheaves.
Their pushforwards in a flat family are vector bundles, so their
inertia multiplicities are locally constant. The prescribed
multiplicities select an open-and-closed part. This part is
GIT-saturated, since multiplicities are additive in Jordan--H\"older
filtrations; the polynomial then fixes the prescribed degree.

Annihilation alone does not prescribe the characteristic polynomial.
Its actual coefficients define an invariant algebraic map to $A$,
which descends to the quotient. Impose equality with the parameter
in $A$; the diagonal of $A$ is closed. The resulting projective
family is exactly the weakly parabolic Higgs moduli and its
characteristic-coefficient map.

Numerical genericity makes every semistable object stable, for the
chosen degree. Vanishing, or equality to the prescribed scalar map,
on each graded block is an invariant closed condition on the Quot
atlas. Exactness of invariants for the reductive GIT group identifies
the restricted quotient with a closed subscheme of the original
quotient. This gives the strong and prescribed-scalar assertions. Full-flag ordered residues give a map to a
separated ordered coefficient base over $A$; its graph is closed
in the base change of the projective family. Thus the ordered map,
and its residue and line slices, are projective as well.
\end{proof}

\subsection{Normalizations and the statement}

If $h:Y\to A$ is projective and $Y$ is smooth of dimension $d_Y$, our
centered convention is
\begin{equation}\label{betti:centered-P}
 P_jH^i(Y)=\im\left[
 H^{i-d_Y}\left(A,{}^p\tau_{\leq j}Rh_*\Q_Y[d_Y]\right)
 \longrightarrow H^i(Y)\right].
\end{equation}
For a Hitchin system of relative dimension $N$, the unit has centered
perverse degree $-N$.  This convention is useful because pullback and
Gysin maps over a common base have dimension shifts that cancel in the
flag correspondences below.

There is a universal bundle $\mathcal E$ on the moduli stack times $C$,
and there are universal graded block bundles $\mathcal V_{p,a}$.
Choose $x\in C\setminus D$ and set
\begin{equation}\label{betti:normalization}
 u=\frac1n c_1(\mathcal E_x),\qquad
 \ch^{\mathrm{nor}}(\mathcal E)=e^{-u}\ch(\mathcal E),\qquad
 \ch^{\mathrm{nor}}(\mathcal V_{p,a})=e^{-u}\ch(\mathcal V_{p,a}).
\end{equation}
These expressions are unchanged when the universal bundle is tensored
by a line bundle from the moduli stack.  They therefore define rational
classes on the coarse moduli space.  Equivalently, use the scalar gerbe
and take the coefficient independent of its degree-two generator.
The normalized Chern classes of a block are obtained from its
normalized Chern character by the Newton identities.

Give
\[
 \int_C\ch^{\mathrm{nor}}_k(\mathcal E)\,\gamma,
 \quad \gamma\in H^*(C),
 \qquad c_k^{\mathrm{nor}}(\mathcal V_{p,a})
\]
Chern index $k$.  Define $C_bH^*(M_{\mathrm{Dol},\mu})$ to be the span
of products of these classes whose indices sum to at most $b$, including
the empty product in index zero.  Negative steps are zero.  Numerical
constants, even if they occur as degree-zero components of a Chern
character, are assigned index zero as scalar multiples of the unit.

\begin{theorem}\label{betti:pc}
For every $g\geq0$ and every collection of partial flags, the above
normalized classes generate the cohomology, and
\begin{equation}\label{betti:pc-formula}
 P_jH^*(M_{\mathrm{Dol},\mu})
       =C_{j+N_\mu}H^*(M_{\mathrm{Dol},\mu}).
\end{equation}
The assertion holds in every degree $d_0$ for which the stability
parameter is numerically generic, including noncoprime degrees.
\end{theorem}

We use the surface Hecke algebra and its polynomial reduction in the
precise form of \cite[\S\S4--7]{HMMS}.  Those constructions allow
every genus.  Their geometric hypotheses, tautological generation,
passage to zero residues, and passage to partial flags are proved
below; these are needed separately from the operator construction.

\subsection{Auxiliary markings and stability}

When $M_{\mathrm{Dol},\mu}$ is empty, both sides of
\eqref{betti:pc-formula} vanish. We henceforth take it to be nonempty.
A marking with the single block $(n)$ and weight zero is harmless:
strong parabolicity there says that the residue is zero, which says
exactly that the Higgs field is regular at that point.  Add such
markings until $|D|\geq3$ if $g=0$, and $|D|\geq1$ otherwise.
Then
\begin{equation}\label{betti:positive-L}
 L=K_C(D),\qquad \deg L>0.
\end{equation}
The moduli problem and its Hitchin map have not changed.

Refine each block to a complete flag.  Replace its repeated weight by
nearby strictly ordered rational weights, chosen sufficiently close to
the original ones.  This can be done uniformly for all Higgs bundles
of the prescribed type.  Indeed, for a subrank $0<r<n$ and subprofile
$\nu$, the difference of parabolic slopes has the form
\[
 \frac{e}{r}-\frac{d_0}{n}
 +\sum_{p,a}\alpha_{p,a}
       \left(\frac{\nu_{p,a}}r-\frac{\mu^p_a}n\right),
 \qquad e\in\Z.
\]
There are finitely many pairs $(r,\nu)$.  For a fixed pair these values
are a translate of a discrete subgroup of $\Q$.  Those sufficiently
close to zero thus form a finite set; numerical genericity excludes
zero.  A sufficiently small weight perturbation changes none of their
signs.  Values farther from zero also retain their signs, since the
weight contribution to the perturbation is uniformly bounded.
Consequently refinement and forgetting preserve stability on the
locus where each original graded block has zero induced residue.

Write $X$ for the stable full-flag \emph{weakly} parabolic moduli space:
the Higgs residue preserves each flag.  Write $X_0$ for the locus on
which the ordered residue eigenvalues vanish.  Its Higgs residues
strictly lower the complete flags.  If
\begin{equation}\label{betti:NF}
 N_F=(g-1)n^2+1+|D|\binom n2,
\end{equation}
then $\dim X_0=2N_F$.

\subsection{A universal sheaf and generators on a residue fiber}

We first prove the generation statement that the Hecke argument will
require.  Choose distinct ordered residues
$\xi=(\xi_{p,i})$ with
$\sum_{p,i}\xi_{p,i}=0$.  The regular spectral correspondence is
realized on the surface obtained by blowing up
$\mathbb P(L\oplus\OO_C)$ at the $n$ prescribed residue points above
each $p\in D$.  Denote this smooth projective surface by $Z_\xi$ and
its exceptional curves by $E_{p,i}$.  Removing the infinity section
and the strict transforms of the marked fibers gives a symplectic
surface $S_\xi$.  Its compact spectral curves are finite over $C$.
The spectral class is
\begin{equation}\label{betti:spectral-class}
 \Sigma=n\pi^*C_0-\sum_{p,i}E_{p,i},\qquad
 \Sigma\cdot E_{p,i}=1.
\end{equation}
Here the zero-section class is pulled back as a divisor class; the
formula therefore also covers a zero residue.  The blowup spectral
correspondence \cite[\S2.2]{bettiLeeLee}, applied independently
in the disjoint charts at the marked points, identifies the
fixed-residue Higgs moduli $X_\xi$ with an open space of pure
one-dimensional sheaves of class $\Sigma$ and Euler
characteristic $d_0+n(1-g)$ on $Z_\xi$. In a chart at $p$,
the blowup equation is $y-\xi_{p,i}=xt$; the distinct residue
differences are units. The local sheaf constructions and
their inverses therefore commute with parameter base change
and agree on the unchanged complements of these charts.

\begin{lemma}\label{betti:compactification}
The space $X_\xi$ has a projective compactification carrying a
universal spectral sheaf. The pure cohomology of $X_\xi$ is
generated by the curve and full-flag Chern classes. These
assertions hold for every $d_0$.
\end{lemma}

\begin{proof}
Let $C_\infty$ be the infinity section and let $F_p'$ be the
strict transform of the fiber over $p$. If $F$ is the pullback
of the class of a point of $C$, choose rational $\kappa\gg0$
and sufficiently small rational $\epsilon>0$ and set
\[
 A=C_\infty+\kappa F+\epsilon\sum_{p\in D}F_p'
  =C_\infty+(\kappa+|D|\epsilon)F
                 -\epsilon\sum_{p,i}E_{p,i}.
\]
The ruled-surface divisor $C_\infty+\kappa F$ is ample for
$\kappa\gg0$. After pullback to its blowup, subtracting a
sufficiently small positive multiple of the exceptional divisors
is ample; this proves the assertion for $A$. Both $C_\infty$
and the $F_p'$ are removed from $S_\xi$, so
$A|_{S_\xi}=\kappa F|_{S_\xi}$. Keep $A$ fixed.  If an
interior spectral subsheaf has rank $r$ over $C$ and profile $\nu$,
then
\[
 \Sigma'=r\pi^*C_0-\sum_{p,i}\nu_{p,i}E_{p,i},\qquad
 A\cdot\Sigma'=\kappa r.
\]
For a rational twisting class $\beta$, twisted Gieseker stability for
one-dimensional sheaves compares the slopes
\[
 \frac{\chi(F')+\beta\cdot\Sigma'}{A\cdot\Sigma'}
 =\frac1\kappa\left(
 \frac{\deg E'}r+1-g+\beta\cdot\pi^*C_0
 +\frac1r\sum_{p,i}\alpha'_{p,i}\nu_{p,i}\right),
 \qquad \alpha'_{p,i}=-\beta\cdot E_{p,i}.
\]
The common additive term and the positive factor cancel in every
comparison.  Initially take
$\beta_0=\sum\alpha_{p,i}E_{p,i}$.  Small changes of $\beta$ preserve
the entire interior stability chamber by the preceding discrete-slope
argument.

There are only finitely many stability walls in a bounded neighborhood
of $\beta_0$.  To see this, a destabilizing effective subcycle satisfies
$0<A\cdot\Sigma'<A\cdot\Sigma$.  After clearing denominators in $A$,
the possible cycles occur in finitely many projective Chow varieties
of bounded degree, with finitely many numerical classes.  The wall
equation
\begin{equation}\label{betti:beta-wall}
 (A\cdot\Sigma)(\chi'+\beta\cdot\Sigma')
       =(A\cdot\Sigma')(\chi+\beta\cdot\Sigma)
\end{equation}
bounds the integer $\chi'$ for each of those classes.  A same-cycle
proper subsheaf has a positive-length quotient and a smaller Euler
characteristic, so cannot give equality.  Finally, a wall could be
identically satisfied as $\beta$ varies only if
$\Sigma'=a\Sigma$ numerically for $0<a<1$.  Intersection with any
$E_{p,i}$ would give the impossible equality
$\Sigma'\cdot E_{p,i}=a\in(0,1)$ between an integer and such a rational
number.  We may therefore choose rational $\beta$ in the original
chamber for which every semistable sheaf, including a boundary sheaf,
is stable.  The projective moduli construction for pure
one-dimensional twisted-semistable sheaves
\cite[Theorem~7.1]{bettiYoshiokaTwisted}, with twisting class
$-\beta$ in the convention of \cite[Definition~5.1]{bettiYoshiokaTwisted},
therefore gives a projective stable-sheaf space $\mathcal P_\xi$.

On its scalar gerbe, let $\mathcal F$ be the universal sheaf.  For one
exceptional divisor $E$, the determinant of cohomology
\[
 \mathcal L_E=\det Rp_*
       (\mathcal F\mathbin{\otimes}^{L}q^*\OO_E)
\]
is defined by a perfect complex: use the two-term resolution of
$\OO_E$, the base-flat universal family, and proper pushforward from
the smooth surface. It has scalar weight
\[
 \chi(F\mathbin{\otimes}^{L}\OO_E)=\Sigma\cdot E=1.
\]
This follows directly from surface Riemann--Roch, since
$\ch_0(F)=0$ and $\ch(\OO_E)=1-e^{-[E]}$.  It remains valid at every
boundary point.  Thus $\mathcal F\otimes p^*\mathcal L_E^{-1}$
descends to a universal sheaf on
$\mathcal P_\xi\times Z_\xi$.  In particular no divisibility condition
on $d_0$ was used.

Take the closure of $X_\xi$ in $\mathcal P_\xi$ and resolve that
closure while leaving its smooth open part $X_\xi$ unchanged.  This
gives a smooth projective compactification $\overline X_\xi$ of the
required dimension.  

If $2N_F=0$, the graph and generation assertions can be checked
without the positive-dimensional diagonal formula.  Suppose first
that $X_\xi$ is nonempty and choose $F\in X_\xi$.  \mbox{Smoothness} of
this zero-dimensional symplectic moduli space gives
$\Ext^1(F,F)=0$, whereas stability and Serre duality give
$\Hom(F,F)=\Ext^2(F,F)=\mathbb C$.  Thus $\chi(F,F)=2$.
For any other stable sheaf $G$ in the compactification, stability
and the fact that $F\otimes K_{Z_\xi}\simeq F$ would give
$\Hom(F,G)=\Ext^2(F,G)=0$, hence
$\chi(F,G)=-\dim\Ext^1(F,G)\leq0$.  This contradicts
Riemann--Roch, since $F$ and $G$ have the same numerical class.
The compactification therefore consists of the single point $F$;
it is reduced because $F$ lies in its smooth interior.  Its graph
class is $c_0=1$, and the generation assertion is immediate.
The empty case is vacuous.  We may henceforth assume $2N_F\geq2$.

We apply \cite[Lemma~4 and \S4]{Markman} directly on the
smooth product $\overline X_\xi\times X_\xi$, using the
pulled-back universal families. Put $m=2N_F\geq2$. The
relative $\RHom$ complex in \eqref{betti:graph} is perfect
of amplitude $[0,2]$; represent its shift by one as
$V_{-1}\xrightarrow{g}V_0\xrightarrow{f}V_1$.
All sheaves have the same twisted reduced Hilbert polynomial,
so Hom in both directions vanishes off the graph. Serre
duality gives the same vanishing for $\Ext^2$, using the
canonical-bundle trivialization of the interior family.

The two cokernel hypotheses in Markman's lemma hold
scheme-theoretically. Near the graph, nonzero Hom between
the universal stable families is the Isom functor, a
$\Gm$-torsor over their equality locus. Because the resolution
is an isomorphism over $X_\xi$, this locus is the actual
graph $\Gamma$. After eliminating an invertible block of
the first differential, its remaining column has entries
$s_1,\ldots,s_a$. The nonzero Hom functor has equations
$s_i z=0$ with $z$ invertible; hence the $s_i$ generate the
ideal of $\Gamma$. Thus $\operatorname{coker}(g^\vee)$ is
the pushforward of a line bundle on $\Gamma$. Swapping the
two families and using relative Serre duality gives the
same assertion for $\operatorname{coker}(f)$. Moreover
$\ker(g)=0$, since it is a subsheaf of a vector bundle
supported in positive codimension. The virtual rank is
$m-2$ by the Riemann--Roch calculation below. Markman's
lemma, with $m$ even, gives the graph class with coefficient
one.
Consequently, if $p_{13}$ integrates over $Z_\xi$,
\begin{equation}\label{betti:graph}
 [\Gamma]=c_{2N_F}\!\left(
 -Rp_{13*}\RHom(\mathcal F_{12},\mathcal F_{32})\right)
 \quad\hbox{on }\overline X_\xi\times X_\xi.
\end{equation}
Here $\Gamma$ is the graph of the open inclusion
$j:X_\xi\hookrightarrow\overline X_\xi$. Surface Riemann--Roch gives
$\Sigma^2=2N_F-2$ and virtual rank $2N_F-2$ for the negative
relative $\RHom$ complex; the class in \eqref{betti:graph} is
its Chern class of index $2N_F$.

Write its K\"unneth expansion as
$[\Gamma]=\sum_s a_s\otimes b_s$.  The graph acts by restriction:
\[
 j^*\eta=\sum_s\left(\int_{\overline X_\xi}\eta a_s\right)b_s.
\]
Its right-hand components therefore span the image of
$H^*(\overline X_\xi)\to H^*(X_\xi)$, which is the lowest-weight,
or pure, part of the cohomology of this smooth open variety.
Grothendieck--Riemann--Roch applied to
\eqref{betti:graph} expresses every $b_s$ in the universal Chern
components.  For the ruled surface, the summand complementary to
$\pi^*H^*(C)$ carries the infinity-section class.
The universal spectral sheaf is disjoint from that section,
so multiplication of its Chern character by this class is zero.
The blowup decomposition of $H^*(Z_\xi)$ therefore leaves only
the curve and exceptional-divisor components.  Restriction
to $E_{p,i}$ is the corresponding flag quotient line.  In making this
identification one retains $\ch(\OO_E)=1-e^{-[E]}$; its surface
point-class terms vanish on the right factor $X_\xi$ after
multiplication by its universal spectral Chern character: this
spectral sheaf vanishes at a fixed point of the removed infinity
section. This proves the
unnormalized generation assertion.

The universal sheaf was normalized by one flag line, so that line is
trivial on the coarse space.  After \eqref{betti:normalization} its
first Chern class is $-u$.  Thus $u$ is recovered from a normalized
flag generator.  Multiplication by $e^u$ is a finite polynomial in
each cohomological degree, proving that the normalized generators
also generate the pure part.
\end{proof}

\subsection{Residue geometry in every genus}

Let
\[
 A_D=\{(\xi_{p,i})\in\A^{n|D|}:\sum_{p,i}\xi_{p,i}=0\}.
\]
The ordered-residue map $r:X\to A_D$ has fiber $X_\xi$.
The ordered-residue Hitchin base is an equivariant affine product
$A_D\times A_0$, with residue coordinates of weight one. For $i\geq2$,
\begin{equation}\label{betti:residue-vanishing}
 H^1(C,L^i(-D))=0.
\end{equation}
For $g=0$, its degree is $i(|D|-2)-|D|\geq-1$; for $g=1$ it is
$(i-1)|D|>0$; for $g\geq2$ it is greater than $2g-2$.  For $i=1$,
the residue theorem gives precisely the displayed total-trace
relation.  Choose linear splittings of the evaluation maps for the
characteristic coefficients.  Subtract from the $i$th coefficient
the chosen lift of the degree-$i$ elementary symmetric polynomial
in the residues.  These homogeneous polynomial changes of coordinates
give the stated equivariant product.

The weak and fixed-residue deformation complexes, in degrees
zero and one, are
\begin{align*}
 K_{\rm weak}&=[\ParEnd(E)\xrightarrow{[\theta,\,\cdot\,]}
                    \ParEnd(E)\otimes K_C(D)],\\
 K_{\rm fix}&=[\ParEnd(E)\xrightarrow{[\theta,\,\cdot\,]}
                    \SParEnd(E)\otimes K_C(D)].
\end{align*}
Parabolic Serre duality identifies
$\mathbb H^2(K_{\rm weak})^\vee$ with the commuting strongly
parabolic endomorphisms. Stability makes a commuting parabolic
endomorphism scalar; a strictly lowering scalar at a nonempty
marked set is zero. Thus $\mathbb H^2(K_{\rm weak})=0$ and $X$
is smooth. The same duality gives
$\mathbb H^2(K_{\rm fix})=\C$, dual to the scalar identity.
The residue map gives an exact sequence of complexes
\[
 0\longrightarrow K_{\rm fix}\longrightarrow K_{\rm weak}
 \longrightarrow\bigoplus_{p,i}\C[-1]\longrightarrow0.
\]
Its connecting map to $\mathbb H^2(K_{\rm fix})$ is the sum
of the residue traces, since its dual includes the scalar
identity into all diagonal endomorphisms. Hence the end of the
long exact sequence is
\[
 \mathbb H^1(K_{\rm weak})\longrightarrow\C^{n|D|}
       \xrightarrow{\ \sum\ }\C\longrightarrow0.
\]
The image of $dr$ is therefore exactly the tangent space of $A_D$,
so $r$ is smooth.

If $X_0$ is nonempty, the image of this smooth map is an open subset
of $A_D$ containing zero and stable under positive scaling.  Its
complement is closed and scaling invariant.  Every nonempty such
complement would contain zero, by taking the limit under scaling.
Thus $r$ is surjective.  The projective Hitchin morphism and its
positive-weight base make $X$ semiprojective.

We use smooth-fiber semiprojective contraction
\cite[Corollary 1.3.3]{HRVPurity}, whose target is an affine line.
Here all ordered residues have weight one. For a nonzero $\xi$, take
the line $\ell_\xi$ through $0$ and $\xi$ in $A_D$. Its inverse image
$X_{\ell_\xi}$ is smooth, since $r$ is a submersion, and is a closed
invariant semiprojective subvariety of $X$. It has the same core as
$X$ and $X_0$: the core is the zero Hitchin fiber, by properness and
positive weights on the Hitchin base. The inclusion of the core in
a smooth semiprojective variety is a homotopy equivalence. Therefore
$H^*(X)\to H^*(X_{\ell_\xi})$ is an isomorphism. The affine-line
fiber theorem now gives isomorphisms from this latter cohomology to
both $H^*(X_\xi)$ and $H^*(X_0)$. If $A_D$ is a point, the assertion
is immediate. All restriction maps are algebraic, so the resulting
isomorphisms respect mixed Hodge structures. Thus
\begin{equation}\label{betti:residue-cohomology}
 H^*(X)\xrightarrow{\sim}H^*(X_\xi),\qquad
 H^*(X)\xrightarrow{\sim}H^*(X_0).
\end{equation}
These groups are pure, and the restrictions carry the universal
curve and flag classes to the corresponding classes.  Lemma
\ref{betti:compactification} proves that all three are generated by
the normalized tautological classes.

Let $U\subset X$ be the open locus of integral spectral curves with
distinct marked residues.  Choose $\xi$ outside all hyperplanes
\begin{equation}\label{betti:residue-generic}
 \sum_{p,i}\nu_{p,i}\xi_{p,i}=0,
 \qquad \sum_i\nu_{p,i}=r,\quad 0<r<n,\quad\nu_{p,i}\in\{0,1\}.
\end{equation}
A proper spectral factor would give a saturated invariant subbundle
of rank $r$ and the forbidden relation by the residue theorem for
its trace.  A repeated factor is excluded by the distinct residues
at any marking.  Thus $X_\xi\subset U$.  The composite
\[
 H^*(X)\longrightarrow H^*(U)\longrightarrow H^*(X_\xi)
\]
is an isomorphism, so the first map is injective.  For a smooth open
inclusion, the lowest-weight part of the open cohomology is the
restriction of the lowest-weight part of the original space; this
also follows by choosing a common smooth projective compactification.
Hence
\begin{equation}\label{betti:pure-U}
 H^*(X)=H^*_{\mathrm{pure}}(U)=H^*_{\mathrm{taut}}(U).
\end{equation}

\subsection{The Hecke action and its reduction}

We describe the geometric inputs to the operator argument in enough
detail to fix the lines, gerbe, and normalization involved.  On the
elliptic stack let $\mathcal F$ be the universal spectral sheaf.  The
ordered branch above $(p,i)$ has graph $\Gamma_{p,i}$ and is smooth
and unramified over $p$.  Define
\begin{equation}\label{betti:eigenline}
 \mathcal D_{p,i}=(\Gamma_{p,i})_*\OO,\qquad
 \mathcal L_{p,i}=\Gamma_{p,i}^*\mathcal F.
\end{equation}
The degree-one modification is the exact sequence
\begin{equation}\label{betti:branch-modification}
 0\longrightarrow\operatorname{Mod}_{p,i}^*\mathcal F_{d-1}
 \longrightarrow\mathcal F_d
 \longrightarrow\mathcal L_{p,i}\otimes\mathcal D_{p,i}
 \longrightarrow0.
\end{equation}
Equivalently $\mathcal L_{p,i}=\Hom(\mathcal F,\mathcal D_{p,i})^\vee$.
The skyscraper in this Hom is unweighted; this distinction is needed
to obtain the eigenline.

The scalar automorphism acts on $\mathcal L_{p,i}$ with weight one.
Choosing one branch and tensoring by its inverse splits the scalar
gerbe on $U$ and supplies a universal spectral sheaf.  Its
first Chern class $v=c_1(\mathcal L_{p,i})$ is the tautological gerbe
coordinate used for polynomial reduction.

The surface for the Hecke construction is $\Tot L$.
The surface Hecke operator
is defined from the correspondence of colength-one inclusions
$F'\subset F$.  Its middle
space is $\mathbb P(\mathcal F)$, interpreted as the zero locus of
$\mathcal E_1^*(1)$ in $\mathbb P(\mathcal E_0)$ for a locally free
resolution $\mathcal E_1\to\mathcal E_0\to\mathcal F$.  If $z$ is
the first Chern class of its quotient line, then
\[
 T_k(\gamma)(a)=p_{+*}
       \bigl(z^k p_S^*\gamma\,p_-^*a\cap[\mathbb P(\mathcal F)]^{\vir}\bigr).
\]
The tautological multiplication operators have the curve expression
\begin{equation}\label{betti:psi-GRR}
 \psi_k(\gamma)=k!\int_C
 \bigl(\ch_k(\mathcal E)+(1-g)\omega\ch_{k-1}(\mathcal E)\bigr)
 \gamma,\qquad \gamma\in H^*(C),
\end{equation}
where $\omega$ is the point class and negative Chern indices give
zero. Indeed, their surface definition uses
$\ch(\mathcal F)\Td(S)$; Grothendieck--Riemann--Roch for the
spectral projection sends this expression to
$\ch(\mathcal E)\Td(C)$, and $\Td(C)=1+(1-g)\omega$.
In particular,
$\psi_1(\omega)=c_1(\mathcal E_x)$ and
$\psi_1(1)=d_0+n(1-g)$.
Multiplication by $e^{-u}$ gives the normalized series.
The nonzero leading coefficient $k!$ and the lower-index terms in
\eqref{betti:psi-GRR} give the Chern filtration
of \eqref{betti:normalization}. The degree-one exact sequence on the
correspondence gives the basic relation
\begin{equation}\label{betti:hecke-basic}
 [\psi_k(\gamma),T_l(\eta)]
       =kT_{k+l-1}(\gamma\eta).
\end{equation}
Brackets here and below are graded brackets when both operators are
odd.  The virtual projective-bundle formula evaluates $T_k(\gamma)1$;
together with \eqref{betti:hecke-basic} this determines the action on
the tautological ring.  The surface Hecke relations of
\cite[\S\S4--5]{HMMS} are relations between these
correspondences and their virtual classes, so pull back to the
parabolic elliptic stack.

Put $y_{p,i}=c_1(\mathcal L_{p,i})$ and let $X_{p,i}$ denote branch
modification.  On its own branch the line changes by the cotangent
line of the spectral curve at that branch.  The unramified projection
identifies it with the fixed line $T_p^*C$, whose first Chern class
on the parameter space is zero.  Other branch lines are unchanged.
Thus the extended relations are
\begin{align}
 [X_{p,i},y_{p',i'}]&=0,
 & [\psi_k(1),X_{p,i}]&=k y_{p,i}^{k-1}X_{p,i},\label{betti:branch-relations}\\
 [\psi_k(\gamma),X_{p,i}]&=0\quad(\deg\gamma>0),
 & [y_{p,i},T_0(1)]&=X_{p,i}.\nonumber
\end{align}
For the last equality, equality of the moving Hecke point and the
marked branch is one transverse Cartier equation on the smooth
universal spectral curve near that branch.  Comparing the two
eigenlines gives this divisor with multiplicity one; the virtual
pullback is its ordinary divisor class.  This establishes the
coefficient and excludes an extra multiplicity.

Let $H_{n,D}$ be the extension of $H^*(C,\Q)$ by degree-two
symbols $\tau_{p,i}$, with relations
\[
 \sum_{i=1}^n\tau_{p,i}=\omega,\qquad
 \tau_{p,i}H^{>0}(C)=0,\qquad
 \tau_{p,i}\tau_{q,j}=0.
\]
Before reduction define
\[
 \psi_k(\tau_{p,i})=y_{p,i}^{k},\qquad
 T_k(\tau_{p,i})=y_{p,i}^{k}X_{p,i},\qquad
 q_1(\gamma)=T_0(\gamma).
\]
These assignments respect the relations: the sum of the eigenline
powers is the point component of the universal Chern character,
and the analogous identity for $T_k$ follows by decomposing the
Hecke correspondence over $p$ into its ordered branches.

The coefficient ring is the one in \cite[Definition 7.8]{HMMS}.
We verify the algebra input explicitly.

\begin{lemma}\label{betti:flag-hecke-algebra}
The displayed tautological and branch operators satisfy the
open-surface Hecke algebra relations with coefficient ring
$H_{n,D}$. Its surface parameters satisfy
$c_1^2-c_2=0$ and $c_1\Delta=0$, so the exact Lie relations of
\cite[Theorem 5.6]{HMMS} apply to this enlarged action.
\end{lemma}
\begin{proof}
Let $\overline S$ be a smooth ruled compactification of
$S=\Tot_C L$, put $\overline H=H^*(\overline S,\Q)$, and let
$J=\ker(\overline H\to H^*(C,\Q))$. Write $\delta$ for the
point class of $\overline S$, with integral one. Let $V$ be
the degree-two vector space generated by $v_{p,i}$ subject to
$\sum_i v_{p,i}=0$ for every $p$. Give $V^\vee$ degree two as
well. On the graded vector space
\[
 \widehat H=\overline H\oplus V\oplus V^\vee
\]
retain the product on $\overline H$, let its unit act as the
identity, and put
\[
 \overline H^{>0}(V\oplus V^\vee)=0,\qquad
 VV=V^\vee V^\vee=0,\qquad
 v\alpha=\alpha(v)\delta .
\]
These rules are associative. Integration on $\overline H$,
extended by zero, gives a nondegenerate graded Frobenius
pairing on $\widehat H$. For dual bases $v_a,v_a^\vee$, its
diagonal and formal surface parameters are
\[
 \widehat\Delta=\Delta_{\overline S}
   +\sum_a(v_a\otimes v_a^\vee+v_a^\vee\otimes v_a),\qquad
 \widehat c_1=c_1(\overline S),\qquad
 \widehat c_2=c_2(\overline S)+2\dim(V)\delta .
\]
The diagonal is balanced for every element of $\widehat H$,
its contraction with integration is the unit, and
$\widehat\Delta^2=\widehat c_2\widehat\Delta$.
Indeed, mixed old/new terms in the square vanish, and the
new terms contribute $2\dim(V)\delta\otimes\delta$.
Thus these data satisfy the hypotheses of
\cite[\S5.3]{HMMS} before any quotient is taken.

Since $J$ has positive degree and contains $\delta$, the
subspace $\widehat I=J\oplus V^\vee$ is a graded ideal.
The quotient is exactly $H_{n,D}$ under
\[
 \tau_{p,i}=\omega/n+v_{p,i}.
\]
The new summands of $\widehat\Delta$ vanish in the quotient;
the images of $\widehat\Delta,\widehat c_1,\widehat c_2$
are therefore the usual open-surface data
$\Delta_S,c_1(S),0$. The class $\Delta_S$ is a scalar
multiple of $\omega\otimes\omega$. In particular every
$\tau_{p,i}$ annihilates it, $c_1(S)\Delta_S=0$, and
$c_1(S)^2=0$. The graded-ideal quotient construction of
\cite[\S5.3]{HMMS} supplies the corresponding formal
open-surface algebra and Fock action.
For the rank-zero surface sheaves used here, the formal
operator in \cite[\S4.6 and Corollary 5.5]{HMMS} is
\[
 T_l^F(\beta)f=\mathcal Q\bigl(\beta u^{l+1}R(f)\bigr),
 \qquad l\geq0.
\]
The tautological ideal generated by $p_k(\widehat I)$,
$k\geq1$, is stable: the $R$-formula preserves it up to
coefficients in $\widehat I$, and $h_j(\widehat I)$ lies
in this ideal for $j\geq1$. Only positive powers of $u$
occur in the displayed formula. Thus $h_0$ is never used,
and no augmentation is required on the quotient.

It remains to identify this action with the actual operators.
For the original curve classes this is the surface
projective-bundle calculation above. For a flag symbol,
\eqref{betti:branch-relations} and the identity
\[
 T_l(\gamma)=\frac{1}{l+1}
       [\psi_{l+1}(\gamma),T_0(1)]
       \qquad(\gamma\in H^*(C))
\]
give, for $k,l\geq0$,
$[\psi_k(\alpha),T_l(\beta)]
 =kT_{k+l-1}(\alpha\beta)$
for all $\alpha,\beta\in H_{n,D}$, including pairs of flag
symbols. In the latter case both sides vanish because
every $X_{p,i}$ commutes with every branch Chern root.
When $k=0$ the commutator vanishes; a negative-index term
with zero coefficient is omitted.
Also
$T_l(\tau_{p,i})1=y_{p,i}^l$.
In the formal symmetric-function calculation, the vanishing
$\Delta_S\tau_{p,i}=0$ makes
$(fg)(\tau_{p,i})=0$ whenever $f,g$ have positive degree.
Since $c_1(S)\tau_{p,i}=0$, this gives
\[
 h_{l+1}(\tau_{p,i})
   =\frac{p_{l+1}(\tau_{p,i})}{l+1}
   =\psi_l(\tau_{p,i})=y_{p,i}^l .
\]
These are exactly the commutator and vacuum formulas
\cite[(4.9)--(4.10), \S4.6 and Corollary 5.5]{HMMS},
with the rank-zero surface-sheaf index shift. Commuting an
operator past the tautological generators reduces its
action to its value on the unit. Hence evaluation of the
formal Fock space intertwines the actual operators on the
entire enlarged tautological ring. Its Hecke relations,
and then the exact Lie relations under the displayed
vanishing conditions, follow. The degree and gerbe
hypotheses for the subsequent reduction are checked below.
\end{proof}

For the degree comparison, let $U_d$ denote the ordered elliptic
space in degree $d$, over the same ordered Hitchin base, and put
$R_d=H^*_{\mathrm{taut}}(U_d)$ with the normalized Chern filtration.
Thus the space previously denoted by $U$ is $U_{d_0}$.
For every $d$, this space is the restriction of the
semistable projective Hitchin construction of
Lemma~\ref{betti:projectivity} to the ordered integral
spectral locus. Every such spectral sheaf is stable, so
$U_d$ is smooth and projective over that base even when
the chosen weights have walls in degree $d$ on the full
Hitchin base.
On the moduli stack over $U_d$, a scalar gerbe, write
$u_d=c_1(\mathcal E_{d,x})/n$ and
$\ell^{(d)}_{p,i}=c_1(\mathcal L^{(d)}_{p,i})-u_d$.

\begin{lemma}\label{betti:degree-filtered}
The degree operator $Q_d:R_{d-1}\to R_d$ induced by
$T_0(\omega)$ is an isomorphism, and
\[
 Q_d C_bR_{d-1}=C_bR_d,\qquad
 Q_d P_jR_{d-1}=P_jR_d.
\]
Moreover, $R_d=H^*_{\mathrm{pure}}(U_d)$ for every $d$.
The normalized maps $Q_d/n$ and their inverses preserve the unit.
\end{lemma}

\begin{proof}
Fix $p\in D$.  The ordered branch $\Gamma_{p,i}$ is a relative
Cartier divisor in the smooth locus of the universal spectral curve.
Tensoring by $\mathcal O(-\Gamma_{p,i})$ gives an isomorphism
$\operatorname{Mod}^{(d)}_{p,i}:U_d\to U_{d-1}$ over the Hitchin
base, with inverse tensoring by $\mathcal O(\Gamma_{p,i})$.
Integral spectral support makes all these sheaves stable.
Consequently
$X^{(d)}_{p,i}=(\operatorname{Mod}^{(d)}_{p,i})^*$ is a unital
cohomology-ring isomorphism in the opposite direction.

The modification is supported at $p$, so $X^{(d)}_{p,i}u_{d-1}=u_d$.
On its own branch the eigenline changes by the fixed line $T_p^*C$,
and the other eigenlines are unchanged. Hence every normalized
flag root is preserved.  Pushing forward
\eqref{betti:branch-modification} to $C$ gives
\[
 X^{(d)}_{p,i}\ch^{\mathrm{nor}}(\mathcal E_{d-1})
 =\ch^{\mathrm{nor}}(\mathcal E_d)
       -e^{\ell^{(d)}_{p,i}}\omega.
\]
Thus, for $k\geq1$ and
$a^{(d)}_{k,\gamma}=\int_C
\ch^{\mathrm{nor}}_k(\mathcal E_d)\gamma$,
\begin{equation}\label{betti:branch-C}
 X^{(d)}_{p,i}a^{(d-1)}_{k,\gamma}
 =a^{(d)}_{k,\gamma}
  -\frac{(\ell^{(d)}_{p,i})^{k-1}}{(k-1)!}
      \int_C\omega\gamma.
\end{equation}
The correction has Chern index at most $k-1$, including index zero
when $k=1$.  Since $X^{(d)}_{p,i}$ is a ring map, this proves the
filtration bound for every product of generators. Its inverse has
the same formula with a plus sign, and therefore
$X^{(d)}_{p,i}C_bR_{d-1}=C_bR_d$.
These algebraic isomorphisms also identify the pure cohomologies.
The equality $R_{d_0}=H^*_{\mathrm{pure}}(U_{d_0})$ already proved
in \eqref{betti:pure-U} consequently holds in every degree.

The Hecke correspondence over $p$ is the disjoint union of its
$n$ ordered branches, each with multiplicity one. Hence
\[
 Q_d=\sum_{i=1}^n X^{(d)}_{p,i},\qquad Q_d(1)=n\,1.
\]
Fix a branch $i_0$. By \eqref{betti:branch-C}, each ring
automorphism $(X^{(d)}_{p,i_0})^{-1}X^{(d)}_{p,i}$ is the identity
modulo one lower Chern step. Thus
\[
 (X^{(d)}_{p,i_0})^{-1}Q_d=n\operatorname{id}+N_d,
 \qquad N_d C_bR_{d-1}\subset C_{b-1}R_{d-1}.
\]
The finite-dimensionality and exhaustiveness of the Chern
filtration make $N_d$ nilpotent. The finite geometric series for
$(n\operatorname{id}+N_d)^{-1}$ shows that $Q_d$ and $Q_d^{-1}$
both preserve $C$.

Each branch modification is an isomorphism over the same base,
so it strictly preserves the centered perverse filtration, with
no dimension shift. Therefore $Q_dP_j\subset P_j$, while any
single branch isomorphism gives
$\dim P_jR_{d-1}=\dim P_jR_d$.
The injectivity of $Q_d$ makes this inclusion an equality.
The assertion about the unit follows from $Q_d(1)=n\,1$.
\end{proof}

Here is the precise algebraic reduction input we shall use from
\cite[\S\S6--7]{HMMS}.  For the above pure one-dimensional
surface-sheaf correspondence, assume that colength-one subsheaves
remain in the elliptic moduli, that a weight-one tautological line
splits the scalar gerbe, and that cohomological positive-degree
classes on the coarse space are nilpotent. The degree identifications
used in the polynomiality construction are given on the stack by
$T_0(\omega)/n$. On normalized tautological cohomology they induce
the maps $Q_d/n$ of Lemma~\ref{betti:degree-filtered}.
We use the polynomiality assertion of \cite[Proposition 6.4]{HMMS}.
The uniform nilpotence needed for its normalization is established
from branch operators below; the Weyl reduction uses local nilpotence.
Weyl reduction with
\begin{equation}\label{betti:y-reduction}
 y=\psi_1(\omega)/n=c_1(\mathcal E_x)/n
\end{equation}
produces operators $D_{a,b}(\gamma)$ on the reduced tautological
cohomology. We use $D_{a,b}(\gamma)$ for the operators denoted
$\widetilde D_{a,b}(\gamma)_{\mathrm{red}}$ in
\cite[Section 6.6 and Proposition 7.5]{HMMS};
$q_1(\omega)=T_0(\omega)$ retains its unreduced meaning as an
operator between successive degrees.
Reduction replaces every curve and flag Chern series by
$e^{-y}$ times that series.  The difference $y-v$ descends to the
coarse space and is nilpotent, so the splitting by
\eqref{betti:eigenline} gives the same reduced operators.
The stack operator satisfies
$T_0(\omega)(u_{d-1}a)=u_dT_0(\omega)(a)$ for every tautological
class $a$ on the source stack. Hence its quotient by $y=u$
induces the operator $Q_d$ of Lemma~\ref{betti:degree-filtered}.
The normalized maps $Q_d/n$ fix the unit. This is the quotient
identification of reduced cohomology in \cite[Section 6.6]{HMMS}.
For the operator argument now fix
\[
 d_*=n(g-1),\qquad U_*=U_{d_*},\qquad
 R_*=H^*_{\mathrm{pure}}(U_*)=R_{d_*}.
\]
The branch isomorphisms identify $U_*$ with $U_{d_0}$ over the
ordered Hitchin base. In this degree
$\psi_1(1)=d_*+n(1-g)=0$, and the three relations needed below are
\begin{align}
 [D_{2,0}(1),D_{a,b}(\gamma)]&=-2bD_{a+1,b-1}(\gamma),\label{betti:quadratic-relations}\\
 [D_{1,1}(1),D_{a,b}(\gamma)]&=(a-b)D_{a,b}(\gamma),\nonumber\\
 [D_{0,2}(1),D_{a,b}(\gamma)]&=2aD_{a-1,b+1}(\gamma).\nonumber
\end{align}
The extended relations \eqref{betti:branch-relations} add the flag
generators to this reduction.  These are statements about the raw
operator construction and its algebraic reduction.

Here the algebraic scope can be checked without using any assertion
from \cite[Section 8]{HMMS}: Section 7 of that paper explicitly starts
with $g\geq0$.  For $S=\Tot L$, the identities
$H^*(S)=H^*(C)$ give $c_1(S)^2-c_2(S)=0$ and
$c_1(S)\Delta_S=0$, as required by its Theorem 5.6.
The five geometric assumptions in Sections 4 and 6 are also satisfied.
Purity of the spectral sheaves gives (A1), and integral spectral
support gives (A2), since colength-one subsheaves have the same
integral support and remain stable.  The weight-one branch line
splits the gerbe and is tautological, giving (A3) and (A5).
For (A4), tensoring by $\pi_C^*\OO_C(x)$ preserves the spectral
support and the ordered branches and identifies degree $d$ with
degree $d+n$; here $\eta=\pi_C^*[x]$ and
$\psi_0(\eta)=n$.  Alternatively, the successive-degree
invertibility required for polynomiality is already supplied by
Lemma~\ref{betti:degree-filtered}.
The tautological cohomology of the coarse space is finite dimensional
and its positive-degree ideal is nilpotent.  Hence
\begin{equation}\label{betti:sl2}
 e=\tfrac12D_{0,2}(1),\qquad
 h=-D_{1,1}(1),\qquad f=-\tfrac12D_{2,0}(1)
\end{equation}
is an $\mathfrak{sl}_2$-triple, and
\begin{equation}\label{betti:chern-commutator}
 [h,\psi_k(\gamma)]=k\psi_k(\gamma),\qquad
 [h,y_{p,i}]=y_{p,i}
\end{equation}
after the indicated normalization. All these operators and exact
commutators are now taken on $R_*$. We will establish the
filtration comparison there, and then use
Lemma~\ref{betti:degree-filtered} to return to degree $d_0$.

\subsection{Relative Lefschetz theory and low genus}

We give the filtration comparison explicitly.  We use two elementary
consequences of relative hard Lefschetz
\cite[Theorem 3.6 and Propositions 3.7--3.9]{HMMS}.
First, a relatively
ample class and the centered filtration form a Lefschetz structure,
and restriction to an open base is a morphism of such structures.
Second, if $a:Y\to Z$ is over a common base, both structure maps are
projective and both spaces are smooth, then on pure cohomology
\begin{equation}\label{betti:perverse-map-bound}
 a^*P_j\subset P_{j+\dim Z-\dim Y},\qquad
 a_*P_j\subset P_{j+\dim Z-\dim Y}.
\end{equation}
The Gysin map retains its usual cohomological degree
$2(\dim Z-\dim Y)$.  These inequalities follow either from the
perverse truncations of the corresponding cohomological
correspondences or from their projective compactifications and the
nilpotent filtration for a pulled-back ample base class.

Every Hecke correspondence above preserves the spectral curve.
We spell out why neither a singular Hecke space nor the two algebraic
reductions change the filtration bound.  The virtual class of the
length-one correspondence has dimension one more than its source
and target.  As an algebraic cycle it is a rational sum of cycles
of that dimension.  Resolve each cycle and apply
\eqref{betti:perverse-map-bound} to its two projections, which are
projective over the common Hitchin base.  Each projection contributes
$-1$ to the centered bound.  The insertion $z^b\gamma$ is pure of
cohomological degree $2b+i$, so its cup product contributes $2b+i$.
This is the virtual-cycle interpretation of
\cite[Proposition 3.9]{HMMS}, and gives
\[
 T_b(\gamma)P_j\subset P_{j+2b-2+i}.
\]
On the split scalar gerbes, extend the coarse filtration
to $R_d[v_d]$ by giving the weight-one coordinate $v_d$
perverse degree two. On a length-one correspondence write
$p_-^*v_-=v_++t$ and $z=v_++z_0$, where $t,z_0$ are
pure degree-two coarse classes. An input $a v_-^l$ of
perverse degree at most $j$ has $a\in P_{j-2l}$.
In the expansion of $(v_++t)^l(v_++z_0)^b$, a term with
total coarse exponent $k$ has gerbe exponent $b+l-k$.
The preceding cycle calculation bounds its output by
\[
 j-2l+(2k+i-2)+2(b+l-k)=j+2b-2+i.
\]
This proves the same bound on the gerbe. Changing from
$v_d$ to $y$ preserves the filtration, since $y-v_d$ is
a pure degree-two coarse class.
Multiplication by $\psi_b(\gamma)$ has the same bound by
\cite[Proposition 3.7]{HMMS}.  The unreduced formula
\[
 D^{\mathrm{raw}}_{m,b}(\gamma)
 =\frac{b!}{(m+b)!}
       (-\operatorname{ad}_{T_0(1)})^m\psi_{m+b}(\gamma)
\]
therefore has bound $2b-2+i$, independently of $m$.

Put $\mathsf Q=T_0(\omega)/n$.  Lemma~\ref{betti:degree-filtered}
shows that $\mathsf Q$ and its inverse have perverse degree zero.
All coefficients of the polynomial
$\mathsf Q^{-m}D^{\mathrm{raw}}_{m,b}(\gamma)$ consequently have
the same bound, by polynomial interpolation.

We verify the finite normalization of \cite[Section 6.5]{HMMS}
directly. Fix $p\in D$ and write $X_i=X_{p,i}$ on
$\bigoplus_d R_d[u_d]$. Branch modifications commute with one another
and preserve $u_d$. The raw Hecke relations of
Lemma~\ref{betti:flag-hecke-algebra} give $[T_0(1),X_i]=0$.
Together with $[y_{p,i},T_0(1)]=X_i$ and
$\psi_m(\tau_{p,i})=y_{p,i}^m$, the repeated-commutator formula gives
\[
 D^{\mathrm{raw}}_{m,0}(\tau_{p,i})=X_i^m,\qquad
 D^{\mathrm{raw}}_{m,0}(\omega)=\sum_i X_i^m.
\]
Set $S_i=\mathsf Q^{-1}X_i$. These degree-preserving operators commute,
and $\sum_iS_i=n\id$. By \eqref{betti:branch-C} and the finite inverse
in Lemma~\ref{betti:degree-filtered}, on each coarse $R_d$ we have
$S_i=\id+K_i$ with $K_iC_b\subset C_{b-1}$. Thus
\[
 \mathsf Q^{-m}D^{\mathrm{raw}}_{m,0}(\omega)=\sum_i S_i^m,
 \qquad \theta=[m]\sum_iS_i^m=\sum_i\log S_i,
\]
where each logarithm is a finite polynomial in $K_i$.
Since $\sum_iK_i=0$, we have $\theta C_b\subset C_{b-2}$.
Choose $B$ with $C_BR_d=R_d$; the degree identifications make this
bound uniform in $d$. Then $\theta^{\lfloor B/2\rfloor+1}=0$.
All these operators are $u_d$-linear, so the same exponent works on
$R_d[u_d]$. Each $S_i$ and its inverse preserves $P$, hence $\theta$
has perverse degree at most zero. Consequently
$\mathsf U=\mathsf Q\exp(\theta/n)$ and its inverse preserve $P$.
The finite exponential normalization is polynomial in $m$, so
extracting coefficients using $\mathsf U$ gives the same bounds.
Finally $\partial_y=-\widetilde D_{1,0}(1)$ has perverse degree
$-2$, whereas $y$ has degree two.  In the locally finite reduction
formula of \cite[Lemma 6.8]{HMMS},
\[
 F_{\mathrm{red}}
  =\sum_{a,b\geq0}\frac{y^a}{a!b!}
     \bigl(\operatorname{ad}_y^b
          (-\operatorname{ad}_{\partial_y})^aF\bigr)
     \partial_y^b,
\]
the added filtration shifts sum to zero in every term.
The quotient by $y$ has the original coarse filtration: its
constant inclusion and evaluation at $y=0$ are filtered inverses
on the quotient.  Thus the reduced operators used here satisfy
\[
 D_{a,b}(\gamma)P_j\subset P_{j+2b-2+i}.
\]
For a flag symbol $\tau_{p,i}$ the same argument uses $i=2$.
It follows that $(e,h,f)$ on $R_*$ has perverse degrees
$(2,0,-2)$.

A relatively ample class $\alpha$ on $U_*$ is pure and, by
Lemma~\ref{betti:degree-filtered}, tautological. The following
linear-algebra argument takes place on $R_*$ and permits the same
comparison in genus zero and one. Write
$y(\gamma)=\psi_1(\gamma)$ and $x(\gamma)=D_{1,0}(\gamma)$ for
positive-degree curve or flag classes. Put
$\langle\gamma,\eta\rangle=\int_C\gamma\eta$ for curve classes.
The reduced relations give
\begin{equation}\label{betti:weyl-linear}
 [y(\gamma),x(\eta)]=n\langle\gamma,\eta\rangle
 \quad(\gamma,\eta\in H^1(C)),\qquad
 [e,x(\gamma)]=y(\gamma).
\end{equation}
The first bracket vanishes if one argument is a flag class.  Operators
$x$ have $h$-degree $-1$, and operators $y$ have degree $1$.
Exponential conjugation by the nilpotent flag operators adds arbitrary
flag terms to $e$ while preserving the $h$-filtration.  For the odd
curve generators, the operators $x(\gamma)y(\eta)$ generate the
ordinary $\mathfrak{gl}(H^1(C))$ action.  They preserve the
$h$-filtration. The flag operators $x(\tau_{p,i})$ have perverse
degree zero. For odd curve classes, $x(\gamma)y(\eta)$ has
perverse degree $-1+1=0$. Their conjugations and inverse
conjugations therefore also preserve $P$. In our normalization
$\psi_2(1)=2e$.
Choose a symplectic basis $\gamma_1,\ldots,\gamma_{2g}$, and put
\[
 y_i=y(\gamma_i),\qquad
 \Omega_y=\sum_{i=1}^g y_i y_{i+g},\qquad
 J=\begin{pmatrix}0&I_g\\-I_g&0\end{pmatrix}.
\]
The odd generators satisfy
\[
 [\Omega_y,x(\gamma)]=-n y(\gamma),\qquad
 [\Omega_y,x(\gamma)y(\eta)]=-n y(\gamma)y(\eta),
 \qquad [e,x(\gamma)y(\eta)]=y(\gamma)y(\eta).
\]
For example, the first identity follows by applying the graded
product rule to each $y_i y_{i+g}$ and using
\eqref{betti:weyl-linear}; the two nonzero pairings in a symplectic
pair give $-n$ times the corresponding component of $y(\gamma)$.
Thus $K=e+\Omega_y/n$ is fixed by this linear-group action,
as are all flag classes. Write the pure degree-two class as
\[
 \alpha=aK+\sum_{i<j}B_{ij}y_i y_j
                 +\sum_{p,i}C_{p,i}y_{p,i},
\]
where $B$ is the antisymmetric matrix with upper entries $B_{ij}$.
Replacing $\alpha$ by $\alpha+\lambda\psi_2(1)$ changes its
coefficients to
\[
 a_\lambda=a+2\lambda,\qquad
 B_\lambda=B-(2\lambda/n)J.
\]
For $g>0$,
\begin{equation}\label{betti:alternating-determinant}
 \det B_\lambda=(2/n)^{2g}\lambda^{2g}
                 +\text{a polynomial of degree at most }2g-1,
\end{equation}
since $\det J=1$. For $g=0$, the determinant is the empty
determinant $1$. Thus $a_\lambda\ne0$ and $B_\lambda$ is
nondegenerate outside a finite set of parameters in every genus.

Scale the original triple and conjugate by the flag operators to
make its raising operator
$a_\lambda e+\sum C_{p,i}y_{p,i}$.
In the $K$ decomposition its alternating part is
$-(a_\lambda/n)J$. The group $\GL(H^1(C))$ carries this
nondegenerate alternating form to $B_\lambda$, while fixing $K$
and the flag terms. This gives a triple with raising operator
$\alpha+\lambda\psi_2(1)$ and the same $h$-filtration.
A sufficiently small permissible rational $\lambda$ preserves
relative ampleness. We obtain a triple
$(e',h',f')$ with $e'=\alpha+\lambda\psi_2(1)$, the same increasing
$h$-filtration, and perverse degrees $(2,0,-2)$. The conjugation may
be performed over $\mathbb C$; equality of the resulting rational
filtrations descends from that scalar extension.

On $\Gr^P R_*$, relative hard Lefschetz provides
the centered grading $h_P$ and a triple with the same $e'$.  The
operator $h'$ has degree zero, so it commutes with $h_P$.  We use the following finite-dimensional uniqueness fact.
Suppose $(E,H_1,F_1)$ and $(E,H_2,F_2)$ are two
$\mathfrak{sl}_2$-triples and $[H_1,H_2]=0$.
Then $A=H_2-H_1$ commutes with $E$ and has weight zero for
$\operatorname{ad}_{H_1}$ on $\End(V)$.
In a finite-dimensional $\mathfrak{sl}_2$-module a weight-zero
vector killed by the raising operator lies in a trivial summand.
Hence $[F_1,A]=0$.  Applying the same argument to the second
triple gives $[F_2,A]=0$.  The commuting semisimple operators
$H_1,H_2$ make $A$ semisimple, and each $A$-eigenspace is
preserved by both triples.  On such an eigenspace both $H_i$ have
trace zero, since $H_i=[E,F_i]$.  Thus every eigenvalue of $A$
is zero, proving $H_1=H_2$.  Applied on $\Gr^P R_*$ this gives
$h'=h_P$.

The integral spectral curve has arithmetic genus
\[
 p_a(\Sigma)=1+(g-1)n^2+|D|\,n(n-1)/2=N_F.
\]
The integral Hitchin base is smooth, and its compactified
Jacobian has relative dimension $N_F$.  The unit map from the
constant complex of the base consequently places the unit in
centered perverse step $-N_F$: after shifting by the dimension
of the total space, its source is the perverse constant
complex of the base shifted by $[N_F]$.  On the smooth spectral
locus it is the nonzero degree-zero fiber class, so it belongs
to no smaller step.  The comparison $h'=h_P$ already proved,
and preservation of the increasing $h$-filtration under the
conjugations above, give $h$-degree $-N_F$ for the unit.
Tautological generation gives $R_*^0=\Q$; all degree-zero
generators are numerical constants.  Equation
\eqref{betti:chern-commutator} and its flag-class counterpart
now identify the increasing eigenspace filtration with
$C_{j+N_F}R_*$. We have proved
\[
 P_jR_*=C_{j+N_F}R_*.
\]
Let $\mathcal T_{d_0,d_*}:R_*\to R_{d_0}$ be the composition of
the normalized successive-degree maps $Q_d/n$, using their
inverses when necessary. Lemma~\ref{betti:degree-filtered} gives
\[
 P_jR_{d_0}
 =\mathcal T_{d_0,d_*}(P_jR_*)
 =\mathcal T_{d_0,d_*}(C_{j+N_F}R_*)
 =C_{j+N_F}R_{d_0}.
\]
Thus, for the original space $U=U_{d_0}$,
\begin{equation}\label{betti:pc-U}
 P_jH^*_{\mathrm{pure}}(U)
       =C_{j+N_F}H^*_{\mathrm{pure}}(U).
\end{equation}
Choose a relatively ample class on the original space $X$ and
restrict it to $U$. Restriction from $X$ is an isomorphism onto
the pure part by \eqref{betti:pure-U}, and is a morphism of the
corresponding Lefschetz structures. Such morphisms are strict:
kernels and cokernels inherit relative Lefschetz isomorphisms on
their associated gradeds, so the two filtrations on the image
agree. The same restriction identifies the normalized Chern
generators. Hence \eqref{betti:pc-U} proves $P=C$ on the original
space $X$ in degree $d_0$.

\subsection{The zero-residue fiber and its centered shift}

We now check that the second restriction in
\eqref{betti:residue-cohomology} and its inverse preserve centered
perversity.

Let $q=\dim A_D$, $d_X=\dim X$ and $d_0'=\dim X_0=d_X-q$.
Use the scaling compactifications
\[
 \overline X=
 ((X\times\A^1)\setminus(h^{-1}(0)\times\{0\}))/\Gm,
 \qquad
 \overline X_0=
 ((X_0\times\A^1)\setminus(h_0^{-1}(0)\times\{0\}))/\Gm.
\]
Away from the excluded zero fiber the scaling stabilizers are finite.
These are smooth proper orbifolds. Their coarse spaces are rational
homology manifolds, so their rational intersection complexes are the
shifted constant complexes used in duality and relative Lefschetz theory.
The Hitchin maps extend to projective morphisms to weighted projective bases.  Write $L_B$
and $L_{B,0}$ for the pulled-back weighted hyperplane classes.
The complement of the zero Hitchin fiber in $\overline X$ is the
orbifold line bundle over its boundary.  Purity and the localization
sequence imply
\begin{equation}\label{betti:boundary-quotient}
 H^*(X)=H^*(\overline X)/L_BH^*(\overline X),\qquad
 H^*(X_0)=H^*(\overline X_0)/L_{B,0}H^*(\overline X_0).
\end{equation}
Indeed, the complement of the core retracts to the smooth proper
orbifold boundary by its line-bundle projection, so its cohomology is
pure. Lowest-weight surjectivity from the compactification gives
surjectivity onto the boundary. Its Gysin map composed with
restriction is multiplication by the boundary
class $L_B$.  The resulting short exact localization sequence gives
the first quotient, and gives the second with the identical geometric
argument for $X_0$.

The inclusion $\iota:\overline X_0\into\overline X$ is the regular
zero locus of the $q$ weight-one residue sections.  Consequently
\begin{equation}\label{betti:zero-selfintersection}
 \iota_*\iota^*=a L_B^q\quad(a\in\Q^\times).
\end{equation}
The isomorphism modulo $L_B$ in
\eqref{betti:residue-cohomology} shows that
$\im\iota_*\subset\im L_B^q$.  Write
$\beta=\iota^*\gamma+L_{B,0}\beta_1$ and push forward:
\[
 \iota_*\beta=aL_B^q\gamma+L_B\iota_*\beta_1.
\]
Repeat this lifting $q$ times.  Every term is divisible by $L_B^q$.
It follows for every $a'\geq0$ that
\begin{equation}\label{betti:kernel-power}
 (\iota^*)^{-1}(\ker L_{B,0}^{a'}+\im L_{B,0})
       \subset\ker L_B^{a'+q}+\im L_B.
\end{equation}
Indeed, write $\iota^*\alpha=\beta+L_{B,0}\beta_1$ with
$L_{B,0}^{a'}\beta=0$, and use the preceding inclusion to write
$\iota_*\beta_1=L_B^q\gamma$. Projection formula and
\eqref{betti:zero-selfintersection} give
\[
 L_B^{a'+q}(\alpha-a^{-1}L_B\gamma)
       =a^{-1}\iota_*L_{B,0}^{a'}\beta=0.
\]
This changes $\alpha$ only by an element of $\im L_B$.

On the quotient by the image of a nilpotent operator $L_B$, its
canonical filtration at index $b\geq0$ is represented by
$\ker L_B^{b+1}$; at negative indices it is zero.  The projective
perverse/nilpotent-filtration formula represents
$P_jH^i(X_0)$ by this filtration at index $j+d_0'-i$.
Equation \eqref{betti:kernel-power} replaces its kernel exponent by
\[
 (j+d_0'-i+1)+q=j+d_X-i+1,
\]
which is precisely the exponent for $P_jH^i(X)$.  Thus the inverse
of restriction preserves centered $P$.  It commutes with a chosen
relative ample class, so it is a morphism of Lefschetz structures;
strictness gives a filtered isomorphism.  We obtain
\begin{equation}\label{betti:pc-full-zero}
 P_jH^*(X_0)=C_{j+N_F}H^*(X_0)
\end{equation}
in every genus and every numerically generic degree.

\subsection{Blockwise Gysin transfer}

Return to the original partial flags and put
\begin{equation}\label{betti:cflags}
 c=\sum_{p,a}\binom{\mu^p_a}{2},\qquad N_F=N_\mu+c.
\end{equation}
Inside $X_0$, impose zero induced residue on each original graded
block and call the resulting locus $Z$.  It has two maps
\[
 X_0\xleftarrow{\ i\ }Z\xrightarrow{\ \pi\ }M_{\mathrm{Dol},\mu}.
\]
The stability perturbation already proved makes $\pi$ the product
of complete flag fibrations in the graded blocks; its relative
dimension is $c$.  If the partial-flag scalar gerbe is nontrivial,
the block bundles are taken on that gerbe.  Their flag varieties
and their endomorphism bundles have trivial scalar action and
descend to the coarse spaces.  The normalized full-flag roots
also descend in rational cohomology and restrict to the usual
Chern roots on each flag fiber.  Their standard monomials give a
Leray--Hirsch basis, so the rational flag-integration formula below
requires no untwisted universal bundle on the partial-flag coarse
space.  The residue condition is the zero of the rank-$c$
bundle of strictly lowering endomorphisms inside those blocks.
Both $Z$ and $X_0$ are smooth and their dimensions differ by $c$,
so this section is regular.  Its normal bundle is $T_\pi^*$.

The partial-flag moduli space $M_{\mathrm{Dol},\mu}$ is smooth
semiprojective: scaling the Higgs field has a limit by properness
of the Hitchin map, and its fixed locus is contained in the proper
zero fiber. Its cohomology is pure by
\cite[Corollary 1.3.2]{HRVPurity}. The flag-bundle formula gives
purity of $H^*(Z)$ as well, so the pure-cohomology bounds
\eqref{betti:perverse-map-bound} apply to both maps.

Let $y_{p,a,b}$ be the normalized Chern roots of the refined block
and set
\[
 \Delta_\mu=\prod_{p,a}\prod_{b<b'}(y_{p,a,b}-y_{p,a,b'}).
\]
The Euler class of $T_\pi^*$ is $\epsilon\Delta_\mu$, where
$\epsilon\in\{1,-1\}$ depends only on the flag convention.  Define
\begin{equation}\label{betti:AB}
 A=\pi_*i^*,\qquad B=i_*\pi^*.
\end{equation}
Self-intersection and integration on the flag fibers give
\begin{equation}\label{betti:AB-scalar}
 AB=\delta_\mu\id,\qquad
 \delta_\mu=\pm\prod_{p,a}\mu^p_a!\ne0.
\end{equation}
Writing $M=M_{\mathrm{Dol},\mu}$, their cohomological degrees and
Tate twists are
\[
 A:H^k(X_0)\longrightarrow H^{k-2c}(M)(-c),\qquad
 B:H^k(M)\longrightarrow H^{k+2c}(X_0)(c).
\]
In centered perversity the shifts cancel.  In fact
\[
 \dim M_{\mathrm{Dol},\mu}=2N_\mu,\quad
 \dim Z=2N_\mu+c,\quad \dim X_0=2N_\mu+2c,
\]
so \eqref{betti:perverse-map-bound} gives $+c$ for $i^*,i_*$ and
$-c$ for $\pi^*,\pi_*$.  Both composites in
\eqref{betti:AB} preserve centered $P$.

For tautological polynomials, $B$ is multiplication by
$\epsilon\Delta_\mu$ after lifting the symmetric block polynomial.
It therefore raises Chern index by $c$.  Conversely, flag integration
is the ordinary divided difference
\begin{equation}\label{betti:flag-integration}
 \pi_*F=\pm\frac{\Alt_{\prod_{p,a}S_{\mu^p_a}}F}{\Delta_\mu},
\end{equation}
expressed as a polynomial symmetric in each block.  It lowers Chern
index by $c$.  Formula \eqref{betti:AB-scalar} also proves partial
tautological generation: express $Bv$ in full-flag generators and
apply $\delta_\mu^{-1}A$.

If $v$ has partial Chern index at most $b$, then $Bv$ has full index
at most $b+c$ and, by \eqref{betti:pc-full-zero}, perversity at most
$b+c-N_F=b-N_\mu$.  Apply $A$ to obtain one inclusion in
\eqref{betti:pc-formula}.  Conversely, if $v\in P_j$, then
$Bv\in P_j(X_0)$ has a tautological expression of index at most
$j+N_F$.  Applying $A$ lowers this to $j+N_\mu$, proving the reverse
inclusion. This proves Theorem \ref{betti:pc} using pullback,
regular Gysin, and flag integration.

\section{The weight filtration at finite-order unitary parameters}
\label{betti:weight-section}

We now compare the preceding normalization with the Betti mixed Hodge
structure.  Suppose that the distinct eigenvalues at each puncture
are of finite order and have modulus one.  Write them as
\begin{equation}\label{betti:unitary-weights}
 \xi_{p,a}=\exp(-2\pi i\alpha_{p,a}),\qquad
 \alpha_{p,a}=c_{p,a}/s_p\in\Q\cap[0,1).
\end{equation}
Let
\[
 \mathcal C=C[\sqrt[s_p]{p}:p\in D],\qquad
 \nu:\mathcal C\longrightarrow C
\]
be the proper root curve.  We use the convention that its root line
$\OO_{\mathcal C}(q_p)$ has character one and degree $1/s_p$.
The associated orbifold bundle has parabolic degree zero, so its
coarse degree is
\begin{equation}\label{betti:coarse-degree}
 d_0=-\sum_{p,a}\mu^p_a\alpha_{p,a}.
\end{equation}
The determinant condition makes this an integer.

\subsection{The finite-order correspondence and universal classes}

We use the nonabelian Hodge correspondence only on the stable locus.
The homeomorphism of coarse moduli spaces will be denoted by
\[
 \Psi:M_{\mathrm{Dol},\mu}^{\mathrm{top}}
                  \longrightarrow M_{B,\mu}(\xi)^{\mathrm{top}}.
\]
The comparison of universal classes requires a continuous family
construction, which we now describe.

First add three auxiliary root markings of orders at least two,
with trivial inertia and parabolic weight zero, and write
$\mathcal C^+$ for the resulting root curve.  This leaves the
moduli problems unchanged.  Indeed, a bundle with trivial inertia
at a new marking descends across that marking.  In an invariant
local frame, with $z=t^s$, an invariant regular differential is
$t^{s-1}h(t^s)\,dt=h(z)\,dz/s$, so regular Higgs fields descend as
well.  Finite-group averaging makes this descent compatible with
families.  Local systems descend by making the new inertia
generators act trivially.  The ordinary-point fiber, the original
inertia summands, and scalar automorphisms are preserved.

By \cite[Theorem~4.2, Remark~4.3, and Proposition~5.7]{bettiBehrendNoohi},
we may write
\[
 \mathcal C^+=[Y/\Gamma]
\]
with $Y$ a connected smooth projective curve and $\Gamma$ a finite group.
Here $Y\to\mathcal C^+$ is a representable finite \'etale
$\Gamma$-torsor; the map to the coarse curve may be ramified.
For genus zero the three new nontrivial root markings put us in
Case~C of the proof of that proposition.  No global finite-quotient
presentation of the original root curve is being assumed.

We check the harmonic-type hypothesis without using the
correspondence.  If $(E,\theta)$ is a stable degree-zero Higgs
bundle on $\mathcal C^+$, the first Harder--Narasimhan term of
its pullback to $Y$, if destabilizing, is $\Gamma$-invariant by
uniqueness and descends to a destabilizing Higgs subbundle of $E$.
Thus the pullback is semistable.  Its maximal polystable
slope-zero Higgs subbundle, or socle, is also $\Gamma$-invariant.
If it were proper, it would descend to a proper slope-zero
subbundle of $E$, contrary to stability.  The pullback is
therefore polystable.  Degree zero gives the vanishing of the
rational first Chern class, and higher Chern classes vanish on
a curve.  Thus the objects have harmonic type in the sense of
\cite[Definitions~9.1 and~9.6]{bettiSimpsonOrbifold}.

The correspondence and the coarse homeomorphism $\Psi$ now
follow from \cite[Theorem~9.7]{bettiSimpsonOrbifold}.
Proposition~9.9 of that reference, with $\lambda=0$, identifies
regular Higgs fields on the root curve with parabolic Higgs
fields whose residue is zero on every parabolic graded piece.
The total logarithmic residue is allowed to be strictly lowering.

\begin{lemma}\label{betti:universal-topological-comparison}
Under $\Psi$, the normalized topological characteristic classes
of the universal orbifold bundle and of its inertia multiplicity
bundles agree.  The scalar-normalizing class
$u=c_1(\mathcal E_x)/n$ also agrees on the common scalar-gerbe
model used to define these normalized classes.
\end{lemma}

\begin{proof}
Choose an ordinary point $x$ away from all markings, a lift
$y_0\in Y$, and its free $\Gamma$-orbit $O$.  Use frames at every
point of $O$.  Let $R_{\eta,O}$ denote the usual fine parameter scheme
of framed semiharmonic Higgs bundles, or of framed flat bundles,
on $Y$, for $\eta=\mathrm{Dol},\mathrm{DR}$.  In this proof we
work in its harmonic subspace, hence with polystable degree-zero
Higgs bundles or semisimple flat bundles.  The full parameter
schemes and their added-frame bundles have the usual analytic
topology; the framed representability and added-frame description
are also recorded in \cite[Theorem~6.5]{bettiSimpsonOrbifold}.

Write $R_{\eta,O}^{h}$ for the subspace on which there exists
\emph{one} harmonic metric making every frame at $O$ unitary.
Its value in the frame at $y_0$ fixes the harmonic metric
uniquely.  The requirement is not separate existence of a
possibly different metric for each frame.

The harmonic correspondence gives a homeomorphism
\[
 R_{\mathrm{Dol},O}^{h}\simeq R_{\mathrm{DR},O}^{h}.
\]
For completeness, the passage from one frame to the finite set
$O$ uses exactly the convergence argument of
\cite[Corollary~7.10, Lemma~7.13, and proof of Lemma~7.16]
     {bettiSimpsonModuliII}.
After the metric-preserving bundle identifications supplied
there, the operators converge on a fixed smooth bundle.
All the additional frames lie in finite products of $U(n)$,
so a common subsequence of them converges.  The operator-and-frame
convergence gives convergence in the usual fine parameter and
frame-bundle topologies by
\cite[Lemma~5.10, Corollary~5.11, and Theorem~5.12 and its proof]
     {bettiSimpsonModuliI}.
In particular, the compactness identifications and the standard
local trivializations of the universal family differ by maps
converging to the identity in $C^0$.  This controls evaluation
at all the finitely many points of $O$ simultaneously.
Separatedness identifies the limit with the prescribed framed
object.  Applying this to every
subsequence proves continuity, and the same argument in the
opposite direction proves the displayed homeomorphism.

We also need the universal bundles, rather than only the
parameter spaces.  Let $\mathcal V_\eta$ be the universal bundle
on $R_{\eta,O}^{h}\times Y$, with its usual topological bundle
structure.  Define $F_\eta^h$ to be the subset of its full frame
bundle consisting of one additional frame at $y\in Y$ which is
unitary for the uniquely normalized harmonic metric.  Initially
this is merely a subspace of the ordinary frame bundle; we do
not assume that the harmonic metrics form a continuous family.

The same metric-preserving convergence proves that
$F_\eta^h\to R_{\eta,O}^{h}\times Y$ is proper.  Namely, if
$(p_i,y_i)$ converges, pass to the fixed limiting smooth bundle
as above and choose a smooth unitary reference frame near the
limit of $y_i$.  An arbitrary unitary frame at $y_i$ is then
represented by a matrix in the compact group $U(n)$ and has a
convergent subsequence.  The operator-and-frame convergence
used above applies also to this frame: allowing $y_i$ to move
only introduces evaluation at convergent points in that local
trivialization.  The $C^0$ comparison with the standard universal
family trivializations in
\cite[Lemma~5.10, Corollary~5.11, and proof of Theorem~5.12]
     {bettiSimpsonModuliI}
shows that this convergence is in the ordinary full frame bundle.
Equivalently, one can allow the point of evaluation to vary by
base change to the product with $Y$ and use its tautological
section.  The limit is a frame for the prescribed limiting
object and is unitary for its normalized harmonic metric.
This proves sequential properness, hence properness here, since
the parameter and frame spaces are metrizable subspaces of
finite-dimensional analytic spaces.  It also proves closedness
of $F_\eta^h$ in the full frame bundle.

This properness supplies the omitted continuity check for the
metric.  In a local continuous complex frame, let $H_i$ be the
positive Hermitian matrix of the normalized harmonic metric
at $(p_i,y_i)$.  The columns of $A_i=H_i^{-1/2}$ form a unitary
frame.  Properness gives a convergent subsequence in the full
frame bundle.  Its limit $A$ is invertible and unitary for the
limiting metric, so
\[
 H_i=(A_iA_i^*)^{-1}\longrightarrow (AA^*)^{-1}=H.
\]
The same reasoning applies to every subsequence.  The metrics
are therefore continuous, and $F_\eta^h$ is the usual continuous
$U(n)$-reduction of the universal frame bundle.

Repeating the two-direction convergence argument with this
additional, variable frame gives a homeomorphism
\[
 F_{\mathrm{Dol}}^h\simeq F_{\mathrm{DR}}^h
\]
over the preceding base homeomorphism times $Y$.  It commutes
with the right $U(n)$ action.  Associated bundles for the
standard representation consequently identify the entire
universal topological bundles on $Y$.  This step is what turns
pointwise harmonic correspondence into a comparison of
families on the whole curve.  Framed Riemann--Hilbert then gives
the same assertion on the Betti side; see
\cite[Theorem~7.1]{bettiSimpsonModuliII}.

The finite group $\Gamma$ acts by pullback on $Y$ and by
permutation of $O$.  All the preceding constructions commute
with this action and with changes of unitary frames.
A fixed point of the $\Gamma$ action on the fine multi-framed
space gives descent isomorphisms preserving the frames.
They are unique, since an automorphism preserving one frame is
the identity.  Their cocycle identities therefore follow from
uniqueness.  Conversely, a $\Gamma$-linearization and a frame at
$y_0$ give the compatible frames at all points of $O$.
The same normalized harmonic metric is $\Gamma$-invariant:
its pullback by a descent isomorphism is a harmonic metric
with the same value in a frame at $y_0$, hence is equal to it.
Thus restriction to the fixed subspaces is continuous descent,
not an inference from an equivalence of untopologized categories.

Restrict now to the fixed inertia type and to objects stable
on $[Y/\Gamma]$.  The resulting two harmonic framed spaces
are identified by a $U(n)$-equivariant homeomorphism; denote
their common space by $P$.  Here $U(n)$ changes the frame at
$x$, and hence all the compatible frames at $O$, diagonally.
The universal bundle identification just constructed is
$\Gamma$-equivariant, so it descends to an identification of
$U(n)$-equivariant topological orbifold bundles on
$P\times\mathcal C^+$.  Every inertia summand is the image of
the same finite-group isotypical projector in this bundle.
The identified bundles therefore include all inertia
multiplicity bundles.

We spell out the passage to the coarse spaces.  On the stable
locus the automorphisms are the scalars, and harmonic metrics
are unique up to a positive scalar.  Consequently each fiber
of $P\to M_\eta$ is $PU(n)$.  The compactness argument above,
applied after restriction to $Y$, shows that this map is proper
over compact subsets of $M_\eta$.  Thus
$P/PU(n)\simeq M_\eta$ with its usual topology, as in
\cite[Lemma~7.17]{bettiSimpsonModuliII} and
\cite[proof of Theorem~8.8]{bettiSimpsonOrbifold}.
Let $R_{\eta,\Gamma}^{\mathrm{st}}$ be the ordinary complex-framed
space for the stable descended objects.  It is a
$PGL_n(\C)$-torsor over the stable coarse space.  The continuous
inclusion $P\to R_{\eta,\Gamma}^{\mathrm{st}}$ induces, by the
quotient topology just proved, a continuous section of
$R_{\eta,\Gamma}^{\mathrm{st}}/PU(n)\to M_\eta$.
The space $P$ is the pullback of the principal $PU(n)$-bundle
$R_{\eta,\Gamma}^{\mathrm{st}}\to
 R_{\eta,\Gamma}^{\mathrm{st}}/PU(n)$ along this section.
Thus $P\to M_\eta$ is a continuous $PU(n)$-reduction.

Use the common Borel construction
\[
 \mathscr H=EU(n)\times_{U(n)}P.
\]
The equivariant inclusions and the group inclusion
$U(n)\hookrightarrow\GL_n(\C)$ give the actual pullback maps
\[
 \jmath_\eta:\mathscr H\longrightarrow
 E\GL_n(\C)\times_{\GL_n(\C)}R_{\eta,\Gamma}^{\mathrm{st}}.
\]
These are the classifying-space maps of the continuous quotient
stack maps
$[P/U(n)]\to[R_{\eta,\Gamma}^{\mathrm{st}}/\GL_n(\C)]$.
The latter quotient presents the original stable complex moduli
stack.  Its universal bundle pulls back to the associated bundle
constructed above from the $U(n)$-equivariant bundle on $P$;
the same holds for every inertia multiplicity bundle.
The maps $p_\eta:\mathscr H\to M_\eta$ have fiber $BU(1)$.
With the standard universal-bundle convention, the central
$U(1)$ acts with weight one on the ordinary-point fiber and
on each inertia multiplicity bundle, on both sides of the
comparison.  The identified universal bundles on $\mathscr H$
therefore give the same class
$u=c_1(\mathcal E_x)/n$, whose restriction to $BU(1)$ is its
standard degree-two generator.  Rational Leray--Hirsch gives
\[
 H^*(\mathscr H,\Q)\simeq H^*(M_\eta,\Q)[u],
\]
so $p_\eta^*$ is injective.  This use of a common Borel model
does not assert an equivalence of all semistable topological
moduli stacks.  The replacement of scalar $\C^*$ by $U(1)$
preserves the class $u$, since its positive-real factor is
contractible.

The two pulled-back Chern characters and the class $u$ are
equal, so the pulled-back expressions
$e^{-u}\ch(\mathcal E)$ and
$e^{-u}\ch(\mathcal V_{p,a})$ are equal as well.
The normalized coarse classes are detected by the injective
maps $p_\eta^*$, and $p_B=\Psi\circ p_{\mathrm{Dol}}$ under
the common construction.  This proves their equality under
$\Psi$.  Descending away the auxiliary trivial-inertia roots
preserves these identities, and proves the lemma for the
original root curve.
\end{proof}

This argument compares topological bundles and their rational
characteristic classes.  The mixed Hodge weights on the Betti
side are supplied by the algebraic restriction map and the
tautological weight theorem below.

\subsection{An algebraic finite-cover map on the entire Betti stack}

The Betti moduli stack is a scalar $\Gm$-gerbe over its smooth
irreducible-character space.  On the stack, evaluation at an ordinary
point gives an algebraic rank-$n$ bundle.  Its class
$u=c_1(\mathcal E_x)/n$ restricts to the standard generator of
$H^2(B\Gm)$, and is a Tate class of weight two.  Rational
Leray--Hirsch for this gerbe gives
\begin{equation}\label{betti:gerbe-LH}
 H^*(\mathcal M_B,\Q)=H^*(M_B,\Q)[u]
\end{equation}
compatibly with mixed Hodge structures.  This follows by filtering
the Leray complex by powers of the global class $u$, whose restrictions
give a basis of the cohomology of every fiber.  The normalized
expressions \eqref{betti:normalization} are the elements invariant
under the scalar-gerbe coaction and hence lie in the coarse factor.

For the finite-cover, transfer, and coarse/root calculations in the
remainder of this section, we use the augmented root curve
$\mathcal C^+$ constructed above and abbreviate it again by
$\mathcal C$.  The coarse curve $C$ is unchanged.  In these
calculations $D$ includes the auxiliary root markings;
their orders remain fixed, their inertia is required to be trivial
on the moduli space under consideration, and their sole nonzero
isotropy block is the character-zero block of rank $n$.
Thus their parabolic weight is zero, and adding them changes
neither $d_0$ nor $N_\mu$.  At the start of
Section~\ref{betti:constancy-section}, the marking and profile
notation again refers to the original punctures and profiles;
the auxiliary parameters are never varied.

To justify this temporary notation, let
$\rho:\mathcal C^+\to\mathcal C_{\mathrm{orig}}$
forget the auxiliary roots.  Rationally,
$R\rho_*\Q\simeq\Q$: at a new root marking the additional
topological fiber is the classifying stack of a finite group, whose positive
degree rational cohomology vanishes.  Hence $\rho$ induces the
canonical rational cohomology and homology identifications,
compatible with the maps to $C$.  On the locus of trivial new
inertia, the universal bundle is the pullback of the original
one; the original inertia summands and the ordinary-point
normalizing class are also preserved.  The same identities hold
for families by the descent proved above.  In the subsequent
coarse/root formula, every auxiliary term has character $c=0$
and therefore coefficient $c/s_p=0$.

We now take $C'=Y$ and use the actual finite \'etale
$\Gamma$-torsor of degree $a=|\Gamma|$,
\begin{equation}\label{betti:finite-cover}
 f:C'=Y\longrightarrow\mathcal C=\mathcal C^+.
\end{equation}
Restriction is defined on the entire local-system stack of this
augmented curve:
\begin{equation}\label{betti:restriction-stack}
 R_f:\Loc_{\GL_n}(\mathcal C)\longrightarrow\Loc_{\GL_n}(C').
\end{equation}
After applying this map and the transfer identity, we restrict
to the prescribed original local monodromies and to trivial
inertia at the auxiliary markings.  This locus is identified with
the original Betti moduli problem by $\rho$.  The map obtained
by composing $f$ with $\rho$ is not used as an \'etale cover.
The restriction morphism \eqref{betti:restriction-stack} is algebraic
on the entire representation stacks.
Choose finite presentations of the two fundamental groups.  Every
generator of the covering group is a word in the base generators,
so restriction is given by regular matrix-word functions on
representation schemes, equivariant for simultaneous conjugation.
An irreducible representation may become reducible upon restriction;
the target of \eqref{betti:restriction-stack} includes those
representations.

\subsection{The homogeneous weights of orbifold tautological classes}

We recall and explain the precise universal-class weight statement
\cite{Shende}.  For a topological space $Y$ with a finite model,
the Betti local-system stack has universal classes
\[
 \int_\gamma\eta\in H^{2k-j}(\Loc_G(Y)),\qquad
 \gamma\in H_j(Y,\Q),\quad \eta\in H^{2k}(BG,\Q)
\]
when $\eta$ is a characteristic class.  They lie in
\begin{equation}\label{betti:shende-weight}
 F^k\cap\overline{F^k}\cap W_{2k}.
\end{equation}
Thus each nonzero rational such class defines a copy of $\Q(-k)$
in the indicated cohomology group.  The statement concerns the
entire local-system stack, without stability restrictions.

Here is the reason for the degree-independent weight in
\eqref{betti:shende-weight}.  Replace $Y$ by a finite simplicial
model and use the constant simplicial algebraic scheme whose
components in each simplicial degree are points indexed by that
model.  Its cochain complex has weight zero.  Evaluation of a
local system on the vertices and transport on the edges gives an
algebraic simplicial evaluation to $BG$.  The Chern class on $BG$
has type $(k,k)$ and weight $2k$; its pullback has these same bounds
in the simplicial mixed Hodge complex.  Pairing with a degree-$j$
topological cycle changes cohomological degree by $j$, while the
cochain factor being paired has weight zero.  It therefore does not
change the weight or the two Hodge bounds.  Simplicial descent gives
\eqref{betti:shende-weight}.  Finally, on $W_{2k-1}$ the two bounds
$p,q\geq k$ are incompatible with $p+q\leq2k-1$, so a nonzero
rational class satisfying them is a pure Tate class of weight $2k$.

Apply this result on $C'$ and pull back algebraically by
\eqref{betti:restriction-stack}.  Rational homological transfer for
\eqref{betti:finite-cover} satisfies
\[
 f_*f^!=a\id:H_*(\mathcal C,\Q)\longrightarrow H_*(\mathcal C,\Q).
\]
Naturality of the universal bundle consequently gives
\begin{equation}\label{betti:transfer-taut}
 \int_\gamma\ch_k(\mathcal E_{\mathcal C})
  =\frac1a R_f^*
       \left(\int_{f^!\gamma}\ch_k(\mathcal E_{C'})\right).
\end{equation}
This proves the homogeneous Tate weight $2k$ for every orbifold
universal-curve component.  The algebraic pullback on representation
stacks preserves mixed Hodge structures.  The topological transfer
supplies the equality of
universal cohomology classes in \eqref{betti:transfer-taut}.

The eigenbundle at a marking is algebraic on the fixed-monodromy
stack: it is the image of the polynomial spectral projector
\[
 \prod_{b\ne a}\frac{M_p-\xi_{p,b}\id}{\xi_{p,a}-\xi_{p,b}}.
\]
Its $k$th Chern class is therefore a Tate class of weight $2k$.
Normalization by $e^{-u}$ preserves this statement at total Chern
index $k$, since $u^r\ch_{k-r}$ has weight $2r+2(k-r)=2k$.
The normalized invariant classes descend via
\eqref{betti:gerbe-LH}, which is an identity in mixed Hodge
structures.  All normalized orbifold and block generators on the
coarse Betti space are thus homogeneous of the required weight.

\subsection{The coarse/root comparison is triangular}

The Dolbeault generators in Theorem \ref{betti:pc} use the coarse
curve bundle, while \eqref{betti:transfer-taut} uses the orbifold
bundle.  We compute their difference.  Let $\mathcal E_0=\nu_*\mathcal E$
and let $\mathcal V_{p,c}$ denote the multiplicity bundle of character
$c$, with $0\leq c<s_p$.  On a local root chart the map
$\nu^*\mathcal E_0\to\mathcal E$ is injective.  For a character-$c$
summand, its quotient has a filtration with $c$ factors supported
on the root gerbe.  Rationally, the characters of a finite group
have Chern character equal to their ranks and the normal character
has first Chern class zero.  The root gerbe has divisor class
$[q_p]=\nu^*[p]/s_p$.  The local filtration and the pushforward
formula therefore give
\begin{equation}\label{betti:coarse-root-ch}
 \ch(\mathcal E)=\nu^*\ch(\mathcal E_0)
   +\sum_{p,c}\frac c{s_p}\nu^*[p]\ch(\mathcal V_{p,c}).
\end{equation}
For example, the formula for the root line itself is
$\ch(\OO(cq_p))=1+(c/s_p)\nu^*[p]$; higher curve powers vanish.
The same equality holds after multiplication by $e^{-u}$.

Point components away from $D$ and components paired with
$H^1(C)$ are unchanged.  The integrated curve component satisfies
\begin{equation}\label{betti:triangular-ch}
 \int_{\mathcal C}\ch_k^{\mathrm{nor}}(\mathcal E)
  =\int_C\ch_k^{\mathrm{nor}}(\mathcal E_0)
    +\sum_{p,c}\frac c{s_p}
                      \ch_{k-1}^{\mathrm{nor}}(\mathcal V_{p,c}).
\end{equation}
The right-hand correction has smaller Chern index.  The two sets of
generators are related by inverse triangular substitutions, and so
define exactly the same increasing multiplicative filtration.
This is also why individual coarse generators need not be assigned
homogeneous Betti weight: for instance
$\int_Cc_1(\mathcal E_0)=d_0$ is a scalar of weight zero.  In index
one, \eqref{betti:triangular-ch} cancels this scalar against the
weighted isotropy ranks, consistently with orbifold degree zero.

\begin{proposition}\label{betti:wc}
At finite-order unitary generic parameters, the Betti character
variety is Hodge--Tate and
\begin{equation}\label{betti:wc-formula}
 C_bH^*(M_{B,\mu})=W_{2b}H^*(M_{B,\mu})
                         =W_{2b+1}H^*(M_{B,\mu}).
\end{equation}
Here $C$ is transported from the normalized coarse Dolbeault
generators by the bundle-compatible identification of
Lemma~\ref{betti:universal-topological-comparison}.
\end{proposition}

\begin{proof}
Theorem \ref{betti:pc} supplies generation.  The inverse triangular
change \eqref{betti:triangular-ch} replaces the generators by
homogeneous Tate orbifold and block generators of weight twice
their Chern indices, without changing $C$.

In a fixed cohomological degree only finitely many positive-degree
monomials are needed.  Give their free supercommutative algebra the
direct-sum mixed Hodge structure in which an index-$k$ generator is
$\Q(-k)$.  Evaluation into cohomology is a surjective morphism of
mixed Hodge structures.  Strictness for $W$ identifies its image
in weights at most $2b$ with the span of monomials of index at most
$b$.  All source weights are even and all source Hodge types are
diagonal.  The same holds for the quotient, proving
\eqref{betti:wc-formula} and the Hodge--Tate assertion.  This argument
allows odd cohomological degrees: a class paired with $H_1(C)$ can
have odd cohomological degree and still have even Tate weight.
\end{proof}

\begin{theorem}\label{betti:pw}
Let $g\geq0$, let the semisimple conjugacy classes have arbitrary
multiplicity partitions $\mu$, and assume their eigenvalues are
generic and of finite order on the unit circle.  Under tame
nonabelian Hodge theory, with degree
\eqref{betti:coarse-degree}, one has
\begin{equation}\label{betti:pw-formula}
 P_jH^*(M_{\mathrm{Dol},\mu})
   =W_{2(j+N_\mu)}H^*(M_{B,\mu})
   =W_{2(j+N_\mu)+1}H^*(M_{B,\mu}).
\end{equation}
The Betti cohomology is Hodge--Tate.  If the variety is nonempty, its
complex dimension is $d=2N_\mu$, and the corresponding compactly
supported assertion is obtained by Poincar\'e duality, including the
cohomological degree shift and Tate twist by $d$.
For an empty variety both cohomological assertions are zero identities.
\end{theorem}

\begin{proof}
Genericity excludes a proper subobject of parabolic degree zero:
the exponential of its parabolic degree would give the forbidden
proper-subprofile monodromy product.  Thus the weights are
numerically generic for this degree.  Theorem \ref{betti:pc} and
Proposition \ref{betti:wc} apply and give
\eqref{betti:pw-formula}.  For a smooth $d$-dimensional space, the
duality being used is
\[
 H_c^i(M)\simeq H^{2d-i}(M)^\vee(-d).
\]
In particular a weight-$w$ summand before duality becomes weight
$2d-w$. Under this pairing $P_jH_c^i$ is the annihilator of
$P_{-j-1}H^{2d-i}$. Since $d=2N_\mu$ and all Betti weights are even,
\[
 P_jH_c^i(M_{\mathrm{Dol},\mu})
       =W_{2(j+N_\mu)}H_c^i(M_{B,\mu})
       =W_{2(j+N_\mu)+1}H_c^i(M_{B,\mu}).
\]
This transports the perverse filtration across the topological
identification; it does not identify the two mixed Hodge structures.
\end{proof}

\section{Variation of all generic eigenvalues}
\label{betti:constancy-section}

For the fixed profile $\mu$, let $B_\mu$ be the open subset of
\begin{equation}\label{betti:determinant-torus}
 T_\mu=\left\{(\xi_{p,a})\in\prod_{p,a}\Gm:
             \prod_{p,a}\xi_{p,a}^{\mu^p_a}=1\right\}
\end{equation}
on which the eigenvalues at every puncture are distinct and every
proper same-rank subprofile has nonunit total product.  Let
$f:\mathcal X_\mu\to B_\mu$ be the family of geometric character
varieties.  Genericity makes the conjugation stabilizers precisely
the scalars; thus the usual representation quotient gives this
algebraic smooth family.  We establish constancy of the weights,
separately in each cohomological degree.

\begin{theorem}\label{betti:constancy}
For every $i,w$, the sheaf
\begin{equation}\label{betti:weight-lisse}
 \Gr_w^W R^if_!\Q_{\mathcal X_\mu}
\end{equation}
is a local system on $B_\mu$.  Its fibers are Hodge--Tate, with
locally constant Hodge numbers.  Consequently the compactly
supported mixed Hodge polynomial is constant on each nonempty
generic part of a connected component of $T_\mu$.
\end{theorem}

We use the fixed braid and walk construction of
\cite[\S\S5--8]{MellitToric}.  Its published local-constancy statement
varies the last full-flag eigenvalues with the earlier conjugacy
classes fixed.  We verify here that its strata and maps vary
algebraically when \emph{all} the earlier eigenvalues vary with fixed
multiplicities.

\subsection{A relative full-flag family at an identity puncture}

Add a final identity puncture. Put
$T_1=\{t\in(\C^*)^n:\prod_i t_i=1\}$, and let
$V\subset B_\mu\times T_1$ be the open locus where the enlarged
tuple, including the ordered eigenvalues $t$, is generic.
It contains $B_\mu\times\{(1,\ldots,1)\}$.
Here genericity imposes the proper-subprofile product exclusions
and permits repeated entries of $t$.
The Grothendieck--Springer family
$\mathcal X_{\mathrm{flag}}\to V$ is the geometric quotient
of tuples
\[
 (b,t,A_1,B_1,\ldots,A_g,B_g,M_1,\ldots,M_m,Y,F),
\]
where $M_p\in\mathcal C_p(b)$, $F$ is a full flag,
$YF_i\subset F_i$, the action of $Y$ on $F_i/F_{i-1}$ is $t_i$,
and
\[
 \prod_{i=1}^g[A_i,B_i]\prod_{p=1}^mM_p\,Y=I_n.
\]
The quotient is by simultaneous $\operatorname{PGL}_n$
conjugation. Write $f_{\rm flag}:\mathcal X_{\rm flag}\to V$
for the projection and $X_{\mathrm{flag},(b,t)}$ for its fiber.
At $t=(1,\ldots,1)$ the matrix $Y$ is unipotent; its closed
sublocus $Y=I_n$ is the full flag bundle over $\mathcal X_{\mu,b}$.
The preceding semisimple matrices have fixed block centralizers
\[
 L_p=\prod_a\GL_{\mu^p_a}
\]
and fixed associated parabolics.  All their Bruhat index sets and
unipotent dimensions are consequently independent of the parameters.

Let $B_n\subset\GL_n$ be the upper triangular Borel,
$T_n$ its diagonal torus, $U_n$ its unipotent radical, and
$Z_n$ the scalar center.  Put $c_n=\dim U_n=\binom n2$.
Let $\mathcal R_{B_n}$ be the relative representation space
with the final flag fixed to the standard flag.  Its last
matrix has the unique form $Y=ut$, with $u\in U_n$, and its
relation is
\begin{equation}\label{betti:standard-flag-relation}
 \prod_{i=1}^g[A_i,B_i]\prod_{p=1}^mM_p\,u=t^{-1}.
\end{equation}
The defining equations hold over all of $V$, including
$t=(1,\ldots,1)$.

Genericity makes every tuple irreducible, so
$\mathcal R_{B_n}\to\mathcal X_{\rm flag}$ is a principal
$B_n/Z_n$ bundle.  This bundle is Zariski locally trivial.
Indeed, $B_n/Z_n$ is an extension of a split torus by a
unipotent group filtered by additive groups.  Torus torsors
are locally products of line-bundle frame torsors; after
trivializing them on affine opens, the successive additive
torsors split by vanishing of quasi-coherent first cohomology.
Define
\begin{equation}\label{betti:affine-cover}
 \widetilde{\mathcal X}_{\rm flag}
       =\mathcal R_{B_n}/(T_n/Z_n),\qquad
 \epsilon:\widetilde{\mathcal X}_{\rm flag}
       \longrightarrow\mathcal X_{\rm flag},\qquad
 \widetilde f=f_{\rm flag}\epsilon.
\end{equation}
The local trivializations identify the fiber of $\epsilon$
with $B_n/T_n\simeq U_n\simeq\A^{c_n}$.  Thus $\epsilon$ is a
Zariski locally trivial affine-space bundle of rank $c_n$ on
the entire parameter space $V$.

\subsection{Uniform puncture and walk strata}

\begin{proposition}\label{betti:relative-strata}
The family
$\widetilde f:\widetilde{\mathcal X}_{\rm flag}\to V$
has a finite filtration
$\varnothing=Z_{-1}\subset Z_0\subset\cdots\subset Z_s
=\widetilde{\mathcal X}_{\rm flag}$
by relative closed subvarieties such that,
for $f_a:Z_a\setminus Z_{a-1}\to V$, every
$\mathcal H^i(Rf_{a!}\Q)$ is a local system with constant
Tate weight gradeds.
\end{proposition}

\begin{proof}
Here and below a model for a handle includes its torus surface factor.  When
$g>0$ the fixed model is the convolution of braid factors and the marked
surface factors of \cite[\S7.4, especially (7.9)--(7.10) and Remark 7.6]
{MellitToric}.  It is not necessary to identify it with an ordinary positive
braid variety alone.  For example, at rank one each handle still contributes
two multiplicative coordinates.

Put $R=\mathcal O(V)$.  All of the following changes of coordinates are made
over this ring.  For a puncture, the conjugacy family is
$B_\mu\times G/L_p$: its inverse identification with the matrix family is
algebraic by the spectral projectors, because all differences of distinct
block eigenvalues are units on $B_\mu$.  Choose the fixed parabolic containing
$L_p$ and its unipotent radical $N_p$.  In a root coordinate $x_\rho$, ordered
by root height, the map
\begin{equation}\label{betti:unipotent-change}
 z\longmapsto C_p^{-1}zC_pz^{-1}
\end{equation}
has the form
\[
 x_\rho\longmapsto
       \bigl(\rho(C_p)^{-1}-1\bigr)x_\rho+
       Q_\rho((x_\eta)_{\operatorname{ht}(\eta)<\operatorname{ht}(\rho)}).
\]
The choice of $\rho$ or its inverse only changes the displayed ratio.
Every coefficient of $x_\rho$ is a unit: a root of $N_p$ joins different
eigenvalue blocks.  Recursive substitution gives the inverse over $R$.
The other puncture changes use multiplication in fixed unipotent groups,
fixed permutations, and diagonal conjugation.  They are relative algebraic
isomorphisms as well.

For a handle, use its two fixed Bruhat indices $(\sigma,\tau)$, and write its
two torus coordinates as $a,b\in T_n$.  After the unipotent factors have
been moved as in \cite[\S7.4]{MellitToric}, the intervening torus factor is
\[
       \tau^{-1}(a)\,b\,a^{-1}\,\sigma^{-1}(b^{-1}).
\]
This expression and all its changes of coordinates have no puncture
eigenvalue parameter.  It is the moment map of the fixed marked surface
associated to $(\sigma,\tau)$, inserted between the four braid factors.
The complete handle contribution, including these four factors, is
equivariant for the identity permutation: its permutation is
\[
 (\sigma\tau)(\tau^{-1}\sigma^{-1}\tau\sigma)
                  (\sigma^{-1}\tau^{-1})=1.
\]
Gluing all handles and puncture
factors therefore gives a fixed convolution model of total permutation
$1$.  All varying puncture eigenvalues occur only in its target
\begin{equation}\label{betti:diagonal-target}
       C_\pi(b,t)=t^{-1}\prod_p\pi_p(C_p(b)^{-1}).
\end{equation}
This argument uses the upper-triangular variable $Y=ut$ already present in
the full-flag family.  No inverse of
$u\mapsto utu^{-1}t^{-1}$ is used near $t=1$.

For each fixed first-stage Bruhat choice, record the Bruhat cells of the
successive partial products in the convolution model.  Torus factors
preserve these cells.  The resulting finite walk map is algebraic as a map
to the finite Bruhat stratification, with closed inverse images of lower
sets.  The first-stage maps have the same property.  Refining these two
finite stratifications lexicographically and choosing a linear extension
gives a finite closed filtration.  Make the target pullback over $V$ before
descending by the residual torus.  On this generic pullback the quotient is
a torsor for $T_n/Z_n$, so invariant closed subsets descend to closed
subsets.  This proves the claimed closed filtration on
$\widetilde{\mathcal X}_{\rm flag}$, uniformly over $V$.

\paragraph{The permutation of the individual toric walk surface.}
The total equivariance permutation of the complete convolution must also
be compared with the boundary permutation after the walk reduction.
Read the factors in the order of multiplication used in the walk,
adjoining each new factor on the left.  Write $p$ for the current Bruhat
index and $\Pi$ for the equivariance permutation of the current partial
convolution.  The toric surface accumulated by the walk has permutation
\[
                         \theta=p^{-1}\Pi.
\]
For braid factors this is the induction in
\cite[Corollary 5.25]{MellitToric}: an up or down step changes
$(p,\Pi)$ to $(\tau_i p,\tau_i\Pi)$ and introduces no toric piece,
whereas a stay step leaves $p$ unchanged and introduces the elementary
toric piece with permutation $p^{-1}\tau_i p$.

The same invariant is preserved by a diagonal surface factor.  Let
$h:S\to T_n$ be its moment map and $\pi_S$ its equivariance permutation.
For a partial Bruhat factorization $F=u p d v$, with $d\in T_n$, one has
\[
 h(x)F=\bigl(h(x)u h(x)^{-1}\bigr)
                   p\,\bigl(p^{-1}(h(x))d\bigr)v.
\]
Thus its insertion leaves the Bruhat index $p$ unchanged and relabels
the surface by $p^{-1}$.  Its toric permutation is consequently
$p^{-1}\pi_Sp$.  The convolution rule for equivariance therefore gives
\[
 \theta_{\rm new}
   =(p^{-1}\pi_Sp)\theta
   =p^{-1}\pi_S\Pi
   =p^{-1}\Pi_{\rm new},
\]
as required.  These relabelings are fixed on each walk and are independent
of all eigenvalue parameters.

At the endpoint, the target equation makes the complete matrix product
upper triangular: it is an upper-unipotent factor times the diagonal
target $C_\pi(b,t)$.  The identity is the Bruhat index of the Borel,
so $p_{\rm final}=1$.  The complete convolution has
$\Pi_{\rm total}=1$ by the puncture-pair cancellation and the complete
handle calculation above.  Hence the individual toric walk surface has
\[
             \theta_{\rm final}
                 =p_{\rm final}^{-1}\Pi_{\rm total}=1.
\]
Its boundary permutation is therefore the identity.  Combined with the
fact that every boundary circle carries marked points, this is exactly
the assertion needed to conclude that each boundary circle has one black
point and that $\psi(e_i)$ traverses that entire circle once.

For a walk in the complete convolution model let $(\Sigma,A)$ be its glued
marked surface and put $\Lambda=H_1(\Sigma,A;\mathbb Z)$.  The handle pieces
are included in this definition of $\Sigma$.  These are the marked surfaces
of \cite[Definition 6.1]{MellitToric}: every component has boundary and every
boundary component has alternating black and white marked points.  The
elementary braid pieces satisfy this condition.  A handle piece is the
finite cover of a once-punctured torus in \cite[Proposition 7.4]{MellitToric};
each component covers the base and each boundary circle covers its boundary
circle, hence contains preimages of both marked points.

Only the prescribed convolution gluing of \cite[\S6.3, Proposition 6.5]
{MellitToric} is used.  It identifies the outgoing boundary arc at black
point $i$ on the left with the incoming arc at black point $i'$ on the
right, retaining the identified point as a black boundary point.  The
resulting marked set is precisely the right-hand set $A'$; all of its
points remain on the boundary.  Each left component has such a gluing
point and hence joins a component carrying a retained point of $A'$;
each right component already carries one.  Thus every resulting component
meets $A'$.  The remaining boundary arcs still alternate black and white
vertices.  Induction over the convolution excludes unmarked closed
components; this is not a claim about arbitrary gluing of surfaces.

The torus moment map has,
up to a fixed sign translate, cocharacter homomorphism
\begin{equation}\label{betti:surface-boundary}
 \partial:\Lambda\longrightarrow
 \ker\bigl(\mathbb Z^A\longrightarrow H_0(\Sigma;\mathbb Z)\bigr).
\end{equation}
This follows by gluing the elementary braid and handle surface pieces:
their lattice maps are relative boundaries, and the boundary homomorphism
commutes with gluing.  If $\Sigma$ is disconnected, choose one proper
union of components.  The target equation on its marked points is the
product-one equation for a same-rank proper selection of eigenvalues at
each original puncture and at the final puncture.  For an elementary braid toric piece the product of its signs on
its two labels is the sign of its transposition.  A handle piece has
no sign translate; on a union of its covering components its boundary
permutation is a commutator and has sign one.  Transporting the label
sets through the fixed relabelings and multiplying gives the sign of
the complete permutation on the chosen union.  That permutation is
the identity, so this product of signs is one.
The defining genericity of $V$ excludes this equation.

For connected $\Sigma$, relative homology gives the integral exact sequence
\[
 0\longrightarrow H_1(\Sigma;\mathbb Z)
 \longrightarrow\Lambda\xrightarrow{\partial}
 \mathbb Z^A_0\longrightarrow0,
 \qquad
 \mathbb Z^A_0=\ker\bigl(\mathbb Z^A\xrightarrow{\sum}\mathbb Z\bigr).
\]
In particular $\partial$ is surjective as a homomorphism of integral
lattices.  The scalar subgroup is the entire stabilizer of the gauge
torus.  This can also be seen directly: its characters on the nonzero
coordinates are differences of vertex coordinates, and a spanning tree
of the connected graph makes all vertex coordinates equal.  A spanning
tree generates the primitive type-$A$ root lattice, so there is no
additional finite stabilizer.

For completeness, saturation after the quotient can be read from surface
homology.  Let $\bar\Sigma$ be obtained by capping all boundary components.
The permutation of a marked surface sends each black point to the next
black point along its boundary.  Its cycles therefore correspond exactly
to the boundary components.  Since the total permutation is $1$, each
boundary component contains exactly one black point $a_i$.  The gauge map
$\psi$ sends $e_i$ to the boundary path from $a_i$ to its next black point;
in this case that path traverses the entire boundary circle once.  Thus
$\psi(e_i)$ is its oriented fundamental cycle, up to the common choice of
clockwise versus counterclockwise orientation.  All boundary circles occur,
so the gauge image in $H_1(\Sigma;\mathbb Z)$ is exactly the image of
$H_1(\partial\Sigma;\mathbb Z)$, not merely a finite-index sublattice.  Moreover,
\[
 H_1(\Sigma;\mathbb Z)/\operatorname{im}H_1(\partial\Sigma;\mathbb Z)
       \simeq H_1(\bar\Sigma;\mathbb Z)
\]
is free.  Dividing by the effective gauge torus consequently leaves the
integral exact sequence
\[
 0\longrightarrow H_1(\bar\Sigma;\mathbb Z)
 \longrightarrow\Lambda/\operatorname{im}\psi
 \longrightarrow\mathbb Z^A_0\longrightarrow0.
\]
Its right-hand term is free, so choose an integral splitting once for
each of the finitely many walks.  The induced torus map is a product
projection.  Its pullback by $C_\pi:V\to T_1$ is therefore a product of
$V$ with a fixed torus, after undoing the fixed sign translate.
The affine factors descend as affine-space bundles of their fixed ranks;
their compact-support direct images are given by their canonical traces.
Thus a stratum with affine rank $a$ and torus rank $b$ has
\[
 Rf_{a!}\mathbb Q\simeq
 \mathbb Q_V\otimes R\Gamma_c((\mathbb C^*)^b,\mathbb Q)(-a)[-2a]
\]
in the derived category with its mixed Hodge structure.  This is an
isomorphism of relative objects and is preserved by parameter base change.

\end{proof}

\subsection{Localization in mixed Hodge modules}

Use the actual localization triangles for the closed filtration just
constructed.  If two terms of a triangle have locally constant ordinary
cohomology sheaves, the long exact cohomology sequence expresses each
cohomology sheaf of the third as an extension of a kernel and a cokernel
of maps of local systems.  It is again a local system.  In mixed Hodge
modules these are smooth objects, equivalently admissible variations
shifted by $\dim V$, and are closed under subquotients and extensions.
The strict weight filtration therefore gives local systems on every
weight grade.  In this statement the weight index for a smooth Hodge
module is reduced by $\dim V$ to obtain the fibre-weight convention.
All boundary maps are included in the localization triangles; no
degeneration of a spectral sequence is asserted or needed.

For the affine-space bundle \eqref{betti:affine-cover}, the
smooth trace is a canonical isomorphism
\begin{equation}\label{betti:affine-trace}
 R\epsilon_!\Q_{\widetilde{\mathcal X}_{\rm flag}}
                 (c_n)[2c_n]
       \xrightarrow{\ \sim\ }\Q_{\mathcal X_{\rm flag}}.
\end{equation}
On a trivializing open it is the trace
$H_c^{2c_n}(\A^{c_n},\Q)(c_n)\to\Q$; all other compact
fiber cohomology groups vanish.  Complex orientation makes these
traces agree on overlaps.  The map is defined in mixed Hodge
modules, and compact-support base change identifies every
parameter pullback with the trace of the pulled-back bundle.
Consequently
\begin{equation}\label{betti:flag-from-cover}
 Rf_{{\rm flag}!}\Q_{\mathcal X_{\rm flag}}
 \simeq
 R\widetilde f_!\Q_{\widetilde{\mathcal X}_{\rm flag}}
                  (c_n)[2c_n].
\end{equation}
The original full-flag family therefore has the same
local-constancy and Tate assertions, with this explicit shift
and twist.

\subsection{Relative Springer sign extraction}

Here is an explicit relative construction of the sign identification.
Let $\mathscr N_n$ be the variety of all unipotent matrices, let
$\pi_n:\widetilde{\mathscr N}_n\to\mathscr N_n$ be its Springer flag
resolution, and let $i_1:\{I_n\}\hookrightarrow\mathscr N_n$.
In the usual Springer normalization the universal sign summand is
\[
 \bigl(R\pi_{n*}\mathbb Q_{\widetilde{\mathscr N}_n}\bigr)^{\mathrm{sgn}}
       \simeq i_{1*}\mathbb Q[-2c_n](-c_n).
\]
The morphism is restriction to the identity fibre followed by integration
along its flag variety, as in \cite[Proposition 8.5]{MellitToric}; its Tate
twist is the top class of that flag variety. To obtain the action in
mixed Hodge modules, start with the finite \'etale regular-semisimple
Grothendieck cover. Its deck action preserves the variation of type
$(0,0)$. Smallness identifies its direct image with the intermediate
extension, so the action extends in pure Hodge modules. Proper base
change to the nilpotent cone gives the restriction-normalized Springer
action; translate by $x\mapsto I_n+x$ to the unipotent variety
\cite[\S2.5 and \S\S3.4--3.5]{SpringerAction}.
Restriction to the identity and integration over the flag
variety are morphisms in mixed Hodge modules \cite{SaitoMHM}.
Apply this morphism to the image of the genuine idempotent
$e_{\mathrm{sgn}}=(n!)^{-1}\sum_{w\in\mathfrak S_n}
\mathrm{sgn}(w)w$ in that category. Its underlying rational
map on this summand is the isomorphism of
\cite[Proposition 8.5]{MellitToric}. Conservativity therefore
gives the displayed isomorphism of mixed Hodge modules.
These constructions are conjugation-equivariant, giving the same
action and map in the equivariant category.

Let $\mathcal R_{\rm uni}$ be the framed representation family over
$B_\mu$ with the final matrix unipotent.  The map
$\mathcal R_{\rm uni}\to\mathscr N_n$ sends a tuple to that matrix.
The framed flag family at $t=1$ is its Cartesian pullback of $\pi_n$,
and the inverse image of $I_n$ is the original framed family.  Proper
base change pulls back the displayed universal isomorphism.  Since the
effective conjugation action is free, the equivariant isomorphism descends
to the geometric quotients.  Writing $\pi$ for the resulting flag map
and $i:\mathcal X_\mu\hookrightarrow\mathcal X_{\rm uni}$ for the
identity-monodromy inclusion gives, over the whole parameter base,
\[
 \bigl(R\pi_*\mathbb Q_{\mathcal X_{{\rm flag},1}}\bigr)^{\mathrm{sgn}}
       \simeq i_*\mathbb Q_{\mathcal X_\mu}[-2c_n](-c_n).
\]
Pushing to $B_\mu$ by compact supports yields
\[
 \bigl(Rf_{{\rm flag},1!}\mathbb Q\bigr)^{\mathrm{sgn}}
       \simeq Rf_!\mathbb Q[-2c_n](-c_n).
\]
Thus the comparison is an isomorphism of relative direct images, not
only an isomorphism independently chosen at each point.  The sign
idempotent is horizontal and weight preserving.  Together with the
affine trace and the preceding localization argument, this proves the
claimed local constancy when all the original eigenvalues vary.

In particular, on each fiber the normalization is
\begin{equation}\label{betti:springer-sign}
 H_c^i(X_{\mathrm{flag},(b,1)})^{\sgn}
       \simeq H_c^{i-2c_n}(\mathcal X_{\mu,b})(-c_n).
\end{equation}
The relative sign idempotent is
\[
 e_{\sgn}=\frac1{n!}\sum_{\sigma\in S_n}\sgn(\sigma)\,\sigma.
\]
Its image in each weight-graded local system is a local system.
Undoing the displayed shift and twist gives
\eqref{betti:weight-lisse}, with Tate fibers.

Each nonempty generic open in a component of $T_\mu$ is the
complement of finitely many proper character hypersurfaces in a
connected complex torus translate.  It is irreducible and connected.
The ranks of the local systems, and their Tate Hodge numbers, are
therefore constant on it.  This completes the proof of Theorem
\ref{betti:constancy}.

\section{Generic torsion parameters and the required degree}
\label{betti:torsion-section}

The comparison at finite-order unitary parameters reaches every
generic determinant component.  We record the exact statement,
including the numerical degree required in the Higgs realization.

\begin{theorem}\label{betti:torsion}
Every connected component of $T_\mu$ meeting $B_\mu$ contains a
generic finite-order unitary point.  Such a point can be chosen
with rational weights $\alpha_{p,a}\in[0,1)$ for which
\begin{equation}\label{betti:target-chi}
 S=\sum_{p,a}\mu^p_a\alpha_{p,a}\in\Z,\qquad
 d_0=-S,\qquad \chi_0=n(1-g)-S,
\end{equation}
and
\begin{equation}\label{betti:target-primitive}
 \gcd(n,\chi_0,(\mu^p_a)_{p,a})=1.
\end{equation}
More generally, in a chosen nonempty generic real weight chamber
relatively open in the age hyperplane $\mu\cdot\alpha=S$, they may avoid any prescribed
finite family of rational affine hyperplanes none of which contains
that age hyperplane.  In particular, for any fixed finite collection
of active profiles, these weights may simultaneously avoid every
proper parabolic-slope wall at auxiliary Euler characteristic $1$.
\end{theorem}

\begin{proof}
Let $d$ be the gcd of all positive entries of $\mu$.  The connected
components of \eqref{betti:determinant-torus} are
\begin{equation}\label{betti:component}
 T_{\mu,\zeta}=
 \left\{\prod_{p,a}\xi_{p,a}^{\mu^p_a/d}=\zeta\right\},
 \qquad\zeta\in\mu_d.
\end{equation}
Indeed, the exponent vector divided by $d$ is primitive, so its
kernel is a connected torus.  Each component is a torsion translate
of that kernel.

If $\zeta$ has order $e<d$, the integral subprofile
$\nu=(e/d)\mu$ has common rank $en/d$ strictly between zero and
$n$, and its eigenvalue product is $\zeta^e=1$.  Hence this
component has no generic points. Thus permissible components have
$\zeta$ of order $d$.

On a component that meets the generic open, the compact unitary
torus translate is Zariski dense.  Its torsion points are dense in
its ordinary topology.  Every excluded equal-eigenvalue or
proper-subprofile condition is a proper character equation on
this component.  Its intersection with the compact torus has
empty interior.  A finite union of these proper closed subsets
cannot fill that compact torus, so their complement contains a
relatively open set and hence a torsion point.  This gives a
generic finite-order unitary point in the required component.

The convention is $0\leq\alpha_{p,a}<1$: weight zero is allowed, weight
one is represented by zero, and an auxiliary identity marking has its
weight fixed at zero.  For the existential choice in
Theorem~\ref{betti:torsion}, choose the generic unitary point also outside
the loci $\xi_{p,a}=1$ for every unfixed coordinate that is nonconstant
on its determinant component.  This is possible by the same finite
proper-character avoidance argument.  With at least two unfixed
coordinates every coordinate is nonconstant: a coordinate character
cannot be proportional to the determinant exponent vector, which has
positive entries in all those coordinates.  If there is only one
unfixed coordinate, the determinant component is a point, and the
zero-dimensional case is treated directly.

The chosen point consequently has $0<\alpha_{p,a}<1$ in every
nonconstant coordinate.  A sufficiently small logarithm neighborhood
then gives a nonempty relatively open subset of the rational age
hyperplane $H_S$ inside the weight box.  No branch discontinuity is
crossed.  The additional chamber assertion is understood for a chamber
relatively open in $H_S$ after fixed auxiliary coordinates are omitted.
It does not assert avoidance of a hyperplane containing an imposed
boundary face merely because that hyperplane does not contain all of
$H_S$.  If a separate application prescribes such a face, the
noncontainment hypothesis must refer to the affine span of that face.
The finite active-slope wall argument and rational density apply to
the relative open chamber exactly as stated.  In the zero-dimensional
case a hyperplane not containing $H_S$ misses it, so no further
perturbation is needed.

\begin{equation}\label{betti:age-hyperplane}
 H_S=\{\alpha:\mu\cdot\alpha=S\}.
\end{equation}
Its component is fixed by
$\zeta=e^{-2\pi iS/d}$, so the preceding argument implies
$\gcd(S,d)=1$.  A coordinate corresponding to an auxiliary identity
marking is fixed at zero and may be omitted throughout.

Consider an active profile $\beta$ of common rank $r$ and a proper
subprofile $\beta'$ of common rank $0<r'<r$.  At auxiliary ordinary
Euler characteristic one, an equal-slope wall is
\begin{equation}\label{betti:active-wall}
 v\cdot\alpha=r'-r\chi',\qquad
 v=r\beta'-r'\beta,\quad\chi'\in\Z.
\end{equation}
At every puncture, $\sum_a v_{p,a}=0$.  If a nonzero wall contained
$H_S$, its normal would be a scalar multiple of $\mu$.  Taking the
coordinate sum at any varying puncture would give $0=an$, hence
$a=0$, a contradiction.  If $v=0$, the wall is empty: the equality
$r\chi'=r'$ has no integral solution for $0<r'<r$.  Auxiliary
identity coordinates already have $v$-coordinate zero, so omitting
them does not affect this argument.  If every original puncture has
one block, all these normals vanish and all the walls are empty.

In the bounded weight box there are only finitely many integers
$\chi'$ relevant to a fixed profile pair.  The given finite set
of active profiles therefore contributes finitely many proper
affine hyperplanes in $H_S$.  The original genericity exclusions
are also finitely many affine integer hyperplanes in this box.
Removing them leaves a nonempty relative open in $H_S$.  Adding any
prescribed finite family of rational affine hyperplanes that does
not contain $H_S$ preserves this conclusion.  Rational
points are dense in this rational affine hyperplane; choose one
inside the chosen ordering chamber.  It is a finite-order unitary
point and has all the required simultaneous avoidance properties.

Parabolic degree zero now forces exactly
\eqref{betti:target-chi}.  A proper equal-slope subbundle would have
an integral weighted subprofile sum and hence a product-one local
monodromy, contradicting genericity.  If an integer $h>1$ divided
$n$, $\chi_0$, and all the $\mu^p_a$, then it would divide
$S=n(1-g)-\chi_0$.  The proper subprofile $\mu/h$ would have
eigenvalue product $e^{-2\pi iS/h}=1$, another contradiction.
This proves \eqref{betti:target-primitive}.
\end{proof}

The auxiliary Euler characteristic one in
\eqref{betti:active-wall} chooses chambers for the finite active
coefficient construction. For the character variety in
Theorem \ref{main:hlrv}, positive-source degree transport is applied
to $\chi_0$ from \eqref{betti:target-chi}, followed by its canonical
vanishing-cycle realization. Theorem \ref{betti:constancy} carries
the resulting weight-graded numbers to every generic parameter in
that determinant component. Theorem \ref{betti:torsion} supplies
this construction in each component.

\section{Recovery of the mixed Hodge polynomial}
\label{main:recovery}

We now combine the root-curve primitive with the punctual calculation.
We retain Hodge classes until the two independent cohomological
indices have been recovered. The ordinary-curve argument has already
established this procedure in Section~\ref{sec:recovery}; we give
the formulas with all puncture data present.

\subsection{The full Hodge identity}

In each generic determinant component, choose finite-order unitary
eigenvalues as in Theorem~\ref{betti:torsion}, avoiding also the
finite active-profile walls of Lemma~\ref{root:active-weights}.
Write
$\xi_{p,a}=\exp(-2\pi\mathrm i\alpha_{p,a})$ with
$\alpha_{p,a}\in\Q\cap[0,1)$. Put
\[
 S=\sum_{p,a}\mu^p_a\alpha_{p,a}\in\Z,
 \qquad d_0=-S,
 \qquad\chi_0=n(1-g)-S,
 \qquad N=\frac12d_{\boldsymbol\mu}.
\]
Let $M$ be the corresponding stable strongly parabolic Higgs moduli
space of coarse degree $d_0$, and let $h:M\to\mathcal A$ be its
proper Hitchin morphism. By Theorem~\ref{betti:pw}, its cohomology
is identified with that of the Betti variety, with the specified
perverse and weight filtrations. Define
\begin{equation}\label{main:perverse-objects}
 P_i={}^{p}\!\mathcal H^i(Rh_*\Q_M[2N]),
 \qquad A_i=[R\Gamma_c(\mathcal A,P_i)].
\end{equation}
All sums over $i$ are finite.

For a symmetric series in the $m$ independent alphabets, let
$\operatorname{Coeff}_{\boldsymbol\mu}$ mean Hall pairing with
$\prod_p h_{\mu^p}[X_p]$. Equivalently, it is the coefficient
of the prescribed monomial of multiplicities $\mu^p$ in each
alphabet. These two descriptions agree because $h_\rho$ and
$m_\rho$ are dual for the Hall pairing. There is no factorial
in this coefficient operation.

Use $R$ for the formal rank variable in the root stable-pair series
$Z_{\mathrm{nil}}$. The Fock formula of
Theorem~\ref{root:nil-series}, followed by
Theorem~\ref{vert:macdonald}, is
\begin{equation}\label{main:nil-macdonald}
 Z_{\mathrm{nil}}(R,x;X_1,\ldots,X_m)
 =\sum_\lambda R^{|\lambda|}
       x^{-(g-1)\|\lambda\|^2}
       \prod_{b\in\lambda}\zeta_C(x^{h_b}\TT^{l_b})
       \prod_{p=1}^m\widetilde H_\lambda[X_p;x^{-1},x\TT].
\end{equation}
Here $\zeta_C$ is the full Hodge-class series
\eqref{rec:curve-zeta}. The root baseline and removed-point factors
have already canceled before this expression is formed.
The primitive theorem, with $\chi_0$ as above,
gives
\begin{equation}\label{main:primitive-identity}
 [R^n]\operatorname{Coeff}_{\boldsymbol\mu}\Log Z_{\mathrm{nil}}
 =\frac{x\TT^{-N}}{(1-x)(1-x\TT)}\sum_i(-x)^i A_i.
\end{equation}
This is Theorem~\ref{root:primitive}, after positive-source
transport to $\chi_0$ and application of the canonical critical
functor.

The coefficientwise finiteness proved for the positive source and
the full root-character bounds make both sides meaningful in the
same completed Grothendieck group. In any fixed rank and profile,
there are finitely many possible lower-rank decompositions and
perverse indices. The two nonnegative free indices in the scalar
primitive have a prescribed sum in a fixed power of $x$.

If $M$ is empty, the right side of
\eqref{main:primitive-identity} is zero. The hook substitution
below then gives $\mathbb H_{\boldsymbol\mu}=0$, so the formulas
hold with zero cohomology. In the separation of degrees that
follows, assume $M$ is nonempty.

\subsection{Separation of the two degrees}

The space $M$ is smooth semiprojective and $h$ is proper.
Apply the shared weight and duality calculation of
Subsection~\ref{rec:degree-recovery} to $(M,\mathcal A,N,P_i)$.
In particular $H_c^j(\mathcal A,P_i)$ is pure of weight $2N+i+j$.
If
\[
 F_{\boldsymbol\mu}(x)
 =x^{-1}\TT^N(1-x)(1-x\TT)
      [R^n]\operatorname{Coeff}_{\boldsymbol\mu}\Log Z_{\mathrm{nil}},
\]
then \eqref{main:primitive-identity} yields
\begin{equation}\label{main:weight-extraction}
 [H_c^j(\mathcal A,P_i)]
  =(-1)^{i+j}\Gr^W_{2N+i+j}
                          \bigl([x^i]F_{\boldsymbol\mu}(x)\bigr).
\end{equation}
The right side determines the pure Hodge structure, since the
category of pure polarizable Hodge structures of a fixed weight is
semisimple. Thus this extraction retains both $i$ and $j$.

The centered perverse objects in \eqref{main:perverse-objects}
correspond to the nonnegative perverse index $k$ by $i=k-N$.
Put
\begin{equation}\label{main:ordinary-perverse-piece}
 V_{D,k}=H^{D-N-k}(\mathcal A,P_{k-N}),
 \qquad \beta_{D,k}=\dim V_{D,k}.
\end{equation}
Since $\mathbb D P_i=P_{-i}(2N)$, Verdier duality gives
\begin{equation}\label{main:duality-index}
 V_{D,k}
 \simeq H_c^{N+k-D}(\mathcal A,P_{N-k})^\vee\otimes\TT^{2N}.
\end{equation}
The compact indices corresponding to $(D,k)$ are consequently
\[
 i_c=N-k,\qquad j_c=N+k-D,
 \qquad 2N+i_c+j_c=4N-D.
\]
By Theorem~\ref{betti:pw},
\begin{equation}\label{main:beta-betti}
 \beta_{D,k}
  =\dim\Gr^W_{2k}H^D(\mathcal M_{\boldsymbol\mu},\Q),
 \qquad
 H(\mathcal M_{\boldsymbol\mu};Q,u)
       =\sum_{D,k}\beta_{D,k}Q^ku^D.
\end{equation}
The Hodge--Tate property follows in the same theorem from the
normalized orbifold and flag Chern generators.

\subsection{The hook substitution}

Let $s$ denote the weight character of the half-Tate object,
so $\TT$ has character $s^2$. Then
\[
 \zeta_C(y;s)=\frac{(1-sy)^{2g}}{(1-y)(1-s^2y)}.
\]
Take this character only after \eqref{main:weight-extraction}.
As in \eqref{rec:hook-substitution}, work coefficientwise in rank
and alphabet degree in the rational-function field $\mathbb Q(x,s)$.
The substitution
\begin{equation}\label{main:substitution}
 x=z^{-2},\qquad s=zw
\end{equation}
also sends the two local Macdonald parameters $(x^{-1},xs^2)$
to $(z^2,w^2)$.  The box cancellation in
\eqref{rec:box-cancellation}, with $h=g-1$, cancels the baseline
in \eqref{main:nil-macdonald} partition by partition.  Thus the
resulting series is the rank-marked version of
$\Omega_{g,m}$ in \eqref{main:cauchy-series}.

If $E_c(P_i;s)$ is the alternating weight character of $A_i$,
multiplying the transformed primitive identity by
$(z^2-1)(1-w^2)$ gives
\begin{equation}\label{main:Hmu-perverse}
 \mathbb H_{\boldsymbol\mu}(z,w)
       =(zw)^{-2N}\sum_i(-z^{-2})^i E_c(P_i;zw).
\end{equation}
For the compact indices in \eqref{main:duality-index}, the total
sign is $(-1)^{i_c+j_c}=(-1)^D$ and the weight is $4N-D$.
Consequently
\begin{equation}\label{main:finite-Hmu}
 \mathbb H_{\boldsymbol\mu}(z,w)
 =\sum_{D,k}\beta_{D,k}(-1)^D
                      z^{2k-D}w^{d_{\boldsymbol\mu}-D}.
\end{equation}
All signs in the plethystic calculations are additive signs in
the lambda ring. An ordinary evaluation of the final rational
function at negative $z$ or $w$ is made after these calculations.

\subsection{Proof of the main theorem}

\begin{proof}[Proof of Theorem~\ref{main:hlrv}]
First consider the finite-order unitary parameters fixed above.
For each term of \eqref{main:finite-Hmu}, since $d=2N$ is even,
\[
 (u\sqrt Q)^d(-1)^D(\sqrt Q)^{2k-D}
       \left(-\frac1{u\sqrt Q}\right)^{d-D}
       =Q^ku^D.
\]
Thus
\begin{equation}\label{main:ordinary-formula}
 H(\mathcal M_{\boldsymbol\mu};Q,u)
 =(u\sqrt Q)^d\mathbb H_{\boldsymbol\mu}
                  \left(\sqrt Q,-\frac1{u\sqrt Q}\right).
\end{equation}
Smooth Poincare duality then gives
\[
 \begin{split}
 H_c(\mathcal M_{\boldsymbol\mu};Q,u)
 &=Q^du^{2d}
           H(\mathcal M_{\boldsymbol\mu};Q^{-1},u^{-1})\\
 &=(u\sqrt Q)^d
            \mathbb H_{\boldsymbol\mu}(Q^{-1/2},-u\sqrt Q).
 \end{split}
\]
Transposing every summation partition in
\eqref{main:cauchy-series} exchanges $z$ and $w$, since the
modified Macdonald transpose symmetry and the hook product
exchange simultaneously. It follows that
$\mathbb H_{\boldsymbol\mu}(z,w)
 =\mathbb H_{\boldsymbol\mu}(w,z)$.
The hook factors and the squared Macdonald parameters also give
$\mathbb H_{\boldsymbol\mu}(-z,-w)
 =\mathbb H_{\boldsymbol\mu}(z,w)$.
This proves \eqref{main:hlrv-formula} at the chosen parameters.

Theorem~\ref{betti:torsion} supplies such a generic finite-order
unitary point in every nonempty generic determinant component.
Theorem~\ref{betti:constancy} makes every compactly supported
weight-graded rank locally constant on that component. The same
argument, or the relative Hodge--Tate stratification used there,
keeps the off-diagonal Hodge numbers zero. Applying the formula
separately in each component proves it for every generic tuple.
The expression obtained is the same function of
$g,n,\boldsymbol\mu$ in each case, which proves eigenvalue
independence across the components as well.

Equation~\eqref{main:finite-Hmu} also proves the
polynomiality assertion. The ordinary cohomology of a smooth
affine variety of complex dimension $d$ vanishes above degree
$d$, and its weights in degree $D$ are at least $D$.
Thus $D\leq d$ and $2k\geq D$ whenever $\beta_{D,k}\ne0$.
Both exponents in \eqref{main:finite-Hmu} are nonnegative.
Replacing $z$ by $-z$ removes its sign, since
$(-1)^{D+2k-D}=1$. The coefficients are the nonnegative integers
$\beta_{D,k}$. This proves
$\mathbb H_{\boldsymbol\mu}(-z,w)\in\Z_{\geq0}[z,w]$.
If the variety is nonempty, its nonzero $H^0$ contributes a
positive multiple of $w^d$. No term has larger $w$-degree.
The symmetry in $z,w$ proves the asserted degree in both variables.
For a monomial $z^aw^b$ in $\mathbb H_{\boldsymbol\mu}$,
formula \eqref{main:hlrv-formula} has cohomological degree $d+b$
and weight $d-a+b$. Equality of these two degrees holds exactly
when $a=0$. Keeping precisely these terms gives
\eqref{main:pure-part}.
The empty case gives the zero polynomial by the same primitive
identity. The displayed ordinary and compact formulas show
directly that no choice of square root remains.
\end{proof}

\begin{corollary}\label{main:hrv-all-genera}
The central-twist formula \eqref{eq:hrv-main} holds for every
$g\geq0$ and $n\geq1$.
\end{corollary}
\begin{proof}
Take one puncture, $\mu^1=(n)$, and monodromy $\zeta^{-1}I_n$,
where $\zeta$ is a primitive $n$th root of unity. This is generic.
Pairing a homogeneous symmetric function of degree $n$ with
$h_n$ is its one-letter evaluation. Since
$\widetilde H_\lambda[1;z^2,w^2]=1$, the specialization of
\eqref{main:Hmu} is precisely $\overline H_n$.
Formula \eqref{main:ordinary-formula} is therefore
\eqref{eq:hrv-main}. For $g=0,n>1$, the defining variety is
empty; the formula includes this case with value zero.
\end{proof}

\end{document}